\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=MidnightBlue,bookmarksnumbered=true,pdfstartview=FitH]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Every effectively closed space as a space of mapping degrees on the four-torus}}
\microtypesetup{expansion=false}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=2.1em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{question}{Question}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\definecolor{ink}{HTML}{16595E}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\N}{\mathbb N}\newcommand{\R}{\mathbb R}\newcommand{\T}{\mathbb T}\newcommand{\F}{\mathbb F}\newcommand{\A}{\mathbb A}
\newcommand{\Spec}{\operatorname{Spec}}\newcommand{\SL}{\mathrm{SL}}

\newcommand{\id}{\mathrm{id}}

\title[Mapping degrees on the four-torus]{Every effectively closed space as a space of mapping degrees on the four-torus}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
All partial integer matrices satisfy rank-two compactness and finite determination.
On the four-torus one marked integer at rank three realizes every
effectively closed Baire subspace, with unique completion of each
visible assignment modulo every integer. Even with a computable solution, uncountability versus
uniqueness is $\Sigma^1_1$-hard. One extra generic coordinate
recovers all closed rational affine schemes on finite-type arithmetic
tests. A fixed visible plane gives a continuum antichain under Borel reduction. One complete theory of marked
arithmetic domains represents all countable structures and homomorphisms.
One computable isomorphism class has $\Sigma^1_1$-complete recognition.
One endomorphism realizes every continuous map between
zero-dimensional Polish spaces by pullback. Tensor products modulo universal integer
divisibility realize precisely the reduced finite-type affine
$\mathbb Q$-schemes soluble over every $\mathbb Q_p$ and all
dominant morphisms between them.
\end{abstract}
\maketitle
\tableofcontents

\section{What the congruence tower determines}\label{new:intro}
Write $\T^d=\R^d/\Z^d$ with its standard orientation. For labelled linear fibrations
$F_i:\T^4\to\T^2$ with connected kernels, the observable integer at a pair of labels is
$\deg(F_i,F_j)$, the signed degree of the product map to $\T^2\times\T^2$. The tables
below have two sets of labels. Pairings on the same side vanish, and the cross block
contains three distinguished rows and columns forming $I_3$. The cross block has split
rank three and the corresponding symmetric pairing has split rank six. All fixed
prescriptions apart from the one integer parameter are zero or one.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.22\linewidth}X@{}}\toprule
\textbf{Question}&\textbf{Answer}\\\midrule
Integral completions & All effectively closed subspaces of $\Z^\N$, with unique polynomial reconstruction on every congruence scheme. Theorem~\ref{fac:full}. At rank two every finite projection stabilizes, even without anchors (Corollary~\ref{primitive:all}).\\
Finite-dimensional geometry & Every closed $Y\subseteq\mathbb A^d_\Q$ is recovered inside one generic affine $(d+1)$-space. One extra generic coordinate suffices and is optimal. Theorems~\ref{jets:one}, \ref{par:scheme}, Proposition~\ref{bound:algebraic}.\\
Arithmetic homotopy type & Every smooth quasi-projective arithmetic motivic type occurs. A model with generic $\mathbb A^4$ and reductions $\mathbb A^3$ represents the motivic projective line on smooth tests. Corollary~\ref{par:motives}.\\
Local dimension & For a flag $Y_1\supseteq\cdots\supseteq Y_s$, the dimension lost on completion is exactly the number of its closures through the point, at every prime. Theorem~\ref{loc:flag}.\\
Descent and dynamics & The binary model has an obstruction of order three. One permutation realizes all nonnegative hyperarithmetical entropies and infinity. Theorems~\ref{ar:branch}, \ref{dyn:entropy}.\\
Classification on a plane & Prime support gives a continuum antichain even with rigid rings. Theorems~\ref{graph:rigid}, \ref{pr:low} and Corollary~\ref{trans:antichain}.\\
All maps of structures & A computable fully faithful functor works in one complete theory. One endomorphism within it realizes all continuous maps of zero-dimensional Polish spaces. Theorem~\ref{freeze:effective}, Corollary~\ref{ext:end}.\\
Tensor products & Quotient by $\bigcap_m mT$ realizes the reduced affine schemes soluble over every $\Q_p$ and all dominant maps. Theorem~\ref{cone:adelic}.\\\bottomrule
\end{tabularx}
\end{center}

A congruence describes all $\Z/m$-algebras. A finite-type arithmetic
test instead uses a finitely generated $\Z$-algebra $R$. Writing
$R_\Q=R\otimes\Q$, our finite-dimensional model satisfies
\[
 X_Y(R)=\{x\in R^d:x_\Q\in Y(R_\Q)\}.
\]
For example, $Y=V(t^h)$ detects nilpotent thickness on
$\Z[\varepsilon]/(\varepsilon^k)$ even though the generic scheme is
the affine plane. The non-Noetherian locus in finite characteristic
detects the closure of $Y$ although every completed local ring there
is regular (Theorem~\ref{loc:defect}). The Rees construction lifts
polynomial maps of embedded pairs (Theorem~\ref{fun:rees}).
Even when every prime admits a solution over a finite
$\Z$-algebra inside $\Z_p$, existence after inverting finitely
many primes is computably enumerable complete
(Theorem~\ref{par:descent}).

Give $\Z$ the discrete topology. A list of forbidden finite prefixes
specifies an effectively closed $P\subseteq\Z^\N$. Reading the visible
entries gives a computable homeomorphism $X_e(\Z)\simeq P$.
Its inverse computes every degree. Every finite fragment is soluble
at every visible integer assignment.

The factorial construction excludes each forbidden sequence even
over proper localizations inside $\Q$. The binary construction permits
lifts over $\Z[1/3]$, but its isomorphisms over $D(2)$ and $D(3)$
have a gluing obstruction of order three. Both use the same incidence
equations.

\section{Binary degree prescriptions and their geometric realizations}\label{geo:sec}
For a commutative ring $R$, an anchored rank-three completion is a matrix $B$
over $R$ with three distinguished rows and columns forming $I_3$, satisfying
the prescribed entries and the vanishing of every $4$-minor. In block form,
\[
 B=\begin{pmatrix} I_3&V\\ U&W\end{pmatrix},\qquad W=UV .
\]
Indeed, the minor through the three anchors and a single entry of $W$ gives
this equality with coefficient one. Conversely it factors $B$ through $R^3$.
This works with arbitrary index sets because each individual minor is finite.

\begin{lemma}\label{geo:gates}
Every computably presented countable system of finite polynomial equations
over $\Z$ admits an anchored countable completion table built with $0,1$ pins.
The correspondence between solutions and full completions is natural in $R$.
The scalar variables occur as individual entries, and every entry of the
completed matrix is given by a computable finite integer polynomial in them.
The presentation is computable, including random access to the pins when finite
equation blocks have decidable addresses.
\end{lemma}
\begin{proof}
Use the row $A(s)=(s,0,1)$ for every scalar. To read the following display, pin
each displayed numerical coordinate to its value. Introduce every named row or
column with fresh local indices unless it is the shared scalar row. Pin to zero
its pairing with each previously specified incident vector in the last column.
The operations in the middle column indicate the defining order.
\[
\begin{array}{lll}
\text{new vector} & \text{type} & \text{incident vectors}\\ \hline
D_s=(1,1,-s) & \text{column} & A(s)\\
Y_s=(0,s,1) & \text{row} & D_s\\
V_s=(1,0,-s) & \text{column} & A(s)\\
H_s=(0,1,-s) & \text{column} & Y_s\\
P_{s,t}=(s,t,1) & \text{row} & V_s,H_t\\
L_t=(-t,1,0) & \text{column} & P_{1,t}
\end{array}
\]
Pin the first coordinate of $P_{1,t}$ directly. The two gates are
\[
 P_{s,t}\cdot D_u=s+t-u,\qquad P_{s,u}\cdot L_t=u-st.
\]
Set the appropriate pairing to zero. In the displayed order every
new coordinate is determined with coefficient $\pm1$, over any $R$.
Starting with $0,1$ and using $s+t=0$ for negation gives all integral
constants. Evaluation from the inputs and restriction back to the
scalar entries are inverse natural maps.
Factors in $UV$ now determine the entries between different blocks. The only
shared nonanchor slots are the explicitly named variables. Label a private
slot by the equation number, the gate address in its finite circuit, and its
local role. Inspecting one or two named finite circuits decides any putative
pin. A padded inactive equation may be omitted when its activity is decidable;
alternatively its local slots may be fixed coordinate vectors. A c.e. list
can always be arranged in bounded-time event slots, using a tautology when
no event occurs. With discrete integer coefficients each direction of the
correspondence computes one output entry after reading finitely many input
entries, so it gives a computable homeomorphism.
\end{proof}

Write $I$ for all row and column labels, including their six anchors. On the
oriented real four-torus take $h_0,h_1,h_2,h_3$ as the standard basis of
$H^1(\T^4;\Z)$. Set $a_i=h_0\wedge h_i$ and $b_i=h_j\wedge h_k$ for cyclic
$(i,j,k)$ in $(1,2,3)$. In this basis $L=H^2(\T^4;\Z)$ has symmetric wedge
pairing $D$ with $D(a_i,b_j)=\delta_{ij}$ and zero pairings on each side.
Its divided square is $q(\sum r_i a_i+s_i b_i)=\sum r_i s_i$.

A linear fibration $F:\T^4\to\T^2$ is a group homomorphism induced by a
surjection $\Z^4\twoheadrightarrow\Z^2$; its kernel is connected. If $v_F$
is the wedge of the two rows of its matrix, then
$\deg(F,G):=\deg(x\mapsto(F(x),G(x)))=D(v_F,v_G)$.
Every primitive integral vector with $q(v)=0$ is such a wedge. Indeed, its
nonzero rational two-form has rank two by the Pfaffian equation. Its rational
support plane cuts out a saturated rank-two lattice, a basis of which extends
to an integral basis of $H^1$. Primitivity fixes the wedge up to orientation.
All ordered bases giving a specified wedge form a free transitive
$\mathrm{SL}_2(\Z)$-set.

\begin{theorem}\label{geo:realize}
Let $X$ be the space of full integral completions from Lemma~\ref{geo:gates},
possibly with specified scalar values. Prescribe zero pair degrees within
each side and the original pins on the cross pairs. Take the product topology
on the countable lists of linear maps, giving each integer matrix the discrete
topology. The space of all labelled realizing families is computably
homeomorphic to
\[
 X\times O(L,D)\times\mathrm{SL}_2(\Z)^I .
\]
With the six anchor cohomology classes fixed in the displayed basis, quotienting
by the independent orientation-preserving target basis changes gives exactly
$X$. With free anchors, quotienting by those target changes and by one common
orientation-preserving linear change of source gives four copies of $X$.
\end{theorem}
\begin{proof}
Given $B$, put a row with anchor coordinates $r$ in $\langle a_i\rangle$
and a column with coordinates $s$ in $\langle b_i\rangle$. Their pairings
give exactly $B$. The vectors are primitive because their coordinates include
a pinned one. Every isometry of $L$ preserves these properties, hence gives
realizing classes. Conversely the Gram matrix of the six anchor classes is
$\left(\begin{smallmatrix}0&I_3\\I_3&0\end{smallmatrix}\right)$, whose
determinant is $-1$. The anchors form an integral basis: the square of their
index equals the quotient of the two Gram determinants. Their ordered values
therefore give the unique isometry taking the standard frame to the observed
frame. Pairing with these anchors forces all remaining coordinates. Over a
general ring the corresponding factorization by $q$-null vectors is
$X(R)\times O(q,R)$ by the same coordinate argument: the frame matrix has unit
determinant, and the basis values of $q$ together with its polar pairings
determine $q$. The quadratic equation keeps its meaning in characteristic
two. Every permitted full array over $\Z/m$ also occurs as the pair degrees
of an integral family taken modulo $m$: in the standard frame lift the three
anchor coordinates of each slot independently to integers, retaining a
designated coordinate one. The resulting primitive null vectors give genuine
fibrations. The prescriptions in this assertion hold modulo $m$.

For each primitive null vector an effective basis choice is given by
enumerating ordered integer row pairs in increasing bounded boxes until their
wedge equals that vector. Two such pairs differ by a unique oriented change
of basis. The section, recovery of the changes of basis, and the isometry
read from the frame are computable and coordinatewise continuous. This gives
the stated product and the quotient with the frame fixed.

For a finite set of table pins, keep every finite arithmetic circuit touched
by those pins, including the circuits owning either endpoint of a requested
entry. Only finitely many input equations are then involved. An integral
solution to this finite subsystem, with all visible values already specified,
gives the required vectors on these slots. Give the other scalar rows their
specified visible value or any integer value, as applicable, and fill
all remaining private triples by primitive vectors. Their dot products
satisfy every rank minor simultaneously. The standard frame construction
therefore realizes the requested finite fragment by an actual family of
connected-kernel fibrations, with the prescribed visible sequence.

For the quotient by source changes put $E=\langle a_i\rangle$ and
$F=\langle b_i\rangle$. The exterior square of a source change acts through
$\bigwedge^2\mathrm{SL}_4(\Z)$. We show that the four left cosets in $O(L,D)$
have representatives $1,-1,\tau,-\tau$, where $\tau$ exchanges $a_i$ with $b_i$.
A maximal totally null rational three-space is either
$v\wedge\Q^4$ or $\bigwedge^2 H$ for a hyperplane $H\subset\Q^4$. To see
this, two independent forms in it have support planes meeting in a line
$\langle v\rangle$, spanning a hyperplane $H$. A third plane meeting
both and missing their common line lies in $H$. If it occurs, its form and
the first two span $\bigwedge^2H$. Otherwise all forms contain $v$ as a factor.
Two spaces of the same type meet nontrivially, so $gE$ and $gF$ have opposite
types for every $g\in O(L,D)$.

After right multiplication by $\tau$ if needed, $gE$ has the first type.
An integral change of basis of determinant one moves its primitive common
line to $\Z h_0$. Both the resulting image of $E$ and $E$ are saturated,
so they coincide. The action on $E$ is now $P\in\mathrm{GL}_3(\Z)$.
An overall minus sign makes $\det P=1$. Remove $P$ by the exterior square
of $\operatorname{diag}(1,P)$. The residual matrix has the form
$\left(\begin{smallmatrix}I&S\\0&I\end{smallmatrix}\right)$ with
$S$ skew symmetric by preservation of $D$. Every such matrix is induced by
$h_i\mapsto h_i+t_i h_0$ for $1\le i\le3$: the coefficient change in
$b_i$ is $t_j a_k-t_k a_j$. This proves exhaustion. Exterior squares preserve
the two types, and any integral source change fixing $E$ acts on $E$ with
positive determinant. Indeed it acts by $s=\pm1$ on $\Z h_0$ and by $C$ on
the quotient with $s\det C=1$, hence $\det(sC)=1$. These invariants
distinguish the four cosets. The discrete frame is read at six coordinates,
and the four representatives supply continuous computable sections of the
orbit map. One can decide the coset by enumerating $\mathrm{SL}_4(\Z)$ and
the four representatives until a factorization appears.
\end{proof}

A class modulo oriented target changes can equivalently be recorded as its
connected kernel subtorus with its induced quotient orientation. For the
usual Hausdorff topology on closed subsets of the flat torus, the space of
two-dimensional connected subtori is discrete. Indeed, if $K_n\to K$ then
each of two independent characters defining $K$ maps $K_n$ into an arbitrarily
small arc about zero. Connectedness forces each character to vanish on
$K_n$ for large $n$. Thus $K_n\subset K$, and equality follows by dimension.
Consequently the quotient with fixed anchor classes gives $X$ also as a space
of countable configurations of oriented connected subtori in the natural
product topology.

\begin{corollary}\label{geo:raw}
If $I$ is countably infinite and $X\ne\varnothing$, the space of realizing
families of parametrized linear maps is classically homeomorphic to Baire
space. As a mass problem it is uniformly Medvedev equivalent to $X$: either
kind of solution computes a solution of the other kind by fixed algorithms.
\end{corollary}
\begin{proof}
Projection and the section with the standard frame and the chosen target
bases give the effective equivalence. For the classical assertion,
$\mathrm{SL}_2(\Z)^I$ is Baire space. The product in
Theorem~\ref{geo:realize} is zero dimensional, separable and completely
metrizable: $X$ is closed in a countable product of discrete spaces. Every
nonempty clopen subset contains a basic clopen cylinder with an unrestricted
target coordinate. At any desired mesh it admits a countable disjoint clopen
partition by refining a countable clopen base and removing earlier members.
If that partition is finite, split a cylinder inside one member into infinitely
many pieces at an unrestricted target coordinate, keeping the clopen
remainder when nonempty. Recursion gives partitions with countably infinite
branching and mesh tending to zero. Every branch determines one point by
completeness, and these partitions give the required homeomorphism.
\end{proof}

\begin{corollary}\label{geo:manifold}
Let $M$ be a closed connected oriented four-manifold with $b_1(M)\le4$.
There is a pair of maps $M\to\T^2$ of product degree one precisely when
$b_1(M)=4$ and evaluation of $\bigwedge^4H^1(M;\Z)$ on $[M]$ is unimodular.
Whenever this holds, for every partial prescription the full pair-degree
arrays of $\pi_1$-surjective maps $M\to\T^2$ agree with the full arrays of
linear connected-kernel fibrations on $\T^4$.
\end{corollary}
\begin{proof}
Four classes evaluating to one are independent. In rank four, writing them
in an integral basis expresses the evaluation as the basis evaluation times
the coordinate determinant, so both factors are units. Conversely a suitably
oriented basis defines $A:M\to\T^4$ of degree one by its coordinate
maps to the circle. The induced map on fundamental groups is the
projection onto the free abelianization in this basis. Every map
$M\to\T^2$ is classified up to homotopy by its two integral degree-one
cohomology classes since $\T^2$ is a $K(\Z^2,1)$. It is therefore homotopic
to a unique linear homomorphism $\T^4\to\T^2$ composed with $A$. The map
induces a surjection on fundamental groups exactly when the linear
homomorphism has primitive row lattice of rank two. Multiplication by
$\deg A=1$ preserves every pair degree, in any number of slots.
\end{proof}

\section{A table with a unique completion in every congruence}
\label{fac:section}
We first record the recurrence suggested in correspondence by Dot.
This gives a short construction of the congruence property.
For a discrepancy $d\in\Z_{\ge0}$ put $P_0=1$ and
\[
 P_i=\prod_{k=1}^i(d-k)^2,\qquad
 b_i=(i+2)P_i,\qquad w_i=1+b_iw_{i+1}\quad(i\ge0).
\]
\begin{lemma}\label{fac:dot}
Every positive-characteristic ring admits exactly one solution for the $w_i$
at every $d$, and the solution modulo any integer is polynomial in $d$.
An integral discrepancy has an integral solution precisely when $d>0$,
and that solution is unique.
\end{lemma}
\begin{proof}
The product of $r$ consecutive multipliers is a multiple of $r!$ in
$\Z[d]$, since the factors $i+2$ are consecutive. Iterating from index
$i$ until $r!$ vanishes therefore determines $w_i$ as a finite polynomial.
These polynomials give compatible solutions by another iteration.
For $d>0$ all $b_i$ vanish from $i=d$ onward. For $d=0$ put
$B_0=1$, $B_n=\prod_{i<n}b_i$. The residue of $w_0$ modulo $B_n$ is
$S_n=\sum_{i<n}B_i$. Here $P_i=(i!)^2$, all $b_i\ge2$,
and $b_i\to\infty$. Hence $S_n\to\infty$ and
$B_n-S_n\ge(b_{n-1}-2)B_{n-1}\to\infty$.
No fixed integer lies in all the prescribed residue classes.
\end{proof}

We move the vanishing factors from the multipliers to the increments.
This makes the generic scheme affine space and allows a uniform bound at
each prime. Set
\[
 L_i=((i+2)!)^{2^{i^2}},\quad C_0=1,\quad
 C_n=\prod_{i<n} L_i,\qquad
 w_i=P_i(z)+L_iw_{i+1}.                                    \tag{*}
\]
There are two choices for $P_i$. For a discrepancy register use
$P_i(z)=\prod_{k=1}^i(z-k)^2$. For a register on a visible scalar use
$P_i(z)=\prod_{k=1}^i(z-a_k)^2$, where
$(a_k)_{k\ge1}=0,1,-1,2,-2,\ldots$. Both empty products are one.
In either case set $S_n(z)=\sum_{i=0}^n C_iP_i(z)$.

\begin{lemma}[Simultaneous transcendence at the finite places]\label{fac:height}
Let $v$ be a finite place of a number field $K$, and let $z\in K$
be integral at $v$. If none of the factors $z-a_k$ vanishes (with
$a_k=k$ in the discrepancy register), the convergent $v$-adic series
$\lim_n S_n(z)$ is transcendental over $K$. If a factor vanishes, all
tails of the series are finite sums. For an ordinary integer input at
which a factor vanishes, every tail is an ordinary integer.
\end{lemma}
\begin{proof}
If $v$ lies over $p$, then eventually $\operatorname{ord}_p(L_n)\ge2^{n^2}$.
Together with $v(P_i(z))\ge0$, this proves convergence. Suppose the limit
equals an algebraic $y$. Enlarge $K$ to $K(y)$ inside the completion
and take its induced place. Choose an integer $D\ge1$ such that $Dz,Dy$
are algebraic integers. For $n\ge1$ the number
$u_n=D^{2n+1}(y-S_n(z))$ is an algebraic integer. If it is nonzero,
its absolute norm is divisible by $p^{2^{n^2}}$ for every sufficiently
large $n$, since $y-S_n(z)$ belongs to $C_{n+1}\mathcal O_v$ in the
completion. On the other hand, over all complex embeddings $\sigma$ of
this one number field,
\[
 |\sigma(P_i(z))|\le (i+1+\max_\sigma|\sigma z|)^{2i}.
\]
Consequently $\log|N(u_n)|=O_{K,z,y}(\log C_n+n\log(n+2))$
as an upper bound when $u_n\ne0$. Also
$\log C_n=O(n^2\log(n+2)2^{(n-1)^2})=o(2^{n^2})$.
The norm inequalities are incompatible. Hence $y=S_n(z)$ for every
sufficiently large $n$, contradicting
$S_n(z)-S_{n-1}(z)=C_nP_n(z)\ne0$. The termination assertion follows
from the defining product.
\end{proof}

For each visible coordinate $x_j$ use its own register of the second
kind. A fixed effective enumeration addresses all triples $(a,s,t)$
with $a$ an integer, $s$ a finite word of integers and $t$ a time.
A triple is active if program $a$ enumerates $s$ at time $t$, with
negative programs inactive. This predicate is decidable by bounded
simulation. Put
\[
 d_{a,s}=(u-a)^2+\sum_{j<|s|}(x_j-s_j)^2 .
\]
Attach a discrepancy register on $d_{a,s}$ to every active triple.
An inactive triple may carry a register with all increments zero.
Take all scalar equations together with the distinguished parameter $u$.
Write $X_e$ for the fibre $u=e$, $B=\Spec\Z[x_0,x_1,\ldots]$ for its
visible base and $P_e$ for the complement of the enumerated cylinders.

\begin{theorem}\label{fac:full}
These equations present a single computable partial degree table on
the oriented four-torus with the following properties.
\begin{enumerate}
\item $X_e(\Z)\to B(\Z)$ identifies the full integral array space
computably homeomorphically with $P_e$. Every finite fragment has an
integral realization above every prescribed entire visible integer sequence.
\item For every $m\ge2$, the visible projection
$X_e\times\Spec(\Z/m)\to B\times\Spec(\Z/m)$ is an isomorphism
of schemes. These canonical isomorphisms commute with all changes of
modulus. Over any commutative ring $R$ complete and separated for a
$p$-adic topology, and over every profinite ring, visible projection
on points is a bijection, a homeomorphism for the indicated topologies.
\item Over $\Q$ the visible projection is a trivial affine-space bundle
in countably many coordinates, one free initial value per register.
Over $\Z$ the entire $X_e$ is a flat normal integral inverse limit of
finite-dimensional affine spaces with affine transition maps.
\end{enumerate}
\end{theorem}
\begin{proof}
When $u=e$ and the visible entries are integers, the guards terminate,
and the discrepancy of an active register vanishes precisely when
$a=e$ and $s$ is a prefix of the given sequence. Each nonzero discrepancy
is a positive integer and its increments eventually vanish. If every
register terminates, truncating its sum after its first zero increment
computes its integral solution:
\[
 w_i=\sum_{j\ge i}(C_j/C_i)P_j(z).
\]
All homogeneous tails in $\Z$ vanish by divisibility by arbitrarily
large powers of two. At an active zero discrepancy
Lemma~\ref{fac:height} rules out an integral solution. The inverse on
$P_e$ computes each requested coordinate from finitely many visible inputs,
finding the terminating index by integer arithmetic. In a finite fragment
put a terminal value zero beyond every prescribed recurrence and solve
backwards. The binary incidence construction identifies the scalar
variables with literal degree entries and all remaining entries with
finite polynomial expressions. Its anchored torus realization therefore
transfers these facts to genuine arrays, including the assertion with
all visible integer entries fixed.

Modulo $m$, for any $i$ one has $m\mid C_j/C_i$ for all sufficiently
large $j$. Iteration gives the displayed formula as a finite integer
polynomial in the visible coordinates modulo $m$. Its values satisfy
the recurrences, and iterating any solution gives the same polynomials.
This proves the scheme isomorphism, with its compatibility, over every
algebra of characteristic dividing $m$. Over a $p$-adically complete and
separated ring take inverse limits modulo $p^k$. Over a profinite ring
take the inverse limit over its finite quotient rings. The formulae for
each modulus use finitely many input coordinates, proving continuity.

Over $\Q$ every $L_i$ is invertible and each initial $w_0$ is free.
For finite stages retain finitely many visible variables, finitely many
registers at finite depths, and the input variables needed by their
polynomials. Eliminate each earlier register coordinate in favour of its
terminal coordinate. This gives an ordinary polynomial ring over $\Z$.
Increasing depth substitutes $w_i=P_i+L_iw_{i+1}$, which is injective
as seen over $\Q$. Increasing the finite sets adjoins independent
variables. The directed union is therefore a flat domain. A rational
function integral over this union and a monic equation witnessing its
integrality already occur at one common finite stage, where normality
puts the function in the ring.
\end{proof}

\begin{theorem}[Arithmetic test rings]\label{fac:rigidity}
In each of the following cases the map $X_e(\Z)\to X_e(R)$ is a
bijection:
\begin{enumerate}
\item $R$ is any nonfield domain whose fraction field is an algebraic
extension of $\Q$.
\item $R$ is any characteristic-zero domain finitely generated as a
$\Z$-algebra, in arbitrary transcendence degree.
\end{enumerate}
In particular all localizations of number rings strictly contained in
their fraction field and all subrings of the algebraic integers
that contain $1$ satisfy the conclusion.
\end{theorem}
\begin{proof}
In the first case some rational prime $p$ is a nonunit, since an algebraic
domain containing $\Q$ is a field. Choose a maximal ideal above $p$
and a valuation ring of $\operatorname{Frac}(R)$ dominating the local
ring there. On every number field in the fraction field its restriction
is a valuation ring at a finite place above $p$. For each register,
all tails belong to this valuation ring. In fact the tails belong to
the one finite field generated by its input $z$ and its initial value
$w_0$, since $w_{n+1}=(w_0-S_n(z))/C_{n+1}$. Consequently $w_0$
is the limit of $S_n(z)$ at the indicated finite place. The visible
guards and Lemma~\ref{fac:height} force all visible coordinates to belong
to $\Z$. A matching discrepancy would now force a transcendental initial
value, so every active register terminates. Its solution is the unique
integral one, since elements divisible through all $C_n$ in the selected
valuation ring vanish. Inactive homogeneous registers vanish for the same
reason.

For the second case, every algebraic point of the generic fibre induces
a homomorphism $R\to\overline{\Q}$. Its image is contained in
$\mathcal O_L[1/N]$ for one number field $L$ and one integer $N$, by
finite generation. Hence that image is a nonfield, to which the first
assertion applies. If a visible element $x\in R$ were transcendental
over $\Q$, the resulting dominant morphism
$\Spec(R\otimes\Q)\to\mathbb A^1_\Q$ would have constructible image
containing a nonempty open. Specialize $x$ to a noninteger rational
in that open, then take an algebraic point of this nonempty finite-type
fibre. This contradicts the visible integer restriction just obtained.
If $x$ is algebraic over $\Q$, any algebraic point induces an embedding
of $\Q(x)$ and therefore cannot take $x$ to an integer unless $x$ already
is that integer. All visible elements thus belong to $\Z$. Evaluation
at any algebraic point shows they are allowed. Every register then has
the same integer values at all algebraic points of the generic fibre.
Those points are Zariski dense, and $R$ is a characteristic-zero domain,
so the register values already equal the same integers in $R$.
\end{proof}

\subsection{The universal division group and its torsor}
The cofinality of the $C_n$ in the divisibility order gives a canonical
identification
\[
 H=\varprojlim(\mathbb G_a\xleftarrow{L_0}\mathbb G_a
   \xleftarrow{L_1}\cdots)
  =\operatorname{Hom}_{\Z}(\Q,\mathbb G_a),\qquad
 \mathcal O(H)=\Z[t/r:r\ge1]\subset\Q[t].
\]
The middle formula is a functor on rings, taking homomorphisms of
additive groups. A sequence $y_i=L_i y_{i+1}$ gives the image of
$1/C_i$ as $y_i$. It follows that $H_{\Q}\cong\mathbb G_{a,\Q}$,
whereas $H_{\Z/m}$ is the trivial group scheme for every $m\ge2$.

\begin{proposition}\label{fac:torsor}
For any torsion-free commutative ring $A$, write
$\widehat A=\varprojlim_m A/mA$, with moduli ordered by divisibility.
There is a natural isomorphism
\[
 H^1_{\rm fpqc}(\Spec A,H)=\widehat A/\operatorname{im}(A).
\]
For any set of indices $I$ the corresponding group for $H^I$ is the
$I$th power of this quotient. The projection $X_e\to B$ is the torsor
whose class in these coordinates has entries
$\sum_{i\ge0}C_iP_i(z)\pmod{\mathcal O(B)}$.
\end{proposition}
\begin{proof}
On $V=\prod_{i\ge0}\mathbb G_a$ let
$\delta(y)_i=y_i-L_iy_{i+1}$. Its kernel is $H$. The equation
$\delta y=c$ is solvable fpqc-locally: its coordinate algebra is a
filtered colimit of polynomial algebras, hence flat, with nonzero
fibre over each residue field. Over a field of characteristic zero its
fibre ring is polynomial in one variable and over a field of positive
characteristic it is that field. The same argument applies to any product
of the equations, since finite tensor products of nonzero algebras over a
field remain nonzero and their transition maps on adjoining factors are
injective. Also $H^1_{\rm fpqc}(\Spec A,V^I)=0$ by coordinatewise
faithfully flat descent for the additive group. For example, a cocycle
on a faithfully flat affine trivializing cover is solved one coordinate
at a time by the exact augmented Amitsur complex. Thus the torsor group
is the cokernel of the difference map on global sequences, one copy per
index. Sending $c$ to $\sum C_i c_i$ in $\widehat A$ is surjective by
successive lifting from $A/C_n A$. It takes $\delta y$ to the image of
$y_0$. Conversely, if the sum equals the image of $y_0\in A$, use
$y_n=(y_0-\sum_{i<n}C_ic_i)/C_n$ in $A$. Divisibility follows from the
congruence at $C_n$, and torsion-freeness makes the quotients a compatible
solution. Substitution of the prescribed increments gives the final
formula.
\end{proof}

In particular every computably specified $\alpha\in\widehat\Z$ can
serve as a prescribed obstruction on a matching discrepancy. Use the
Newton factors $P_i(z)$ from the discrepancy register and replace its
increment by $k_iP_i(z)$. At a match, $P_i(0)=(i!)^2$. The integers
$D_i=C_i(i!)^2$ have $D_0=1$, satisfy $D_i\mid D_{i+1}$,
and are cofinal. Take $k_i$ to be the mixed-radix digits of $\alpha$ in
the radices $D_{i+1}/D_i$. Then $\sum_i C_i k_iP_i(0)=\alpha$ and all
nonmatching integral registers still terminate. If
$\alpha\notin\operatorname{im}\Z$, every matching register has no integral
solution, while its $p$-adic initial value is exactly $\alpha_p$ at
every prime $p$. This prescription need not yield transcendence. The
uniform choice $k_i=1$ is the one for which Lemma~\ref{fac:height}
proves simultaneous transcendence at every prime.

\section{A rank threshold for finite observations}\label{rk:section}
An anchored rectangular table of split rank $d$ contains a fixed
$I_d$ in specified rows and columns. Each extra row and column is read
in the corresponding anchor coordinates. We call the table
\emph{normalized} here when one designated coordinate in each such
slot is prescribed to be $1$. These are the affine charts used by
the rank-three arithmetic gates. Additional entries may have arbitrary
prescribed integer values. The minors through $I_d$ give the other
entries as scalar products.

\begin{theorem}\label{rk:main}
Let $B$ be any countable normalized rank-two table over $\Z$.
\begin{enumerate}
\item Every finitely solvable system of prescriptions has an integral
completion. This remains true after prescribing any further scalar
coordinates, finitely or countably many.
\item For every finite list of anchor coordinates, a finite subtable
has exactly the same set of realized tuples as the full countable
table. This set is a finite union of integral loci defined by equations
of the forms
\[
     t_i=\pm t_j+c,\qquad t_i=c,\qquad c\in\Z .
\]
For any finite list of degree entries, including unreported
cross entries, one finite subtable has exactly the same realized tuples.
\item For one scalar coordinate the possible integers form a finite set
or all of $\Z$. For an arbitrary single entry they form a finite union
of singletons, arithmetic progressions and sets
$\{1\pm n^2+bn:n\in\Z\}$, with integer $b$.
\end{enumerate}
The finite-subtable assertions are existential. For uniformly effective
tables with known normalizations, integral nonemptiness is co-c.e.,
and a nonempty solution space has a completion computable in the
halting set.
\end{theorem}
\begin{proof}
In each nonanchor slot the free coordinate is an integer $t$.
Depending on the two chosen normalizing coordinates, a cross entry is
either $t+s$ or $1+ts$. A pin on a scalar coordinate is a unary
equation. To impose $1+ts=k$ with $k\ne1$, branch on the finitely
many ordered integer divisor pairs of $k-1$. To impose $ts=0$,
branch on $t=0$ or $s=0$. Each alternative imposes only unary
equations. Let $D$ be the product, over all product constraints,
of their finite sets of choices. For each finite subsystem consider
the set of choices in $D$ for which its resulting linear equations
are soluble over $\Z$. These are clopen conditions, because only
finitely many choices occur. Finite solvability gives their finite
intersection property. By compactness of $D$ one can make all choices
simultaneously so that every finite set of the remaining equations
has an integral solution.

It remains to solve a finitely soluble system of unary equations
and $t+s=k$ relations. In each connected component of the latter
graph choose a root, with value $v$. Transport along one finite path
to each vertex expresses its value as $\pm v+c$. Each additional
edge or unary pin now gives a test on $v$ whose solution set is empty,
a singleton, or all of $\Z$. Every finite family of such tests is
consistent, since the paths used to derive it are finite. Therefore
the root has an allowable value. Choosing such a value independently
in each component yields a global integral assignment. This proves
the first assertion, including all additional scalar pins.

For a finite subsystem and a fixed branch, path transport also
computes the projection to any finite set of displayed scalar
coordinates. A component with free root gives signed translates
of one arbitrary integer. A component with fixed root contributes
a fixed tuple. Unobserved components require only consistency.
Consequently each finite-subsystem projection is a finite union of
the stated integral affine loci. In particular it is closed in the
Zariski topology on $\Z^k$ inherited from $\mathbb A^k_{\Q}$. List
the constraints in increasing finite subsystems, always including
the displayed slots and their normalizations. Their projections form a
descending chain of closed sets in this Noetherian space.
The chain stabilizes. Its intersection equals the full projection by
the first assertion applied with the displayed tuple fixed. To treat
arbitrary entries, retain the finite list of scalar coordinates in
all their incident slots and apply the dot product at the end.

In one coordinate a signed affine locus is a singleton or the whole
line. In two coordinates the loci are points, the plane, horizontal
or vertical lines, and the lines $s=\pm t+c$. The images of each
under $1+ts$ are as asserted. The map $t+s$ yields only singletons
and arithmetic progressions. These computations include the empty
set and constant entries.

Finite solvability is decidable by the finite branching and graph
calculation. An inconsistent finite fragment witnesses emptiness.
For a nonempty effective system, an oracle for the halting set tests
whether a prescribed finite scalar tuple extends to the countable
table. Visit all scalar slots in order and choose the first integer
in a fixed enumeration that passes this test. Every finite constraint
is then satisfied. All other entries are computable dot products.
\end{proof}

Thus normalized rank two has the finite observation property, whereas
at rank three one normalized table realizes every effectively closed
Baire subspace and has a lightface $\Sigma^1_1$-complete set of soluble
parameters. In rank two even $\Z\setminus\{0\}$ cannot be the set of
values of a single normalized scalar. We next remove the normalization
from the compactness and finite observation assertions.

\subsection{Primitive slots without designated unit coordinates}

\begin{theorem}[Compactness and finite determination]\label{primitive:compact}
In a countable anchored rank-two table over $\Z$, require every
slot to be primitive. Prescribe arbitrary integer entries.
Finite solvability implies integral solvability. Moreover, for
every finite list of observed entries, some finite subtable has
exactly the same set of observed tuples as the whole table.

Both assertions hold over a domain $R$ with an absolute value
having finite bounded sets and with $R/kR$ finite for every
$k\ne0$, using unimodular slots. Examples include imaginary
quadratic orders and $\F_q[t]$ with the degree absolute value.
\end{theorem}
\begin{proof}
Turn each column $(a,b)$ into $(-b,a)^t$, so the constraints
are signed determinants of unimodular vectors. Include the two
standard basis vectors in every finite subsystem. The anchors
are held fixed. Take solutions on an increasing exhaustion and
denote their vectors by $v_i(m)$, each defined for all large $m$.
After diagonal extraction, every pairwise determinant is either
eventually constant or tends in absolute value to infinity.
Indeed every bounded set in $R$ is finite.

Identify vectors that are eventually parallel, remembering their
unit multipliers. Two parallel unimodular vectors differ by a unit,
and the unit group is finite, since every unit has absolute value
one. Pass to a further subsequence so that all these multipliers
are constant. Call the resulting classes directions.

For two distinct directions with constant determinant $k\ne0$,
form a set of directions by including all those with bounded
determinants against both. Call such a set a block. In the basis
of the defining pair over the fraction field, each direction
in the block has eventually constant coordinates by Cramer's rule.
Thus every two directions in the block have bounded determinant,
and every two distinct ones define the same block. In particular
distinct blocks share at most one direction.

The incidence graph of directions and blocks is a forest.
Otherwise let $v_1,\ldots,v_l$ represent the directions on a
simple cycle, with cyclic indices. Consecutive determinants
$k_i=\det(v_i,v_{i+1})$ are fixed and nonzero. Each
$\det(v_{i-1},v_{i+1})$ must diverge, since a bounded value
would identify the two incident blocks. But
\[
 \det(v_{i-1},v_{i+1})v_i=k_i v_{i-1}+k_{i-1}v_{i+1}.
\]
For each large $m$ take $i$ of maximal vector norm, using the
maximum of the two coordinate norms. The displayed identity bounds
the absolute value of the left coefficient by
$|k_i|+|k_{i-1}|$, a contradiction.

Each block admits a single realization over $R$. Indeed a
unimodular first vector can be sent to $(1,0)^t$ by
$\SL_2(R)$. The second then has the form $(a,k)^t$, and a shear
chooses $a$ modulo $kR$. There are finitely many possibilities.
Pass to a subsequence fixing one for each block. The constant
coordinates above now give a simultaneous realization of the
whole block, since each individual vector eventually occurs in
this frame and is unimodular. Along the forest, attach successive
blocks by determinant-one transformations taking the shared
vector to its assigned value. Start with the anchor block in the
standard frame. Other roots can be placed arbitrarily. Restore
the unit multipliers. All prescriptions hold, since each nonzero
one lies in a block and every zero one identifies directions.

For finite determination suppose each finite stage has a solution
whose observed tuple does not extend. Use these solutions for the
same extraction. In each component join the finitely many observed
directions and anchor directions by the finite paths of the forest.
For large $m$ their vectors and those on these paths can be kept
exactly as in the $m$th solution. Indeed, for every block on these
paths its chosen frame at stage $m$ takes the fixed realization
back to the given vectors on the paths, by eventual constancy for
this finite list. Extend to the other blocks as before. This
extends the observed tuple, a contradiction.
\end{proof}

\begin{corollary}\label{primitive:effective}
For effective primitive rank-two integer tables, nonemptiness is
co-c.e. and every nonempty table has a completion computable in
the halting set.
\end{corollary}
\begin{proof}
A finite determinant system on primitive vectors is decidable.
One may test it in the monadic theory of the virtually free group
$\SL_2(\Z)$. Explicitly write $v_i=g_i(1,0)^t$.
For prescribed determinant $k$ the lower left entry of
$g_i^{-1}g_j$ must be $k$. For $k\ne0$ these group elements form
a finite union of double cosets of the upper unitriangular subgroup,
indexed by unit classes modulo $|k|$. For $k=0$ use that subgroup
and its negative. These are regular path relations in a Cayley
graph, hence monadically definable. For example, reachability by a finite automaton is membership in
every forward-closed family of vertex sets indexed by its states
and containing the initial vertex in the initial state. Apply the
decidability theorem
of Muller and Schupp \cite{primitive:MS}. The two anchor vectors
can be fixed by a common change of basis. Theorem~\ref{primitive:compact}
now gives the same finite inconsistency test and successive
coordinate selection as in Theorem~\ref{rk:main}.
\end{proof}

\begin{corollary}[Arbitrary partial integer matrices]\label{primitive:all}
Let the row and column sets have any cardinalities. An integer
partial matrix admits an integral completion of rank at most two
if every finite submatrix does. For any finite list of entries,
the projection of the completion space onto this list is already
the projection for one finite submatrix containing it. Every
such completion factors through $\Z^2$.

For uniformly computable countable instances, existence is
co-c.e.-complete, even with binary prescriptions. A completion,
when one exists, can be computed with the halting set.
\end{corollary}
\begin{proof}
Any integral matrix of rational rank $s\le2$ has an integral
factorization of width two. Projection to $s$ suitable coordinates
is injective on the rational row space. The integral row module
thus embeds in $\Z^s$ and a basis gives the factorization.
Adjoin a free pair of standard anchors and work with determinant
constraints as above.

Take an ultrafilter on the finite submatrices containing every
tail under inclusion. Use one solution for each submatrix.
If finite determination fails, choose solutions whose observed
tuples have no global extension, starting on the tail containing
all observed positions. For each vector first decide along the
ultrafilter whether it vanishes. Write each nonzero vector as
its positive content times a primitive vector. At a vertex with
a nonzero prescription the content divides that prescription,
so it is constant on a set in the ultrafilter. At other vertices
only the zero constraints matter.

Apply the block argument to the primitive parts. In place of
subsequence extraction, a determinant takes a fixed value on
a set in the ultrafilter or exceeds every fixed bound in absolute
value along the ultrafilter. The signs and the finitely many
frame choices for each block likewise have selected values.
Every identity or contradiction used for a finite path or cycle
requires only finitely many of these choices at once. Thus the
same forest construction works in arbitrary cardinality.
At the finitely many observed vertices keep the primitive parts
from one common stage as in Theorem~\ref{primitive:compact},
including all vanishing decisions and all determined contents
there. Restore those actual contents even at observed vertices
incident only to zero constraints. Elsewhere use the selected
contents, or one when free, and restore zero vectors. This gives
a global solution preserving the stage tuple.

Finite feasibility is decidable by the preceding determinant
test, enumerating the finitely many positive divisors at vertices
with nonzero prescriptions and setting the other vectors to zero.
This also applies after prescribing any finite set of further
matrix entries. Searching for a finite obstruction and selecting
successive entries gives the two upper bounds. For hardness,
at stage $m$ prescribe a fresh $3\times3$ identity block exactly
if a given computation halts for the first time at step $m$.
All other positions are free.
\end{proof}

\section{Arbitrary closed schemes on arithmetic test rings}\label{jets:section}

Let $V=\mathbb A^n_{\Z}$. For an affine test scheme
$\Spec R$ of finite type over $\Z$, write $R_{\Q}=R\otimes_{\Z}\Q$.
The following realization allows arbitrary singularities and nilpotent
structure in the prescribed characteristic-zero equations. The generic
fibre of the realization has just one extra affine coordinate.

\begin{theorem}\label{jets:one}
For every closed subscheme $Y\subseteq V_{\Q}$ there exists a
countably presented affine integral scheme $X\to V$, realizable as
a normalized rank-three degree table on the four-torus, with the
following properties.
\begin{enumerate}
\item Projection induces isomorphisms
$X_{\Z/m}\to V_{\Z/m}$ for every $m\ge2$, and over $\Q$ it is
isomorphic to the projection $V_{\Q}\times\mathbb A^1_{\Q}\to V_{\Q}$.
\item On every finitely generated $\Z$-algebra $R$, including nonreduced
algebras, projection is a natural bijection
\[
 X(R)\ \simeq\ \{x\in R^n:x_{\Q}\in Y(R_{\Q})\}.
\]
Consequently, for any integral model defined by the chosen equations,
$X$ and that model have the same marked functor of points on all
torsion-free finite-type arithmetic test rings.
\item The scheme $X$ is an inverse limit of copies of
$\mathbb A^{n+1}_{\Z}$, with the visible coordinates fixed. In particular
it is flat and normal. For any finite set of the table prescriptions,
all visible integer assignments extend on that finite set.
\end{enumerate}
The construction is effective in a finite list of defining equations.
\end{theorem}

\begin{proof}
After multiplying by integer denominators write
$Y=V(f_1,\ldots,f_r)$ with $f_j\in\Z[x_1,\ldots,x_n]$. Take the
cofinal radices $L_i$ and $C_i=\prod_{k<i}L_k$ used in
Lemma~\ref{fac:height}, starting with $C_0=1$.
That lemma applied at a matching discrepancy gives an effectively
specified $\alpha\in\widehat\Z$ whose component $\alpha_p$ is
transcendental over $\Q$ at every prime $p$. For $1\le j\le r$ choose
ordinary mixed-radix digits $c_{i,j}$ such that
$\alpha^j=\sum_{i\ge0}C_ic_{i,j}$ in $\widehat\Z$.
These digits are computable from the residues of $\alpha$.
Use one register
\[
 w_i=L_iw_{i+1}+\sum_{j=1}^r c_{i,j}f_j(x),\qquad i\ge0 .
\]
Any finite truncation has polynomial ring over $\Z[x]$ in one terminal
variable. Transitions are injective, and after tensoring with $\Q$
all tails are polynomials in $w_0,x$ with rational coefficients.
The ring is a directed union of integrally closed domains inside the
common fraction field $\Q(x_1,\ldots,x_n,w_0)$, so it is integrally
closed. Past any fixed index the products of the $L_i$ are eventually
multiples of every $m$. Backward substitution therefore gives unique
polynomial tails over $\Z/m$, naturally over all $\Z/m$-algebras.
The normalized gate construction transfers these statements, including
finite-fragment solvability, to the table.

Write $J\subset R$ for its ideal of integer-torsion elements.
If $x_{\Q}\in Y(R_{\Q})$, all the $f_j(x)$ lie in $J$ and are killed
by one common positive integer. The sum for each tail terminates
in $R$. The homogeneous recurrence has only the zero solution in $R$,
by the vanishing of the universal division group on finite-type
arithmetic rings. Explicitly, for any maximal ideal of $R$ with
finite residue characteristic $p$, every homogeneous tail lies in
every power of $pR$ and hence vanishes in that local ring by Krull
intersection. All maximal ideals have finite residue fields.

Conversely suppose $f_j(x)$ survives in $R_{\Q}$ for at least one $j$.
Every finitely generated $\Q$-algebra is separated by finite-dimensional
$\Q$-algebra quotients, even on nilpotents. Indeed choose a maximal ideal
containing the annihilator of the chosen nonzero element. The element
is still nonzero in the localization there. By Krull intersection it
survives in a quotient by a power of the maximal ideal, and this quotient
has finite length with residue field finite over $\Q$. Denote it by $E$.
Choose a $\Q$-linear functional $\lambda:E\to\Q$ nonzero on the
chosen image. There is a single $N\ge1$ with
$\lambda(\operatorname{im}(R\to E))\subseteq\Z[1/N]$.
To see this, choose a $\Q$-basis of $E$ and enlarge $N$ to clear all
denominators of its multiplication constants, the unit, the finitely
many algebra generators from $R$, and the coefficients of $\lambda$.

For $p\nmid N$, apply $\lambda$ to a putative register and use
$\Z[1/N]\subset\Z_p$. Iteration and convergence yield
\[
          \lambda(w_0)=\sum_{j=1}^r \alpha_p^j\lambda(f_j(x)).
\]
All coefficients and the left side are rational. At least one
coefficient on the right is nonzero, contradicting the transcendence
of $\alpha_p$. This proves the asserted functor formula.
\end{proof}

For instance take $Y=V(t^h)\subset\mathbb A^1_{\Q}$ with $h\ge2$.
On $R_k=\Z[\varepsilon]/(\varepsilon^k)$ the visible assignment
$t=\varepsilon$ has a completion exactly for $k\le h$.
All of these models have generic fibre $\mathbb A^2_\Q$ over the
same affine line and the same canonical completion tower at every
prime. The formula with a general ideal prescribes the full
scheme-valued infinitesimal structure on such arithmetic tests.

\begin{corollary}\label{jets:spreading}
For a commutative ring $D$ take the points of $X(D)$ descending to
some finitely generated $\Z$-subalgebra of $D$. Via the visible projection
this subfunctor is the ind-scheme
\[
 \varinjlim_{N\mid N'} V(N f_1,\ldots,N f_r)\ \subseteq\ V,
\]
where the closed subschemes over $\Z$ are ordered by divisibility of
$N\ge1$. For every $\Q$-algebra $D$ its image in
$X(D)=D^n\times D$ is $Y(D)\times\{0\}$. In particular
\[
        \bigcup_{N\ge1}X(\Z[1/N])=Y(\Q)\times\{0\}
                      \quad\text{inside }X(\Q).
\]
\end{corollary}
\begin{proof}
If $N f_j(x)=0$ for all $j$ in $D$, the same identities hold in
the finitely generated subring generated by the $x_i$. The terminating
sums in Theorem~\ref{jets:one} define its lift. Conversely, an
assignment descending to a finitely generated subring satisfies
these identities for some common $N$. If two descending assignments
have the same visible coordinates, pass to the subring generated by
the union of their two rings of definition. Uniqueness in
Theorem~\ref{jets:one} identifies them there. When $D$ is a
$\Q$-algebra the identities force $f_j(x)=0$ and the canonical tails
are all zero. Every finite subset of $\Q$ belongs to some
$\Z[1/N]$, proving the last assertion.
\end{proof}
Consequently the existence of a point after inverting finitely
many primes is equivalent to rational solvability of the defining
equations of $Y$. The equivalence preserves the entire functor
on rational algebras.

For the universal parameter family of Theorem~\ref{par:scheme},
the graph on $\Q$-algebras is $w_0=H_e(x)$ above $Y$, using its
finite initial correction polynomial. This recovers the isomorphism
class of $Y$ even after forgetting the projection and all coordinate
markings: an isomorphism of the underlying arithmetic schemes induces
an isomorphism of the functors of points descending to finite-type
arithmetic subalgebras, hence an isomorphism of their restrictions to
$\Q$-algebras. Those restrictions are represented by the respective
$Y$ and the conclusion follows by Yoneda. Across all finite inputs
and ambient dimensions, sending the system to its index in the
universal list and reading the equations back are effective.

\subsection{One parameter for all closed schemes in a fixed affine space}\label{par:section}
\begin{theorem}\label{par:scheme}
For every fixed $d\ge1$ there is a single computable degree table with a distinguished
entry $u$ and $d$ visible entries on the same four-torus. As $u=e$ ranges over nonnegative
integers, the fibres $X_e$ realize Theorem~\ref{jets:one} for every closed subscheme of
$\mathbb A^d_{\Q}$. All have generic scheme $\mathbb A^{d+1}_{\Q}$ and full reduction
$\mathbb A^d_{\Z/m}$ via the visible projection for every $m$.

If the chosen ideal is nonzero, the domain $\mathcal O(X_e)$ is separated, for \emph{each}
prime $p$, by homomorphisms to the cyclic rings $\Z/p^k$ as $k$ varies. Its full profinite
completion as a ring is canonically that of $\Z[x_1,\ldots,x_d]$.
\end{theorem}
\begin{proof}
Enumerate all finite lists $(f_{a,1},\ldots,f_{a,r_a})$ of integral polynomials in $d$
variables. Take $L_i,C_i$ as in Theorem~\ref{jets:one} and write $D_i=i!C_i$. The radices
$D_{i+1}/D_i=(i+1)L_i$ are integers and the $D_i$ are cofinal for divisibility. For each
$j\ge1$ write the same all-place transcendental $\alpha^j$ in mixed radix for $D_i$, with
digits $c_{i,j}$. For $0\le a\le i$ put
\[
 E_{a,i}(u)=(-1)^{i-a}\binom ia\prod_{\substack{0\le b\le i\\ b\ne a}}(u-b).
\]
The integer polynomial $E_{a,i}$ takes the values $i!\,\delta_{ae}$ at the integers $0\le
e\le i$. Use a single sequence $w_i$ with increment
\[
 w_i=L_iw_{i+1}+F_i(u,x),\qquad
 F_i(u,x)=\sum_{a=0}^{i}E_{a,i}(u)\sum_{j=1}^{r_a}c_{i,j}f_{a,j}(x).
\]
Every formula is finite and the program generating it is fixed. At $u=e$ the terms through
$i=e-1$ are integral polynomials. For $i\ge e$ only the $e$th program contributes.
Consequently at each prime the forced initial coordinate on the complete base is
\[
       w_0=H_e(x)+\sum_{j=1}^{r_e}\alpha_p^j f_{e,j}(x)
\]
for a single integral polynomial $H_e$. Specifically it is the sum of the early terms
$C_iF_i(e,x)$ minus the early radix terms $D_i\sum_j c_{i,j}f_{e,j}(x)$, summed for $i<
e$. The proof of Theorem~\ref{jets:one} now applies, since its rational functional can
subtract $H_e(x)$ before testing the remaining coefficients. A finite presentation for the
list of equations is encoded at just one degree entry. Over $\Q$ all tails are recovered
from $w_0$ and the visible variables, for any parameter.

For fixed $p$, substituting this formula and the corresponding tails sends the coordinate
ring into $\Z_p[x_1,\ldots,x_d]$. The coefficients of each tail are integral at $p$ by its
convergent sum, and the tail is a polynomial since at this fixed parameter only a finite
set of polynomials in $x$ occurs after the first $e$ terms. When some $f_{e,j}\ne0$, the
displayed expression is transcendental over $\Q(x_1,\ldots,x_d)$: substitution
$T\mapsto\alpha_p$ embeds $\Q(x)[T]$ in $\Q_p(x)$, and the expression is a nonconstant
polynomial in $T$.

Thus the substitution is injective on the generic coordinate ring and on the integral
domain inside it. A nonzero polynomial over $\Z_p$ has nonzero value at some ordinary
integer tuple, and that value survives modulo a sufficiently high power of $p$. Finally
every finite ring has finite characteristic, so the marked scheme isomorphisms modulo all
integers identify all homomorphisms to finite rings. They preserve surjectivity onto
finite quotients, since the original visible variables generate the image after reduction.
This identifies the full profinite completions.
\end{proof}

\begin{theorem}[Undecidable arithmetic descent]\label{par:descent}
For each number field $K$ there is a single computable table constructed as in
Theorem~\ref{par:scheme} for which each of the following conditions
on the marked integer $e$ is computably enumerable complete.
\begin{enumerate}
\item $X_e(\Z[1/N])\ne\varnothing$ for some integer $N\ge1$,
\item $X_e(\mathcal O_K[1/N])\ne\varnothing$ for some $N\ge1$,
\item some $A$-point of $X_e$ descends to a finitely generated
$\Z$-subalgebra of $A$, for any fixed commutative $\Q$-algebra $A$
with a unital map to $K$.
\end{enumerate}
Every input has generic fibre $\mathbb A^{d+1}_\Q$ and reductions
$\mathbb A^d_{\Z/m}$. For each prime it has a point over a subring
of $\Z_p$ finite over $\Z$.
\end{theorem}
\begin{proof}
Use the construction of Theorem~\ref{par:scheme} with a computable
list of systems in a fixed dimension. On a fibre indexed by $e$ the
three tests amount to solvability of the listed system over $\Q$,
$K$ and $A$, respectively. For the first two clear finitely many
denominators. For the third use the subring generated by the
coordinates of a solution and apply the arithmetic test formula.
We choose a list for which the three tests agree.

Represent a computably enumerable complete set by an integer
polynomial with integer witnesses, using the
Davis--Putnam--Robinson--Matiyasevich theorem. Impose integrality of each
witness using the Diophantine definition over $K$
\cite[Theorem~A and \S4.4]{field:BB}. Expand the auxiliary variables
in a rational basis of $K$ and set each coefficient equal to zero.
Integer inputs to the definition have rational coordinate witnesses,
and even $K$-solutions recombine to solutions of the definition.
For each index we now have equations over $\Z$ in a fixed number
of variables with a rational solution for a positive instance and
no $K$-solution for a negative instance.

Choose distinct primes $\ell,m$ unramified in $K$, with
$\ell\equiv1\bmod 8$ and $m\equiv1\bmod 8\ell$, by Dirichlet's
theorem. Put
\[
 h(Z)=(Z^2-\ell)(Z^2-m)(Z^2-\ell m).
\]
Each radicand has odd valuation somewhere in $K$. Yet $h$ has a
root in every $\Q_v$. At $2$ and infinity use $\ell$, at $\ell$
use $m$, and at $m$ use $\ell$ by quadratic reciprocity.
At any other prime at least one radicand is a nonzero square
modulo the prime, so Hensel's lemma applies.

Multiply each equation by $h(Z)$ with one common new variable.
For a positive instance a rational solution works in $A$ and $K$.
For a negative one an $A$-solution would induce a $K$-solution,
which is impossible. Thus all three index sets equal the chosen
enumerable set. The construction of Theorem~\ref{par:scheme}
applies to this computable list in a fixed dimension. At each
prime use an integral root $z_p$ of $h$ and set all other visible
coordinates to zero. The resulting point lifts over the finite
$\Z$-algebra $\Z[z_p]\subset\Z_p$ by the arithmetic test formula.
\end{proof}

\begin{corollary}\label{par:motives}
Every smooth quasi-projective scheme $Y$ of finite type over $\Z$ occurs, up to $\mathbb
A^1$-equivalence over $\Z$, as the restriction to the smooth site of one of the schemes in
Theorem~\ref{par:scheme}, allowing $d$ to vary. Every smooth quasi-projective $\Q$-variety
likewise occurs up to motivic equivalence after generic base change of such an arithmetic
motivic space. In each construction the generic fibre of the representing degree scheme
itself is affine space.
\end{corollary}
\begin{proof}
Choose a Jouanolou affine bundle $Y'\to Y$, whose total space is affine of finite type and
which is a torsor under a vector bundle \cite{jou}. Embed $Y'$ as a closed subscheme of
some $\mathbb A^d_\Z$ and apply Theorem~\ref{par:scheme} to its generic defining ideal. On
smooth affine finite-type $\Z$-tests the coordinate ring is torsion-free. Membership in
the generic equations is therefore precisely membership in $Y'$, since the ideal of the
generic fibre is obtained by inverting the integers in the original equations.

Gluing gives equality on the smooth site. The vector-bundle torsor is Zariski locally a
projection with affine-space fibre, hence a motivic equivalence. A smooth quasi-projective
variety over $\Q$ spreads to a smooth quasi-projective model over some $\Z[1/N]$;
composition with the open immersion into $\Spec\Z$ gives a smooth quasi-projective
arithmetic scheme. Motivic base change preserves its representable smooth generic fibre.
\end{proof}

For a numerical example with geometric content use $d=3$ and
\[
 Y'=\Spec\Z[a,b,c]/(a(1-a)-bc).
\]
The matrix $\left(\begin{smallmatrix}a&b\\ c&1-a\end{smallmatrix}\right)$ is an idempotent of rank one. Its image line gives a Zariski locally trivial affine-line bundle $Y'\to\mathbb P^1_\Z$: over a given line the possible projections differ by homomorphisms from its quotient to the line. The corresponding normal domain defines $X$ with
\[
 X_{\Q}\simeq\mathbb A^4_{\Q},\qquad
 X_{\Z/m}\simeq\mathbb A^3_{\Z/m},\qquad
 h_X|_{\mathrm{Sm}/\Z}\simeq_{\mathbb A^1}\mathbb P^1_\Z .
\]
Thus complex Betti realization of this arithmetic motivic space has the homotopy type of
the two-sphere, while the complex scheme obtained by base change is affine four-space.
Restriction to smooth finite-presentation tests and base change of an infinitely presented
affine scheme are different operations here.

For any proper closed target whose marked functor on torsion-free finite-type tests
differs from the full visible affine space, the one generic affine coordinate is optimal
among dominant integral models. Indeed Proposition~\ref{bound:algebraic} makes a
generically algebraic model the visible scheme itself.

\subsection{Polynomial maps of pairs and the Rees algebra}\label{fun:section}
There is a functorial version for diagrams. Here the generic coordinate algebra is the
Rees algebra of the defining ideal. Fix the same $\alpha\in\widehat\Z$ used above, with
all components transcendental over $\Q$. Let $B=\Z[x_1,\ldots,x_d]$, $B_0=B\otimes\Q$ and
$I\subseteq B_0$ be an ideal. Inside $B_0[t]$ take
\[
  A_I=\{h\in B_0[I t]: h(x,\alpha)\in\widehat B_{\Z}\},\qquad
  \widehat B_{\Z}=\varprojlim_m B/mB .
\]
Evaluation of a polynomial with rational coefficients is taken in $\widehat
B_{\Z}\otimes\Q$. The natural map $B_0[t]\to\widehat B_{\Z}\otimes\Q$ is injective, as can
be seen at any one prime. Polynomials in finitely many variables with coefficients in
$\widehat\Z$ evaluate in $\widehat B_{\Z}$.
\begin{theorem}\label{fun:rees}
The arithmetic model $\Spec A_I$ has generic coordinate ring $B_0[I t]$ and visible
reduction $\Spec(B/mB)$ for all $m\ge2$. Let $B'=\Z[y_1,\ldots,y_s]$ and $J\subset
B'_{\Q}$ be another ideal. A polynomial map on visible coordinates $\phi^*:B'\to B$ lifts
to a morphism $\Spec A_I\to\Spec A_J$ if and only if
\[
                      \phi^* J\subset I
\]
over $\Q$. In this case there is exactly one such lift. Thus the category of closed
subschemes embedded in rational affine spaces with specified integral polynomial maps of
their ambient spaces is realized fully faithfully in the category of these marked
arithmetic models with polynomial maps on the visible bases.
\end{theorem}
\begin{proof}
Choose integral polynomials $f_1,\ldots,f_r$ generating $I$ over $B_0$. Write $s_n$ for a
compatible integer representative of $\alpha$ modulo $C_n$. The ring $A_I$ is generated
over $B$ by
\[
                    (t-s_n)f_j/C_n\quad(n\ge0,\ 1\le j\le r).
\]
For the reverse inclusion, take $h$ in the defining intersection and clear one integer
denominator $m$ in both its coefficients and the expressions of each degree-$k$
coefficient in products of $k$ generators of $I$. Choose $m\mid C_n$. Expand $h(x,t)$ in
powers of $t-s_n$. The constant term $h(x,s_n)$ is integral by reduction of $mh(x,\alpha)$
modulo $m$. Each term of order $k\ge1$ has coefficient in $m^{-1}(f_1,\ldots,f_r)^k B$,
hence is generated by the displayed elements.

As $n$ increases these are compatible finite presentations by copies of the integral Rees
ring $B[(f_1,\ldots,f_r)z]$. Explicit relations come by elimination from $Y_j-f_jz$ and
the transition of the shifted coordinates. This is an effective countable polynomial
presentation for the gate compiler.

For $a\in A_I$ choose $b\in B$ representing $a(x,\alpha)$ modulo $m$ in $\widehat B_{\Z}$.
Then $(a-b)/m\in A_I$ by definition. The same evaluation shows $mA_I\cap B=mB$, so the
reductions are as asserted. Clearing constant denominators gives $A_I\otimes\Q=B_0[I t]$.

If $\phi^*J\subset I$, substitution of $\phi(x)$ for $y$ and $t$ for $t$ gives a map on
Rees rings that preserves the arithmetic subrings by continuous coefficient reduction.
Conversely, on any candidate lift the two evaluations of each element of $A_J$, one by the
lift followed by evaluation on $A_I$ and one by evaluation followed by completed visible
substitution, agree modulo every $m$. They therefore agree in the completion.

Applied to $g(y)t$ for $g\in J$ after multiplying by an integer to clear its coefficients,
this forces its generic image to be exactly $g(\phi(x))t$, by injectivity of evaluation.
Degree one of the Rees algebra now gives $g(\phi(x))\in I$. These elements and the visible
variables generate the generic algebra, and the arithmetic rings are torsion-free, proving
uniqueness.
\end{proof}
In particular the identity base map between the models attached to two ideals lifts
precisely in order of ideal containment (contravariantly on closed subschemes). Distinct
nonreduced thickenings are therefore distinguished both by morphisms and by the arithmetic
tests in Theorem~\ref{jets:one}. For a nonzero principal ideal the Rees algebra is
polynomial over its base in one variable, so this construction also has generic relative
dimension one.

\subsection{Recovery of the abstract affine scheme}\label{stab:section}
For an affine finite-type $\Q$-scheme $Y$ choose a closed embedding in
affine space, with ideal $I\subset\Q[x_1,\ldots,x_d]$, and write
$M_I=\Spec A_I$ for the Rees model of Theorem~\ref{fun:rees}.
For an integer $N\ge1$ and a $\Q$-algebra $D$ consider the intrinsic
subfunctor
\[
  M_I^{\mathrm{sp}}(D)=
  \bigcup_{D'\subset D}\operatorname{im}\bigl(
       M_I(D')\to M_I(D)\bigr),
\]
where $D'$ runs through all finitely generated $\Z[1/N]$-subalgebras.
Equivalently evaluate the arithmetic model after base change to
$\Z[1/N]$. The superscript denotes points spreading to one such
subalgebra. Any arithmetic morphism carries them to spreading points.

\begin{lemma}\label{stab:spread}
For every $N$, the functor $M_I^{\mathrm{sp}}$ on $\Q$-algebras is
naturally represented by $Y$. The identification includes the entire
nilpotent structure of $Y$.
\end{lemma}
\begin{proof}
Use integral generators $f_j$ for $I$ over $\Q[x]$ and take $s_0=0$,
$C_0=1$. In the arithmetic ring write
$z_{n,j}=(t-s_n)f_j/C_n$. These generators satisfy
$z_{0,j}=C_nz_{n,j}+s_nf_j$. At a point over any finite-type
$\Z[1/N]$-subalgebra $D'\subset D$, suppose some $f_j(x)\ne0$.
It remains nonzero in $D'_{\Q}$ by torsion-freeness. As in
Theorem~\ref{jets:one}, choose a finite-dimensional $\Q$-algebra
quotient $E$ in which it is nonzero, then a $\Q$-linear functional
$\lambda$ on $E$ nonzero on that image. Such quotients detect even
nilpotents by localization at a maximal ideal and reduction modulo a
power of that ideal. The image of the whole finite-type ring $D'$
under $\lambda$ lies in $\Z[1/L]$ for a single integer $L$,
by clearing multiplication constants and generator coordinates
in $E$. At any prime $p\nmid L$ one may pass to the limit in the
displayed equation to get
$\lambda(z_{0,j})=\alpha_p\lambda(f_j(x))$. This is impossible since
both scalar values are rational and $\alpha_p$ is transcendental.
Thus all $f_j(x)$ vanish. The same displayed equation now forces
$z_{0,j}$ and all $z_{n,j}$ to vanish: each tail is divisible by
arbitrary positive integers in the finite-type $\Z$-algebra $D'$,
so Krull intersection at its maximal ideals applies.
Conversely at any point $x\in Y(D)$ all mixed Rees generators vanish
under evaluation at $t=0$. Their images and the visible coordinates
therefore belong to the finite-type subring
$\Z[1/N,x_1,\ldots,x_d]\subset D$. The generator description in
Theorem~\ref{fun:rees} proves that the point descends. Visible
projection and this zero section are mutually inverse on the
spreading subfunctor and commute with maps of $\Q$-algebras.
\end{proof}

\begin{theorem}\label{stab:iso}
For closed embeddings of two affine finite-type $\Q$-schemes $Y$ and
$Z$ with ideals $I\subset\Q[x_1,\ldots,x_d]$ and
$J\subset\Q[y_1,\ldots,y_s]$, the following hold.
\begin{enumerate}
\item Every $\Q$-scheme morphism $Y\to Z$ is induced on spreading
points by a morphism $M_I\to M_J$ over some $\Z[1/N]$. Each arithmetic
morphism over such a base induces a $\Q$-scheme morphism on spreading
points. Thus existence of an unmarked morphism between these models
after one finite localization is equivalent to existence of a
morphism between the original schemes.
\item The abstract schemes $Y$ and $Z$ are isomorphic precisely when
their models become isomorphic after embedding each input in a larger
affine space by adding coordinates constrained to equal zero and
inverting one positive integer. For the forward implication the
common ambient dimension $d+s$ suffices. For the reverse implication
the arithmetic model isomorphism may be unmarked.
\end{enumerate}
\end{theorem}
\begin{proof}
The localized ring $A_I[1/N]$ consists of the elements of the rational
Rees algebra whose evaluations at $\alpha_p$ are coefficientwise
$p$-integral for every $p\nmid N$. For primes dividing $N$, the
finitely many coefficients of the evaluation of any one polynomial
have bounded denominators. Multiplication by a power of $N$ clears
them simultaneously, verifying the description. Consequently substitution
of polynomials with coefficients in $\Z[1/N]$ on the visible base,
and $t\mapsto t$ on the Rees variable, induces an arithmetic
morphism whenever the corresponding rational ideals pull back into
one another as in Theorem~\ref{fun:rees}.

Given a morphism of the affine schemes, lift its coordinate functions
to polynomials in $\Q[x]$. The resulting ambient map $F$ satisfies
$F^*J\subset I$ by equality in the coordinate algebra $\Q[x]/I$.
Clear the finitely many denominators to apply the substitution just
described. Lemma~\ref{stab:spread} and Yoneda give the converse even
without a visible marking.

For an isomorphism lift its inverse also, to an ambient polynomial
map $G$ in the other direction. In coordinates $(x,y)$ on affine
$(d+s)$-space take the ideals $I+(y_1,\ldots,y_s)$ and
$(x_1,\ldots,x_d)+J$, extended in $\Q[x,y]$. Compose the two
triangular automorphisms
\[
    (x,y)\longmapsto(x,y+F(x)),\qquad
    (x,y)\longmapsto(x-G(y),y).
\]
On the first embedded scheme this sends $(x,0)$ to $(0,F(x))$:
the identity $G(F(x))=x$ holds in $\Q[x]/I$. Its inverse restricts
to $(0,y)\mapsto(G(y),0)$ by the identity $F(G(y))=y$ in
$\Q[y]/J$. Thus the pullback identifies the scheme-defining ideals
themselves. Invert one integer to obtain inverse arithmetic
isomorphisms by substitution. Conversely, adding zero coordinates
preserves the isomorphism class of the functor in
Lemma~\ref{stab:spread}. An unmarked isomorphism after localization
induces an isomorphism of those functors and hence of $Y$ and $Z$.
The stabilization constructs a new Rees model for the zero-coordinate
embedding. An unrestricted affine-space factor changes the input
scheme and does not give this operation.
\end{proof}

\subsection{Prescribing the locus where local dimension exceeds formal dimension}
\label{loc:section}
Non-Noetherian local rings with regular completions of smaller
dimension occur in work of Heinzer, Rotthaus and Wiegand \cite{hrw}.
The one-line construction prescribes the entire locus simultaneously
in all prime fibres.
\begin{theorem}\label{loc:defect}
Let $B=\Z[x_1,\ldots,x_d]$, let $Y\subseteq\Spec B_\Q$ be a
closed subscheme and let $I=I(Y)\cap B$. Take a finite set of
generators $f_1,\ldots,f_r$ of $I$ as the input equations in
Theorem~\ref{jets:one}. For each prime $\mathfrak b$ of $B$ containing a
rational prime $p$, the unique prime of $A=\mathcal O(X)$ over
$\mathfrak b$ is $\mathfrak q=\mathfrak bA$. Its local ring satisfies
\[
 \widehat{A_{\mathfrak q}}\simeq\widehat{B_{\mathfrak b}},\qquad
 \dim A_{\mathfrak q}
    =\operatorname{ht}(\mathfrak b)+
     \begin{cases}1&I\subseteq\mathfrak b,\\0&I\not\subseteq\mathfrak b.\end{cases}
\]
The local ring is regular Noetherian if $I\not\subseteq\mathfrak b$ and
non-Noetherian if $I\subseteq\mathfrak b$. All local rings of residue
characteristic zero are regular Noetherian. Thus the non-Noetherian
points on every prime fibre identify with the support of the
corresponding fibre of the schematic closure of $Y$. At these
points the completed local ring has dimension one less than the
local ring.
\end{theorem}
\begin{proof}
The isomorphism $B/p^kB\simeq A/p^kA$ for every $k\ge1$ gives
$\mathfrak q=\mathfrak b A$ and
$B/\mathfrak b^k\simeq A/\mathfrak q^k$, since $p^k\in\mathfrak b^k$.
Localization at the specified prime and passage to the inverse limit
give the completion formula. Already at $k=2$ the same calculation
identifies the residue fields and cotangent spaces. The embedding
dimension of $A_{\mathfrak q}$ is $h=\operatorname{ht}(\mathfrak b)$.

For the upper bound, choose one distinguishing element for each
strict inclusion in any finite chain ending at $\mathfrak q$.
All lie in one polynomial stage $B[w_N]\subseteq A$, so contraction
of the chain to that stage stays strict. The contraction of
$\mathfrak q$ is $(\mathfrak b,w_N-F_N(x))$ for some $F_N\in B$,
since $w_N$ modulo $p$ is a polynomial in $x$. This prime has
height $h+1$ in the polynomial ring.

Suppose $I\subseteq\mathfrak b$. Choose a minimal prime
$\mathfrak t$ of $I$ contained in $\mathfrak b$. It is horizontal:
$B/I$ embeds in its rationalization, so rational primes are
nonzerodivisors and belong to no minimal prime. Setting all
registers to zero defines $A\twoheadrightarrow B/\mathfrak t$.
Its prime kernel $P$ has height $\operatorname{ht}(\mathfrak t)+1$,
since all primes under $P$ survive after passage to $\Q$, where
$P$ becomes $(\mathfrak t_\Q,w_0)$. The prime $P$ is contained
in $\mathfrak q$, because the preimage of $\mathfrak b/\mathfrak t$
is the unique prime above $\mathfrak b$. The regular polynomial
ring $B$ is catenary, so $(B/\mathfrak t)_{\mathfrak b}$ has
dimension $h-\operatorname{ht}(\mathfrak t)$. Concatenating the
chains gives the lower bound $h+1$. A Noetherian local ring has
dimension at most its embedding dimension. This proves the assertion
on $V(I)$, including $I=0$.

For the complementary open, use the digits $c_{i,j}$ of
$\alpha^j$ from Theorem~\ref{jets:one}. Form the constant system
\[
 C=\Z[T_i:i\ge0]/(T_i-L_iT_{i+1}-c_{i,1}:i\ge0),
 \qquad T=T_0,\qquad S=C[x_1,\ldots,x_d].
\]
Evaluation $C\to\Z_p$ is injective, since $C$ embeds in
$C_\Q=\Q[T]$ and $T$ evaluates to the transcendental $\alpha_p$.
Also $C/p^kC=\Z/p^k$, compatibly with this evaluation. For every
nonzero $c\in C$ its image has finite $p$-adic valuation $v$, so
$c=p^v c'$ in $C$ with $c'\notin pC$. Thus $C_{pC}$ is a
discrete valuation ring: each nonzero element is a power of $p$
times a unit and each nonzero ideal has an element of least valuation.
The unique prime $\mathfrak q'$ in $S$ over $\mathfrak b$ contracts
to $pC$ in $C$, and $S_{\mathfrak q'}$ is a regular Noetherian
local ring, being a localization of $C_{pC}[x_1,\ldots,x_d]$.

Define the generic homomorphism from $A_\Q$ to $S_\Q$ by
\[
 x\longmapsto x,\qquad w_0\longmapsto\sum_{j=1}^r f_j(x)T^j.
\]
It restricts to $A\to S$. In fact $T^j$ reduces to
$\sum_{i<n} C_i c_{i,j}$ in $C/C_nC=\Z/C_n$ for every $j$.
Consequently the numerator for $w_n$ after solving the first $n$
recurrences is divisible by $C_n$ in $S$. This map induces the
identity on the canonical affine reductions modulo $p$, so yields
a local homomorphism $A_{\mathfrak q}\to S_{\mathfrak q'}$, an
isomorphism modulo $p$.

Choose $j$ with $f_j\notin\mathfrak b$. Over $D(f_j)_\Q$ the
displayed generic map gives a quasi-finite morphism: on each
residue field its fibre is cut out by a nonconstant polynomial
in $T$, whose coefficient of $T^j$ is invertible. This morphism
is flat by miracle flatness (Stacks Project, Tag~00R4). Indeed
source and target are regular open subsets of affine spaces of
dimension $d+1$, and the residue field extensions at corresponding
primes are finite, so the two local heights agree and fibre dimension
is zero. After localizing at $\mathfrak q,\mathfrak q'$ all primes
different from $p$ in $\Z$ are units. Inverting $p$ now gives
a localization of this flat morphism.

For clarity, flatness also holds before inverting $p$, even though
Noetherianity of the source local ring has yet to be proved.
In general let $D\to E$ be a map on which $p$ is regular in both
rings. If $E/pE$ is flat over $D/pD$ and $E[1/p]$ is flat over
$D[1/p]$, then $E$ is flat over $D$. To see this, for modules
killed by $p$ the higher $\operatorname{Tor}^D(-,E)$ vanish by
change of rings, since $D/pD\otimes_D^{\mathbf L}E=E/pE$.
The same holds for all $p$-primary torsion modules by filtration
and filtered colimits. For a $p$-torsion-free module $M$, apply
the long exact sequence to $M\subseteq M[1/p]$ with $p$-primary
torsion quotient. Decomposing an arbitrary module by its $p$-primary
torsion then proves the assertion. Apply this argument to
$A_{\mathfrak q}\to S_{\mathfrak q'}$. The map is local and flat,
hence faithfully flat. Noetherianity descends along it: in the
Noetherian target each extended ideal is generated by finitely
many elements of the original ideal, and faithful flatness
contracts their ideal back to the original one. Finally
$A_{\mathfrak q}$ is regular with dimension $h$ by its already
identified completion. Characteristic-zero regularity follows from
$A_\Q=B_\Q[w_0]$.
\end{proof}

For a primitive hypersurface $f$, the comparison above on $D(f)$
simplifies to $A[1/f]=C[x_1,\ldots,x_d,1/f]$ by setting
$T_i=w_i/f$. The contracted ideal of a general input can be
computed by elimination after a rational Gr\"obner basis and
saturation by one nonzero integer. For instance, clear the
denominators of a monic rational Gr\"obner basis and invert their
product. Division by that basis over this localization gives the
contraction there, after which ordinary saturation contracts it
to $B$.

\begin{corollary}\label{loc:arbitrary}
Fix $s\ge1$. The construction can prescribe dimension excess $s$ on
the same locus, retaining its rank-three realization, the canonical
affine congruence tower and the entire finite-type test-ring formula
of Theorem~\ref{jets:one}. Its generic fibre is then
$\mathbb A^{d+s}_\Q$. More explicitly, at every point of positive
residue characteristic,
\[
 \dim A_{\mathfrak q}-\dim\widehat{A_{\mathfrak q}}
     =s\,\mathbf1_{I\subseteq\mathfrak b}.
\]
The regular Noetherian locus is exactly as in Theorem~\ref{loc:defect}.
\end{corollary}
\begin{proof}
Choose a computable tuple $(\alpha_1,\ldots,\alpha_s)\in\widehat\Z^s$
whose components are algebraically independent over $\Q$ at each
prime. For completeness enumerate pairs $(p,G)$ of a prime and a
nonzero integral polynomial in $s$ variables. Given a residue cylinder
already specified modulo $M$, an integral point of that cylinder
satisfies $G\ne0$: a product of infinite arithmetic progressions is
Zariski dense. Search for such a point $a$ and refine the previous
cylinder through $a$ modulo $\operatorname{lcm}(M,p^{v_p(G(a))+1},n!)$
at stage $n$. All subsequent tuples have $G\ne0$ in $\Z_p$,
and the factorial refinement produces a computable limit.
Duplicate the register, using for the $\ell$th copy the mixed-radix
digits of $\alpha_\ell^j$, $1\le j\le r$. The finite-type test-ring
proof applies to each copy, with unique lifts on the prescribed
locus, and the common affine stages now have $s$ free terminal
registers.

For $I\subseteq\mathfrak b$, the prime defined by
$\mathfrak t$ and vanishing of all $s$ registers on the generic
fibre has height $\operatorname{ht}(\mathfrak t)+s$.
A distinguished finite stage gives the matching upper bound
$h+s$. For $I\not\subseteq\mathfrak b$ form the ring of $s$ constant
registers as in the proof above. Its evaluation in $\Z_p$ is injective
by algebraic independence of the $s$ components, and its reduction
modulo $p^k$ is still $\Z/p^k$. Its localization above $p$ is
therefore a discrete valuation ring by exactly the valuation argument
above. The generic comparison sends each $w_{0,\ell}$ to
$\sum_j f_j(x)T_\ell^j$. On $D(f_j)$ each generic fibre is cut out
by $s$ separate nonconstant univariate polynomials, one for each
$T_\ell$; it is zero-dimensional or empty. The equal dimensions
$d+s$ give generic flatness on this open by the same local application
of miracle flatness. The remaining faithfully flat descent argument
and the computation of completed local rings are identical.
\end{proof}

\begin{theorem}\label{loc:flag}
Let $Y_1\supseteq\cdots\supseteq Y_s$ be a finite flag of closed
subschemes of $\mathbb A^d_\Q$, with schematic closures $\overline Y_\ell$
over $\Z$. A single normalized rank-three table on the four-torus
has the canonical affine congruence tower, generic fibre
$\mathbb A^{d+s}_\Q$ and finite-type test-ring formula of
Theorem~\ref{jets:one} for $Y_s$. For every prime $\mathfrak b$
of $B$ with positive residue characteristic the local dimension defect
at its unique lift $\mathfrak q$ is
\[
 \dim A_{\mathfrak q}-\dim\widehat{A_{\mathfrak q}}
     =\#\{\ell:\mathfrak b\in\overline Y_\ell\}.
\]
The local ring is regular Noetherian exactly when this number is
zero. All characteristic-zero local rings are regular Noetherian.
\end{theorem}
\begin{proof}
Use the independent digit streams of Corollary~\ref{loc:arbitrary},
but let register $\ell$ use generators of $I_\ell=I(Y_\ell)\cap B$.
Finite-type test rings satisfy every condition precisely when they
satisfy the deepest one. Fix $\mathfrak b$ above $p$. Let $k$ be
the displayed number, so the first $k$ ideals are contained in
$\mathfrak b$. In each register $\ell>k$ choose a coefficient
$f_{\ell,j}\notin\mathfrak b$.
Replace those $s-k$ registers by constant streams $T_{\ell,i}$
as in Theorem~\ref{loc:defect}, keeping the first $k$ registers
and their recurrences unchanged. The resulting local comparison
$A_{\mathfrak q}\to S_{\mathfrak q'}$ is faithfully flat by the
same trait criterion. All its fibres have dimension zero or are empty:
modulo $p$ the map is an isomorphism, whereas after inverting $p$
and the chosen coefficients, the generic fibres are cut out by
one separate nonconstant polynomial in each replaced variable.
Miracle flatness applies there to the map between smooth spaces
of equal dimension $d+s$. Therefore contraction of any finite
strict chain of primes of $S_{\mathfrak q'}$ remains strict, and
flat going down lifts chains from $A_{\mathfrak q}$. The local
dimensions agree.

Let $C$ be the ring of the $s-k$ constant streams. For $s=k$ take
$C=\Z$. By the independent evaluations its localization
$D=C_{pC}$ is a discrete valuation ring with residue field
$\mathbb F_p$ and fraction field purely transcendental over $\Q$.
The remaining register algebra can be studied over $D[x]$, at
the unique prime $\mathfrak b'$ over $\mathfrak b$ in its $p$-fibre.
This prime has height $h=\operatorname{ht}(\mathfrak b)$, since
$D[x]$ is regular, $(p)$ has height one and $D[x]/p=B/p$.
The finite-stage bound now gives $\dim S_{\mathfrak q'}\le h+k$.
If $k=0$, the local comparison target is regular Noetherian and
faithful flatness descends Noetherianity, as above.

If $k>0$, choose a horizontal minimal prime
$\mathfrak t\subseteq\mathfrak b$ of $I_k$. Its extension
$\mathfrak t'$ to $D[x]$ is prime and lies in $\mathfrak b'$.
Indeed $D\otimes_\Z(B/\mathfrak t)$ injects into its generic
fibre by torsion-freeness, and that fibre is a domain after
extension to the purely transcendental fraction field of $D$.
Every retained register vanishes when set to zero over
$D[x]/\mathfrak t'$ because $I_\ell\subseteq I_k$ for $\ell\le k$.
The resulting horizontal section has prime kernel of height
$\operatorname{ht}(\mathfrak t')+k$, by passage to the fraction
field of $D$. The catenary regular ring $D[x]_{\mathfrak b'}$
supplies $h-\operatorname{ht}(\mathfrak t')$ additional strict
steps up to the specified prime of the special fibre. This proves
the required equality. The completion and embedding dimension are
computed directly from the canonical reductions as before, so a
positive defect precludes Noetherianity.
\end{proof}

\begin{proposition}\label{loc:optimal}
Let $B=\Z[x_1,\ldots,x_d]\subseteq A$ be an arbitrary extension
of domains and suppose $t=\operatorname{trdeg}_{\operatorname{Frac}B}
\operatorname{Frac}A$ is finite. For any prime $\mathfrak q$ of
$A$ above a prime $\mathfrak b$ of positive residue characteristic,
\[
 \operatorname{ht}_A(\mathfrak q)\le \operatorname{ht}_B(\mathfrak b)+t .
\]
In particular, under canonical affine reductions, realizing a defect
of size $s$ forces generic relative transcendence degree at least
$s$. The flag construction attains this bound whenever its deepest
closure meets some prime fibre.
\end{proposition}
\begin{proof}
For any finite strict chain ending at $\mathfrak q$ take one
distinguishing element per strict inclusion and adjoin them to
$B$ to obtain a finitely generated $\Z$-domain $D\subset A$.
The contracted chain is strict. Write $Q=\mathfrak q\cap D$,
and let $p$ be the residue characteristic. The dimension formula
for finite-type domains over $\Z$ gives
\[
 \operatorname{ht}_D(Q)
     =1+\operatorname{trdeg}_{\Q}\operatorname{Frac}D
       -\operatorname{trdeg}_{\mathbb F_p}\kappa(Q)
     \le 1+d+t-\operatorname{trdeg}_{\mathbb F_p}\kappa(\mathfrak b)
     =\operatorname{ht}_B(\mathfrak b)+t .
\]
Taking the supremum over chains proves the assertion. The equality
of the completed local rings follows from the canonical reductions
as in Theorem~\ref{loc:defect}.
\end{proof}

For a flag over $\mathbb A^2$ take $Y_1=V(xy)$ and $Y_2=V(x,y)$.
The generic scheme is $\mathbb A^4_\Q$, and the marked reduction is
$\mathbb A^2$ over every $\Z/m$. At the $\mathbb F_p$-rational points
of the visible plane every completed local ring has dimension three.
The complete distribution of the actual local dimensions is
\[
\begin{array}{c|c|c}
\text{visible point}&\text{local dimension}&\text{number over }\mathbb F_p\\\hline
xy\ne0&3&(p-1)^2\\
xy=0,\ (x,y)\ne(0,0)&4&2(p-1)\\
(x,y)=(0,0)&5&1
\end{array}
\]
The highest excess two requires both generic relative coordinates by
Proposition~\ref{loc:optimal}. Replacing the ideal of the origin by
$(x,y)^2$ preserves this distribution and changes the
functor on torsion-free finite-type arithmetic rings with nilpotents.

\subsection{Nilpotent thickenings of the Baire-space construction}
\label{jets:thicken}
There is also a version of the effectively closed realization for which
every infinitesimal deformation of the visible coordinates lifts. In
the visible guards and discrepancy registers replace each Newton product
$P_i(z)$ by $P_i(z)^{i+1}$. The norm estimate in
Lemma~\ref{fac:height} still applies: the degree is $2i(i+1)$ and the
additional height and common-denominator terms are
$O_{K,z,y}(n^2\log(n+2))$ in the logarithmic bound, negligible compared
with $2^{n^2}$. Where a common denominator $D$ is used there, one now
takes $D^{2n(n+1)+1}$.

\begin{proposition}\label{jets:finite}
For the powered construction let $R$ be any finite-type
$\Z$-algebra. A visible sequence $x\in R^{\N}$ lifts uniquely precisely
when for every horizontal irreducible component of $\Spec R$ its image
on the reduced component is an ordinary integer sequence belonging to
$P_e$. In particular, for a nilpotent ideal $I\subset R$, the square
of the visible projections evaluated at $R$ and at $R/I$ is cartesian.
\end{proposition}
\begin{proof}
A horizontal component corresponds to a minimal prime of characteristic
zero. Necessity follows on its coordinate domain from the finite-type
domain argument for the visible guards and discrepancy registers.
The earlier uniqueness argument applies to $R$. To prove existence let
$J$ be its integer-torsion ideal. This ideal has bounded exponent since
$R$ is Noetherian. All minimal primes of $R/J$ are horizontal, since
every nonzero integer is a nonzerodivisor and every minimal prime
of a Noetherian ring is associated. In fact $J$ is the kernel of
$R\to R_\Q$, and these minimal components are exactly the closures
of the generic irreducible components of $\Spec R$.
For a given active register input $z$, its values on these finitely
many components are among the recognized integer roots, by the
hypothesis. Choose one occurrence of each such root in the product.
Their product after evaluation at $z$ belongs to the nilradical of
$R/J$. Its sufficiently high powers vanish there. Thus every sufficiently
late $P_i(z)^{i+1}$ belongs to $J$. The same argument treats each
visible guard. In any tail sum, $C_i/C_k$ for $i\gg k$ kills $J$.
The sum therefore terminates and gives a solution. If $R/J=0$ the
same bounded-exponent argument applies directly. Passing to a
nilpotent quotient preserves all reduced horizontal components,
which proves the cartesian assertion.
\end{proof}

\section{Classification with one generic affine coordinate}\label{cl:section}
Let $B=\Z[x_1,\ldots,x_d]$, $B_0=B\otimes\Q$, and $\widehat B=\varprojlim_m B/mB$. For an
abelian group or ring $M$ write $M_\Q=M\otimes\Q$. The following specialization of the
arithmetic square explains exactly what index set the one-coordinate construction
occupies. A marked model here is a $B$-algebra $A$ whose additive group is torsion-free
and for which every map $B/mB\to A/mA$ is an isomorphism. All morphisms fix $B$.
\begin{theorem}\label{cl:square}
The category of marked models is equivalent to the category of $B_0$-algebras $C$ supplied
with a $B_0$-algebra homomorphism $\eta:C\to(\widehat B)_\Q$, with morphisms commuting
with $\eta$. The two constructions are
\[
 A\longmapsto(A_\Q,\eta_A),\qquad
 (C,\eta)\longmapsto\{c\in C:\eta(c)\in\widehat B\}.
\]
In particular, if $C=B_0[t]$, the marked isomorphism classes are precisely the orbits of
$u\in(\widehat B)_\Q$ under $u\mapsto a u+h$, with $a\in\Q^\times$ and $h\in B_0$. One may
choose $u\in\widehat B$ after rescaling $t$. For any such $u$, take $s_n\in B$ congruent
to $u$ modulo $C_n$, with the positive integers $C_n$ cofinal under divisibility and
$C_n\mid C_{n+1}$. The corresponding ring is
\[
                    A_u=\bigcup_n B[(t-s_n)/C_n]\subset B_0[t].
\]
\end{theorem}
\begin{proof}
The additive group of $\widehat B$ is torsion-free and $\widehat B/m\widehat B=B/mB$. For
example $\widehat B=\prod_p\varprojlim_k B/p^kB$, and each factor consists of polynomials
completed coefficientwise with only finitely many coefficients nonzero modulo each $p^k$.
The compatible quotient maps give $A\to\widehat B$, hence $\eta_A$. If $a/n\in A_\Q$ maps
into $\widehat B$, its numerator maps to zero modulo $n$, so $a\in nA$.

Conversely, the displayed inverse-image ring has rationalization $C$ by clearing scalar
denominators. Each of its elements has, modulo $m$, the same image as some $b\in B$; their
difference divided by $m$ belongs to the same inverse-image ring. An element of $B$
divisible by $m$ there already lies in $mB$. This gives the required quotients and
recovers $\eta$. The constructions commute with the specified maps in both directions.

For the line, $\eta$ is evaluation at $u=\eta(t)$. A polynomial automorphism in one
variable over the domain $B_0$ is affine in that variable and its leading coefficient is a
unit of $B_0$. This proves the orbit description. All the displayed generators have
integral evaluations. Conversely write a candidate polynomial as $F(t)/m$ with $F\in B[t]$
and take $m\mid C_n$. Its constant term in the expansion about $s_n$ is integral since
$F(s_n)\equiv F(u)\equiv0\bmod m$. All positive-degree terms are polynomials over $B$ in
$(t-s_n)/C_n$. This proves the presentation.
\end{proof}
For $B=\Z$ these rings are the rings of rational polynomials taking integral values at the
single profinite argument $u$, a case of the integer-valued polynomial overrings studied
by Chabert and Peruginelli \cite{chabert}. The point of the orbit description for variable
$B$ is that it includes every marked model with this generic projection, without any
polynomial or convergence bound on its formal parameter.

\begin{corollary}\label{cl:many}
Fix a proper closed subscheme $Y\subsetneq\mathbb A^d_\Q$, allowing the empty scheme.
There are exactly continuum many isomorphism classes of countable flat normal integral
affine models with generic fibre $\mathbb A^{d+1}_\Q$, the marked reductions $\mathbb
A^d_{\Z/m}$ and the finite-type point functor in Theorem~\ref{jets:one}. This count
persists when all markings are forgotten. The constructed models are even mutually
isomorphic over the visible base after actual base change to $\widehat\Z$, a faithfully
flat extension of $\Z$.
\end{corollary}
\begin{proof}
Choose equations $f_1,\ldots,f_r$ for $Y$, at least one nonzero. For $\beta\in\prod_p\Z_p$
whose every component is transcendental over $\Q$, take $u_\beta=\sum_{j=1}^r\beta^j
f_j(x)\in\widehat\Z[x]$. The proof of Theorem~\ref{jets:one} uses only componentwise
transcendence and cofinal divisibility and hence gives the same natural functor for every
$\beta$. Vary $\beta_2$ among the transcendental elements of $\Z_2$ and leave all other
components fixed.

At the prime 2, one coefficient of the polynomial $u_\beta$ is a nonconstant polynomial in
$\beta_2$, so each value there has only finitely many preimages. There are continuum many
distinct $u_\beta$. They give distinct subrings of $\Q[x,t]$: the residues of $t$ against
$B/mB$ recover $u_\beta$ from that subring. Every unmarked isomorphism extends to an
automorphism of the generic rational polynomial algebra. There are countably many such
automorphisms, so continuum many classes remain. There are at most continuum many
countable rings altogether.

For the last assertion choose integral lifts $s_n(x)$ of the coefficients of $u$ modulo
$C_n$ with no other monomials. After tensoring with the flat ring $\widehat\Z$, subtract
$(u-s_n)/C_n$ from the generator $(t-s_n)/C_n$ at stage $n$. This translates the system to
the homogeneous one generated by $(t-u)/C_n$, independently of $u$. Faithfulness follows
since $\widehat\Z$ is torsion-free over $\Z$ and has a nonzero fibre at every prime.

The general continuum of coefficients in this corollary uses arbitrary countable
presentations. The effective selector of Theorem~\ref{par:scheme} supplies a computable
representative for every finite list of rational equations.
\end{proof}

\begin{corollary}\label{cl:borel}
For each fixed proper $Y$ in Corollary~\ref{cl:many}, abstract ring isomorphism even
within the displayed type of arithmetic models admits no complete Borel invariant with
values in a standard Borel space. The parameter space in this assertion can be taken to be
a Borel subset of $\widehat\Z$ of full Haar measure.
\end{corollary}
\begin{proof}
Renumber the equations so $f_1\ne0$. Fix $\alpha\in\widehat\Z$ with all $\alpha_p$
transcendental, and take
\[
           u_b=\sum_{j=1}^r\alpha^j f_j+b f_1 .
\]
Allow all $b\in\widehat\Z$ for which each $b_p$ is transcendental over $\Q(\alpha_p)$.
Only a countable set in each coordinate is excluded. The resulting set has full Haar
measure and is invariant under translation by $1$. The rational linear independence of
$1,\alpha_p,\ldots,\alpha_p^r,b_p$ gives the same finite-type test proof: a nonzero
functional value on some $f_j$ contradicts the register identity.

The two models for $b$ and $b+1$ are isomorphic by translating $t$ by $f_1$. As $b\mapsto
u_b$ is injective (check any nonzero coefficient of $f_1$), the generic automorphism count
still bounds each abstract isomorphism class by a countable set. This is a Borel family:
for each of the countably many generic polynomials, membership in $A_{u_b}$ is decided by
a finite congruence after clearing one denominator.

Translation by $1$ is ergodic on $\widehat\Z$ with its Haar probability. Indeed its
integer powers are dense among translations, and invariance of a measurable indicator
extends to their closure by continuity of translations in $L^2$. Invariance under all
translations makes the indicator constant almost everywhere. If a Borel complete invariant
existed, apply this fact to the inverse images of a countable separating family of Borel
subsets in its target. The invariant would be constant on a set of full measure. Every
individual isomorphism class is countable and has measure zero, which is a contradiction.
\end{proof}

\section{Finite presentation and finite generic coordinates}\label{bound:section}
The marked reductions determine all finite-ring points. Two finiteness conditions impose
different restrictions on what the integral locus can be.

\begin{theorem}\label{bound:finite}
Let $B\to A$ be a homomorphism between finitely generated commutative rings. If restriction
$\operatorname{Hom}(A,R)\to\operatorname{Hom}(B,R)$ is bijective for every finite local ring $R$, the homomorphism is an isomorphism. It suffices that $B$ be Noetherian with finite residue fields at maximal ideals and that $A\otimes_B A$ be separated by homomorphisms to finite local rings.
\end{theorem}
\begin{proof}
In $A\otimes_B A$, the elements $a\otimes1$ and $1\otimes a$ agree under every such test,
by injectivity. Hence they agree. This is the criterion that $B\to A$ be a ring
epimorphism, a property preserved by base change \cite{epi}. For each maximal ideal
$\mathfrak m$ of $B$, all $B/\mathfrak m^n$ are finite local rings. The quotient maps lift
compatibly and uniquely to maps from $A$. Thus $A\to\widehat{B_{\mathfrak m}}$ extends the
completion map.

The base change of $B\to A$ to this completed local ring is an epimorphism with a
retraction, hence an isomorphism. Faithful flatness over $B_{\mathfrak m}$ and testing at
all maximal ideals prove the result. For a finitely generated $\Z$-algebra $C$, each
nonzero $c$ remains nonzero in a localization at some maximal ideal and hence in some
$C/\mathfrak m^n$, by Krull intersection. All its closed residue fields are finite. This
verifies the more general hypotheses with $C=A\otimes_B A$.
\end{proof}

The distinction between $A$ and $A\otimes_B A$ is essential. For the residually finite
models below, both $A$ and $B$ are separated by maps to prime fields. Their relative
tensor product contains the homogeneous difference between the two copies of a register.
This nonzero element is divisible by every positive integer and vanishes in every finite
ring. It is the algebraic reason the epimorphism argument ends at finite type.

\begin{theorem}\label{bound:generic}
Put $B=\Z[x_0,x_1,\ldots]$. Suppose $B\to A$ induces isomorphisms $B/mB\simeq A/mA$ for
all $m\ge2$. Give the ordinary integers the topology induced from $\widehat\Z$. If
$A_{\Q}$ is generated by finitely many elements over $B_{\Q}$, the image of
$\operatorname{Hom}(A,\Z)$ in $\Z^\N$ is a countable union of closed subsets for the
product of these topologies. In particular, any such realization of
\[
                  P=(\Z\setminus\{0\})^{\N}
\]
requires infinitely many generic algebra generators over the visible polynomial ring. This
also holds when the only requirements are existence and uniqueness of compatible lifts for
every visible assignment modulo each integer.
\end{theorem}
\begin{proof}
Choose $a_1,\dots,a_d\in A$ whose images generate $A_{\Q}$ over $B_{\Q}$ by clearing
constant denominators. For each integral visible $x$, its unique compatible system of
lifts gives a homomorphism $A\to\widehat\Z$. The observed values of $(a_1,\ldots,a_d)$
define a continuous map $f:\Z^{\N}\to\widehat\Z^d$: modulo $m$ each is a finite polynomial
in the visible coordinates under the scheme isomorphism. Under just uniqueness of points
at every modulus, continuity still holds.

The set of ring homomorphisms to a finite ring is a closed subspace of the compact product
of copies of that ring indexed by ring elements. A continuous bijection from this compact
space to the Hausdorff visible product is a homeomorphism.

The integral image is precisely $f^{-1}(\Z^d)$. Indeed, if $f(x)$ is integral, for every
$a\in A$ there are a nonzero integer $m$ and an integer polynomial $F$ with
$ma=F(x_j,a_i)$ after clearing denominators and any additive torsion. The value of $a$ is
therefore a rational number integral in every $\Z_p$, hence an integer. The converse
follows by reduction. The claimed image is a countable union of the closed inverse images
of singletons.

For the example, use the ordinary product of discrete topologies on $P$. This is a Baire
space. If the indicated closed sets covered it, one would contain a nonempty relative
discrete-product cylinder in $P$. At a coordinate beyond that cylinder take the nonzero
values $n!$ while keeping the other entries fixed. They converge profinitely to zero, so
the closed set would contain a point outside $P$. This proves the obstruction.
\end{proof}

\begin{proposition}\label{bound:algebraic}
Let $B=\Z[x_0,x_1,\ldots]\subset A$ be integral domains, $K=\operatorname{Frac} B$.
Suppose every finite-field visible assignment lifts to an $A$-point over the same finite
field. Every element of $A$ algebraic over $K$ belongs to $B$. In particular a generically
algebraic extension with this lifting property is the identity.
\end{proposition}
\begin{proof}
Take $a\in A$ algebraic over $K$ and clear denominators in its minimal polynomial to get a
primitive irreducible equation in finitely many variables $x$ and $T$. If its $T$-degree
is $d>1$, Hilbert irreducibility supplies an integral specialization at which the
$T$-polynomial remains irreducible of degree $d$. The transitive Galois group on its roots
has an element without fixed points: the mean number of fixed points is one and the
identity fixes $d>1$.

Chebotarev supplies a prime of good reduction realizing such a conjugacy class, so the
polynomial has no root in $\mathbb F_p$. Reduce the specialized tuple modulo $p$ and
extend it by zero in all unused coordinates. A lift would evaluate $a$ to a root, a
contradiction \cite{serre}.

Thus $a=f/g$ with coprime integer polynomials in finitely many variables. Any irreducible
denominator factor defines a prime divisor in the corresponding finite-dimensional affine
space over $\Z$. Its open locus where $f$ does not vanish is nonempty and has a closed
point with finite residue field, since finite-type $\Z$-schemes are Jacobson. At this
point $g=0$ and $f\ne0$, contradicting $ga=f$ on a lifted point. Hence $a\in B$.
\end{proof}

\section{Finite presentation, the smooth site and the generic fibre}\label{amb:section}

Write $V=\Spec\Z[x_0,x_1,\dots]$ for the visible affine space. Denote the
new factorial fibre by $X_e$ in this section, and write $P_e$ for its
prescribed set of integral sequences. After eliminating the polynomial
auxiliaries, the registers indexed by $r\in I$ have equations
\[
       w_{r,i}=A_i w_{r,i+1}+f_{r,i}(x),\qquad
       C_0=1,\quad C_n=\prod_{i<n}A_i .
\]
Here every $f_{r,i}$ is an integral polynomial in finitely many visible
coordinates, and the $C_n/C_j$ for $n\ge j$ are cofinal under
divisibility for every fixed $j$. The register set $I$ includes the
registers requiring visible integers over arithmetic test schemes.
Constants depending on $e$ are absorbed into the indicated polynomials.

\begin{theorem}\label{amb:finite}
The whole scheme $X_e$ is an inverse limit of finite dimensional affine
spaces over $\Z$ with affine transition maps. Its coordinate ring $B_e$
is a domain, flat over $\Z$, and a filtered colimit of smooth
$\Z$-algebras. Over $\Q$ the projection to $V$ is the product with
$\mathbb A^{I}_{\Q}$. Its relative cotangent complex over $V$ is
concentrated in degree zero and
\[
     \mathbb L_{B_e/\Z[x_0,x_1,\ldots]}
        \simeq (B_e\otimes_\Z\Q)^{(I)}[0].
\]
For every finitely presented $\Z$-scheme $Y$ one has
\[
     \operatorname{Hom}_{\Z}(X_e,Y)\ne\varnothing
      \quad\Longleftrightarrow\quad Y(\Z)\ne\varnothing.
\]
For every $i\ge0$ the structural map induces
$K_i(\Z)\cong K_i(X_e)$. Both $\operatorname{Pic}(X_e)$ and the
cohomological Brauer group $\operatorname{Br}(X_e)$ vanish. Every finite
étale cover of $X_e$ is a disjoint union of copies of $X_e$.
\end{theorem}
\begin{proof}
Choose finitely many registers and truncate each at a finite depth $n_r$.
Include every visible coordinate used in the selected equations and any
additional finite list of visible coordinates. Eliminate the lower
register variables successively. The resulting ring is polynomial in the
visible coordinates retained and the last variables $w_{r,n_r}$. The
transition at one register sends its last variable to
$A_{n_r}w_{r,n_r+1}+f_{r,n_r}(x)$. These maps are injective, as one
sees over $\Q$, where one can use $w_{r,0}$ in place of every
$w_{r,n_r}$. This proves the inverse-limit, integrality, flatness and
generic-fibre claims. For the relative cotangent complex keep the whole
visible base at each stage. Each stage is relatively polynomial and
the transition on the summand of differentials at $r$ is multiplication
by $A_{n_r}$. Filtered colimits compute the cotangent complex after
extension of scalars to $B_e$; here the finite-stage differentials are
free, so this is an ordinary filtered module colimit. Cofinality under
divisibility identifies each resulting summand with $B_e\otimes\Q$.

A map to $Y$ factors through one finite affine space by the limit
criterion for finite presentation. Its zero section gives the required
integral point. The opposite implication uses a constant map.
We recall the finite-stage invariants used in this argument. Algebraic
$K$-theory commutes with filtered ring colimits and is homotopy invariant
on regular Noetherian rings. Line bundles and finite étale algebras
descend to finite stages. Polynomial rings over $\Z$ are factorial.
Over $\Q$ every finite étale cover of affine space is constant by
geometric simple connectedness in characteristic zero. Evaluating at the
integral zero section gives a finite étale $\Z$-algebra, split by
Minkowski's theorem. Normality extends the generic splitting. For the
Brauer assertion, on an affine scheme the torsion cohomological Brauer
group equals the Azumaya Brauer group. Azumaya algebras and equivalences
descend in the filtered system. Restricting from $\mathbb A^d_\Z$ to
$\mathbb A^d_\Q$ injects Brauer groups by regularity and passage to the
function field. The latter group is $\operatorname{Br}(\Q)$, and the
zero section of the integral scheme takes its image into
$\operatorname{Br}(\Z)=0$. These proofs use the same finite-stage
facts as Theorem~\ref{geo:stages}.
\end{proof}

\begin{corollary}\label{amb:elementary}
Let $A=\Z[x_0,x_1,\ldots]$. For a finitely presented $A$-scheme $Y$,
$\operatorname{Hom}_A(X_e,Y)\ne\varnothing$ exactly when $Y(A)\ne\varnothing$.
Moreover $A$ and $B_e$ satisfy the same first-order ring sentences with
a universal block followed by an existential block and a quantifier-free
matrix, allowing parameters from the marked subring $A$.
\end{corollary}
\begin{proof}
Use the relative polynomial stages over $A$ for the first assertion.
In particular $A$ is existentially closed in $B_e$. A solution to any
finite conjunction of equations and inequations in $B_e$ belongs to
a relative polynomial stage. Assign its finitely many terminal variables
integer values avoiding the zero of the product of the nonzero
polynomials in the inequations. Such a choice exists over the infinite
domain $A$. This handles an arbitrary quantifier-free formula by
disjunctive normal form. It transfers universal-existential assertions
from $B_e$ to $A$ by applying it to each tuple in $A$.

Conversely take a tuple in $B_e$ and the finitely many named parameters
of a universal-existential sentence true in $A$. Choose an absolute
polynomial stage containing the tuple and the visible generators
appearing in those parameters. Adjoin infinitely many further visible
generators not used in that stage. They remain algebraically independent
over it, as one sees in the generic fibre. The resulting subring of $B_e$
is a copy of $A$ containing the tuple, with an isomorphism from $A$
fixing every visible generator in the stated finite list. The sentence
holds there and provides witnesses inside $B_e$.\end{proof}

In particular every real and everywhere locally integral tuple on
$X_e$ passes all generic Brauer tests. For each finite étale group
torsor on $X_{e,\Q}$ one twist gives a section over its entire generic
fibre, so the same holds after finite étale descent. Indeed the generic
fibre is a countable affine space. Each finite étale cover and each
Azumaya algebra there descends to a finite dimensional affine space
over $\Q$, giving a constant cover and a constant Brauer class,
respectively. Reciprocity gives the assertion for every tuple.

\subsection{Restriction to smooth arithmetic test schemes}

\begin{theorem}\label{amb:smooth}
For a smooth finite-type $\Z$-scheme $U$ the functor of points of the
factorial scheme is naturally
\[
     X_e(U)=\operatorname{Map}(\pi_0(U),P_e).
\]
On the smooth Nisnevich site of $\Spec\Z$, the presheaf represented by
$X_e$ by restriction is the locally constant sheaf with discrete value
the underlying set of $P_e$. This sheaf, as a discrete space, is already
$\mathbb A^1$-local. In contrast, applying motivic localization to each
finite stage gives the constant point as a pro-object. In particular
for $P_e=\varnothing$ the restricted motivic space is initial, and for
$|P_e|=k$ it consists of $k$ discrete points.
\end{theorem}
\begin{proof}
It suffices to treat a connected nonempty $U$. Such a scheme is
regular and integral, by smoothness over the regular base and
local Noetherianity. Smoothness makes its image open and its generic
fibre nonempty and dense. For any closed point $u$ of $U_\Q$ in an
affine finite-type chart $\Spec D$, the homomorphism from $D$ to the
number field $\kappa(u)$ has image in a ring of $S$-integers for a
finite set $S$. All the evaluated coordinates lie in this same ring,
because they come from $D$. The arithmetic rigidity of the visible
registers therefore makes every value of every $x_j$ at $u$ an ordinary
integer. A nonconstant regular function on the integral generic fibre
would map dominantly to $\mathbb A^1_\Q$: if the function were algebraic
over $\Q$, its minimal polynomial would already have an integer root
by evaluation at any closed point. For a dominant map constructibility
gives a nonempty open of $\mathbb A^1_\Q$ in its image. Choose a
rational noninteger in that open and a closed point in its nonempty
fibre, contradicting the established value restriction. Thus every
$x_j$ is a constant integer on $U$. Evaluating all the registers at
one closed generic point and using arithmetic rigidity again gives
$x=(x_j)\in P_e$.

The integral lift for this $x$ defines a constant $U$-point. Uniqueness
can be checked on affine opens. For every finite-type $\Z$-algebra
$D$ and every $i$,
\[
             \bigcap_{n\ge i}(C_n/C_i)D=0.
\]
Indeed if $b\ne0$, localize at a maximal ideal containing its
annihilator, so $b$ stays nonzero. Its residue field has finite
characteristic $p$ by the Jacobson property. The intersection of the
powers of $p$ in this Noetherian local ring is zero by Krull's
intersection theorem. Differences of potential register tails lie
in the displayed intersection. This proves uniqueness and naturality.
Clopen components give the stated formula for arbitrary $U$.
The sheaf of locally constant maps to a discrete set satisfies
Nisnevich descent, as étale covering maps are open and surjective
in aggregate. Its value is unchanged on $U\times\mathbb A^1$
because this product has the same connected components as $U$.
A sheaf of sets with this invariance is $\mathbb A^1$-local as a
discrete space. Each finite affine-space stage contracts to the base
section, giving the pro-object assertion.
\end{proof}

Both qualifications in this conclusion matter. The integer points
with their coordinate topology remember the full space $P_e$; the
smooth-site sheaf remembers its underlying set. Base-changing the
scheme to $\Q$ and then restricting to the smooth site over $\Q$ gives
an affine space, which is motivically a point. For $P_e=\varnothing$,
pulling back the initial motivic space from $\Z$ still gives the initial
object. Thus restriction of this infinitely presented scheme to smooth
finite-presentation tests does not commute with generic base change.

\subsection{The translation group and faithfully flat descent}

Put $H=\varprojlim(\mathbb G_a\xleftarrow{A_0}\mathbb G_a
\xleftarrow{A_1}\cdots)$. Its Hopf algebra is
$\Z\oplus t\Q[t]\subset\Q[t]$, since $t/C_n$ exhausts all the
denominators. Over the visible affine space $V$, the scheme $X_e$ is
an fpqc torsor under $H^I$: the coordinatewise difference of two
solutions gives a unique group element. Its map to $V$ is faithfully
flat. Flatness follows from the relative polynomial stages, and over
any residue field the equations either determine every tail uniquely
in positive characteristic or have a free initial value in each
register in characteristic zero.

\begin{theorem}\label{amb:fpqc}
Let $D$ be any finitely generated $\Z$-algebra and let $J$ be any set.
Every fppf torsor under $H^J$ over $\Spec D$ has a unique section.
For the fpqc topology one has
\[
 H^1_{\mathrm{fpqc}}(\Spec D,H^J)
       =\left(\widehat D_{\Z}/\operatorname{im}D\right)^J,\qquad
 \widehat D_{\Z}=\varprojlim_{m\ge1}D/mD
\]
with moduli ordered by divisibility. In particular for $D=\Z$ the
fpqc group is $(\widehat\Z/\Z)^J$, whereas its entire fppf
subgroup is zero.
\end{theorem}
\begin{proof}
The intersection argument in Theorem~\ref{amb:smooth} gives
$H(D')=0$ for every finite-type $\Z$-algebra $D'$, including
nonreduced algebras and those of positive characteristic. A trivializing
fppf cover of $\Spec D$ can be refined by finite-presentation affine
patches. Their pairwise fibre products remain of finite type over
$\Z$. Thus sections agree on overlaps by the torsor difference
isomorphism and descend to a unique global section.

Write $W=\prod_{n\ge0}\mathbb G_a$. The difference map
$W\to W$ is $(y_i)\mapsto(y_i-A_i y_{i+1})$. It is fpqc-surjective
by the relative polynomial-tower argument just given, for arbitrary
right hand sides over arbitrary rings. The same holds for its product
over $J$. A torsor under a product of additive groups on an affine
base is fpqc-trivial: after one faithfully flat affine trivializing
cover solve the additive descent cocycle by Amitsur exactness in
each coordinate. The first fpqc cohomology of $H^J$ is therefore the
product of the scalar cokernels of the difference map on $D^\N$.

If the additive group of $D$ is torsion-free, send $(c_i)$ to
$\sum_iC_i c_i$ in the indicated completion modulo $D$. Cofinality
gives surjectivity by successive residue lifting. When the sum equals
the image of $y_0\in D$, its difference from the $n$th partial sum
is divisible by $C_n$ in $D$. Dividing by $C_n$ gives a unique
$y_n$ and solves the difference equation. In general, the ideal
$J_0$ of integer torsion in $D$ has bounded exponent: $D$ is
Noetherian and its finitely many ideal generators have a common
annihilating positive integer. On sequences in $J_0$ the difference
map is bijective by the finite sums for each tail, since every sufficiently
long product of consecutive $A_i$ kills $J_0$. Passing to $D/J_0$
thus preserves the cokernel. For $n$ sufficiently large
$C_nD\cap J_0=0$, since $C_nd\in J_0$ implies $d\in J_0$.
The exact sequences with constant kernel $J_0$ show
$\widehat D_{\Z}/D\simeq
\widehat{(D/J_0)}_{\Z}/(D/J_0)$. This proves the formula.
\end{proof}

\section{Simultaneous detection by prime-field points}\label{res:section}

Formal agreement modulo every positive integer constrains the coordinate
rings and their maps. The following strengthened choice of coefficients
also makes every nonzero regular function visible at almost all points
of every sufficiently large prime field, simultaneously for all the
integral completion spaces.

\begin{theorem}\label{res:density}
The Baire-space factorial family in Theorem~\ref{fac:full} can be chosen with its integer,
finite-stage and congruence properties, the arithmetic tests of Theorem~\ref{fac:rigidity}
and Proposition~\ref{jets:finite},
and the following additional properties. Write $D_e=\mathcal O(X_e)$
and $A=\Z[x_0,x_1,\ldots]$.
\begin{enumerate}
\item Every $D_e$ is a normal domain. For each $b\in D_e\setminus\{0\}$,
at all sufficiently large primes $p$ the fraction of visible assignments
in $\mathbb F_p^{\N}$ at whose unique lift $b$ vanishes is at most
$O((1+\log p)^2/p)$. The probability is product-uniform; each event
uses only finitely many coordinates.
\item There is one computable sequence of visible probes
$t_p\in\mathbb F_p^{\N}$, independent of $e$, such that for each $e$
and every nonzero $b\in D_e$ one has $b(t_p)\ne0$ for every
sufficiently large prime, using the unique lift at parameter $e$.
The evaluations therefore embed $D_e$ into
$\prod_p\mathbb F_p/\bigoplus_p\mathbb F_p$ and into the ultraproduct
for every nonprincipal ultrafilter on the rational primes.
\item Contraction to $A$ is a bijection of the finite-index ideals
of $D_e$ with those of $A$, preserving their quotients and quotient
maps. In particular it induces a canonical isomorphism of their
profinite ring completions. There is also a canonical isomorphism of
the arithmetic completions $\varprojlim_mD_e/mD_e\cong\varprojlim_m A/mA$.
\end{enumerate}
\end{theorem}
\begin{proof}
Choose an enumeration $s_1,s_2,\ldots$ of the integers of at most
linear growth. Put $P_0=1$, $P_n(T)=\prod_{j=1}^n(T-s_j)$, and
$J_n(T)=P_n(T)^{n+1}$. We can also use $P_n$ without the power
when only reduced test rings are desired. In register $r$ replace
its increment $f_{r,n}(x)$ by
\[
           f_{r,n}(x)+a_{r,n}J_n(x_0).
\]
In the special guard for $x_0$ take the entire increment to be
$(1+a_{r,n})J_n(x_0)$ and use nonnegative integer coefficients
$a_{r,n}$. Nonzero guard values then persist for noninteger inputs.
For integer $x_0$ the added increments vanish eventually. More
generally, when $x_0$ takes finitely many integer values on the
reduction of a test algebra and the nilradical is nilpotent,
$P_n(x_0)$ is eventually nilpotent with uniformly bounded nilpotence
exponent. Then $J_n(x_0)=0$ for all large $n$. A finite change
of increments translates the finitely many affected tails by integral
polynomials and preserves existence and uniqueness. Thus the
correction preserves the other registers after the $x_0$ condition
has been established.

Process at stage $n\ge0$ the primes $2^n\le p<2^{n+1}$ (no prime
occurs at stage zero), and put
\[
     A_n=\left(\prod_{p<2^{n+1}}p\right)^{2^{(n+2)^2}},
     \qquad C_0=1,\qquad C_n=\prod_{j<n}A_j .
\]
Use the empty product $1$. A prime in the $n$th interval divides $A_n$
and does not divide $C_n$. All subsequent contributions to the initial
register value vanish modulo that prime. The correction coefficients
at stage $n$ will be chosen in the interval from zero to the product
of the primes of that stage, exclusive at the upper end (and zero for
the empty stage).
Their logarithmic heights are $O((n+1)2^{n+1})$. The elementary
bounds on the prime product show that
$\log C_n=O(n^2 2^n 2^{(n+1)^2})$, whereas for each fixed $p$
and all sufficiently large $n$ one has
$v_p(C_{n+1})\ge2^{(n+2)^2}$. Hence the latter valuation divided
by $1+\log C_n+n^3+(n+1)2^{n+1}$ tends to infinity. The heights
of $J_n$ evaluated at fixed algebraic inputs are $O(n^2\log(n+2))$.
The rapid valuation and product-formula arguments for the guards
therefore continue to hold. At a forbidden integer input the correction
has finite support and leaves every transcendental local obstruction
transcendental.

Over $\Q$ the coordinate ring has independent generators $x_j$ and
$w_{r,0}$. Enumerate all pairs $(e,H)$ where $e$ is a parameter and
$H$ is a nonzero integral polynomial in finite lists of those generators.
At a prime $p$ of stage $n$ take at most the first $n$ pairs, retaining
those with total degree at most $n$ whose polynomial remains nonzero
modulo $p$. Each fixed pair qualifies at every sufficiently large
prime. Work with the finite set of registers mentioned in this list,
and temporarily choose their coefficients $a_r=a_{r,n}$ uniformly
and independently in $\mathbb F_p$. Outside that set put $a_r=0$.
Choose visible coordinates $t$ independently and uniformly, shared
across all parameters and registers. The calculation involves only the
finitely many visible coordinates entering the polynomials and the
registers up to depth $n$.

For every selected $e$, the initial register at this prime has form
\[
      w_{r,0}= U_{e,r,n}(t)+C_n J_n(t_0)a_r ,
\]
where the earlier coefficients and the current uncorrected increment
determine $U$. The probability that $J_n(t_0)=0$ is at most $n/p$
by the squarefree product defining $P_n$. Off that event the vector
of initial registers used by a given polynomial is conditionally
uniform as $a$ varies. For a fixed $H$ in the list this gives
\[
 \Pr_{t,a}\{H(t,w_{0})=0\}\le\frac{n+\deg H}{p}.
\]
Indeed replace the registers by independent uniform variables on the
complement of the exceptional event and use the elementary polynomial
zero bound $\deg H/p$ for a nonzero polynomial over a finite field.
The zero bound follows by induction on the number of variables,
using the leading coefficient in the last variable.

After summing over the at most $n$ pairs, some common coefficient
vector $a$ makes the sum of their individual zero proportions at
most $2n^2/p$. Choose such a vector by exhaustive finite search. For
large $n$ the bound is less than one, and then a single visible
assignment $t_p$ avoids all these zeros for that chosen vector. Choose
the first such assignment in a fixed finite enumeration and fill unseen
coordinates by zero. At the finitely many preliminary primes an
arbitrary assignment suffices if the search has no solution.
Apply the Chinese remainder theorem to the vectors of coefficients for
all primes in this stage, taking their indicated small nonnegative
representatives. Only finitely many nonzero corrections occur at a
stage. This is a computable construction with one family and one
sequence of probes throughout.

Each nonzero $b\in D_e$ becomes $H/d$ in its generic polynomial ring
for some nonzero integer $d$ and nonzero integral polynomial $H$.
At primes outside the divisors of $d$ the estimates for $H$ give
the two detection assertions. The subring $D_e$ is integrally
closed: if a fraction is integral over it, that fraction and the
coefficients of a monic equation for it belong to the fraction field
and ring, respectively, of one polynomial stage. This stage is
integrally closed and injects into the limit. The evaluation maps
to the reduced product and the ultraproducts are injective by
eventual nonvanishing.

Finally $A/mA\to D_e/mD_e$ is an isomorphism for every $m$,
by unique polynomial reconstruction over every $\Z/m$-algebra.
Every homomorphism from $A$ to a finite ring has a unique extension
from $D_e$. For a surjection $D_e\to S$ to a finite ring, the
image of $A$ is a finite subring of $S$ with the same identity.
The same uniqueness applied to that subring makes the original map
factor through it, so the image is all of $S$. This identifies the
finite-index ideals with their quotients and gives both claimed
completion isomorphisms.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{question}[One hidden coordinate and all homomorphisms]\label{q:hidden}
Put $B=\Z[s,x_0,x_1,\ldots]$. Can the category of countably
infinite directed graphs and all graph homomorphisms be represented
fully faithfully by arithmetic domains with one marked degree,
generic algebra $B_\Q[t]$ over $B_\Q$, reductions $B/mB$ via $B$,
and the point functor $s_\Q=0$ on finite-type arithmetic rings?
Theorem~\ref{cat:full} uses infinitely many hidden coordinates.
Proposition~\ref{field:count} forces the ring to equal $B$ if
there are none. The issue includes noninjective maps.
\end{question}

\section{Integral spaces with common Zariski charts}\label{sec:main}
This section uses the binary presentation. In Theorem~\ref{thm:flag} the marked
isomorphisms are over Zariski opens of the base; uniqueness over the $2$-adic integers is
proved separately.
\begin{theorem}\label{thm:flag}
There is a computable countable binary degree prescription on one oriented $\T^4$, with
one additional entry $u$ and a fixed sequence of visible entries. For each effectively
closed $P\subseteq\Z^\N$ one can compute from an index for $P$ an integer $e$ such that
the fibre $X_e$ obtained by prescribing $u=e$ has the following properties.
\begin{enumerate}
\item Projection to the visible entries gives a computable homeomorphism $X_e(\Z)\simeq P$. The inverse computes every unreported degree. Every effectively given table of this anchored form has an effectively closed space of integral completions.
\item For each entire assignment of visible integers, every finite set of prescriptions is realized by genuine linear fibrations. Over $\Z_2$ each assignment of visible $2$-adic integers has exactly one full completion in the arithmetic presentation.
\item All schemes $X_e$ are pairwise isomorphic, over their common visible base, after restriction to either member of the fixed Zariski cover $D(2)\cup D(3)$ of $\Spec\Z$. For every $e$ the natural inclusion $X_e(\Z)\to X_e(\overline{\Z})$ is a bijection, where $\overline{\Z}$ is the ring of all algebraic integers in a fixed algebraic closure of $\Q$.
\end{enumerate}
\end{theorem}

\paragraph{Three explicit parameters.}
In the binary table's integer register-machine numbering, $e=0$ enumerates no forbidden
words, $e=2$ enumerates the empty word, and $e=706$ enumerates the single word $(0)$.
Their full integral completion spaces are respectively
\[
             \Z^{\N},\qquad \varnothing,\qquad
             \{x\in\Z^{\N}:x_0\ne0\}.
\]
At $e=706$ and $x_0=4$, the matching-parameter block for $(0)$ has $d_0=16$ and division
coordinate $z=5$. At $x_0=0$ it instead forces $z=-1/3$ in $\Z_2$. The least possible
ordinary absolute value of $z$ after $n$ levels is $(2^n-(-1)^n)/3$ in this second case.
The first eight values are $1,1,3,5,11,21,43,85$. This quantifies the escape of integral
witnesses in a single named degree entry.

\paragraph{Antecedents.}
Section~\ref{geo:sec} gives the incidence equations and their
four-torus realization over the full completion scheme. Lee and Vakil establish
scheme-theoretic Mnëv--Sturmfels universality for finite-type singularities of incidence
schemes \cite{lee-vakil}. Shitov relates solving polynomial systems to minimal-rank matrix
completion and tensor rank \cite{shitov}. We give the gate and torus proofs because the
distinction between a surjection onto a solution set and an isomorphism of full completion
schemes is essential here. The countable arithmetic presentation supplies uniqueness of
witnesses, the common Zariski forms, and control of the integral points through algebraic
extensions.

\section{The integral model and its two local charts}
\label{ar:construction}

Write $\mathbb A^{\N}=\Spec\Z[x_0,x_1,\ldots]$. A word $s$ is a finite
sequence of integers and $[s]\subset\Z^{\N}$ is its prefix cylinder.
Fix a uniform enumeration of the computably enumerable sets of words by
programs $a\in\N$. Use every triple
\[
 k=(a,s,t)\in I:=\Z\times\Z^{<\N}\times\N .
\]
Call $k$ active if $a\geq0$ and program $a$ outputs $s$ at step $t$.
A machine convention allowing at most one output per step makes this
predicate decidable. For an integer $e$ put
$C_e=\Z^{\N}\setminus\bigcup_{(e,s,t)\text{ active}}[s]$.
In particular every effectively closed set occurs for some $e\geq0$.

Let $u$ be the parameter. For each visible $x_j$ attach a digit expansion
$X_{j,0}=x_j$, $X_{j,i}=2X_{j,i+1}+B_{j,i}$,
$B_{j,i}^2=B_{j,i}$. For each $k=(a,s,t)$ attach the following separate
coordinates, suppressing $k$ in the formulas. Define $\epsilon_i=1$ for
even $i$ and $\epsilon_i=0$ for odd $i$, and impose
\begin{align}
 d_0&=(u-a)^2+\sum_{j<|s|}(x_j-s_j)^2,&g_0&=1,\label{ar:d}\\
 d_i&=2d_{i+1}+b_i,&b_i^2&=b_i,\nonumber\\
 g_{i+1}&=g_i(1-b_i),&
 v_i&=2v_{i+1}+3\epsilon_i g_{i+1}.\label{ar:v}
\end{align}
In each active block add a coordinate $z$ and one equation
\begin{equation}v_0=3z.\label{ar:division}\end{equation}
These equations define one countably presented affine scheme over
$\Z[u]$. Write $X_e$ for its fibre at $u=e$. Each block, including an
inactive block, has the full recurrence \eqref{ar:v}. This makes the
local charts uniform.

\begin{lemma}\label{ar:detector}
For each integral $d_0$, the coordinates $d_i,b_i,g_i,v_i$ have unique
integral values. Denote the values of $v_i$ by $h_i$. If $d_0\ne0$, all
$h_i$ belong to $3\Z$. If $d_0=0$, then $h_{2i}=-1$ and
$h_{2i+1}=-2$. For arbitrary $d_0\in\Z_2$, all coordinates have unique
values in $\Z_2$, including $z$ when it is present.
\end{lemma}
\begin{proof}
Parity determines successive bits and tails in $\Z$ and in $\Z_2$.
For $d_0\ne0$, its first nonzero bit occurs at the finite valuation
$\operatorname{ord}_2(d_0)$, after which all flags vanish. Over $\Z_2$
iteration gives the unique value
\[
 v_i=3\sum_{j\geq0} 2^j\epsilon_{i+j}g_{i+j+1}.
\]
For $d_0\ne0$ the sum terminates. For $d_0=0$ the geometric sums have
values $-1,-2$ in alternating positions. Thus all asserted values already
belong to $\Z$ when $d_0\in\Z$, and $3$ is a unit in $\Z_2$.
\end{proof}

\begin{theorem}\label{ar:integral}
The visible projection identifies $X_e(\Z)$ computably homeomorphically
with $C_e$. Every finite set of defining equations has an integral
solution at every prescribed $x\in\Z^{\N}$. Over $\Z_2$ the same
projection is a homeomorphism onto $\Z_2^{\N}$ for the product of the
$2$-adic topologies. Over $\Z[1/3]$ it is a bijection onto
$\Z[1/3]^{\N}$.
\end{theorem}
\begin{proof}
For integral inputs the sum of squares in \eqref{ar:d} vanishes precisely
when $u=a$ and $s$ is a prefix of $x$. Lemma~\ref{ar:detector} gives the
unique values in all blocks, and \eqref{ar:division} is soluble exactly
when the active word does not match at this parameter. To recover any
given coordinate, read the finitely many entries occurring in its block,
test integer equality with zero, and determine the first nonzero bit when
needed. This gives computability and continuity; the inverse is read from
the visible entries. For a finite fragment take all visible and detector
digits from the given integers. In each relevant block cut the recurrence
beyond its deepest displayed equation, choose terminal $v=0$ and recurse
backwards. All resulting $v$ are multiples of three, so the displayed
divisions have integral solutions. At depth $n$ in an active block with
$d_0=0$, the exact constraint on $z$ is
$z\equiv\sum_{i<n}2^i\epsilon_i\pmod{2^n}$, since $3$ is odd.
The least $|z|$ is $(2^n-(-1)^n)/3$, by taking the nearest
representative of the geometric sum.

Over $\Z_2$ uniqueness follows from the lemma. To determine any fixed
precision of a tail, only finitely many additional input bits are needed,
as the displayed convergent series and the digit recurrence show. Over
$\Z[1/3]\subset\Z_2$, parity and division of an even element by two give
digit tails in the same ring. At nonzero $d_0$ the $v$-sum truncates;
at zero it alternates between $-1$ and $-2$. Division by three is
available throughout this ring.
\end{proof}

\begin{theorem}\label{ar:charts}
All the $X_e$ are isomorphic over the visible affine space on each of
the two opens $D(2)$ and $D(3)$ of $\Spec\Z$. In particular their
base changes to every local ring are isomorphic as marked schemes.
\end{theorem}
\begin{proof}
On $D(2)$ retain $x_j$, the independent idempotents $B_{j,i}$ and
$b_{k,i}$, and a single free coordinate $T_k$ in each block. Take
$T_k=z_k$ if the block is active and $T_k=v_{k,0}$ otherwise.
Set $v_{k,0}=c_kT_k$ with $c_k=3$ or $1$, respectively.
All other coordinates follow by iterating the recurrences forwards.
Every output is polynomial in finitely many chart coordinates over
$\Z[1/2]$, so these are actual affine scheme charts. They have identical
coordinates for every $e$.

On $D(3)$ eliminate $z_k=v_{k,0}/3$ and forget all activity flags on the
index set. For $h=e'-e$, relabel the entire block $(a,s,t)$ by
$(a+h,s,t)$. Equation \eqref{ar:d} is unchanged. Keep the visible
digits and tails, and recover the $z$'s of the target from its $v$'s.
The inverse relabelling uses $-h$. The opens cover $\Spec\Z$.
In a local ring at least one of $2,3$ is invertible. Over the overlap
$D(6)$ the relabelling sends the initial coordinate of $k$ to that of
$k'=(a+h,s,t)$ with
$T'_{k'}=(c_k/c_{k'})T_k$, and permutes the corresponding block bits.
\end{proof}

For a finite ring its $2$-primary factor and its complementary factor
are functorial, by the Chinese remainder theorem. Apply the $D(3)$
chart to the former and the $D(2)$ chart to the latter. This gives
isomorphisms on arbitrary finite coefficient rings, natural in the ring,
and compatible scheme isomorphisms modulo all positive integers.
The same two charts apply separately to $\Z_2$ and to
$\prod_{p\ne2}\Z_p$.

There is also a version indexed by an arbitrary family $F$ of forbidden
words. Use one block for every $s\in\Z^{<\N}$, put
$d_0=\sum_{j<|s|}(x_j-s_j)^2$, and mark the blocks of $F$ active.
Every closed $C\subseteq\Z^{\N}$ occurs in this way. All resulting
schemes have the same two local isomorphism types over the visible base.
On $D(3)$ the identification uses the identity on block labels; on
$D(2)$ use their free initial coordinates. In the common coordinates
on $D(6)$ their transition is the diagonal scaling by the ratios of
the corresponding $c_s$. Thus the unrestricted version gives continuum
many distinct isomorphism classes of marked global schemes, since even
the singleton visible images are distinct.

\subsection{Rigidity over algebraic integers}
Let $\overline{\Z}$ be the ring of all algebraic integers in a fixed
algebraic closure of $\Q$.

\begin{theorem}\label{ar:absolute}
For every integral domain $R$ of characteristic zero integral over
$\Z$, extension of scalars identifies $X_e(\Z)$ with $X_e(R)$.
In particular this holds simultaneously for all rings of integers of
number fields and for $\overline{\Z}$.
\end{theorem}
\begin{proof}
Embed $R$ into an algebraic closure of $\Q$. If $x\in R$ has a digit
expansion as above, each digit is $0$ or $1$ since $R$ is a domain.
There are integers $s_n$ with $(x-s_n)/2^n\in R$ for all $n$.
These quotients lie in the single field $K=\Q(x)$ and are algebraic
integers. The subgroup $\Z\cdot1$ is primitive in the finite free
abelian group $\mathcal O_K$, because
$\mathcal O_K\cap\Q=\Z$. In the free quotient
$\mathcal O_K/\Z$ the class of $x$ belongs to every
$2^n(\mathcal O_K/\Z)$, whose intersection is zero. Hence $x\in\Z$.
The tails and digits then have their usual integer values, as each
rational tail is integral. Apply this first to every visible entry and
then to each detector. For the neutral coordinates, let $r=v_i-h_i$.
Iteration gives $r/2^n\in R\cap\Q(r)$ for every $n$. Separation of
the lattice $\mathcal O_{\Q(r)}$ forces $r=0$. Finally $z=h_0/3$ is
a rational algebraic integer precisely when it is an ordinary integer.
\end{proof}

The same proof works in a characteristic-zero domain $R$ with
$R\cap\Q=\Z$ inside its fraction field and with both
$\bigcap_n 2^nR=0$ and $\bigcap_n 2^n(R/\Z)=0$ as additive groups.
For example, adjoining any set of polynomial indeterminates to
$\overline{\Z}$ preserves these properties, by comparing coefficients.

\begin{corollary}\label{thm:proper}
For every nonempty proper flat scheme $Y$ over $\Spec\Z$ there is a natural identification
\[
 \operatorname{Hom}_{\Z}(Y,X_e)
   =\operatorname{Map}\bigl(\pi_0(Y),X_e(\Z)\bigr).
\]
If $X_e(\Z)$ is empty, $X_e$ has no section after any integral surjective base change, or
after any proper surjective base change of schemes over $\Spec\Z$.
\end{corollary}
\begin{proof}
For a nonzero connected finite flat $\Z$-algebra $B$, digits in $B$ are $0$ or $1$ because
its idempotents are trivial. The inclusion $\Z\cdot1\subset B$ is primitive: a rational
scalar in $B\subset B\otimes\Q$ is integral over $\Z$, hence an integer. Both $B$ and
$B/\Z$ are finite free abelian groups. The separation argument of
Theorem~\ref{ar:absolute} applies verbatim, including to nilpotent coordinates, and gives
$X_e(B)=X_e(\Z)$.

A finite flat algebra is a product of its finitely many connected factors. For proper flat
$Y$, its global functions form a finite $\Z$-module by proper coherent direct image
\cite{proper}. This ring is torsion-free by flatness. Its idempotents are precisely the
clopen decompositions of $Y$, and every map to affine $X_e$ is determined by the induced
map to global functions. This gives the formula.

For an integral surjection onto $\Spec\Z$, the source is affine with an integral
coordinate algebra having a prime above $(0)$. Reduction at that prime gives a
characteristic-zero integral domain integral over $\Z$, to which Theorem~\ref{ar:absolute}
applies. For a proper surjective $Y$ the ring of global functions is a finite algebra of
characteristic zero (restrict constants to a point above the generic point), so the same
argument applies to that ring.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:flag}]
Apply Lemma~\ref{geo:gates} to the equations of Section~\ref{ar:construction}, leaving the
scalar $u$ as a single unreported entry. Pinning it to $e$ presents the fibre of that same
scheme. The ring isomorphism commutes with every base change, so
Theorems~\ref{ar:integral}, \ref{ar:charts} and \ref{ar:absolute} apply to full arrays.
Conversely, failure of a prescribed entry or of a rank equation has a finite witness,
giving the effective upper bound for anchored completion spaces.

For the geometric finite-fragment assertion, include the defining circuits for every private slot incident to any of the finitely many requested pins. There are finitely many such circuits, each involving finitely many scalar equations. By Theorem~\ref{ar:integral} choose scalar values satisfying them while retaining $u=e$ and the entire assigned visible sequence. Use the gate formulas for those circuits and the normalized scalar rows for \emph{all} visible entries. Give unused private slots any primitive normalized values. The two standard null summands in Theorem~\ref{geo:realize} then produce actual connected-kernel maps realizing the required observations. This argument also applies after relabelling by a computable group.\end{proof}

\section{The obstruction as a Zariski torsor}
\label{ar:torsors}
Let
\[
 G=\varprojlim\bigl(\mathbb G_a\xleftarrow{\;2\;}\mathbb G_a
       \xleftarrow{\;2\;}\cdots\bigr)
   =\Spec\Z[y_0,y_1,\ldots]/(y_i-2y_{i+1}).
\]
It is an affine group scheme, with addition coordinatewise. On $D(2)$,
$y_0$ identifies it with $\mathbb G_a$. Globally its ring is
$\Z[y_0/2^n:n\geq0]\subset\Q[y_0]$. For $h\in\Z$ write
\[
 H_h=\Spec\Z[z,r_0,r_1,\ldots]/
       (r_i-2r_{i+1},\ r_0-3z+h).
\]
The $G$-action adds $y_0$ to $z$ and $3y_i$ to $r_i$.

\begin{proposition}\label{ar:cohomology}
There are natural identifications
\[
 H^1_{\mathrm{Zar}}(\Spec\Z,G)
    \simeq\Q/\Z[1/2]
    \simeq\bigoplus_{\ell\text{ an odd prime}}\Z[1/\ell]/\Z .
\]
With the transition given by the $D(3)$ section minus the $D(2)$
section, $H_h$ has class $h/3$. In particular $T:=H_{-1}$ has exact
order three and no integral point.
\end{proposition}
\begin{proof}
The $D(2)$ section sets $z=0$ and $r_i=-h/2^i$.
The $D(3)$ section sets $r_i=0$ and $z=h/3$.
Their translates by $G$ give isomorphisms on these two opens:
the free coordinate is $z$ on $D(2)$, and the coordinates
$r_i/3$ form a point of $G$ on $D(3)$.
The transition translates $z$ by $h/3$.
More generally, for odd $m>0$ the group of $G$-torsors trivialized on
$D(2),D(m)$ is the quotient
\[
 G(\Z[1/(2m)])/
 (G(\Z[1/2])+G(\Z[1/m]))
 =\Z[1/(2m)]/\Z[1/2].
\]
Indeed $G(\Z[1/m])=0$ by $2$-adic separation, and the numerator and
other summand are obtained by inverting two. This is the ordinary
two-open transition description of torsors. Every Zariski $G$-torsor
is trivial over the affine $D(2)$ because the additive group has
vanishing first cohomology there. A local section about $(2)$ is defined
on some $D(m)$ with $m$ odd. The refinement maps for $m\mid m'$
are the inclusions induced inside $\Q/\Z[1/2]$. Taking the union gives
the first isomorphism. The second follows from primary decomposition
of $\Q/\Z$ after quotienting its $2$-primary summand. The class of
$-1/3$ has order three. A section over $\Z$ would trivialize $T$.
\end{proof}

\begin{theorem}\label{ar:branch}
Fix $x\in\Z^{\N}$ and consider the fibre of $X_e$ over this visible
sequence. In its generic fibre, fix every Boolean digit to the binary
digit of the corresponding integral input. The scheme-theoretic
closure $M_{e,x}$ of this generic subscheme has exactly two possible
isomorphism types over $\Z$:
\[
 M_{e,x}\simeq
 \begin{cases}
       G^{\N},& x\in C_e,\\
       T\times G^{\N},&x\notin C_e .
 \end{cases}
\]
All integral points over $x$, including all points over
$\overline{\Z}$, factor through $M_{e,x}$. Its torsor class before
changing coordinates is the vector supported on the active matching
blocks with value $-1/3$ in each such coordinate.
\end{theorem}
\begin{proof}
Inside the integral fibre, fix digits, flags, visible tails and
detector $d_i$ to their canonical integer values. In the generic fibre
all these values follow from the digits and the visible input. Within
the resulting closed subscheme set $r_i=v_i-h_i$, using the integral
values $h_i$ of Lemma~\ref{ar:detector}. Thus $r_i=2r_{i+1}$. An
inactive block gives a copy of $G$, and an active block gives
$H_{h_0}$. For $d_0\ne0$ the section $r_i=0$, $z=h_0/3$ trivializes
that torsor. Each active matching block gives exactly $T$. All blocks
have independent remaining variables, so their product is the displayed
closed subscheme. It is flat over $\Z$: $G$ is flat as a filtered limit
of affine spaces with flat coordinate rings, and the entire product
of torsors is trivialized on the same two opens. More explicitly, the
ring of $G^{I}$ is the filtered colimit of finite tensor products of
flat $\Z$-modules. Flatness implies schematically dense generic fibre,
so the closed subscheme is the claimed closure.

If some block is a copy of $T$, choose one such label. For each other
copy of $T$, the difference from the chosen point is a unique point of
$G$ by the torsor isomorphism $T\times G\simeq T\times T$. This
gives the asserted product decomposition over $\Z$ even for infinitely
many labels. The two products are distinguished by integral points,
since $G(\Z)=0$ and $T(\Z)=\varnothing$. The assertion about
$\overline{\Z}$ follows from Theorem~\ref{ar:absolute}. The same
two-open trivializations compute the transition vector, after translating
away the integral values $h_0/3$ at the other active labels.
\end{proof}

\begin{proposition}\label{ar:invisible}
Fix $x\in\Z^\N$, and inside its fibre impose only the canonical values
of the Boolean digits. This closed subscheme is
$M_{e,x}\times K^{\N}$, where $K=\ker(G\xrightarrow{y_0}\mathbb G_a)$.
The augmentation ideal of $K^{\N}$ is square-zero and as an abelian
group is a direct sum of countably many copies of $\Z[1/2]/\Z$.
The group scheme $K^{\N}$ becomes trivial over $\Q$ and over
$\Z/m$ for every integer $m\geq2$.
\end{proposition}
\begin{proof}
After fixing the digits, each visible or detector tail differs from its
canonical integral value by a sequence $w_i=2w_{i+1}$ with $w_0=0$.
The flags are determined by the digits. The remaining $v_i,z$ are exactly
the variables defining $M_{e,x}$. This proves the product decomposition.
As a subalgebra of $\Q[y_0]$, the ring of $G$ has constant term in
$\Z$ and arbitrary coefficients in $\Z[1/2]$ in positive degrees.
Quotienting by $(y_0)$ kills all degrees at least two and leaves
$D=\Z[1/2]/\Z$ in degree one. Thus the coordinate ring of $K$ is
$\Z\oplus D$ with $D^2=0$. Also $D\otimes_{\Z}D=0$, since any
element of the first factor has $2$-power order and the other factor is
$2$-divisible. Taking finite tensor products and their filtered union
gives $\mathcal O(K^\N)=\Z\oplus D^{(\N)}$ with square-zero
augmentation ideal. The group $D$ is torsion and divisible, giving the
assertions after base change. The factor itself is detected on the ring
$\Z\oplus D$: the sequence $(0,2^{-i}\bmod\Z)$ gives a nonzero
$K$-point. In particular every finite congruence reduction of the
canonical-digit subscheme agrees with that of its horizontal closure.
\end{proof}

\begin{proposition}\label{ar:allbranches}
For fixed integral $x$, prescribe arbitrary Boolean digits in every
visible and detector register. If the prescription differs from the
canonical one, let $j$ be the least position of any mismatch. The entire
resulting closed subscheme is
\[
 \mathbb A^{\N}_{\Z[1/2]}\ \amalg\ \Spec(\Z/2^j).
\]
The second component is empty when $j=0$.
\end{proposition}
\begin{proof}
In a register mismatching at position $j$, the difference between the
integral initial value and the prescribed truncation through position
$j$ is $2^j c$ with $c$ odd. Therefore $2^j(2d_{j+1}-c)=0$, using
$d$ for the tail of this register. The two factors generate comaximal
ideals: $2d_{j+1}-c$ is a unit modulo $2^j$ since $c$ is odd.
The Chinese remainder theorem splits their coordinate ring quotients.
On the second-factor quotient, $2d_{j+1}=c$ makes two invertible,
and on $D(2)$ this equality is forced, so this is precisely the
$D(2)$ subscheme. With $x$ and all bits fixed, its free coordinates
are exactly the $T_k$. On the quotient by $2^j$, every tail is forced
by the next $j$ digits, the flags are forced, and $v_i$ is the finite
sum of its next $j$ prescribed increments. Also $3$ is invertible.
The initial values obey all conditions because all registers match in
positions below $j$. This gives exactly $\Spec(\Z/2^j)$.
\end{proof}

\subsection{A line through the local integral points}
\begin{proposition}\label{ar:brauer}
For every integral visible $x$ there exist
$P\in X_e(\Z[1/2])$, $Q\in X_e(\Z[1/3])$ over $x$ and a morphism
$L:\mathbb A^1_{\Q}\to X_{e,\Q}$ with $L(0)=P$, $L(1)=Q$ after
base change. The tuple with value $Q$ at $2$ and $P$ at every other
place, including infinity, is integral at all finite places. For
every $\beta\in\operatorname{Br}(X_{e,\Q})$ its local invariant sum is
defined and equals zero. For each torsor under a finite \'etale
$\Q$-group on $X_{e,\Q}$ there is a twist admitting a lift of the
whole line; the corresponding lifted tuple also has zero invariant sum
for every Brauer class of the twist.
\end{proposition}
\begin{proof}
Take $Q$ to be the point from Theorem~\ref{ar:integral}. In the
$D(2)$ chart choose its same bits and visible $x$, and put every
$T_k=0$ to obtain $P$. In that chart set $T_k(\lambda)=\lambda T_k(Q)$
and hold the remaining independent coordinates fixed. This defines $L$
over $\Q$ since each coordinate is polynomial. In the block indexed by
$(e,\varnothing,0)$ we have $v_0=-\lambda$, so the parameter is
recovered on its image. On $L$ all $d_i$ and all flags are the fixed
canonical integers; the neutral and division coordinates restrict to
\[
 v_i=h_i+(\lambda-1)h_0/2^i,\qquad z=\lambda h_0/3
 \quad\text{(at active labels).}
\]
The coordinate ring of the schematic closure of this line over $\Z$
is its image algebra in $\Q[\lambda]$. The empty-word block contributes
$(\lambda-1)/2^i$ up to sign and integral translation. It follows that
the algebra is $\Z[(\lambda-1)/2^i:i\geq0]$ for $x\in C_e$.
For $x\notin C_e$ it also contains $\lambda/3$ from a matching active
block, and these generators suffice by the formulas. The corresponding
closed line models are respectively $G$ and $T$, using $z=-\lambda/3$
and $r_i=(1-\lambda)/2^i$ in the second case.

Write $\operatorname{Br}$ for the torsion cohomological Brauer group.
Since $\operatorname{Br}(\mathbb A^1_{\Q})=\operatorname{Br}(\Q)$,
the pullback $L^*\beta$ is a single global Brauer class. Indeed the
residue sequence of Faddeev forces the possible residue at the rational
point at infinity to vanish once all finite residues vanish
\cite{CT-Sk}. Consequently the evaluations at $P$ and $Q$ agree over
$\Q$. Global reciprocity gives finite support of the local invariants
and sum zero \cite{ABHN}.

Every finite \'etale cover of $\mathbb A^1_{\overline{\Q}}$ splits:
in the completion of a connected cover of degree $n$, with $r$ points
over infinity, Riemann--Hurwitz in characteristic zero gives
$2g-2=-n-r$ and hence $n=r=1$ \cite{StacksRH}. Finite \'etale descent
then identifies the finite \'etale covers of $\mathbb A^1_{\Q}$ with
those of $\Q$; explicitly the geometric sheets carry a continuous
Galois action, since their automorphisms are constant permutations.
For a finite \'etale group torsor pulled back to the line this
equivalence respects the action, so it descends from its fibre torsor
$E$ over $0$. The twist by $E$, expressed as the scheme of equivariant
isomorphisms from $E$ to the fibres of the original torsor, consequently
has a section along $L$. Apply the Brauer argument to this lifted line.
The evaluations used here occur at two rational points of the twist;
the proof therefore applies directly to this tuple for the countably
presented scheme.
\end{proof}

\subsection{Finite stages and invariants of the canonical branch}
\begin{theorem}\label{geo:stages}
For every integral visible sequence $x$, the canonical branch
$M=M_{e,x}$ of Theorem~\ref{ar:branch} admits an inverse system of finite
dimensional affine spaces over $\Z$ with limit $M$. For every finitely
presented $\Z$-scheme $Y$,
\[
        \operatorname{Hom}_{\Z}(M,Y)\ne\varnothing
        \quad\Longleftrightarrow\quad Y(\Z)\ne\varnothing .
\]
Its Picard group and its cohomological Brauer group are zero,
every finite \'etale cover is a disjoint union of copies of $M$, and pullback
gives $K_i(\Z)\simeq K_i(M)$ for every $i\ge0$. Viewed as a presheaf
on smooth $\Z$-schemes, $M\to\Spec\Z$ is an $\mathbb A^1$-weak
equivalence. These conclusions include every forbidden branch.
\end{theorem}
\begin{proof}
In the coordinates of Theorem~\ref{ar:branch}, an inactive factor truncated
at depth $n$ has ring $\Z[r_n]$. For an active factor the ring is
\[
    \Z[z,r_n]/(2^n r_n-3z+h_0).
\]
The coefficient pair $(2^n,-3)$ is primitive. An integral unimodular
change of the two coordinates, followed by a translation, identifies
this ring with $\Z[t]$. Taking finitely many factors and finite depths
therefore gives polynomial rings over $\Z$; increasing either bound
exhausts the coordinate ring of the branch as a filtered colimit.
The limit criterion for morphisms into finitely presented schemes
\cite[Tag 01ZC]{geo-limits} implies that every $M\to Y$ factors through
one of these affine spaces. Its zero section gives a point of $Y(\Z)$,
and a point of $Y(\Z)$ gives a constant map from $M$.
A line bundle and its inverse descend to a finite stage
by finite presentation. Each such polynomial ring is factorial, hence
has trivial Picard group. Filtered colimits commute with algebraic
$K$-theory, and homotopy invariance for regular Noetherian rings identifies
the $K$-groups of every stage with those of $\Z$ \cite{geo-weibel}.
The identifications are by structural pullback and so respect all transition
maps, including the affine translations.

Finite \'etale algebras and their defining properties also descend along
filtered colimits. A finite \'etale cover of $\mathbb A^d_\Z$ is constant on
$\mathbb A^d_\Q$: after passing to $\overline{\Q}$ it splits by characteristic
zero comparison with the simply connected space $\mathbb C^d$, and the sheets
carry a Galois action. The cover at the zero section over $\Z$ is split
by Minkowski's discriminant bound. Thus its generic constant cover is
split as well. Since $\mathbb A^d_\Z$ is normal, the generic splitting
extends: a finite \'etale algebra over a normal integral domain is the
integral closure in its generic algebra. This proves the assertion at
every stage and therefore on $M$.

For the Brauer calculation, Gabber's theorem identifies the torsion
cohomological Brauer group of an affine scheme with its Azumaya group
\cite[Theorem 3.3.2]{CT-Sk}. An Azumaya algebra descends to a finite stage
because the finite projective algebra, its multiplication and its
Azumaya isomorphism involve finite data. Over $\Q$ the Brauer group of
$\mathbb A^d$ is $\operatorname{Br}(\Q)$ by homotopy invariance in
characteristic zero. For $\mathbb A^d_\Z$ the Brauer group injects into
that of its function field by regularity \cite{CT-Sk}; evaluation at the
zero section shows its rational restriction comes from
$\operatorname{Br}(\Z)=0$, by global reciprocity. Consequently
$\operatorname{Br}(M)=0$. The same descent at the generic fibre, with
evaluation at a rational point for injectivity, gives
$\operatorname{Br}(M_\Q)=\operatorname{Br}(\Q)$.

Finally $G^{\N}$ contracts over $\Z$ by multiplying every coordinate by the
same affine-line parameter. Over $D(2)$ and $D(3)$ the branch is a trivial
$G^{\N}$-torsor, giving a relative $\mathbb A^1$-homotopy equivalence
on each open and on their intersection. The \v Cech nerve of this cover of
the base, and its pullback to $M$, compute the corresponding presheaves
after Nisnevich descent. Levelwise $\mathbb A^1$-equivalence of the nerves
gives the claimed equivalence \cite{geo-mv}. This use of the presheaf of
points permits the countable affine presentation of $M$. When $x$ is
forbidden the equivalence still holds, while $M(\Z)$ is empty.
\end{proof}

\begin{corollary}\label{geo:all-adeles}
Fix $x\in\Z^\N$. Every tuple in
$M_{e,x}(\R)\times\prod_\ell M_{e,x}(\Z_\ell)$ satisfies on $X_{e,\Q}$
all the generic Brauer and finite \'etale descent tests of
Proposition~\ref{ar:brauer}. For each finite \'etale group torsor one twist
works simultaneously for the whole displayed product.
\end{corollary}
\begin{proof}
The generic branch $M_\Q$ is an affine space in countably many
coordinates. Every finite \'etale cover descends to a finite dimensional
affine space and there comes from $\Q$, as in Theorem~\ref{geo:stages}.
This equivalence respects morphisms and finite group actions. For any
finite \'etale group torsor over $X_{e,\Q}$, its restriction to $M_\Q$
therefore comes from a torsor over $\Q$. Twisting by that torsor gives a
section over all of $M_\Q$. Pull every Brauer class on the twist back
along this section. Its restriction comes from
$\operatorname{Br}(\Q)$ by Theorem~\ref{geo:stages}, so it has finite
support and zero invariant sum on every indicated tuple by reciprocity.
The untwisted Brauer assertion follows by restricting directly to $M_\Q$.
\end{proof}

\section{Finite evidence, choice and change of primes}\label{sec:tests}
For example, taking $P$ to be empty or to consist of the zero sequence yields two schemes
which are isomorphic on both opens of the same cover. Their sets of global sections have
cardinalities zero and one. Taking $P$ to consist of $n$ computable sequences gives
infinitely many pairwise nonisomorphic global schemes with those same two local forms. In
particular the local isomorphisms between the empty and singleton cases cannot agree on
$D(6)$: compatible isomorphisms would glue. In the empty fibre this failure of integral
solvability persists over the ring of integers of every algebraic extension of $\Q$.

\begin{corollary}\label{thm:complex}
For one fixed table, the set of integer parameters giving an integral completion is
lightface $\Sigma^1_1$-complete under computable many-one reductions. Some nonempty fibres
have no hyperarithmetical full completion. Every finite subsystem over every specified
visible integer sequence in each of these examples is integrally solvable.
\end{corollary}
\begin{proof}
A witness is an infinite integer array satisfying computably listed finite polynomial
tests, giving the analytic upper bound. Ill-foundedness of recursive trees on $\N$ is
$\Sigma^1_1$-complete. Send the index of a recursive tree to the parameter for its closed
path space. The parameter has a completion exactly when the tree has a path. A Kleene tree
has paths and no hyperarithmetical path. Projection of a hyperarithmetical completion
computes its visible path, which proves the second assertion. The effective
descriptive-set-theoretic inputs are classical \cite{dean,marker}.
\end{proof}

\begin{corollary}\label{cardinal:perfect}
In this same table, uncountability of the integral completion space
is $\Sigma^1_1$-complete and countability is $\Pi^1_1$-complete.
Hardness persists under a promise of a specified computable
completion, with the alternatives a singleton and continuum many
completions.
\end{corollary}
\begin{proof}
A closed subset of Baire space is uncountable precisely when its
tree admits a binary system of nested prefixes with incompatible
siblings. Indeed, below a prefix with uncountably many paths there
are two incompatible such extensions, since otherwise all but one
path lie in countably many countable subtrees. A system of this
kind is an analytic witness. For hardness, from a recursive tree
$T$ form the disjoint union of one isolated computable point and
$[T]\times 2^{\mathbb N}$, using a first coordinate to distinguish
the pieces and interleaving subsequent coordinates. This class is
effectively closed uniformly in $T$. Theorem~\ref{fac:full} realizes
it with the prescribed computable completion. The second piece has
cardinality continuum exactly when $T$ is ill-founded.
\end{proof}

Section~\ref{dyn:relative} gives a single fixed parameter where selecting a completion
over a target point has the strong Weihrauch degree of closed choice on Baire space.

\subsection{The two primes can be chosen}
\begin{proposition}\label{thm:primes}
Fix any prime $p$ and any integer $m\ge2$ coprime to $p$. The conclusions of
Theorem~\ref{thm:flag} hold with $(2,3)$ replaced by $(p,m)$, with unique lifts for all
visible sequences over $\Z_p$. For $S$ a set of rational primes with $p\notin S$, put
$R_S=\Z[1/\ell:\ell\in S]$. In the resulting fibre a sequence in $R_S^\N$ has at most one
lift. It has a lift exactly when either $m$ is a unit in $R_S$ or it avoids every active
forbidden word. Here a word requires exact equality to its integer letters. If $p\in S$,
every visible sequence lifts in the free-coordinate chart.
\end{proposition}
\begin{proof}
Use $p$ mutually orthogonal idempotents of sum one at each digit, with digit $b_i$ their
weighted sum with weights $0,\dots,p-1$. Write $E_{i,0}$ for the indicator of digit zero.
Use base $p$ for every digit register. The fixed base-$p$ digits $c_i$ of $-1/m\in\Z_p$
are computable and periodic: $m$ divides $p^k-1$ for some $k$, and
\[
 -1/m=\big((p^k-1)/m\big)\sum_{j\ge0}p^{kj}.
\]
Initialize the usual residue and flag, then impose
\[
 d_i=p d_{i+1}+b_i,\qquad g_{i+1}=g_i E_{i,0},\qquad
 v_i=pv_{i+1}+m c_i g_{i+1}.
\]
Impose $v_0=mz$ exactly in the active blocks. A nonzero rational $d$ of nonnegative
$p$-adic valuation turns off the flag in finite time, giving integral $v_i$ divisible by
$m$. At $d=0$, all flags persist, forcing $v_0=-1$. Every tail of $v$ in that case is an
ordinary integer: the tail of the periodic expansion of $-1/m$ multiplied by $m$ lies in
$\Z$. Indeed $( -1-m\sum_{i<n}c_ip^i)/p^n$ is integral. Thus inactive blocks always lift.
In an active zero block exactly the extra coordinate $z=-1/m$ must belong to the
coefficient ring.

When $p$ is invertible all tails follow by forward substitution after one independently
chooses the digits and $z$ or $v_0$ in each block. When $m$ is invertible one eliminates
$z$ and translates the integer block index along with the parameter. This gives the same
pair of local isomorphisms as in the binary case. Over $R_S$ for $p\notin S$, the digits
and flags of a visible rational number are determined in $\Z_p$.

Each of its base-$p$ tails belongs to $R_S$, since subtracting its integer residue gives
the required divisibility at $p$ and division by $p$ changes no other denominator. The
same argument applies to each polynomial $d$. A sum of rational squares vanishes exactly
when each term vanishes. This proves the criterion. For a finite subsystem use a common
truncation and solve the active congruence $mz\equiv v_0\pmod{p^n}$, which is possible
since $(p,m)=1$. The proof for algebraic integers uses $\bigcap_n p^n(\mathcal O_K/\Z)=0$
as in the binary case.
\end{proof}

\subsection{The torsor classes over number rings}\label{sec:numberrings}
The group scheme which records a compatible division by $p$ is
\[
 H_p=\varprojlim(\mathbb G_a\xleftarrow{p}\mathbb G_a
                         \xleftarrow{p}\cdots).
\]
Its points over a ring $A$ are the sequences $y_i=py_{i+1}$. Thus $H_2$ is the group of
translations of the canonical branch above. Over $\Z$, any class of
$H^1_{\mathrm{Zar}}(\Spec\Z,H_p)=\Q/\Z[1/p]$ can be used for a forbidden prefix. Indeed a
nonzero class has a representative $k/m$ with $0<k<m$, $(p,m)=1$, $(k,m)=1$, after
possibly multiplying the numerator by an inverse of a power of $p$ modulo $m$.

Replace $-1/m$ by $-k/m$ in Proposition~\ref{thm:primes}. The neutral register takes the
value $-k$ on a match, so the transition class of the active register is $-k/m$ with the
convention of Proposition~\ref{ar:cohomology}. The zero class is obtained by keeping the
divisibility condition trivial. The following calculation describes extension of these
classes and the extra classes that exist over a number field.
\begin{theorem}\label{thm:numberrings}
Let $K$ be a number field, $A=\mathcal O_K$, and $V_p(K)$ the set of primes of $A$ above
$p$. There is a natural isomorphism
\[
 H^1_{\mathrm{Zar}}(\Spec A,H_p)
  \ =\ K^{V_p(K)}\big/\Delta A[1/p].
\]
For every finite extension $L/K$, pullback is injective. It sends a tuple $(c_v)_v$ to
$(c_{w\cap A})_{w\mid p}$ using $K\subset L$. If $p$ has at least two primes in $K$, every
tuple with two unequal entries represents a class of infinite order.
\end{theorem}
\begin{proof}
Let $j:D(p)\hookrightarrow\Spec A$ and $i_v:\{v\}\hookrightarrow\Spec A$. On nonempty open
sets inside $D(p)$, the zeroth coordinate identifies $H_p$ with the additive structure
sheaf. On an open set containing any $v\mid p$, every zeroth coordinate belongs to
$\bigcap_n p^n A_v=0$, and all its tails vanish by the same reasoning. The integral scheme
embeds its regular functions in $K$. Consequently there is an exact sequence of sheaves of
abelian groups on the small Zariski site
\[
 0\longrightarrow H_p\longrightarrow j_*\mathcal O_{D(p)}
  \longrightarrow\bigoplus_{v\mid p}i_{v,*}K\longrightarrow0 .
\]
The last map takes a rational function to its germ at each included $v$. At $v$ the source
stalk is $A_v[1/p]=K$, and the map is the identity onto the sole surviving summand. At
every other point the last stalk is zero. The middle sheaf is the quasi-coherent sheaf of
$A[1/p]$ on the affine base, hence has zero first cohomology. The long exact sequence
gives the displayed cokernel. Pulling back local rational representatives repeats the
coordinate above each $v$.

If the resulting tuple is a diagonal element of $\mathcal O_L[1/p]$, its common value lies
in $K\cap\mathcal O_L[1/p]=A[1/p]$. Unequal coordinates remain unequal after
multiplication by any nonzero integer, proving the last assertion.
\end{proof}
For example, $2$ splits in $\Q(\sqrt{17})$: the minimal polynomial of $(1+\sqrt{17})/2$
reduces to $X(X-1)$ modulo two. The tuple $(0,1)$ defines an infinite-order torsor locally
trivial on the Zariski site of its ring of integers. The order-three obstruction of the
binary table pulls back to the diagonal class of $-1/3$ and retains order three. These are
distinct sources of classes in the same group.

\subsection{Which torsors split in each topology?}\label{sec:sites}
Write $\mathcal O_v$ for the completion of $A=\mathcal O_K$ at $v\mid p$, and $K_v$ for
its fraction field. We compute the change of topology on the same group $H_p$. Here a
torsor represents a cohomology class in a given topology precisely when it has a section
on a cover for that topology.
\begin{theorem}\label{thm:sites}
All the comparison maps from Zariski through Nisnevich, étale and fppf to fpqc torsors for
$H_p$ over $\Spec A$ are injective. Inside
\[
 H^1_{\mathrm{fpqc}}(\Spec A,H_p)
       =\Big(\prod_{v\mid p}\mathcal O_v\Big)/\Delta A
\]
the Zariski subgroup consists exactly of classes whose coordinates lie in $K$. The
Nisnevich, étale and fppf subgroups coincide. They consist exactly of the classes whose
$v$th coordinate is algebraic over $K$ for every $v\mid p$. In particular, for $A=\Z$ the
three successive answers are
\[
 \Z_{(p)}/\Z\quad\subsetneq\quad
 \{\alpha\in\Z_p:\alpha\text{ is algebraic over }\Q\}/\Z
 \quad\subsetneq\quad\Z_p/\Z .
\]
\end{theorem}
\begin{proof}
Let $V=\prod_{i\ge0}\mathbb G_a$ and $\delta(y)_i=y_i-py_{i+1}$. The sequence $0\to H_p\to
V\xrightarrow{\delta}V\to0$ is exact as fpqc sheaves. For a given right hand side $(c_i)$
over a ring $B$, the solution algebra is the filtered colimit of $B[t_n]$ with transition
$t_n\mapsto c_n+pt_{n+1}$. It is flat over $B$. Its fibre over a field is a polynomial
algebra if $p$ is invertible and is the field if $p=0$.

It is therefore faithfully flat. On an affine base $V$ has zero first fpqc cohomology:
trivialize a torsor by a faithfully flat affine cover and use exactness of the Amitsur
complex of the structure sheaf to solve its descent cocycle in each coordinate.
Equivalently its pushouts to the individual additive groups are trivial, and their product
identifies with the torsor after a trivializing cover. Thus $H^1$ is the cokernel of
$\delta$ on sequences in $A$. Torsors for this affine group descend effectively in the
fpqc topology. Isomorphisms of the represented torsors are independent of the topology,
giving the stated injections.

The classical derived inverse limit calculation sends $c$ to $\alpha=\sum_{i\ge0}p^i c_i$
modulo $A$ in $\widehat A=\varprojlim A/p^nA=\prod_{v\mid p}\mathcal O_v$ \cite{weibel}.
Every element has such an expansion, by successively lifting residues in $A/pA$. A change
by $\delta y$ changes the sum by $y_0$. Conversely, if $\alpha=y_0\in A$, subtract the
partial sums $s_n=\sum_{i<n}p^ic_i$ and divide by $p^n$ in $A$ to recover an integral
solution. These arguments identify the cokernel. A local section in a torsion-free
$A$-algebra $B$ amounts to an element $y_0\in B$ with $y_0-s_n\in p^nB$ for all $n$.

Suppose a section exists on an fppf cover. For each $v\mid p$, choose an affine open on
that cover, of finite presentation over $A$, with a point $\mathfrak q$ over $v$. Pass to
the local ring there, then to the quotient $D$ by a minimal prime. Flatness over $A_v$
before quotient ensures that this minimal prime lies over zero: each nonzero element of
$A$ acts as a nonzerodivisor, and minimal primes in a Noetherian ring are associated.

The domain $D$ is essentially of finite type, local and faithfully flat over the DVR
$A_v$. In the finite $D$-module $\Omega_{D/A}$ the differential $d y_0$ lies in every
$p^n\Omega_{D/A}$, because $y_0=s_n+p^n y_n$. Krull intersection gives $dy_0=0$. In the
finitely generated characteristic-zero field $\operatorname{Frac}D$ the kernel of the
universal derivation relative to $K$ consists of the elements algebraic over $K$, by a
separating transcendence basis.

Thus some nonzero $F\in A[X]$ satisfies $F(y_0)=0$. Since $F(s_n)\in p^n D\cap A_v=p^n
A_v$, passing to the completion gives $F(\alpha_v)=0$. This establishes necessity for the
largest of the three finite-presentation topologies.

Conversely let $\alpha_v$ be algebraic over $K$ and in $\mathcal O_v$. In the number field
$L_v=K(\alpha_v)\subset K_v$, the selected place $w$ over $v$ has completion $K_v$ since
$K$ is dense there. In particular the map of integer rings is étale at $w$ with identical
residue fields. Choose an affine open neighbourhood of $w$ in the étale locus, removing
all other primes over $p$ and any poles of $\alpha_v$.

On this open every $(\alpha_v-s_n)/p^n$ is regular: at $w$ the asserted congruence holds
in the completion, and elsewhere $p$ is invertible. These tails solve the torsor. Taking
the neighbourhoods for all $v$, together with $D(p)$, gives a Nisnevich cover. The same
proof with $L_v=K$ gives Zariski sufficiency for coordinates in $K$; a Zariski-local
section at $v$ has $y_0\in A_v$ and directly forces $y_0=\alpha_v$, proving necessity.

Equivalently the description in Theorem~\ref{thm:numberrings} is obtained by subtracting a
diagonal element of $A[1/p]$ to make a tuple in $K^{V_p(K)}$ integral at its indicated
places. Such a diagonal element exists by the Chinese remainder theorem after multiplying
by a common power of $p$.

For strictness over $\Z$, choose a nonsquare positive integer $D\equiv 1\pmod{8p}$ (one
can take $(8p)^2+1$). It has a square root in $\Z_p$ by Hensel's lemma, including for
$p=2$, and no rational square root. Transcendental $p$-adic integers exist by cardinality.
Both differences persist modulo $\Z$.
\end{proof}

\paragraph{Choosing the obstruction.}
For any fixed computable $\alpha=\sum p^ic_i\in\Z_p\setminus\Z$, use only the active
blocks of the enumerator and impose $w_i=pw_{i+1}+c_i g_{i+1}$, with the usual digit and
flag registers. At a mismatch the sum terminates in integers, and at a match its zeroth
value would be $\alpha$. All integral conclusions about the prescribed closed space and
finite fragments follow as before. On the canonical digit branch the matched register is
the $H_p$-torsor of class $\alpha\bmod\Z$.

This realizes the distinctions of Theorem~\ref{thm:sites} by changing the digit sequence.
For a computable transcendental example take $\alpha=\sum_{n\ge2}p^{n!}$. If an integral
polynomial $F$ killed it, its values at the partial sums through $N!$ would be divisible
by $p^{(N+1)!}$, whereas their ordinary absolute values are $O_F(p^{(\deg F)N!})$. The
sums are distinct, so eventually these values are nonzero, a contradiction. The neutral
binary construction is the one for which the full parameter fibres share both Zariski
chart isomorphisms.

\subsection{Simultaneous splitting of a family of torsors}
\label{ar:products}
At one integral visible point the canonical branch contains a countable
family of torsors. The common cover in Theorem~\ref{ar:branch} is an
additional arithmetic condition on such a family. We determine it for
any set of indices. Retain $A=\mathcal O_K$ and the completion
$\mathcal O_v\subset K_v$ for $v\mid p$.

\begin{theorem}\label{ar:uniform}
For any set $I$, the fpqc torsors under $H_p^I$ over $\Spec A$ have
classes
\[
 H^1_{\mathrm{fpqc}}(\Spec A,H_p^I)
  \simeq\left(\Big(\prod_{v\mid p}\mathcal O_v\Big)/\Delta A\right)^I .
\]
Choose representatives $(\alpha_{i,v})_{v\mid p}$ for each $i\in I$.
The Nisnevich, \'etale and fppf subgroups coincide. A family belongs to
them exactly when, for each $v\mid p$, there exist a single finite
extension $L_v/K$ inside $K_v$ and a finite set $S_v$ of finite places
of $L_v$ such that
\[
 \alpha_{i,v}\in\mathcal O_{L_v,S_v}\qquad\text{for every }i\in I .
\]
Here $\mathcal O_{L,S}$ denotes the elements integral at all finite
places outside $S$. For the Zariski subgroup the criterion is the same
with $L_v=K$ for every $v$. All conditions are independent of the
representatives.
\end{theorem}
\begin{proof}
Apply the difference map in the proof of Theorem~\ref{thm:sites} on
each index. Its product is fpqc-surjective: take the tensor product
of the scalar solution algebras, defined as the filtered union in the
sense of colimits of its finite tensor products. This algebra is flat
and has nonzero fibre over every field, since all those finite tensor
products of nonzero field algebras have injective transition maps.
The product of the coordinate additive sheaves has vanishing first
fpqc cohomology on $\Spec A$ by the same coordinatewise descent
argument. The cokernel of the product difference map is the product
of the individual cokernels.

Suppose an affine fppf patch $\Spec B$ carrying simultaneous sections
has a point $\mathfrak q$ over $v$. Choose a minimal prime
$\mathfrak n\subseteq\mathfrak q$ as in Theorem~\ref{thm:sites}.
Put $C=B/\mathfrak n$, $D=C_{\mathfrak q/\mathfrak n}$ and
$F=\operatorname{Frac}(C)$. In this one finitely generated extension
$F/K$, the initial values $y_i\in C$ of all the sections have zero
differential by the Krull intersection argument. Hence they generate
a subfield $L=K(y_i:i\in I)$ of the relative algebraic closure of
$K$ in $F$, which is finite over $K$. To see this finiteness choose
a transcendence basis $t$ of $F/K$. Each finite constant subextension
$L'/K$ satisfies $[L':K]=[L'(t):K(t)]\le[F:K(t)]$.

There is a single embedding $L\hookrightarrow K_v$ taking all $y_i$ to
$\alpha_{i,v}$. Indeed, choose simultaneous partial sums $s_{i,n}\in A$
from the individual torsor recurrences, so $y_i-s_{i,n}\in p^nD$.
For any polynomial relation over $K$ among finitely many $y_i$,
clear its denominators to obtain $f$ over $A$. The value on the
corresponding partial sums belongs to
$p^nD\cap A_v=p^n A_v$. Passing to $\mathcal O_v$ gives the same
relation on the $\alpha_{i,v}$. Thus evaluation defines a homomorphism
on $K[y_i:i\in I]$, which is already the field $L$ because all its
generators are algebraic.

The poles of all $y_i$ in $L$ form a finite set. The subring
$\mathcal O_L[C]\subset F$ is a finitely generated $\mathcal O_L$-algebra
dominating $\mathcal O_L$. Its spectrum has image containing a nonempty
open of $\Spec\mathcal O_L$, by constructibility of the image.
For each finite place in this open, a local ring above it contains all
$y_i$ and dominates its discrete valuation ring. An element of $L$
with a pole there cannot belong to that local ring, since its inverse
would be a unit times a positive power of the uniformizer. This proves
the uniform pole bound. For a Zariski patch take an affine open of
$\Spec A$ itself, giving $L=K$.

Conversely choose the field and finite set in the criterion. Its place
$w$ induced by $L_v\subset K_v$ has completion $K_v$, so the map on
integer rings is \'etale at $w$ with identical residue field. All
$\alpha_{i,v}$ are integral at $w$ already. Select one affine
neighbourhood of $w$ in the \'etale locus, removing $S_v\setminus\{w\}$
and all other places above $p$. Every $(\alpha_{i,v}-s_{i,n})/p^n$ is
regular on this same neighbourhood, by its valuation at $w$ and the
invertibility of $p$ elsewhere. The neighbourhoods for all $v$ together
with $D(p)$ supply simultaneous Nisnevich sections. If $L_v=K$ they
are Zariski sections. Changing each representative by an element of
$A$ preserves all stated field and integrality properties.
\end{proof}

Two examples over $\Z$ show independence of the finite field and
finite pole conditions. The family $\alpha_q=1/q$ indexed by all
rational primes $q\ne p$ consists of rational $p$-adic integers.
Each torsor is locally trivial in the Zariski topology, while the
product has no fppf-local section over a cover: no finite set of places
in one number field contains places above all $q$.
For the other condition, fix a prime $q\ne p$, and for every prime
$\ell\nmid p(p-1)$ choose a root $\alpha_\ell\in\Z_p$ of
$X^\ell-q$. Raising to the $\ell$th power permutes
$\mathbb F_p^\times$, and Hensel's lemma lifts its unique residue
root. All $\alpha_\ell$ are algebraic integers; Eisenstein's criterion
at $q$ gives $[\Q(\alpha_\ell):\Q]=\ell$. The degrees are unbounded.
Every individual torsor has Nisnevich-local sections, whereas the
family has no simultaneous fppf-local sections. In the scheme of
Theorem~\ref{ar:branch} all the classes use the rational field and
the single possible denominator three.

\section{One table with prescribed dynamics and entropy}
\label{dyn:section}

A symmetry of a partial degree table consists of a permutation of its row labels
and a permutation of its column labels preserving the prescribed entries.
It acts on complete arrays by relabelling, and hence on the completion scheme
over every coefficient ring. The two permutations act on observations of
fibrations on the four-torus. We give no action on the torus itself.

Write $B=\Z^{\N}$ with its product of discrete topologies.
A computable group here has a computable presentation of its underlying
set, multiplication and inversion. A computable action on an effectively
closed $P\subseteq B$ gives a procedure which, on input $g$, an oracle
$x\in P$ and a coordinate $i$, computes $(T_g x)_i$.

\begin{theorem}[Equivariant realization]\label{dyn:realization}
Fix a computable countable group $G$. There exists one computable binary
anchored rank-three table with a fixed $G$-action by label permutations,
one parameter $u$, and visible coordinates indexed by $G\times\N$.
Its integral fibres, with their induced action, realize every computable
$G$-action on an effectively closed subspace of $B$, up to computable
equivariant homeomorphism. Each fibre admits integral solutions on all
finite fragments with every visible assignment prescribed.

For any parameters $e,e'$, the fibre isomorphisms over $\Z[1/2]$,
over $\Z[1/3]$, and compatibly over all $\Z/m$ can be chosen
$G$-equivariant and preserving the visible coordinates.
\end{theorem}

\begin{proof}
On $B^G$ let $(\sigma_k y)_{h,i}=y_{k^{-1}h,i}$. Use as potential
forbidden patterns finite lists $s=((h_j,i_j,c_j))_{j<r}$ with distinct
positions $(h_j,i_j)$. For each address $(a,s,t)$ of the universal
enumerator, place a separate copy of the neutral register at every $h\in G$
with input
\[
             d_{a,s,t,h}=(u-a)^2+
             \sum_{j<r}(y_{hh_j,i_j}-c_j)^2.
\]
Activate the divisibility equation in each such copy exactly when
program $a$ enumerates $s$ at step $t$. This decision is independent
of $h$. Give every circuit its own gate labels in the order displayed
in $s$, sharing just the anchors, fixed constants, and named variables.
Give each visible coordinate its own digit register.
Left multiplication $h\mapsto kh$ now permutes every type of private
label, with identical gate positions inside each copy. It sends the
visible labels $(h,i)$ to $(kh,i)$ and fixes the parameter, its fixed
circuitry, and the anchors. The two resulting permutations preserve all
binary pins and satisfy the group law. The induced action on points
restricts to $\sigma_k$ on the visible coordinates.

At parameter $e$ the integral obstruction rules out exactly the
translates of the patterns enumerated by $e$. Each surviving visible
configuration determines the unique full integral completion. The proof
of finite-fragment solvability applies separately to the finitely many
translates involved. In the chart where $3$ is invertible, erase the
divisibility variables using $z=v_0/3$, translate the program-address
coordinate by $e'-e$, and reconstruct those variables at the target.
This translation commutes with the action on $h$. Where $2$ is
invertible, the chart isomorphism retains the free digits and the free
initial value in each register and solves forward at the new parameter.
These rules commute with permutations of the registers. Chinese
remaindering gives the asserted compatible equivariant isomorphisms
over all moduli.

Given $(P,T)$, embed it by its orbit map
\[
        x\longmapsto y,\qquad y_h=T_{h^{-1}}x.
\]
The identity coordinate recovers $x$. To enumerate the complement of
the image, first enumerate violations of $y_1\in P$. In parallel,
simulate each requested output coordinate of $T_{h^{-1}}$ on $y_1$.
Whenever a terminating computation disagrees with $y_h$, enumerate its
finite witness. On the domain $P$ all computations terminate. These
tests describe precisely the complement, even when the oracle algorithms
are partial off $P$. The image is invariant since
$\sigma_k(y(x))=y(T_k x)$. Enumerating its complementary patterns
therefore leaves exactly this orbit image after imposing all their
translates. The reconstruction from visible coordinates is computable on
the image, and uniqueness makes the reconstruction equivariant.
\end{proof}

\begin{remark}\label{dyn:marking}
There is a necessary distinction between the whole visible orbit and the
identity slice. Suppose a fixed symmetry acts in a family whose full
visible projection is a homeomorphism on $\Z_2$-points, and whose marked
equivariant isomorphisms over $\Z_2$ fix these coordinates. Its induced
action on $(\Z_2)^{\N}$ is then the same for every parameter. If every
computable singleton in $\Z^\N$ were literally the full visible image
of some integral fibre, the induced action would fix each of these
points. They are dense in $(\Z_2)^{\N}$, so continuity forces the
symmetry to act identically there, hence also on integral arrays.
In Theorem~\ref{dyn:realization} the full configuration transforms by
the shift, while the identity slice reads the original system.
\end{remark}

\subsection{The entropy spectrum of one label permutation}

Take $G=\Z$ and let $S$ denote its generator acting on the complete arrays.
Topological entropy below uses natural logarithms and the open-cover
definition on nonempty compact spaces. A real is hyperarithmetical if it
has a hyperarithmetical fast Cauchy name, equivalently a lower rational
cut of lightface class $\Delta^1_1$. A visible space is computably bounded
if some computable $b$ gives $|y_i|\le b(i)$ in a fixed computable
enumeration of its coordinates.

\begin{theorem}[Exact entropy spectra]\label{dyn:entropy}
The finite values of $h_{\rm top}(S|X_e(\Z))$ on the nonempty compact
fibres of the table in Theorem~\ref{dyn:realization} are exactly the
nonnegative hyperarithmetical reals. On the subfamily with computably
bounded visible coordinates, the finite values are exactly the
nonnegative reals with $\Sigma^0_2$ lower rational cut.
Both subfamilies attain $+\infty$.

Every value in the first spectrum occurs on a fibre homeomorphic to
Cantor space and having no computable point. Every value in the second
spectrum also occurs on a fibre homeomorphic to Cantor space.
\end{theorem}

\begin{proof}
The visible conjugacy reduces the upper bounds to a compact effectively
closed $P\subseteq B$ with a computable homeomorphism $T$. For each $i$
there is a bound on its $i$th coordinate by compactness. The relation
\[
             Q(i,b)\ \Longleftrightarrow             (\forall x\in P)\ |x_i|\le b
\]
on integers is $\Pi^1_1$. Kreisel's uniformization theorem on natural
numbers gives a hyperarithmetical function $b$ with $Q(i,b(i))$ for all
$i$ \cite[Theorem 3G.2]{dyn-moschovakis}. Relative to $b$, the containing
box $\prod_i[-b(i),b(i)]$ is effectively compact. Its effectively closed
subset $P$ is effectively compact relative to the same oracle: a finite
cover of $P$ is verified by adjoining the enumerated complement and
searching for a finite cylinder cover of the box.

Let $\mathcal P_j$ be the clopen partition by the first $j$ coordinates.
Write $N_{j,n}$ for the number of length-$n$ itineraries for this partition.
Relative to $b$ the alphabet is finite and known. The failure of a proposed
itinerary is semidecidable: the complement of its realization is relatively
effectively open in $P$, since $T$ is computable and the partition is
clopen, and covering $P$ is semidecidable. Thus $N_{j,n}$ is uniformly
approximable from above relative to $b$. Finite clopen partitions
$\mathcal P_j$ refine every open cover for sufficiently large $j$, by
compactness. Subadditivity of $\log N_{j,n}$ gives
\[
     h_{\rm top}(T)=\sup_j h_j,\qquad
     h_j=\inf_{n\ge1}\frac{\log N_{j,n}}{n}.
\]
Each $h_j$ is right computably enumerable relative to $b$. Consequently
the strict lower cut of the supremum is $\Sigma^0_2(b)$: for a rational
$r$ it suffices to find $j$ and a rational $s>r$ below every member of a
descending rational approximation to $h_j$ (allowing equality at $s$).
For computable $b$ this is $\Sigma^0_2$, and for hyperarithmetical $b$
it is hyperarithmetical. The effective compactness bound in this argument
is also part of the general theory of Gangloff, Herrera, Rojas and
Sablik. Their Theorem~21, attributed to Hochman, gives the exact
$\Sigma^0_2$ spectrum for the shift on effectively closed binary arrays
indexed by $\N\times\Z$ \cite{dyn-ghrs}.

For the converse, write entropy in units of $\log 2$; rescaling by a
positive computable constant preserves the stated classes of cuts.
For each nonnegative rational $q=p/k$, with $k\ge1$, take a height-$k$
cyclic tower over the two-sided shift on $2^p$ symbols. Its homeomorphism
adds one to the tower level and shifts the sequence on returning to
level zero. The $k$th iterate restricts on each level to the full shift,
so the entropy is $q\log 2$. These systems have uniformly computable
closed binary presentations: encode the phase with finitely many bits and
each symbol by $p$ bits, using a fixed enumeration of the sites in $\Z$.
For the one-symbol shift use a fixed zero tail.

If $L\ge0$ has $\Sigma^0_2$ lower cut, take a recursive predicate $R$
such that for nonnegative rational $q$,
\[
                         q<L\quad\Longleftrightarrow\quad
                     (\exists j)(\forall t)\ R(q,j,t).
\]
Put a copy of the $q$-tower at tag $n=\langle q,j\rangle$ exactly when
$\forall t\,R(q,j,t)$, and add a single fixed point at infinity. Realize
the $n$th copy after the prefix $1^n0$ in Cantor space and the point at
infinity by $1^\infty$. The set is effectively closed. A failed predicate
removes an entire cylinder, and invalid phase or symbol codes are
enumerably excluded. Both directions of the tower map are computable:
a requested finite prefix either ends inside the tag, which the map
fixes, or locates the tag and invokes the corresponding tower map.
Every clopen partition puts a whole neighbourhood of infinity in one
atom, so all sufficiently high tagged components remain in that atom
under all iterates. The entropy visible to the partition is bounded by
the largest entropy of the finitely many remaining components (or zero).
Conversely each retained component is invariant and compact. The
entropy of the union is therefore $L\log 2$. Retaining all positive
integer towers gives infinite entropy. This proves the bounded
realization by taking orbit images with binary visible coordinates.

Now fix any finite nonnegative hyperarithmetical $H$. By cofinality
of the degrees of effectively closed singletons in Baire space, choose
an effectively closed singleton $\{a\}\subseteq\N^{\N}$ from which a
name for $H$ is computable \cite[discussion following Theorem 3.2]{dyn-kmp}.
The preceding construction relativizes to $a$ with $L=H/\log 2$.
It gives an $a$-effectively closed compact binary space $K_a$.
Include $a$ among the visible data, fixed by the dynamics. The joint
set $\{a\}\times K_a$ is effectively closed without an oracle.
Indeed, reject a proposed pair $(b,z)$ either upon a witnessed violation
of $b\in\{a\}$ or upon a finite computation with oracle $b$ rejecting
$z$ from $K_b$. When $b=a$ these are the required relative tests, and
every $b\ne a$ is already rejected by the first test. On the surviving
set the orbit map and its inverse are computable; the tower rules are
uniform in their tags. This gives the required compact realization.

Finally, taking a product with the identity on Cantor space preserves
entropy, by the product formula, and produces a nonempty compact
metrizable zero-dimensional space without isolated points. Such a space
is homeomorphic to Cantor space. For the first spectrum take a further
factor given by a fixed noncomputable effectively closed Baire singleton,
with the identity action. It preserves entropy and topological type.
Every full completion computes this singleton by projection, and hence
none is computable. The integral conjugacy and the local equivariance of
Theorem~\ref{dyn:realization} apply to each of these products.
\end{proof}

For $G=\Z^2$, two fixed commuting label symmetries already realize every
finite-alphabet shift of finite type. Hochman and Meyerovitch proved that
the per-site entropies of two-dimensional shifts of finite type are exactly
the nonnegative right computably enumerable reals
\cite[Theorem 1.1]{dyn-hm}. Theorem~\ref{dyn:entropy} concerns a different
spectrum: ordinary topological entropy for a single generator on all
compact integral fibres, including compact sets whose coordinate bounds
require a hyperarithmetical oracle.

The entropy also distinguishes equivariant forms of the reference fibre in
the Zariski topology of $\Spec\Z$. In comparing these forms one may forget
every marked coordinate and retain only $S$. An isomorphism of the
resulting schemes with automorphism induces a topological conjugacy on
integral points because each coordinate of an affine scheme morphism is
represented by a polynomial using finitely many coordinates, and the
inverse has the same property. Distinct entropy values therefore
distinguish these forms even among fibres with integral point space
homeomorphic to the Cantor set.

\subsection{Surjectivity of a fixed observation morphism}
\label{dyn:relative}

Use the same table with $G=\Z$. The even-numbered visible channels at
the identity form a sequence $a\in B$. Let $Y$ be the binary degree-table
scheme for $a$ and its unrestricted digit registers alone.
The common labelled rows and columns, with all their determined dot
products, give a morphism $\pi:X\to Y\times\mathbb A^1$ over the
parameter. On the fibre at $e$ this reads $a$ and its digit registers.
Thus $Y(\Z)$ is computably homeomorphic to $B$. For any effectively
closed $F\subseteq B^2$, give $F$ the identity action and interleave its
two factors as even and odd channels. Theorem~\ref{dyn:realization}
represents $F$ by constant orbit configurations. On this fibre $\pi_e$
acts on full integral arrays as the first projection of $F$.

\begin{theorem}[Relative integral existence]\label{dyn:surjectivity}
The set of $e$ for which $\pi_e(\Z)$ is surjective is lightface
$\Pi^1_2$-complete under computable many-one reductions. The hardness
persists for a computable sequence of parameters for which the integral
source, the integral target, and each nonempty inverse image of an
integral point are homeomorphic to Baire space. All the
morphisms $\pi_e$ are pairwise isomorphic over the fixed target on
$D(2)$ and on $D(3)$ and compatibly modulo every integer.
Every $\pi_e$ is surjective on points over every commutative local ring,
every finite commutative ring, $\widehat{\Z}$, and $\Z[1/3]$. It has a
scheme section on $D(2)$. Over $D(3)$ there is a target point whose
local ring admits a lift but on whose every Zariski neighbourhood a
section fails to exist.
\end{theorem}

\begin{proof}
For arbitrary $e$, group all unobserved visible coordinates into a
second sequence $b$; the visible integral image $P_e\subseteq B^2$ is
effectively closed. Surjectivity is
$(\forall a)(\exists b)\,(a,b)\in P_e$, giving the upper bound. For the
converse, the effective analytic normal form gives any $\Pi^1_2$ subset
of $\N$ in the form
\[
        n\in A \quad\Longleftrightarrow\quad
        (\forall a\in B)(\exists b\in B)\ (a,b)\in F_n,
\]
where the $F_n$ are uniformly effectively closed. Indeed, the existential
real witnessing the arithmetic matrix in the usual normal form and the
real witnessing its closed-set projection may be interleaved into one
sequence. Compiling the constant-orbit copy of $F_n$ gives the required
computable map $n\mapsto e$.

To impose the topological assertion at the same time, split $b=(z,w)$ by
interleaving and compile the modified relation
\[
       a_0\ne0\quad\text{or}\quad (a_{\ge1},z)\in F_n,
       \qquad w\in B\ \text{arbitrary}.
\]
It has the same surjectivity criterion. Its source is $E\times B$ for
a nonempty zero-dimensional Polish space $E$, since all inputs with
$a_0\ne0$ are allowed. Each nonempty inverse image has the same
product description. In such a product every nonempty open set contains
a closed copy of $B$, obtained by fixing one first coordinate and
restricting the second to a nonempty cylinder. Every compact subset
therefore has empty interior. The Alexandrov--Urysohn characterization
identifies each of these spaces with $B$ \cite[Theorem 7.7]{dyn-kechris}.

Both local isomorphisms keep the full $a$-registers, giving isomorphisms
over $Y$. To lift a specified $Y(R)$-point, set $b=0$. When $2$ is a
unit, choosing zero free digits and zero free initial values for each
remaining register gives a scheme section by forward substitution.

Suppose that $R$ is local and $2$ is a nonunit. Then $3$ is a unit and
every idempotent is zero or one. Each supplied input digit stream
therefore defines an ordinary binary stream independent of any separation
or completeness property of $R$. For an integer detector polynomial
$f$, compute the output bits $c_i$ by evaluating $f$ on these streams
in $\Z_2$. Write $r_i$ for the vector of integer truncations of the
inputs to $i$ bits, $s_i$ for the corresponding truncation of the output,
and $t_i$ for the given vector of input tails in $R$. For the parameter
use its integer digit expansion. Define the detector tails by
\[
 d_i=\frac{f(r_i)-s_i}{2^i}
       +\left.\frac{f(r_i+2^i T)-f(r_i)}{2^i}\right|_{T=t_i}.
\]
The first quotient is an ordinary integer and the second is a polynomial
over $\Z$ before evaluation. Substitution of $t_i$ by the input bits at
$i$ plus $2t_{i+1}$ yields the identity $d_i=c_i+2d_{i+1}$ over the
integral polynomial ring, hence in $R$ even with $2$-torsion. If the
stream $c$ has a first $1$, the neutral values are finite weighted sums;
if $c$ vanishes they alternate $-1,-2$. In both cases $z=v_0/3$ exists.
This proves the assertion on all local rings. A finite commutative ring
is a finite product of local rings. Taking all $\Z_p$ gives the
assertion on $\widehat{\Z}$. The argument for $2$ noninvertible also
applies to the integral domain $\Z[1/3]$, whose idempotents are zero
and one and in which $3$ is invertible.

For the assertion about sections take the blocker with program address
$e$ and pattern testing only the first observed coordinate $a_0=0$.
This block exists at an arbitrary time address, independently of activity,
and its input is $a_0^2$. A section over $D(3)$ would express its $v_0$
as a regular function on $Y_{\Z[1/3]}$. More generally, let $y_0$
be the point over $\mathbf F_2$ with every observed coordinate, bit and
tail zero. A section on a neighbourhood of $y_0$ would give, on a
principal open $D(F)$ with $F(y_0)\ne0$, a function $v_0=P/F^\ell$
using finitely many scalar coordinates. Evaluate at ordinary integers
$a_0=x$, $a_i=0$ for $i>0$, with the canonical registers in $\Z_2$.
If $2^K\mid x$ and $K$ exceeds all the used digit and tail indices by
at least one, all these bits are zero and the used tails of $a_0$
are $x/2^j\in2\Z_2$. Thus $F$ reduces to $F(y_0)\ne0$, so all these
points lie in $D(F)(\Z_2)$. On this progression $P/F^\ell$ is a single
rational function of $x$ without poles. For $\operatorname{ord}_2(x)=K$
the recurrence forces $v_0=3\sum_{j<K}4^j=4^K-1$; it forces $v_0=-1$
at zero. A rational function constant at infinitely many arguments
cannot take a different value at zero. This contradiction proves the
assertion for every neighbourhood, whereas surjectivity over local rings
applies to $\mathcal O_{Y_{\Z[1/3]},y_0}$ itself. In particular the
universal target point over $\mathcal O(Y_{\Z[1/3]})$ has no lift.
\end{proof}

There is also a single parameter at which choosing a lift has exactly
the strong Weihrauch degree of closed choice on Baire space
\cite{dyn-choice}. In this statement the input is an integral target
point, supplied as an oracle and promised to admit a lift.
Interpret $a$ as an enumeration of forbidden cylinders, allowing padding,
and choose the fixed index for the constant-orbit copy of the closed
incidence relation that the second channel sequence $b$ avoids the
cylinders enumerated by $a$. A procedure for lifting
solves closed choice simply by reading the output $b$. Conversely, from
$a$ compute negative information for the set of pairs $(a',b)$ with
$a'=a$ and $b$ allowed. One application of closed choice gives both $a$
and $b$ back in its output, so reconstruction of the entire integral
array requires no external access to the original input. The two
reductions are strong. More generally, iterating coordinate projection
and complement on the visible integral sets gives the effective
projective hierarchy by its usual normal forms. The surjectivity result
identifies its second universal level with a single morphism property.

\subsection{Canonical congruences in the equivariant family}\label{new:equivariant}
The symmetrization of Theorem~\ref{dyn:realization} applies to the factorial presentation
of Theorem~\ref{fac:full}. Index all translated forbidden patterns by the group, keep
disjoint private registers, use the same multiplier and increment rule at each translate,
and place one identical integer guard on each visible coordinate. Activation is
independent of the translation label. Thus the translated copies of a circuit have the
same list of instructions.

Relabelling them realizes the group action on the degree table. For each modulus the
isomorphism with the visible affine scheme is now the projection itself and commutes with
every relabelling. Canonical lift uniqueness proves equivariance also on complete $p$-adic
rings. Integral orbit images are the same as in Theorem~\ref{dyn:realization} by
uniqueness of the integral witness. Consequently both entropy spectra of
Theorem~\ref{dyn:entropy} and the relative $\Pi^1_2$-completeness of
Theorem~\ref{dyn:surjectivity} occur with these canonical congruence isomorphisms. The
order-three Zariski form and its two-open isomorphisms belong to the binary construction
in Section~\ref{ar:construction}.

\section{A finite local description of the countable equations}\label{sec:localrules}
The table permits random access to its binary prescriptions. The underlying countable
scheme also has a presentation in which a fixed finite set of polynomial rules repeats on
a quarter-plane. We state this for arbitrary presentations because the alternative
description applies to all the arithmetic fibres at once.
\begin{theorem}\label{thm:grid}
There exist a fixed number of scalar tracks on $\N\times\N$, a fixed polynomial
nearest-neighbour update with integer coefficients, and a fixed local zero test with the
following property. A computable presentation $\Z[y_0,y_1,\dots]/(f_0,f_1,\dots)$ is
specified by a finite program word on the initial boundary, with blank control symbols
elsewhere. The corresponding arrays, over every commutative ring, form an affine scheme
isomorphic to the presented scheme by projection to the initial data track. For a fixed
presentation with a distinguished $y_0=u$, all its parameter fibres use the same program
and the single boundary condition $y_0=e$.
\end{theorem}
\begin{proof}
Use a half-line tape, with a permanent left-end marker and one head. Each cell stores an
immutable coefficient-ring datum $y_j$, a work datum, and finitely many ordinary alphabet
tracks. The head carries finitely many coefficient-ring registers. A fixed universal
interpreter runs an ordinary program enumerating polynomial equations. It takes no branch
on a coefficient-ring datum. For each equation it traverses a finite postfix expression:
an input index is computed on the ordinary tape, and the head reads the immutable datum at
that address.

A stack on work cells evaluates sums, products and negation. Copying between addresses
uses a head register and ordinary address markers. Pushing constants uses $0$ and $1$. At
the end of each expression the interpreter enters a designated state with the value in its
accumulator and resumes enumeration. Tape used for the computation and tape used for the
stack may occupy separate tracks; scanning to a marked address and returning are ordinary
one-head operations. Dovetail a c.e. enumeration, buffering finite unfinished outputs, so
that each actual equation is checked at a finite time. The schedule depends only on the
finite program word.

Encode the ordinary local states (symbol, and either no head or a head in a specified
state) by one-hot vectors. Encode the ring payload carried by a head in separate tracks,
with zero in cells having no head. On each triple of adjacent discrete states, the next
state and ring tracks of the centre are known integer polynomials of the three old
payloads: the instructions use copying, addition, negation and multiplication, with head
data transported at most one edge.

Extend this finite collection to a single polynomial rule by multiplying each local
polynomial by the product of the three relevant indicator coordinates and summing over
state triples. Unused triples may have any fixed output. A constant virtual neighbour and
the end marker implement the left boundary. Initially the discrete tracks are specified by
the word and blanks, and the work and head registers vanish.

Induction forces all discrete indicators to be the intended integer constants over every
ring. Additional idempotents in a coefficient ring therefore introduce no alternative
histories. At each site and time impose that the test-state indicator times the
accumulator vanishes.

Given initial data, the update determines one full history. Every coordinate is a finite
polynomial in the initial data by induction on time. The test equations impose exactly the
enumerated polynomials. These coordinate formulae and projection to the initial data are
mutually inverse and natural on rings, proving the scheme isomorphism. Applying the finite
arithmetic gates to the update and test gives finitely many local circuit templates with
shared scalar rows and the six global anchors. The geometric table also has all its
structural same-side zero prescriptions. This is a finite rule description on an infinite
domain; the coordinate ring can have infinitely many generators and relations.
\end{proof}
In symbolic dynamics Aubrun and Sablik simulate effective subshifts by factors and
projective subactions of finite-alphabet subshifts of finite type \cite{aubrun}. The rule
above uses ring-valued tracks, a fixed initial boundary, and projection with a unique
history. Its scheme isomorphism identifies the actions of Section~\ref{dyn:section} by
conjugation. The explicit permutations of slot labels in that section refer to its
symmetrized presentation.

\section{Abstract isomorphism over a fixed smooth hyperplane}\label{class:plane}
Fix the smooth hyperplane $x=0$ in visible affine space. The finite-type point functor
sees precisely those visible tuples on which $x$ becomes zero after tensoring with $\Q$.
At a prime $p$ we can choose a formal graph for one extra generic coordinate $t$. Distinct
choices have identical reductions modulo every integer. We determine how much of the graph
an abstract isomorphism remembers, including the primes at which its coefficients vary.
Dot proposed the simultaneous use of two frozen graphs, the affine change-of-basis action,
and the two directions of the prime-support incomparability argument. We give the
hypotheses and proofs below.

For equivalence relations $E,F$ on standard Borel parameter spaces, $E\le_B F$ means that
a Borel function $f$ satisfies $x E y$ if and only if $f(x)F f(y)$. A countable-to-one
Borel homomorphism requires the forward implication and countable fibres. Incomparable
means that neither ordinary reduction exists. The comparison varies over arbitrary
countable presentations in the specified families; computable presentations enter
separately in Corollary~\ref{cat:selector}.

\subsection{Abstract isomorphism of the linear graphs}\label{graph:section}
Let $n\ge1$, $B=\Z[x,y_1,\ldots,y_n]$ and $K=\Q[x,y_1,\ldots,y_n,t]$. Fix a partition of
the primes into two infinite sets $P_0,P_1$, with $2\in P_0$ and $3\in P_1$. A nonempty
set $S$ of primes greater than three specifies the places at which coefficients may vary.
For every $p\in S$ take a row $b_p=(b_{p,1},\ldots,b_{p,n})$ and a scalar $a_p$ in $\Z_p$,
with $1,a_p,b_{p,1},\ldots,b_{p,n}$ linearly independent over $\Q$. Put
\[
 L_p(y)=a_p+b_p y \quad(p\in S),\qquad
 L_p(y)=i\quad(p\in P_i\setminus S),\qquad u_p=xL_p(y).
\]
Use the arithmetic-square model $A_u\subset K$, explicitly
\[
      A_u=\{F\in K:F(x,y,u_p)\in\Z_p[x,y]\text{ for every }p\}.
\]
It is countable, flat and normal; its generic ring is $K$ and its marked reductions are
$B/mB$. Indeed, take $C_i=i!$, $i\ge1$, and polynomials $s_i\in xB$ reducing to $u$ modulo
$C_i$ coefficientwise. The model is the increasing union of $B[(t-s_i)/C_i]$, by expansion
of a generic polynomial at $s_i$ after clearing one denominator. These are ordinary
polynomial stages and all the presentations compile by the binary normalized rank-three
gates. The parametrization as a subring of the countable $K$ is Borel: membership of $F$
depends on finitely many coefficient congruences after clearing its denominator.
\begin{theorem}\label{graph:iso}
On every finitely generated $\Z$-algebra $R$, marked projection gives
\[
       (\Spec A_u)(R)=\{(x,y)\in R^{n+1}:x=0\text{ in }R\otimes\Q\}.
\]
For two such models, allowing different active sets, abstract ring isomorphism holds
precisely when the active sets agree and a single $M\in\operatorname{GL}_n(\Z)$ and
$d\in\Z^n$ satisfy, at every active prime,
\[
                   b_p=b'_p M,\qquad a_p=a'_p+b'_p d.
\]
In particular the abstract arithmetic ring determines its set of active primes within this family.
\end{theorem}
\begin{proof}
For existence over $R$, suppose $x$ is additive torsion. The increments of the stage
recurrences are integral multiples of $x$ by polynomial factors. If $Nx=0$, all sums
defining a tail terminate in $R$, as sufficiently long factorial ratios are divisible by
$N$. Explicitly, at the coordinate $(t-s_i)/C_i$ take the sum over $j\ge i$ of
$(C_j/C_i)(s_{j+1}-s_j)/C_j$ evaluated at the assigned visible tuple; each polynomial
$(s_{j+1}-s_j)/C_j$ belongs to $xB$. Homogeneous solutions vanish by Krull intersection
after localization at each maximal ideal of $R$, all of which have positive residue
characteristic.

Conversely, suppose a lift exists and $x$ survives in $R_{\Q}$. Choose a
finite-dimensional $\Q$-algebra quotient of $R_\Q$ where $x$ survives (a suitable power of
a maximal ideal detects it by Krull intersection). Choose a rational linear functional
$\lambda$ nonzero on the image of $x$. A common $N$ satisfies $\lambda(R)\subseteq\Z[1/N]$
after composition with this quotient, by clearing denominators in a multiplication table
and the finitely many generators. The divisibilities $t-s_i\in C_i A_u$ then force, for
every $p\nmid N$,
\[
       \lambda(t)=a_p\lambda(x)+\sum_j b_{p,j}\lambda(xy_j)
\]
at active primes and $\lambda(t)=i\lambda(x)$ at each frozen prime in $P_i$. If $S$ is
infinite, one active prime outside $N$ and rational independence contradict
$\lambda(x)\ne0$. If $S$ is finite there are frozen primes of both types outside $N$,
yielding the same contradiction. This includes all mixed-characteristic and nonreduced
finite-type tests.

An abstract isomorphism induces a rational polynomial automorphism between the two generic
rings. Denote the images of the target coordinates by $X,Y,T$ in the source generic
coordinates $(x,y,t)$. At each $p$ the induced map on the $p$-adic completions
interchanges the graph evaluations: on polynomials it acts on the visible variables by
$X(x,y,u_p),Y(x,y,u_p)$. This follows from the canonical identifications of reductions
modulo every $p^k$ and continuity. Because both graph polynomials have finite support with
coefficients in $\Z_p$, it implies the polynomial identity over $\Q_p$
\[
             T(x,y,u_p)= X(x,y,u_p)\,L'_p(Y(x,y,u_p)).
\]
The visible substitutions and their inverses have integral coefficients at $p$ since each
visible generator comes from the arithmetic ring. At $2$ the identity says $T$ vanishes at
$t=0$, and at $3$ it says $T-X$ vanishes at $t=x$. Both $T$ and $T-X$ are irreducible
generic coordinates, so there are $a,c\in\Q^\times$ with
\[
                 T=c t,\qquad X=a x+(c-a)t.
\]
If $p$ is active in the source it must be active in the target: $T$ and $T-X$ would
otherwise give $L_p=0$ or $L_p=1$. The inverse gives equality of the active sets. At an
active prime, cancelling $x$ in the graph identity shows that $a+(c-a)L_p$ divides $cL_p$
in $\Q_p[x,y]$. It is coprime to $L_p$ and $L_p$ is nonconstant. Consequently $c=a$, so
$X=c x$, $T=c t$.

Set $Q(y)=Y(0,y,0)$. The inverse map likewise preserves the ideal $(x,t)$, so $Q$ is a
rational polynomial automorphism of the $y$-space. The integral visible substitutions at
$x=0$ for all primes show that $Q$ and its inverse have integral coefficients. Cancelling
$cx$ in the active graph identity and then setting $x=0$ gives $L_p(y)=a'_p+b'_pQ(y)$. The
rational independence of the components of $b'_p$ makes every coefficient of degrees at
least two in $Q$ zero.

Thus $Q(y)=d+My$ with $M\in\operatorname{GL}_n(\Z)$ and $d\in\Z^n$, and the coefficient
identities follow. Conversely the substitution fixing $x,t$ and sending $y$ to $d+My$
identifies the two graph models, including every frozen prime.
\end{proof}

\begin{corollary}\label{graph:eone}
For each fixed nonempty $S$, the isomorphism problem in Theorem~\ref{graph:iso} with $n=1$
is Borel bireducible with eventual equality $E_0$ of binary sequences.
\end{corollary}
\begin{proof}
Write $H_S=\prod_{p\in S}\Z_p$. In the parameter pair $(a,b)\in H_S^2$ the slope moves
only by sign. Select a canonical sign in each pair $\{b,-b\}$ using a Borel linear order.
The sign change requires no change in the intercept. On these representatives the full
equivalence relation is the orbit relation of the single automorphism
$(a,b)\mapsto(a+b,b)$. Its Borel reducibility to $E_0$ follows from the hyperfiniteness
theorem of Dougherty, Jackson and Kechris.

For the converse, fix one slope family $b$ with each $b_p$ an irrational $p$-adic unit.
Haar-almost every $a$ satisfies the required independence at each prime. Translation by
the element $b$ is ergodic on $H_S$ because its integer multiples are dense by the Chinese
remainder theorem. Each equivalence class is countable. An invariant Borel classification
by real numbers would be constant almost everywhere, a contradiction.

The Harrington--Kechris--Louveau dichotomy now gives $E_0$ reducible to this slice. For
both descriptive-set-theoretic facts see the account in Conley and Miller, \emph{Measure
reducibility of countable Borel equivalence relations}, Ann. of Math. 185 (2017),
Section~1.3.
\end{proof}

\begin{theorem}\label{graph:rigid}
For every nonempty $S$ of primes greater than three one may require every arithmetic
domain in the graph family to have trivial automorphism group. On the resulting invariant
conull parameter space, isomorphism is still exactly the integral affine action of
Theorem~\ref{graph:iso}, and for isomorphic parameters there is precisely one isomorphism.
The generic scheme, all congruence reductions, and the marked finite-type arithmetic
functor remain as in that theorem.
\end{theorem}
\begin{proof}
Require algebraic independence of the tuple $(a_p,b_p)$ over $\Q$ at every active place.
This is invariant under all affine base changes under consideration and has full Haar
measure by induction on the number of variables for the zero set of each nonzero rational
polynomial. At $p=3$ change the one frozen graph from $t=x$ to $t=x+x^2$, keeping all
other graphs as above. Its extra monomial is still divisible by $x$. It changes none of
the finite-type argument, because the rational markers used outside a given $N$ range over
infinitely many primes when $S$ is finite.

As before, any unmarked isomorphism gives $T=ct$. Its second marker identity now gives
\[
     T-X-X^2=k(t-x-x^2),\qquad X+X^2=(c-k)t+k(x+x^2)
\]
with $c,k\in\Q^\times$. Comparing degrees in $t$ shows that $X$ is independent of $t$ and
$c=k$. Similarly $X$ is independent of the $y_j$. Comparing the coefficients of the
resulting quadratic in $x$ yields $c=k=1$ and $X=x$ or $X=-1-x$. Evaluation on the
integral point $x=t=0$, $y=0$ excludes the latter possibility: its image must have $X=0$
by the already proved finite-type formula. Thus $X=x$ and $T=t$. The graph identity proves
equality of active sets, and restriction to $x=t=0$ once again gives $b_p=b'_pM$,
$a_p=a'_p+b'_pd$ with $M,d$ integral as above.

At any active prime put $Z=Y-d-My$, regarded as a vector of generic polynomials. The
identity after restriction to its graph is $b_pM^{-1}Z(x,y,x(a_p+b_p y))=0$. By algebraic
independence we may replace $(a_p,b_p)$ by independent indeterminates $(A,D)$. After
inverting $x$, substitute $A=t/x-Dy$. The resulting polynomial identity $D
M^{-1}Z(x,y,t)=0$ in the independent coordinates $D$ gives $Z=0$. Finally $M,d$ are unique
for these two parameter tuples by rational linear independence of the components of
$b'_p$. All isomorphisms have been identified on the generic coordinate ring, hence also
on its arithmetic subring. Taking both parameters equal proves rigidity.
\end{proof}

\subsection{The complexity jump on the coordinate plane}\label{cost:sec}
A countable Borel equivalence relation is \emph{treeable} if a Borel graph, acyclic on
each equivalence class, generates the relation by connectedness. A Borel reduction must
preserve and reflect equivalence of every pair of inputs.
\begin{theorem}\label{cost:plane}
For every nonempty $S$ of primes greater than three, abstract isomorphism of the rigid
domains of Theorem~\ref{graph:rigid} with $n=2$ is not Borel reducible to any treeable
countable Borel relation. This holds with just one active prime. All the finite-type tests
are those of the same coordinate plane in characteristic zero as specified in
Theorem~\ref{graph:iso}. With one slope instead, the rigid family is Borel bireducible
with $E_0$.
\end{theorem}
\begin{proof}
On the product $H_S^3$ of the three coefficient spaces use normalized Haar measure. Each
transformation
\[
       (a,b)\longmapsto (a+b d,b M),\qquad
       (d,M)\in\Z^2\rtimes\operatorname{GL}_2(\Z)
\]
is an invertible integral linear transformation on each $p$-adic triple and preserves Haar
measure. The independence requirements cut out an invariant Borel conull set. The action
there is free: $b_p(M-I)=0$ at a single active place forces $M=I$ by rational
independence, and then $b_pd=0$ forces $d=0$. By Theorem~\ref{graph:rigid} the resulting
orbit relation is exactly abstract isomorphism.

The group $G=\Z^2\rtimes\operatorname{GL}_2(\Z)$ has fixed price one, since its
translation subgroup is infinite, amenable and normal (Gaboriau, \emph{Co\^ut des
relations d'\'equivalence et des groupes}, Invent. Math. 139 (2000), 41--98, VI.26(a)). It
is nonamenable since $\operatorname{SL}_2(\Z)$ contains a nonabelian free subgroup. By
Theorem~4 of the same paper no free probability-preserving action of such a group is
treeable in measure.

In detail, for a treeable action the cost of its treeing would be one; a measured treeing
of cost one on infinite classes is hyperfinite, and amenability of a free
probability-preserving orbit relation implies amenability of the acting group.
Equivalently apply this reasoning on ergodic components. A Borel reduction from our
countable orbit relation would be countable-to-one; treeability is downward closed under
countable-to-one Borel homomorphisms (Jackson--Kechris--Louveau, Proposition~3.3, also
Conley--Miller, Proposition~1.4.1). A Borel treeing obtained in this way would in
particular be a measured treeing for the invariant Haar probability, which is impossible.

For one slope use the proof of Corollary~\ref{graph:eone}, choosing each fixed slope to be
a transcendental unit and requiring the intercept at each prime to be transcendental over
the countable field generated by its slope. The intercept restriction remains conull and
invariant under the cyclic translations. This gives both reductions for the rigid family.
\end{proof}

\subsection{Rigidity of prime support and a lower bound on dimension}
\label{pr:rigidity}
For a nonempty set $S$ of active primes and $n$ slope variables, write
$E_{S,n}$ for the equivalence relation on the graph parameters given
by integral affine substitution in the slope variables. Thus a
parameter at an active prime is a column $(c,b)$, $b\in\Z_p^n$.
The transformations are
\[
                (c,b)\longmapsto(c+v^t b,Mb),
        \qquad v\in\Z^n,\quad M\in\mathrm{GL}_n(\Z).
\]
We require that $1,c,b_1,\ldots,b_n$ be linearly independent over
$\Q$ at every active prime. The conclusions hold also if algebraic
independence is required there, and on the subfamily with primitive
slope vector at every active prime (at least one coordinate a unit).
In either case the target action is free even on observation at a
single active prime. We use the parameterized ring-isomorphism
problem with this domain, as identified by the formal graph calculation.

\begin{theorem}\label{pr:antichain}
Suppose $n\ge3$, $m\ge1$ and $S,T$ are nonempty sets of active primes.
A countable-to-one Borel homomorphism from $E_{S,n}$ to $E_{T,m}$
exists exactly when $S=T$ and $n\le m$. In the permitted direction the homomorphism can be
chosen injective. In particular distinct prime
supports give Borel-incomparable isomorphism problems at any fixed
$n\ge3$. Within each support a source with $n$ slopes cannot be
translated countable-to-one to a target with fewer slopes.
\end{theorem}
\begin{proof}
Fix once and for all a transcendental $c_p\in\Z_p$ at each $p\in S$.
Restrict the source to these constants and to slopes in
\[
 U=\prod_{p\in S}(\Z_p^n\setminus p\Z_p^n),\qquad
 K=\prod_{p\in S}\mathrm{SL}_n(\Z_p).
\]
Equip $U$ with the product of normalized restricted Haar measures.
The group $K$ acts transitively, since over each local ring every
primitive vector extends to a unimodular basis. The diagonal
$\Gamma=\mathrm{SL}_n(\Z)$ is dense by simultaneous surjectivity
modulo all integers. Its action on $U$ is thus ergodic and profinite.
Remove the invariant null set failing the stated independence
conditions; nonzero polynomial zero sets over a local field have
measure zero. The resulting action is essentially free. A putative
homomorphism restricts to a countable-to-one orbit homomorphism on
this slice.

By Ioana's cocycle superrigidity theorem for free ergodic profinite
actions of Kazhdan groups \cite{pr:ioana}, applied to the unique
target-group cocycle of this map, there is a finite-index subgroup
$\Delta\le\Gamma$ and one of its ergodic components on which the
map, modified pointwise within its countable target orbits, is
equivariant almost everywhere for a homomorphism
$\theta:\Delta\to\Lambda=\Z^m\rtimes\mathrm{GL}_m(\Z)$.
Indeed the finite-stage cocycle supplied by that theorem restricts
to a group homomorphism on the stabilizer of a finite-stage point.
The modified map $F$ still has countable fibres, since a countable
union of original fibres covers each modified fibre.
Write $H=\overline\Delta\subseteq K$. This is an open subgroup;
its orbits are the finitely many ergodic components. Work on the one
just obtained, with its normalized invariant measure.

For $q\in T$ realize the target action linearly on $(c,b)$ in
$\Q_q^{m+1}$. Let $W_q$ be the $\Q_q$-linear span of the essential
range of the $q$-component $F_q$. The restricted representation of
$\theta(\Delta)$ on $W_q$ has compact closure, since the matrices
and their inverses are integral at $q$. It gives a continuous
homomorphism
\[
                      \rho_q:H\to\mathrm{GL}(W_q).
\]
To verify the extension, let $\delta_i\in\Delta$ converge to the
identity in $H$. Then $F_q(\delta_i x)\to F_q(x)$ in measure,
by approximation of a measurable map by finite-stage functions.
Any convergent subsequence of the restricted matrices has limit
fixing $F_q(x)$ almost everywhere, hence fixing $W_q$ pointwise.
Compactness gives convergence to the identity. This is continuity
at the identity on the dense subgroup and proves the extension.
The same convergence-in-measure argument shows
$F_q(hx)=\rho_q(h)F_q(x)$ almost everywhere for each $h\in H$.
The freeness at the prime $q$ shows that $\theta(\Delta)$ acts
faithfully on $W_q$: a matrix acting trivially there fixes an
independent target parameter.

Suppose first $q\in T\setminus S$. The open group $H$ contains an
open product of open local subgroups, equal to the full local
factors except at finitely many primes. Each such local factor is
virtually pro-$p$ for $p\ne q$, so its image in a compact $q$-adic
linear group is finite: a compact $q$-adic linear group is virtually
pro-$q$. The finite subgroups of this fixed compact target have
bounded orders, since it contains an open normal torsion-free
congruence subgroup. Images of finitely many factors together are
still finite, since the factors commute. The common order bound
therefore makes the image of their full product finite by density.
Consequently $\rho_q(H)$ is finite. Its faithfulness on the discrete
image forces $\theta(\Delta)$ finite. Ergodicity then places $F$
almost everywhere in one finite orbit, contradicting countable
fibres on a nonatomic probability space.

Suppose instead $p\in S\setminus T$. The group $H$ contains a
principal congruence subgroup $L$ of $\mathrm{SL}_n(\Z_p)$
in that one factor. For every $q\in T$, $\rho_q(L)$ is finite
by the same different-prime argument. Jordan's theorem for finite
linear groups in characteristic zero gives an abelian normal subgroup
of index at most $J(m+1)$ in each of these finite images
\cite{pr:jordan}. With $M=J(m+1)!$, all commutators
$[g^M,h^M]$, $g,h\in L$, lie in every $\ker\rho_q$.
For $a$ sufficiently large use $g=I+p^a e_{12}$ and
$h=I+sp^a e_{23}$, $s\in\Z_p$. The resulting commutators form
the entire subgroup
\[
                D=\{I+M^2p^{2a}s e_{13}:s\in\Z_p\}.
\]
For each $d\in D$, equivariance gives $F(dx)=F(x)$ almost
everywhere, simultaneously over the countable set $T$. Fubini's
theorem makes this equality hold for Haar-almost every $d$ for
almost every $x$. Its $p$th slope vector has third coordinate
nonzero almost everywhere. The map $d\mapsto dx$ is then injective,
contradicting countable fibres. This argument handles nested prime
supports in the direction where a missing target coordinate could
otherwise have been discarded.

Finally if $m<n$, the image of $\Delta$ under the linear part of
$\theta$ in $\mathrm{GL}_m(\Z)$ is finite by the small-dimension
consequence of Margulis superrigidity \cite{pr:coskey}: every
representation of a finite-index subgroup of $\mathrm{SL}_n(\Z)$
in $\mathrm{GL}_m(\Q)$ has finite image for $m<n$, $n\ge3$.
For clarity, in the integral case an infinite image is unbounded at
the real place. Superrigidity, after passage to finite index and up
to a commuting compact factor, gives a nontrivial representation
of $\mathfrak{sl}_n(\R)$ in $\mathfrak{gl}_m(\R)$; simplicity
and $n^2-1>m^2$ preclude this. The finite-index kernel of the
linear part has property (T) and thus finite abelianization.
Its image in the translation group $\Z^m$ vanishes. The image
of $\theta$ is finite, giving the same contradiction.

Conversely take $S=T$ and $n\le m$. At each prime $p$ fix an
infinite sequence in $\Z_p$ algebraically independent over $\Q$.
For an input tuple, let $k_p=\Q(c_p,b_{p,1},\ldots,b_{p,n})$.
Successively choose the first unused term of the fixed sequence
transcendental over $k_p$ and the extra terms already chosen,
until $m-n$ terms have been selected. At each step the field has
finite transcendence degree, so such a term exists.
These choices are Borel by the countable rational polynomial tests
for algebraic dependence (allowing coefficient relations among the
generators of $k_p$). They are constant on the source orbits since
$k_p$ is unchanged under an invertible rational affine substitution.
Append the selected elements as extra slope coordinates at prime
$p$ and keep all original coordinates. Independence and primitivity
are preserved. Block-diagonal extension of the linear part,
and padding the translation vector by zeros, show this is an orbit
homomorphism. Retaining the old coordinates makes it injective.
This establishes the exact criterion for countable-to-one
homomorphisms; an injective homomorphism need not reflect orbits.
\end{proof}

For full compact groups in place of these homogeneous spaces,
Thomas proved incomparability of the translation actions on
$\prod_{p\in S}\mathrm{SL}_n(\Z_p)$ \cite{pr:thomas}.
The proof above works with the primitive-vector homogeneous spaces
on the source, with the affine coefficient action on the target,
and allows unequal slope dimensions. It uses elementary local
linear groups after the finite-stage cocycle reduction.

\begin{theorem}\label{pr:up}
For the linearly independent coefficient domains, if $m\ge 2n+1$
and $S\ne\varnothing$, ordinary Borel reducibility holds:
$E_{S,n}\le_B E_{S,m}$. The reduction is injective as a map of
parameters and applies also if primitive slopes are required.
For each $S$ the ranks $3,7,15,31,\ldots$ thus form an infinite
strict chain under ordinary Borel reducibility. Chains at different
prime supports are pairwise incomparable term by term.
\end{theorem}
\begin{proof}
Write $L$ for the $\Z$-span in $\prod_{p\in S}\Z_p$ of the $n$
slope columns and $M=L+\Z c$ for the span including the intercept.
Here there is one global integral combination of columns across
all primes. The ring parameter orbit is determined by the actual
lattice $L$ together with its coset $c+L$, since the independent
slope columns are a $\Z$-basis. Thus $M$ and $c+L$ can be used
as exact invariants, without choosing canonical bases for them.

At each $p$ fix an algebraically independent sequence
$(z_{p,i})_{i\ge1}$ of units in $\Z_p$. Write
$F_p=\Q(c_p,b_{p,1},\ldots,b_{p,n})$.
For any field $F\subseteq\Q_p$ of finite transcendence degree define
\[
 D_p(F)=\{i:z_{p,i}\text{ is algebraic over }
                 F(z_{p,j}:j\ne i)\}.
\]
This is a finite set. Indeed, over all finite sets $J$ maximize
$|J|-\operatorname{trdeg}_{F}F(z_{p,j}:j\in J)$, an integer between
zero and $\operatorname{trdeg}_{\Q}F$. Every finite tuple outside
a maximizing $J$ is algebraically independent over
$F(z_{p,j}:j\in J)$; hence $D_p(F)\subseteq J$. Membership in
$D_p(F)$ is Borel for fields given by finite generating tuples,
using finite rational expressions and countably many polynomial
tests, including the condition that a coefficient be nonzero.

Put $k=m-2n-1$. At $p$ choose the $k+1$ consecutive indices
immediately above $\max(D_p(F_p)\cup\{0\})$, and denote
their associated units by $\lambda_p,\eta_{p,1},\ldots,\eta_{p,k}$.
Each chosen element is transcendental over the field generated by
$F_p$ and all the other sequence elements. In particular these
elements are algebraically independent over $F_p$. Write
$\lambda=(\lambda_p)_p$ and similarly for each $\eta_j$.

Keep the intercept $c$ and use as slopes the original basis of $L$,
$\lambda$ times that basis, the single column $\lambda c$, and the
$k$ additional columns $\eta_j$. All desired local linear independence
conditions, including independence from $1$, follow from the preceding
algebraic independence and the original linear independence. An original
primitive vector stays primitive. The new pair of integral lattices is
\[
   L'=L+\lambda M+\textstyle\sum_j\Z\eta_j,\qquad
   M'=L'+\Z c=M+\lambda M+\textstyle\sum_j\Z\eta_j.
\]
An original affine basis change preserves $L,M,c+L$ and every
field $F_p$, so these formulae define an orbit homomorphism.

To reflect isomorphism, first recover $\lambda$ from the output.
Its local field of coefficients (including the intercept) is
$F'_p=F_p(\lambda_p,\eta_{p,1},\ldots,\eta_{p,k})$, since division
of a multiplied nonzero slope by that slope recovers $\lambda_p$.
Adjoining the selected sequence elements enlarges $D_p(F_p)$
by precisely their indices: for an unselected index the field
appearing in its defining algebraicity test is unchanged.
Consequently the smallest of the largest $k+1$ indices in $D_p(F'_p)$
determines $\lambda_p$. Every output orbit has the same field $F'_p$.
Now the original lattice is recovered without recovering its basis:
\[
 M=\{w\in M':\lambda w\in M'\},\qquad
 L=M\cap L',\qquad
 c+L=M\cap(c+L').
\]
For the first identity expand $w=u+\lambda v+\sum_j a_j\eta_j$
with $u,v\in M$. The condition on $\lambda w$ forces $v=0$ and all
$a_j=0$ by local independence of the monomials in
$\lambda_p,\eta_{p,j}$ over $F_p$. Conversely $\lambda M\subseteq M'$.
The other identities follow from the same independence and the displayed
sum for $L'$. The original slope columns and intercept remain explicit
coordinates of the output, so the parameter map itself is injective.
\end{proof}

\begin{theorem}\label{pr:infinite}
When $S$ is infinite and $m\ge n\ge1$, there is an injective Borel
reduction of $E_{S,n}$ to $E_{S,m}$ both for local linear independence
and for local algebraic independence, with or without the primitive
slope condition. Consequently, in slope ranks at least three,
ordinary Borel reducibility on the families with infinite support is
classified exactly by equality of prime supports and inequality of
ranks. It contains continuum many mutually incomparable infinite
chains of successive strict rank increases.
\end{theorem}
\begin{proof}
Assume $m>n$ and set $k=m-n$. Partition $S$ into $k$ infinite
subsets $S_j$. At $p\in S$ multiply the original intercept and all
slope coordinates by $p$. Append $k$ new slopes $e_{p,i}$, chosen
algebraically independent over the local field of the original
coefficients, with
\[
               e_{p,i}\equiv\mathbf1_{p\in S_i}\pmod p.
\]
For example choose the first $k$ successively transcendental elements
from a fixed algebraically independent sequence of units at $p$,
multiply by $p$ and add the required residues. The choices are
Borel and invariant under source affine substitutions and preserve
each of the asserted local independence conditions. The output
always has primitive slopes. The original coefficients can be read
off by division by $p$ locally. A source orbit map gives a target
orbit map by block-diagonal extension.

For the converse, suppose a single integral affine substitution
carries an output to another output. At every $p\in S_j$ reduction
modulo $p$ of the source and target has zero intercept and the
same slope vector, supported on the additional coordinate $n+j$
where its value is one. Every matrix entry in column $n+j$ and
an original slope row is therefore divisible by $p$; the same holds
for the translation coefficient of slope $n+j$ in the intercept.
Each is an integer divisible by all the infinitely many $p\in S_j$
and is zero. Doing this for all $j$ leaves a block-triangular
unimodular slope matrix, whose original $n$-by-$n$ block is itself
unimodular. Reading the original rows and dividing by $p$ recovers
an integral affine substitution independent of $p$ between the inputs.
This proves reflection of orbits. Strictness and incomparability
in the indicated ranks follow from Theorem~\ref{pr:antichain}.
\end{proof}

\begin{theorem}\label{pr:low}
The exact weak criterion of Theorem~\ref{pr:antichain} holds already
for two slope variables on the source. Thus the prime-support antichain
occurs on the original fixed coordinate plane. The chains for infinite
prime support in Theorem~\ref{pr:infinite} can begin at rank two.
\end{theorem}
\begin{proof}
Put $\Gamma=\mathrm{SL}_2(\Z)$, $K=\prod_{p\in S}\mathrm{SL}_2(\Z_p)$,
and let $\pi:K\to U$ take the first column at each prime. Left
translation on $K$ has spectral gap by Selberg's property $(\tau)$
for the congruence quotients, as used in \cite{pr:spectral}.
Fix the transcendental constants on the source slice as above.
Compose the proposed map with $\pi$ and write $f$ for the resulting
map on $K$. It sends source orbits into target orbits. At the
end we will apply the countable-fibre assumption to the original
map on columns. No countable-fibre assumption is made on $f$.

Fix a single $q\in T$. Let $\nu$ be the distribution of $f_q$.
Form $\nu'=\sum_i2^{-i}\lambda_{i*}\nu$ for a list of the target
affine group $\Lambda$ indexed from one. This measure is
quasi-invariant under $\Lambda$ and dominates $\nu$ up to null sets.
Choose the smallest dimension $r$ of a $\Q_q$-linear subspace of
positive $\nu'$-measure. Distinct positive-measure $r$-planes
intersect in a null set, so there are at most countably many.
Their union is invariant and has positive $\nu'$-measure and hence
positive $\nu$-measure. Its inverse image is conull by ergodicity.
Outside null intersections each output point therefore identifies
a unique plane. The map to the countable set of $\Lambda$-orbits
of these planes is invariant, and hence a single orbit suffices
almost everywhere. By a Borel, orbitwise change of $f$, move
the identified plane to a fixed one $W$. On a conull set the
orbit cocycle now takes values in $\Lambda_0=\mathrm{Stab}_\Lambda(W)$.
The new distribution on $W$ vanishes on every proper linear
subspace by the minimal choice of $r$ and countability of the
modifications. The representation of $\Lambda_0$ on $W$ is
faithful, since its action on a single independent output at $q$
is free.

Let $H_q$ be the compact closure in $\mathrm{GL}(W)$ of the
restricted matrices. Finitely many independent samples from the
new distribution span $W$ almost surely: after each draw use the
zero mass of a proper span. The spanning tuples form an invariant
open subset of the Cartesian power of $W$; the compact group
$H_q$ acts freely and smoothly there. Theorem 5.1(1) of
Ioana~\cite{pr:spectral} applies to the map $K\to W$ (use
$\max(2,r)$ samples). On an open subgroup $K_0$ it gives a
continuous homomorphism $\delta:K_0\to H_q$ carrying
$\Gamma\cap K_0$ to $\Lambda_0$, and a measurable correction
in $\Lambda_0$ such that the corrected coordinate is equivariant.
The correction acts on the whole output tuple. Freeness at $q$
forces equivariance of the whole corrected map for this same
homomorphism on $\Gamma\cap K_0$. As in
Theorem~\ref{pr:antichain}, at every target prime we now have a
continuous representation of $K_0$ on the span of the corresponding
essential range.

If $q'\in T\setminus S$, the different-prime argument gives finite
image, hence the original map on columns lands in a countable
orbit on a set of positive measure. If $p\in S\setminus T$,
use Jordan's theorem exactly as before. In this rank take
$g=\mathrm{diag}(u,u^{-1})$ with $u=1+p^a$ and
$h=I+sp^a e_{12}$ in a local congruence subgroup. The commutators
$[g^M,h^M]$ comprise all
$I+(u^{2M}-1)Mp^a s e_{12}$ for $s\in\Z_p$.
The factor in front of $s$ is nonzero. For almost every $k\in K_0$
the second entry of its first column at $p$ is nonzero, and hence
the projected inputs $\pi(dk)$ are distinct as $d$ ranges over
this subgroup. The Fubini argument places the original images of
uncountably many such inputs in a single countable target orbit.
Both alternatives contradict countable fibres on the column space.

If $m=1$, the target group $\Z\rtimes\{\pm1\}$ is virtually
abelian. Every commutator of squares vanishes in it and in all
the compact images on the essential spans. The same diagonal
and unipotent argument at any source prime, now using $M=2$,
again contradicts countable fibres. The increasing-rank
constructions above apply without change.
\end{proof}

\begin{proposition}\label{pr:padding}
For finite nonempty $S$ an increase in rank cannot give an ordinary
Borel reduction by multiplying all old coefficients at each $p$ by
an orbit-invariant nonzero integral scalar and appending
orbit-invariant slopes. This obstruction permits arbitrary Borel
choices of the scalars and the new columns.
\end{proposition}
\begin{proof}
Use normalized Haar probability on all intercepts and primitive
slopes, omitting the null set failing independence. The integral
special affine group acts ergodically: its closure is the product
of the local special affine groups by congruence surjectivity and
each is transitive on these parameters before the null set is
removed. Indeed the special linear part acts transitively on
primitive slopes and the translation paired with a primitive
slope ranges over $\Z_p$. Thus each invariant choice, taking
values in a standard Borel space, is constant on a common conull
set. Let $v_p\ne0$ be the resulting scalar and $e_p$ one new
slope. Choose an integer $k\ne0$ such that $d_p=k e_p/v_p$
is integral at all the finitely many $p$. Translation of the old
intercept by the fixed $(d_p)_p$ preserves Haar measure and
does not affect primitivity. For almost every input the original
and translated tuples lie in the same conull set of choices.
Their images have the same slopes and the first output intercept
is translated by $k$ times the new slope, so they are equivalent.
Their input slopes are identical, whereas their intercepts differ
by an element outside the integral slope lattice: at any $p$ an
equality with an integral combination would give a forbidden
rational linear relation of $e_p$ with the rescaled slopes.
Hence the proposed map cannot reflect equivalence. This also
explains why Theorem~\ref{pr:infinite} uses infinitely many
residue characteristics.
\end{proof}

\subsection{The ordinary reduction threshold at finitely many primes}
\begin{theorem}\label{pr:finite}
Let $S$ be a fixed nonempty finite set of active primes and let
$n\ge3$. For the locally linearly independent graph parameters,
with or without the primitive restriction, one has
\[
 E_{S,n}\le_B E_{S,m}
       \quad\Longleftrightarrow\quad m=n\quad\hbox{or}\quad m\ge2n+1 .
\]
In particular ranks $n$ and $n+1$ are incomparable for finite $S$,
whereas they are strictly increasing for infinite $S$. The obstruction
for $n<m\le2n$ also holds on the locally algebraically independent
domains.
\end{theorem}
\begin{proof}
It remains to rule out $n<m\le2n$. Use the whole source special
affine group $\Gamma=(\Z^n)^*\rtimes\mathrm{SL}_n(\Z)$ with
translations $a\mapsto a+s b$, and its transitive compact closure on
intercepts and primitive slopes. The input distribution is normalized
Haar on this open set in the finite product. Independence holds
conull. The group $\Gamma$ has property (T) for $n\ge3$
\cite[Example 1.7.4]{pr:bhv}. Its action is ergodic, essentially
free and profinite. Ioana's theorem gives a finite-index subgroup
and an open ergodic component on which a proposed reduction, after
modification within its target orbits, is almost everywhere equivariant
for an integral homomorphism $\rho$ to the target affine group acting
on $W=\Q^{m+1}$. Any such modification preserves reflection of
equivalence for pairs in its conull domain. Write $e\in W$ for
the distinguished target intercept vector; its stabilizer in
$\mathrm{GL}_{m+1}(\Z)$ is exactly the target group.

After passage to a smaller finite-index subgroup we may use a
semidirect product of a finite-index special linear subgroup and a
finite-index translation lattice, and a corresponding open component.
The special linear part of $\rho$ there is induced by a rational
algebraic representation of $\mathrm{SL}_n$ on $W$, by rational
superrigidity for $\mathrm{SL}_n(\Z)$ \cite{pr:putman}.
For the finite-index version induce the given representation to the
whole lattice, restrict the virtual algebraic extension to the
original summand, and use Zariski density to see that it preserves
that summand. The commuting translation matrices have finitely
many joint eigencharacters on their lattice. A finite-index
special linear subgroup fixes each character, so they have finite
image: invariance under powers of all elementary transvections
kills a nonzero multiple of each standard generator. Pass to such
a multiple of the translation lattice. The matrices are now
unipotent; their finite logarithms define a rational linear map
\[
       V^*\longrightarrow\mathrm{End}(W),\qquad V=\Q^n,
\]
equivariant for the algebraic special linear group by Zariski
density. Its exponential extends the translation action algebraically,
so the whole remaining representation is algebraic over $\Q$.
It therefore extends continuously, coordinatewise, to the open
compact closure $H$ of the subgroup used. On each prime the corrected
map $F_p$ agrees almost everywhere with an $H$-equivariant orbit
map on its component: lifting a measurable equivariant vector to
$H$ and multiplying by the inverse representation gives a function
invariant under dense left translations, hence constant almost
everywhere. Right invariance by the stabilizer of the basepoint
makes this formula well-defined on its orbit. In particular the
map depends at $p$ only on the local source coordinates there.

We record the resulting restriction on $W$. In each rational
irreducible special linear summand the value at the basepoint
$(a_p,b_p)$ must be nonzero, since the output coefficients have
no rational linear relation. This value is fixed by an open
subgroup of the local stabilizer of $b_p$ in $\mathrm{SL}_n(\Q_p)$,
since special linear matrices preserve $a_p$. This open subgroup
is Zariski dense in the algebraic stabilizer: after a change of
basis the latter is a vector group extended by $\mathrm{SL}_{n-1}$,
and contains a dense rational coordinate chart. An irreducible
representation with such a nonzero fixed vector is a symmetric
power of $V$. Indeed the orbit vector gives an equivariant
regular map $\mathbb A^n\setminus\{0\}\to W_{\Q_p}$,
using the identification with the quotient by the vector stabilizer.
Coordinate functions extend as polynomials across the origin for
$n\ge2$. A nonzero homogeneous part yields an intertwiner from
$\mathrm{Sym}^j V$ onto that irreducible representation. We use
complete reducibility and split highest-weight theory over
characteristic zero here. The fixed rational vector $e$ requires
at least one trivial summand. Since $\dim W\le 2n+1$ and
$\dim\mathrm{Sym}^2 V=n(n+1)/2$, this leaves
\[
                   W=(V\otimes U)\oplus D
\]
with $U,D$ trivial rational spaces, $\dim U=1$ or $2$.
A completely trivial special linear representation would kill the
translation logarithms and make the equivariant image constant.
The only extra possibility is $n=3$, $W=\mathrm{Sym}^2 V\oplus\Q$.
Its endomorphisms contain no subrepresentation $V^*$:
the diagonal blocks have trivial central character, and neither
off-diagonal block is the three-dimensional dual standard module.
Translations would then act trivially, collapsing almost all
intercepts on a fixed positive-measure set of slopes. This
contradicts countable fibres (or, after the correction, countable
preimages of a target orbit). The same argument excludes a zero
translation map in the remaining cases.

For the displayed decomposition the only copies of $V^*$ in
$\mathrm{End}(W)$ come from $\mathrm{Hom}(V\otimes U,D)$, since
$n\ge3$; $\mathrm{End}(V)$ is the sum of the trivial and adjoint
representations and $V\not\simeq V^*$. Thus a single nonzero rational
map $L:U\to D$ specifies all translations by
$v\otimes r\mapsto (s v)Lr$ in the off-diagonal block. At the
basepoint the standard component is $b_p\otimes r_p$ since the
vectors fixed by the stabilizer of $b_p$ form its line. Transporting
around the open component gives, in these rational coordinates,
\[
          F_p(a,b)= b\otimes r_p + (Lr_p)a+d_p,
             \qquad r_p\in U_{\Q_p},\quad d_p\in D_{\Q_p}.
\]
Each $Lr_p$ is nonzero: any nonzero rational linear functional
on $U$ applied to $r_p$ is nonzero, since vanishing would put
the standard output coordinates in a proper rational subspace.
All subsequent rational transvections fix $e\in D$; multiplying
the corresponding nilpotent integral parameter by one integer
clears denominators in the original target lattice. By further
divisibility at the finitely many primes in $S$ they preserve a
nonempty open source box in the component via the indicated
affine shears. More explicitly one may shrink to a product of
cosets of $p^{a_p}\Z_p^{n+1}$ there and require every displacement
to lie in $p^{a_p}\Z_p^{n+1}$; all local coefficients are bounded
on those compact boxes. The resulting source transformations
preserve Haar-null sets, so both endpoints belong to the conull
domain of the equivariant formula almost everywhere on the box.

If $\dim U=1$, identify $U=\Q$ and let $D_0=L(1)\ne0$.
Here $\dim D\ge2$ since $m>n$. If $e$ is parallel to $D_0$,
choose a nonzero rational functional $\ell$ on $D$ killing $D_0$
and extend it by zero on $V$. The target transvection
$w\mapsto w+k\ell(w)D_0$ changes only the source intercept,
by $k\ell(d_p)/r_p$. This is outside the source slope lattice:
any equality $k\ell(d_p)/r_p=v^t b$ would give the nonzero
rational linear relation $k\ell(F_p)-v^t(F_p)_V=0$ on a target
tuple, forbidden by independence. If $e,D_0$ are independent,
choose $\ell(e)=0$, $\ell(D_0)=1$ on $D$, and take $u\in V$
nonzero and rational. The transvection $w\mapsto w+k\ell(w)u$
fixes $a$ and changes $b$ to $b+ku(a+\ell(d_p)/r_p)$.
For each fixed slope vector, as the input intercept varies,
this slope lies in the countable integral linear orbit of the
old slope only on a Haar-null set: already at one prime, each
possible integral matrix permits at most one intercept. Fubini
gives inequivalent source parameters almost everywhere. Both
cases contradict reflection by the reduction.

If $\dim U=2$, the dimension bound forces $m=2n$ and
$D=\Q e$. View $L$ as a rational nonzero functional on $U$.
Choose $B\in U^*$ independent of $L$ and a nonzero rational
coordinate functional $\ell$ on $V$. The transvection into $e$
given by $k(\ell\otimes B)$ fixes the slopes and changes the
source intercept by
\[
                     k\,\frac{B(r_p)}{L(r_p)}\,\ell(b).
\]
At each prime the quotient is irrational over $\Q$, by independence
of the two coordinates of $r_p$ over $\Q$. For any proposed
$v\in\Z^n$, equality with $v^t b$ is therefore a nonzero linear
equation over $\Q_p$ in the variable $b$ and holds on a Haar-null
set. Taking a countable union again gives inequivalent source
points with equivalent images on the open box. This exhausts
the possibilities and proves the threshold.
\end{proof}

\begin{corollary}\label{pr:finallow}
The finite-support criterion of Theorem~\ref{pr:finite} also holds at
$n=2$. In particular for a single active prime the original plane
problem reduces in higher slope rank precisely from five slopes onward.
\end{corollary}
\begin{proof}
Use the full special affine group in rank two. Its translation action
on its congruence completion at $S$ has spectral gap. Indeed the
translation lattice has relative property (T) in the special affine
group \cite{pr:bhv}. Hence on the orthogonal complement of its
invariant vectors, almost invariant vectors are impossible, by
applying the relative property to a direct sum if necessary.
Its invariant subspace in the congruence regular representation
is the regular representation of the special linear congruence
completion (the translation lattice is dense in its compact vector
factor), where Selberg's spectral gap holds off the constants.
Apply the framed-target argument of Theorem~\ref{pr:low} to the
map from this whole compact group to the column-parameter orbit,
followed by the proposed reduction. After transfer on an open
subgroup the same discrete homomorphism acts at all the primes.
Fix one $q\in S$. Its action on the essential span at $q$ is
continuous on an open compact subgroup of the source. Since $S$
is finite, the other local special linear factors have finite total
image there by the different-prime lemma. Restrict them to the
kernels of these images.

We claim that the rational special linear representation on the whole
target space $W$ is virtually algebraic. On the chosen $q$-adic
essential span the representation of a sufficiently small open
subgroup of $\mathrm{SL}_2(\Z_q)$ is algebraic over $\Q_q$.
Indeed continuous homomorphisms of $q$-adic Lie groups are analytic.
The representation of $\mathfrak{sl}_2(\Q_q)$ given by the
derivative is a sum of symmetric powers of the standard module,
and therefore integrates to a rational representation of the
simply connected algebraic group $\mathrm{SL}_2$. The two
homomorphisms with the same derivative agree on some exponential
neighbourhood of the identity. These analytic facts use
the functoriality of the local exponential for analytic group
homomorphisms \cite{pr:padic}.

Take a vector $\xi$ in this span whose target coordinates are
$\Q$-linearly independent; any parameter from the conull image
suffices. For special linear $g$ in the resulting finite-index
subgroup, each entry of $\rho(g)\xi$ is now a polynomial in the
rational entries of $g$ with coefficients in $\Q_q$. Apply
$\Q$-linear functionals selecting each of the coordinates of
$\xi$ on their rational span and extended to the finite-dimensional
rational span including these polynomial coefficients. Since
$\rho(g)$ is rational, this expresses every individual entry of
$\rho(g)$ as a rational polynomial in $g$. Zariski density in
$\mathrm{SL}_2$ extends the resulting matrix homomorphism and
inverse identities algebraically. The translation eigencharacter
and logarithm argument of Theorem~\ref{pr:finite} now applies verbatim.

We check that transfer on a compact group still gives the requisite
vector-stabilizer invariance on its parameter quotient. On an open
component the corrected output has almost everywhere the form
$(\rho(k_p)\xi_p)_{p\in S}$ by equivariance and the just established
rational algebraic representation. At the identity the column orbit
representative can be taken as $(0,e_1)$ at each prime.
Let $J$ be the stabilizer of this representative in the open
source subgroup. Right translation by $h\in J$ leaves the input
unchanged, so for almost all $(k,h)$ the two corrected outputs at
$k$ and $kh$ belong to one countable target orbit. For one such
$k$, Haar-almost all of the compact $J$-orbit of $(\xi_p)_p$
belongs to a countable set after the fixed invertible transformation
$\rho(k)$. The stabilizer of the tuple in $J$ consequently has
positive Haar measure and is open. At each prime an open part of the
algebraic affine point stabilizer thus fixes $\xi_p$. This stabilizer
is connected, is a vector group extended by the special linear
vector stabilizer, and its local open subgroups are Zariski dense.
It therefore fixes the vector algebraically. The corrected orbit
formula descends to the parameter space on this component and
agrees there almost everywhere with the original map up to its
target orbit.

It remains to check the small representations at $m=3,4$.
As before only symmetric powers of the standard can occur.
If a symmetric square or cube occurs, dimension at most five
and the fixed intercept vector leave only trivial summands beside it.
The translation module $V^*\simeq V$ does not occur in the
endomorphism algebra: the diagonal blocks have even central
character, and the off-diagonal modules are the symmetric power
and its dual. Thus translations would collapse. For one standard
summand and a trivial space $D$ there are now two possible
off-diagonal translation blocks. Write $J_0:V^*\simeq V$ for
the invariant alternating isomorphism. The logarithms have form
\[
           N_s(v,t)=(\ell(t)J_0s,\ s(v)D_0),\qquad t\in D .
\]
Their commutativity forces $\ell=0$ or $D_0=0$: the trivial
component of $[N_s,N_r](0,t)$ equals
$2\ell(t)s(J_0 r)D_0$. If only the reverse block survives, the
translations annihilating the base slope $b=e_1$ fix the base
output, forcing $\ell(t)=0$ there. All translations then act
trivially on its orbit, again collapsing the intercept. With the
forward block the proof is exactly the case $\dim U=1$ above.
For two standard copies the remaining trivial summand is the
fixed line $\Q e$, which forbids all reverse blocks; the case
$\dim U=2$ applies. This proves both missing failures of
reducibility.
\end{proof}

\subsection{Translation actions on profinite matrix groups}\label{trans:section}
For every nonempty set $S$ of primes greater than three put
\[
       K_{n,S}=\prod_{p\in S}\operatorname{SL}_n(\Z_p),\qquad n\ge2.
\]
\begin{theorem}\label{trans:exact}
With $n+1$ visible coordinates $x,y=(y_1,\ldots,y_n)$ and one extra generic coordinate
$t$, there is an injective Borel family of flat normal arithmetic domains $A_g$, indexed
by $g\in K_{n,S}$ for all nonempty $S$ as above. Its generic scheme is $\mathbb
A^{n+2}_\Q$, and every marked reduction is $\mathbb A^{n+1}_{\Z/m}$. On every finite-type
arithmetic ring $R$ its visible points are exactly the tuples with $x=0$ in $R_\Q$, each
with one lift.

Two members are abstractly isomorphic precisely when their active sets agree and $g=g'M$
for one $M\in\operatorname{SL}_n(\Z)$. In that event the unique isomorphism fixes $x,t$
and takes $y\mapsto My$. Every member has trivial automorphism group. All models have
countable normalized rank-three degree presentations on the four-torus.
\end{theorem}
\begin{proof}
First build an integral formal series $z(X)$ transcendental over every $\Q_p(X)$ that
terminates on algebraic inputs in the following strong sense. Enumerate all nonzero
integer polynomials $f_1,f_2,\ldots$ and put
\[
 H_i(X)=i!X^{m_i}\prod_{j\le i}f_j(X),\quad m_1=1,\quad
 m_{i+1}=(i+1)(1+\deg H_i),\qquad z(X)=\sum_{i\ge1}H_i(X).
\]
The blocks have disjoint supports and their factorials make $z$ a restricted series over
every $\Z_p$. For $b$ in any finite-dimensional $\Q$-algebra, some $f_j(b)=0$ by
Cayley--Hamilton and denominator clearing, so $z(b)$ has a value there given by a finite
sum. If $F(X,z)=0$ for a nonzero polynomial over $\Q_p$, then for all sufficiently large
$i$ the polynomial $F(X,\sum_{j\le i}H_j)$ vanishes to order at least $m_{i+1}$, which
exceeds its degree. Thus infinitely many distinct polynomial partial sums would be roots
of $F$ in $\Q_p(X)$, a contradiction.

At each prime fix $n^2+1$ elements of $\Z_p$ algebraically independent over $\Q$. For a
matrix $g_p$ choose as $h_p$ the first of these elements transcendental over the field
generated over $\Q$ by the entries of $g_p$. Such an element exists by the
transcendence-degree bound $n^2$. This is a Borel selection: algebraicity is a countable
union of tests of polynomial identities involving the entries together with nonvanishing
of some coefficient. The selection is unchanged by right multiplication by an invertible
rational matrix, since the field of entries remains the same.

Use $B=\Z[x,y]$ in the arithmetic square. At 2 and 3 use $t=0$ and $t=x+x^2$ respectively.
At other inactive primes use $0$ or $x$ according to a fixed partition of the primes into
two infinite sets. At every active prime use the restricted series
\[
                  u_p=x\Big(h_p+\sum_{i=1}^n z(x)^i(g_{p,i}y)\Big),
\]
where $g_{p,i}$ is row $i$ of $g_p$. These data determine $u\in\varprojlim_m B/mB$ by the
Chinese remainder theorem. Polynomial residue representatives can all be taken in $xB$.
The inverse image under evaluation at $u$ in $B_\Q[t]$ has ordinary polynomial stages and
all the asserted ring properties as in Theorem~\ref{graph:iso}. Its membership tests are
Borel because each generic polynomial requires only a finite congruence after denominator
clearing. Polynomial residues, hence the countable table, are computable from the
active-prime, matrix-entry and selected-intercept oracles.

For finite-type arithmetic tests lift every point with torsion $x$ by terminating the tail
sums. Conversely, if $x$ survives rationally, take a finite-dimensional quotient $E$ and
functional $\lambda$ detecting $x$ as in Theorem~\ref{graph:iso}. Write $x_E$ for the
image of $x$. If $S$ is finite, both types of rational frozen primes occur infinitely,
giving the earlier contradiction. If $S$ is infinite choose $p\in S$ outside a finite set
of denominators of the generators and multiplication law of $E$, the functional, and the
coordinate vectors evaluated below.

In $E\otimes\Q_p$, reduction of the formal graph at our assignment converges
coefficientwise in an integral lattice: the image of $R$ lies in a $\Z_p$-algebra lattice
after these exclusions. Moreover $z(x_E)$ equals its finite sum in $E$, since a fixed
integer polynomial annihilates $x_E$. The congruences for all powers of $p$ give the
identity
\[
   \lambda(t)=h_p\lambda(x)+
     \sum_{i,j} g_{p,ij}\lambda(x_E z(x_E)^i y_{j,E}).
\]
All functional values here are rational. This contradicts the choice of $h_p$ since
$\lambda(x)\ne0$. The uniqueness proof is the same Krull intersection argument as before.

Any unmarked isomorphism gives $T=t$ and $X=x$ by the two-marker argument of
Theorem~\ref{graph:rigid}. An active graph equals neither frozen value because $z(x)$ is
transcendental over $\Q_p(x,y)$ and the last matrix row is nonzero. Applying the graph
identity to the isomorphism in both directions identifies its active set. Fix one such
prime and put $F=\Q_p(x,y)$. The element $t=x(h_p+\sum_i (g_{p,i}y)z^i)$ is a polynomial
of degree $n$ in the indeterminate $z$ over $F$.

Hence $[F(z):F(t)]=n$: subtracting an indeterminate $T$ from that polynomial gives an
irreducible element of $F(T)[Z]$ by primitivity and its degree one in $T$. Multiplying the
basis $1,z,\ldots,z^{n-1}$ by $z$ shows that $z,\ldots,z^n$ are linearly independent over
$F(t)$.

The induced map on the $p$-adic completions fixes $x$ and hence fixes $z$, by continuity.
The two graph identities give
\[
 \sum_i z^i(g'_{p,i}Y-g_{p,i}y)=h_p-h'_p,
 \qquad
         1=\sum_i z^i\frac{x g_{p,i}y}{t-xh_p}.
\]
Comparison in the displayed basis yields $(t-xh_p)g'_pY=(t-xh'_p)g_p y$. In the polynomial
ring over $F$, specializing $t=xh_p$ gives $h_p=h'_p$. We obtain $Y=My$ with $M$ a
constant rational matrix and $g=g'M$ at all active primes. The visible substitutions are
integral at every prime, as are their inverses, so $M\in\operatorname{GL}_n(\Z)$. At an
active prime its determinant equals one. Conversely the prescribed substitution transports
all graphs because the intercept selection is invariant and the matrix identity holds.

Uniqueness follows from the polynomial identities. Distinct parameters give distinct
embedded subrings, since each subring remembers every residue of $t$ and those residues
determine each local matrix by transcendence of $z$. The injective Borel parametrization
therefore has Borel image and Borel inverse.
\end{proof}

\begin{corollary}\label{trans:antichain}
For $n=2$ these rigid domains give continuum many pairwise Borel-incomparable
\emph{treeable} isomorphism problems on the same smooth plane $\mathbb
A^2_\Q\subset\mathbb A^3_\Q$ as Theorem~\ref{cost:plane}. They have the same generic
affine four-space and the same visible affine three-space at every modulus. Distinct
nonempty prime sets above three are incomparable even when one contains the other.
\end{corollary}
\begin{proof}
Inversion on $K_{2,S}$ identifies the right translation orbit relation in Theorem~\ref{trans:exact} with left translation by $\operatorname{SL}_2(\Z)$. Ioana's Corollary C (\emph{Orbit equivalence and Borel reducibility rigidity for profinite actions with spectral gap}, J. Eur. Math. Soc. 18 (2016), 2733--2784, \href{https://doi.org/10.4171/JEMS/652}{doi:10.4171/JEMS/652}) proves incomparability for distinct nonempty prime sets. Every matrix in the compact groups is included in Theorem~\ref{trans:exact}.

For treeability use $\operatorname{SL}_2(\Z)=C_4*_{C_2}C_6$ and the freeness of its
translation action. In each $C_2$-orbit connect the two elements and choose the smaller as
representative for a fixed Borel linear order. In each $C_4$-orbit connect its two
representatives; in each $C_6$-orbit connect the three representatives by a star about
their least member. These Borel edges connect the whole orbit. After collapse of the
$C_2$-edges, a cycle would yield a reduced alternating word from the factors returning to
the same $C_2$-coset, contrary to the normal form in the amalgam. This gives a Borel
treeing.
\end{proof}

\section{A bound from finitely many visible coordinates}\label{jump:sec}
For a standard Borel space of infinite sequences of reals, write $=^+$ for equality of
their ranges. Its second Friedman--Stanley jump $=^{++}$ compares countable families of
countable sets of reals by equality as families of sets. Both are Borel equivalence
relations. Write $\widehat B=\varprojlim_m B/mB$, with each countable quotient given its
discrete topology. A countable ring $A$ is separated for the congruences if
$\bigcap_{m\ge2}mA=0$. Residual finiteness implies this condition, since every finite ring
has positive characteristic. We use the standard coding of countable unital commutative
rings by their operations on $\N$.
\begin{theorem}\label{jump:finite}
Fix a finitely generated visible ring $B=\Z[b_1,\ldots,b_d]$. Consider all countable
congruence-separated rings $A$ admitting a map from $B$ which induces an isomorphism
$B/mB\to A/mA$ at every $m$. After forgetting the map, isomorphism on this Borel class is
Borel reducible to $=^{++}$. With the map retained it is reducible to $=^+$. When $B=\Z$,
the unmarked upper bound improves to $=^+$. There is no restriction on the generic
coordinate algebra.
\end{theorem}
\begin{proof}
An admissible tuple $a=(a_1,\ldots,a_d)$ in $A$ satisfies the relations of $B$ and induces
all the indicated quotient isomorphisms. This is a Borel test: relations, surjectivity and
injectivity are countable tests on elements and integer polynomials, and membership in
$mA$ is a countable existential test. Existence of a tuple is a countable union. For each
admissible tuple, send $h\in A$ to its unique compatible residues in $\widehat B$ using
that tuple.

At modulus $m$ search through a fixed enumeration of $B/mB$ for the unique residue
evaluating to $h\bmod mA$. These coordinates are Borel in the operations and the tuple.
The resulting map $\theta_a:A\to\widehat B$ is injective by separation. Its countable
image $D_a$ is a complete marked invariant; equality of images gives the isomorphism by
the two embeddings. The Polish space $\widehat B$ has a standard Borel code by reals.

The collection of $D_a$ over the countably many admissible tuples is unmarked-invariant.
If the two collections have even one member in common, the corresponding embeddings
identify the two rings. Enumerate all tuples, repeating the first admissible tuple in any
unused slots. This gives the claimed second-jump reduction, with just one image set in the
marked case. The unit determines the only possible marking by $\Z$.
\end{proof}

\begin{theorem}\label{jump:zero}
The bound $=^+$ for $B=\Z$ is sharp even among rigid, residually finite, flat normal
integral domains with fixed generic coordinate algebra $\Q[t_0,t_1,\dots]$ and fixed point
functor on every finite-type arithmetic ring. Their reductions are $\Z/m$ for all $m$, and
over $\widehat\Z$ their scalar extensions are mutually isomorphic. More strongly,
countably infinite subsets $S$ of Cantor space can be assigned models $A_S$ such that a
unital homomorphism $A_S\to A_T$ exists precisely when $S\subseteq T$, and it is unique.
The construction on enumerations is Borel.
\end{theorem}
\begin{proof}
Choose a continuous injection $r\mapsto\alpha(r)\in\widehat\Z$ such that at every prime
the images of any finitely many distinct inputs are algebraically independent over $\Q$.
Here is a direct simultaneous construction. At level $n$ of the binary tree refine the
residue cylinders of the parent nodes to two disjoint nonempty cylinders per parent. For
each of the first $n$ tests $(p,F)$, with $F$ a nonzero integral polynomial in finitely
many variables, require $F$ to be nonzero on every ordered tuple of distinct nodes of that
level of its arity.

Choose an integer in each cylinder simultaneously avoiding all these zero sets over $\Q$:
their product is a nonzero polynomial in distinct node variables and a product of infinite
arithmetic progressions is Zariski dense. Refine the cylinders through these choices
modulo sufficiently high powers of the tested primes to preserve nonvanishing in $\Z_p$,
and modulo $n!$ to obtain unique limits. Distinct branches eventually separate and every
fixed test is repeated. The construction is effective.

Inside $\widehat\Z_\Q$ put $C_S=\Q[\alpha(r):r\in S]$ and $A_S=C_S\cap\widehat\Z$.
Independence makes $C_S$ a polynomial ring, and $A_S/mA_S=\Z/m$ by subtracting the common
integral residue and dividing by $m$. Clearing denominators gives $(A_S)_\Q=C_S$. For a
finite list of generators and a cofinal factorial $m$, the shifted coordinates
$(\alpha(r)-s_{r,m})/m$, where $s_{r,m}$ represents the residue, generate a polynomial
stage.

Expansion around these residues, as in Theorem~\ref{cl:square}, identifies $A_S$ with the
union of the stages. It is normal, flat, and separated by maps to the cyclic finite rings.
After tensoring with $\widehat\Z$, the coordinatewise translations by $\alpha(r)$ turn all
the stages into the same homogeneous systems.

Every unital ring homomorphism between these models preserves the residues in $\Z/m$ and
hence is the inclusion of their images in $\widehat\Z$. By generic polynomial independence
$C_S\subseteq C_T$ implies $S\subseteq T$. The converse holds by construction. On a
finite-type ring $R$ of positive characteristic there is a unique point. If $R_\Q\ne0$,
take a finite-dimensional quotient of $R_\Q$ in which the unit survives, and a rational
linear functional taking its unit to $1$.

The image of $R$ under the functional lies in $\Z[1/N]$ for some $N$ by the
multiplication-table argument of Theorem~\ref{jets:one}. A lift would force the rational
functional value at any one generator to be $\alpha_p(r)$ at every $p\nmid N$,
contradicting transcendence. This proves the fixed-test assertion. A Borel code on an
enumeration of $S$ is obtained by testing polynomial integrality modulo its integer
denominator; use an enumeration without repetition. Equality of arbitrary countable ranges
reduces to equality of countably infinite ranges by adjoining a fixed disjoint infinite
sequence of tagged inputs. The lower bound follows.
\end{proof}

\begin{corollary}\label{jump:strict}
For every fixed finitely generated $B$, the unmarked equivalence relation of
Theorem~\ref{jump:finite} is strictly below $=^{++}$ under Borel reducibility.
\end{corollary}
\begin{proof}
We give the cardinal argument for the converse, in the spirit of potential Scott sentences
\cite{u-r-l}. Suppose $f$ were a Borel reduction from $=^{++}$. Work in the ground
universe $V$ and choose a forcing which makes $\mathcal P(\mathcal P(\R^V))$ countable.
For each ground family $\mathcal F\subseteq\mathcal P(\R^V)$ choose a name for an
enumeration by sequences of its now countable sets. Fixed padding and tags can distinguish
the empty or finite cases. Apply $f$ to this name and form $\mathcal D_{\mathcal
F}=\{D_a:a\text{ admissible}\}$ as in Theorem~\ref{jump:finite}.

In the product of two copies of the collapse, the two input enumerations code the same
ground family. The reduction property continues to hold: its failure for Borel equivalence
relations is a nonempty analytic counterexample set, and emptiness of such a set with a
ground Borel code is absolute. The images are thus isomorphic. The collection $\mathcal
D_{\mathcal F}$ computed in either intermediate generic extension remains unchanged in the
common extension: the underlying ring has universe $\N$, candidates for marks are finite
tuples, the admissibility test is arithmetical, and each marked residue sequence is
uniquely determined.

Therefore the left and right names for this collection are forced to agree. The
intersection lemma for mutually generic extensions puts the collection in the ground
universe. Equivalently, a name whose two interpretations are forced equal in product
forcing has a ground-model value.

Each member of $\mathcal D_{\mathcal F}$ is consequently a ground set of compatible
residue sequences, necessarily a subset of $\widehat B^V$. For different ground families
these nonempty collections are disjoint: in a common collapse extension one shared marked
image would give isomorphic output rings, contrary to the reduction. Choosing one member
of each collection in the ground universe injects $\mathcal P(\mathcal P(\R^V))$ into
$\mathcal P(\widehat B^V)$. Since $\widehat B^V$ has cardinality at most that of $\R^V$,
Cantor's theorem precludes this injection.
\end{proof}

\subsection{A second restriction from the generic function field}
A Borel equivalence relation is \emph{essentially countable} if it is Borel reducible to a
Borel equivalence relation with countable classes. The argument below uses the fraction
field of the arithmetic domain and applies even when reduction modulo integers fails to
separate its elements.
\begin{proposition}\label{field:count}
Abstract isomorphism of all countable characteristic-zero domains whose fraction fields
are finitely generated over $\Q$ is essentially countable. Moreover, if $B$ is an integral
domain containing $\Z$, and $B\subseteq A\subseteq B_\Q$ with every $B/mB\to A/mA$
injective, then $A=B$. This last assertion allows countably many visible polynomial
generators.
\end{proposition}
\begin{proof}
Code operations on $\N$. Fraction fields of domains and equality of rational expressions
have uniform Borel presentations by pairs with nonzero denominator. A finite tuple
generates the field precisely when every element is the value of a rational expression in
the tuple. This condition is Borel. There are countably many isomorphism types of finitely
generated fields over $\Q$: a tuple presents its generated algebra as the quotient of a
rational polynomial ring by a finitely generated prime ideal, and taking its fraction
field recovers the field.

Fix one countable representative $K_i$ of each type with a chosen generating tuple. In an
input field, test countably many tuples for generation and for exactly the same vanishing
rational polynomials as the tuple of $K_i$. Choose the first index and the first realizing
tuple, in fixed enumerations. Rational-expression evaluation now gives a Borel
identification with $K_i$. Record the image of $A$ as a subset of $K_i$.

Ring isomorphisms extend uniquely to fraction fields, and conversely an automorphism of
$K_i$ that takes one such subset onto the other restricts to a ring isomorphism. The group
$\operatorname{Aut}(K_i)$ is countable since the images of a finite generating tuple
determine each automorphism. Its orbit relation on subrings of $K_i$ is Borel with
countable classes. Take the countable disjoint union over $i$.

For the second assertion write any $a\in A$ as $b/m$ with $b\in B$. Then $b\in mA\cap
B=mB$, by the injectivity hypothesis. Dividing this equality in $B_\Q$ gives $a\in B$.
\end{proof}
In particular an unmarked classification Borel complete for countable structures is
impossible with a finitely generated function field. This bound and
Theorem~\ref{jump:finite} constrain different parts of a realization. Under congruence
separation the universal example must use an infinitely generated visible ring; it must
also escape every finitely generated function field. Once the visible ring is a countable
polynomial ring, the second assertion rules out relative generic dimension zero in the
particular case $A_\Q=B_\Q$.

\par\Needspace{8\baselineskip}
\begin{question}[Classification over a visible line]\label{q:visible}
For countable congruence-separated domains $A$ containing $\Z[x]$
with $\Z[x]/m\Z[x]\simeq A/mA$ via inclusion for all $m$, is
unmarked isomorphism Borel reducible to equality of countable
sets of reals? Does this already fail with fixed generic countable
affine space and fixed finite-type point functor $x_\Q=0$?
Corollary~\ref{jump:strict} places the relation strictly below
the next jump. Forgetting which element was $x$ is decisive here.
\end{question}

\section{Universality for isomorphism of countable structures at a single prime}\label{all:section}
For countably many visible and generic coordinates the classification reaches the maximal
complexity of isomorphism of countable structures. The arithmetic input may be confined to
one prime. We give the construction for prime $3$; any specified prime works after
relabelling the fixed prime sets.

\begin{theorem}\label{all:universal}
There is a uniform assignment $G\mapsto A_G$ from countable graphs to countable flat
normal integral $\Z$-algebras such that $A_G\cong A_H$ as abstract rings exactly when
$G\cong H$. The assignment is computable relative to the graph. In particular this
isomorphism relation is Borel complete for countable structures. Isomorphism on computable
inputs attains lightface $\Sigma^1_1$-completeness.
\begin{enumerate}
\item A common marked polynomial ring $B=\Z[s,x_v:v\in V]$ and a common generic polynomial algebra $C=B_\Q[t_l:l\in L]$ work for all graphs, with $V,L$ fixed countably infinite sets. Each $A_G$ is a filtered union of finite-dimensional polynomial rings over $\Z$, with $A_G\otimes\Q=C$ and $A_G/mA_G=B/mB$ canonically for every $m$.
\item For every finite-type $\Z$-algebra $R$ the marked point functor is the fixed subfunctor $\{(s,x)\in R\times R^V:s=0\text{ in }R\otimes\Q\}$, with a unique lift for each eligible assignment. On torsion-free rings this is the same coordinate hyperplane for all inputs, with countable polynomial coordinate algebra. It is an inverse limit of smooth finite-dimensional affine spaces. All models admit the normalized rank-three degree realization on the four-torus, uniformly relative to the input.
\item The subrings $A_G[1/3]\subset C$ are equal. At $3$ the arithmetic localizations $A_G\otimes\Z_{(3)}$ are mutually isomorphic over the visible base. The same holds after base change to $\widehat\Z$.
\item There is one computable set of primes of relative density one on which every nonzero regular function is detected by prime-field points for all sufficiently large primes. The proportion where a fixed function vanishes is $O(\log(p)/p)$ for the uniform product distribution on the visible coordinates.
\end{enumerate}
\end{theorem}

\begin{proof}
Use the computable graph-to-field functor of Miller, Poonen, Schoutens and Shlapentokh
\cite{mpss}; it preserves and reflects isomorphism, and its fields have characteristic
zero. We describe the rest of the construction for an arbitrary countably infinite
characteristic-zero field $K$ on a fixed underlying set $U=\N$. The visible variables
include $x_i$ for the elements $i\in U$. Take $L$ to consist of operation labels
$l=(+,i,j),(\cdot,i,j)$ and one further label $g$.

For every label include a distinct auxiliary visible variable $x_{z(l)}$. Thus $V=U\sqcup
z(L)$, in addition to the distinguished visible scalar $s$. All index sets are computable
and independent of the field operations. Every bijection of $U$ transports the labels and
auxiliary variables functorially, fixing $s$ and $g$. Define
\[
 f_{+,i,j}=x_i+x_j-x_{i+_Kj},\qquad
 f_{\cdot,i,j}=x_ix_j-x_{i\cdot_Kj},\qquad f_g=0 .
\]
Choose disjoint infinite computable sparse sets of primes $P_0,P_2$ away from $3$, with
$2\in P_0$. For instance partition the primes whose indices in the increasing enumeration
are powers of two, excluding $3$, into two infinite computable halves. Their union has
$O(1+\log k)$ primes among the first $k$. Let $D$ consist of all remaining primes except
$3$, and put $d_p=\lfloor\log_2 p\rfloor$.
At each prime define the formal value of $t_l$ by a polynomial $u_{l,p}$:
\[
\begin{array}{c|c}
p & u_{l,p}\\\hline
p\in P_0 &0\\
p=3&s f_l\\
p\in P_2&s\text{ for }l=g,\quad 0\text{ for operation labels}\\
p\in D& s x_{z(l)}^{d_p}.
\end{array}
\]
For each $l$ these local values define $u_l\in\widehat B=\varprojlim_m B/mB$ by polynomial
Chinese remaindering at the finitely many prime powers in $m$. Inside $C$ let $A_K$
consist of the rational polynomials $H(x,t)$ for which $H(x,u_p)\in\Z_p[s,x_v:v\in V]$ at
every prime $p$. Clearing a common denominator for $H$ makes this a finite computation,
using only the primes dividing that denominator. Thus membership is decidable from the
field operations.

In particular the rings form a Borel family in the space of subrings of the countable ring
$C$, and their atomic diagrams can be computed by enumerating these subrings in an
effective order. With the degree compiler this also produces countable prescriptions
uniformly.

For a direct presentation, let $C_n=(n+1)!$ and choose scalar-polynomial representatives
$s_{l,n}\in B$ for $u_l\bmod C_n$ all divisible by $s$, by the Chinese remainder theorem.
Include all generators $(t_l-s_{l,n})/C_n$. They generate $A_K$ over $B$: clear a
denominator $m$ of $H$, take $m\mid C_n$ and expand the finitely many participating $t_l$
around $s_{l,n}$. The constant polynomial $H(x,s_{l,n})$ is integral by the defining local
conditions, and every nonconstant term is integral in the displayed generators.

Each finite selection is in a stage generated by finitely many visible variables and
finitely many divided variables of a common depth. These stages are polynomial domains,
which proves flatness and normality by directed union. The finite congruence
identifications follow by evaluating these generators at the corresponding local tails.
Equivalently, for $a\in A_K$ choose $b\in B$ representing $a(x,u)\bmod m$; then
$(a-b)/m\in A_K$, and $mA_K\cap B=mB$. Every finite arithmetic fragment is solvable over
$\Z$ above arbitrary visible integers by choosing terminal values and substituting
backwards.

We verify the assertion on finite-type rings. Under a homomorphism to $R$, the relation
between $t_l$ and $s_{l,n}$ gives congruence modulo $C_n R$ for every $n$. If the guard
input $s$ survives in $R_\Q$, take a finite-dimensional $\Q$-algebra quotient and rational
linear functional $\lambda$ detecting it. Such quotients detect nonzero elements,
including nilpotents, by localization and Krull intersection at a maximal ideal.

On the image of $R$ the values of $\lambda$ lie in some $\Z[1/N]$, by clearing
denominators in a multiplication table and in finitely many algebra generators. Choose
$p\in P_0$ and $q\in P_2$ away from $N$. Applying the congruences to the guard $g$ gives
$\lambda(t_g)=0$ in $\Z_p$ and $\lambda(t_g)=\lambda(s)$ in $\Z_q$. Both equalities
concern rational numbers, a contradiction. Conversely, if $s$ belongs to
$J=\operatorname{Tor}_\Z R$, then every polynomial increment $(s_{l,n+1}-s_{l,n})/C_n$
evaluates in $J$.

This ideal has bounded exponent by Noetherianity. The successive divided variables
therefore have well-defined terminating tail sums in $R$, since the factorial products
kill $J$. Differences of possible tails are divisible by all positive integers in $R$.
They vanish locally at each maximal ideal by Krull intersection (all maximal residue
fields have finite characteristic), proving uniqueness.

The rings agree after inverting $3$, since all the defining evaluations agree away from
$3$; multiplying a polynomial by a sufficient power of $3$ clears its only remaining
denominator there. Over $\Z_{(3)}$ the only integral evaluation condition concerns $p=3$,
by clearing the remaining prime factors of the rational denominator. Translating $t_l$ by
the difference of the two integral polynomials $sf_l$ identifies these models.

Over $\widehat\Z$, the local difference is a polynomial per label, namely that same
difference times the idempotent supported at $3$. It gives a translation of the divided
systems over $\widehat\Z$: after shifting $t_l$, the discrepancy in each divided generator
is an integral polynomial because the undivided discrepancy vanishes modulo $C_n$. Flat
base change and the inverse translations give the asserted isomorphism.

It remains to recover $K$ from the abstract ring. The ideal
\[
 J_p=\Q\otimes_\Z\bigcap_{n\ge1} p^n A_K\quad\text{in }C
\]
is characteristic for each specified prime $p$. It is exactly the kernel of rational
polynomial evaluation $C\to\Q_p[s,x_v:v\in V]$ at $t_l=u_{l,p}$. Indeed a zero evaluation
makes any element of $A_K$ divisible by every $p^n$ there, since division by $p$ preserves
integrality at the other primes. A nonzero polynomial evaluation has a coefficient of
finite $p$-adic valuation, which bounds its divisibility. Clear denominators to pass to
$C$. Therefore $J_2=(t_l:l\in L)$ and $J_3=(t_l-sf_l:l\in L)$. With $I=(f_l:l\in L)\subset
\Q[x_i:i\in U]$, the intrinsic quotient $C/(J_2+J_3)$ has the presentation
\[
                       \Q[s,x_v:v\in V]/(sI).
\]
The operation equations give $\Q[x_i:i\in U]/I\simeq\Q\times K$: they present a nonunital
copy of $K$ inside its unitization. Explicitly $x_{0_K}=0$, additivity makes $i\mapsto
x_i$ rational-linear, and $x_{1_K}$ is an idempotent acting as the identity on the span of
the $x_i$. Evaluation $x_i\mapsto(0,i)$ verifies the decomposition. The ideal $I$ thus has
exactly two minimal primes with quotient rings $\Q$ and $K$.

After extension to the displayed polynomial ring, their intersection is still $I$, and
$(s)\cap I=sI$ because $s$ is a free polynomial variable over the quotient. The prime
$(s)$ is incomparable to both: neither contains $s$, and each contains a nonzero
polynomial in the $x_i$ alone. Consequently the three minimal prime quotients of the
intrinsic ring are polynomial algebras over $\Q,\Q,K$, respectively.

In any polynomial algebra over a field the field is recovered as the set of units together
with zero. The multiset $\{\Q,\Q,K\}$ therefore determines $K$ up to isomorphism,
including $K=\Q$. Conversely, a field isomorphism induces compatible permutations on all
variables and all labels, respecting every displayed local polynomial and therefore the
two rings.

For the detection bound, clear a denominator of a fixed nonzero $H\in C$ and write $M$ for
the total degree of its nonzero integer numerator. For all sufficiently large $p\in D$,
$d_p>M$, reduction preserves a nonzero coefficient and substituting $t_l=s x_{z(l)}^{d_p}$
keeps distinct monomials distinct. The exponent at $z(l)$ uniquely recovers the former
$t_l$ and $x_{z(l)}$ exponents by division with remainder by $d_p$, and subtracting the
sum of the recovered hidden exponents gives the original exponent of $s$.

The degree after substitution is at most $M(d_p+1)$. The elementary polynomial zero bound
over $\mathbb F_p$ gives the stated proportion. Finally graph isomorphism is Borel
complete for countable structures \cite{fri-stan} and is lightface $\Sigma^1_1$-complete
on computable presentations \cite[Theorem~1.3]{calvert-iso}. An isomorphism of computable
rings has a lightface analytic existence condition. The reduction from computable graphs
thus attains the matching upper bound (equivalently, work with indices within the given
class).
\end{proof}

\section{Recovering all maps between countable structures}\label{cat:sec}
The preceding field construction reconstructs an algebraic invariant from two
characteristic ideals. Miller, Poonen, Schoutens and Shlapentokh represent induced graph
embeddings by field homomorphisms \cite{mpss}. Here the source category includes arbitrary
relation-preserving maps, and the images are arithmetic domains subject to simultaneous
local and finite-type conditions. A marked ring morphism in the following theorem
preserves one specified element. As usual all homomorphisms are unital.
\begin{theorem}\label{cat:full}
Fix a countable relational language of finite arities. There is a fully faithful functor
from its structures on countably infinite sets, with relation-preserving maps, to
countable arithmetic domains with one distinguished element $h=s^2+w^2$. This element can
be taken as a single degree entry. Every \emph{unmarked} ring isomorphism between two
objects in its image automatically preserves $s,w$ and hence $h$.

The functor induces a homeomorphism of automorphism groups in the pointwise convergence
topologies. In a computable language the construction and the correspondence on maps are
computable relative to the input diagrams and maps.

All rings have the same countable affine generic fibre, the same marked affine reductions
modulo every integer, and the same marked functor $s_\Q=0$ on all finite-type arithmetic
rings. They are flat normal domains and filtered unions of finite-dimensional polynomial
rings. Their normalized rank-three mapping-degree presentations use the same four-torus.
They agree in a common ambient algebra after inverting $3$, are isomorphic over $\Z_{(3)}$
and become isomorphic over $\widehat\Z$. Every nonzero regular function is nonzero at some
$\mathbb F_p$-point for all sufficiently large $p$; the proportion of its zeros is
$O_H(\log p/p)$.
\end{theorem}
\begin{proof}
For a structure $M$ index the visible variables $x_i$ by the disjoint union of its
underlying set and the pairs $i=(j,\mathbf v)$ witnessing a true instance of a relation
symbol $j$. Adjoin a distinguished everywhere-true unary relation, which adds exactly one
label per vertex and imposes no new condition on maps. This allows a common numbering with
fixed vertex and witness sorts for structures on $\N$. For instance enumerate the true
witnesses in increasing order of their standard codes.

The index sets and all renumberings are effective relative to the diagram. Write
$B=\Z[s,x_i]$, and $C=B_\Q[w,t_i]$. If an isomorphism or a homomorphism on structures is
given, these labelled polynomial coordinates are transported by its action on vertices and
on each tuple.

The following assignments at primes define an evaluation $C\to(\widehat B)_\Q$. Use the
inverse image of $\widehat B$ for the arithmetic ring. At $2$ take $w=0$ and
$t_i=s\exp(4x_i)$. At $5$ take $w=s+s^2$ and $t_i=s\exp(25x_i)$. These exponentials have
coefficients tending to zero in the respective prime-adic topology, so give polynomial
residues at every finite precision. At $3$ put $w=0$ and prescribe
\[
 t_v=0\quad(v\text{ a vertex}),\qquad
 t_{(j,\mathbf v)}=s\left(c_j+\sum_{a=0}^{k_j-1}2^a x_{v_a}\right)
\]
for distinct positive integer codes $c_j$ for the relation symbols, of arities $k_j$. At
every remaining prime $p$ put $k_p=\lfloor\log_2 p\rfloor$ and set
\[
             w=s\alpha_p,\qquad t_i=s x_i^{k_p},
\]
where $\alpha_p\in\Z_p$ is computable, transcendental over $\Q$, and congruent to $k_p$
modulo $p$. Such a number is obtained by enumerating all nonzero integer polynomials and
refining a nested residue cylinder in $k_p+p\Z_p$ to avoid the next polynomial's zeros. An
integer in the current cylinder at which the polynomial is nonzero determines a
sufficiently fine subcylinder by its valuation. Require the modulus to tend to infinity.

The formal evaluations, membership of a rational polynomial after clearing its
denominator, and the polynomial-stage presentation are now uniformly computable. The
construction of Theorem~\ref{all:universal} gives flatness, normality and the congruence
formula. Each residue representative of a hidden variable can be chosen divisible by $s$.
Thus every finite-type visible tuple with torsion $s$ lifts uniquely by terminating tail
sums.

If $s$ survives rationalization, apply a detecting rational linear functional as in
Theorem~\ref{jets:one} to $w=s\alpha_p$ at one good prime outside its finite set of
denominators. This contradicts transcendence. The localization and profinite base-change
assertions follow by the translations supported at $3$ in Theorem~\ref{all:universal},
since only the polynomials at that prime depend on the structure.

First consider any homomorphism that fixes $s,w$. Write $F_i,H_i\in C$ for the generic
images of source $x_i,t_i$ in the target variables. The identifications at a prime commute
with the induced map on completed rings, by compatibility of reductions at all powers of
that prime. At a good prime they give an identity evaluated at $w=s\alpha_p$ and $t_j=s
x_j^{k_p}$. Substitution $w=s\alpha_p$ on $\Q[s,w,x_j]$ is injective by transcendence.
With $k=k_p$ and $D_k$ denoting only $t_j\mapsto sx_j^k$, this proves
\[
                       D_k H_i=s(D_k F_i)^k
                   \quad\text{in }\Q[s,w,x_j].
\]
All sufficiently large integers $k$ occur, by Bertrand's postulate. Work first over
$L=\Q(s,w)$. For any fixed polynomial in $x,t$, different exponent pairs $(a,b)$ give
distinct exponents $a+kb$ at every sufficiently large $k$ because each coordinate of $a$
is bounded. If $F_i$ involves any $t_j$, its substituted degree in $x$ grows at least
linearly in $k$. The degree of the right side grows at least quadratically, and the degree
of the left side is $O(k)$. Hence $F_i\in L[x]$.

If $F_i$ contains two or more monomials, specialize its finitely many $x_j$ to positive
powers of one variable with exponents separating its support. The resulting polynomial has
a nonzero root over an algebraic closure of $L$. Its $k$th power has multiplicity at least
$k$ at that root, while the specialized left side has at most the fixed number of
monomials of $H_i$. A nonzero polynomial with $h$ terms has multiplicity at most $h-1$ at
a nonzero root in characteristic zero, by applying the first $h$ Euler derivatives and the
Vandermonde determinant of its exponents. This contradiction shows $F_i=0$ or $F_i=c x^b$
with $c\in\Q[s,w]\setminus\{0\}$.

In the zero case $H_i=0$ by separation of exponents. Otherwise the same separation, now
compared with the single exponent $kb$ for all large $k$, gives $H_i=h(s,w)t^b$. Comparing
two consecutive $k$ in $h s^{|b|}=s c^k$ gives $c=1$. Polynomiality of $h$ forces
$|b|\le1$. Thus the only possibilities for $(F_i,H_i)$ are $(0,0)$, $(1,s)$ and
$(x_j,t_j)$. At the prime $2$ the first two would respectively give $0=s$ and $s=s\exp(4)$
in the completed visible ring. The latter equality fails since $v_2(\exp(4)-1)=2$, as
follows by comparing the first term with all higher terms. Consequently every index is
sent to a single index, with its two coordinates transported together.

At $3$ the zero graph of a vertex and the positive constant code of a relation distinguish
the two sorts. For a true source tuple, equality of the constant codes identifies the
relation symbol. Equality of the coefficients of every target vertex variable identifies
the set of positions sent to that vertex by uniqueness of the binary expansion. This works
also for repeated vertices or noninjective maps. A nullary relation is identified by its
code.

Hence a homomorphism fixing $s,w$ comes from precisely one relation-preserving map of
structures. Conversely such a map preserves every prescribed local evaluation, including
restricted series, and hence restricts to a ring homomorphism. These constructions respect
identities and composition.

The two intrinsic ideals controlling the mark are
\[
 \left(\bigcap_{r\ge1}2^r A\right)_\Q=(w),\qquad
 \left(\bigcap_{r\ge1}5^r A\right)_\Q=(w-s-s^2).
\]
After clearing denominators these are the kernels of formal evaluation.
There are no further relations: the $\exp(p^2 x_i)$ are algebraically
independent over the rational function field in $s$ and the $x_j$.
Indeed, clear denominators and group the exponentials by their
exponents $a$ in one variable. The operators $(\partial_{x_i}-a)^N$
kill the corresponding polynomial multiples for $N$ large and are
injective on every other exponent. Repeat in each variable.

For a map preserving $h$, the generic images $S,W$ satisfy
$S^2+W^2=s^2+w^2$. Leading squares cannot cancel over $\Q$, and
restriction to $s=w=0$ forces both forms to vanish there. They thus
give a rational orthogonal matrix. Every morphism preserves prime-power
divisibility, so $W=cw$, $S=as$ with $a,c=\pm1$ by the first ideal.
Reducing modulo the second gives
\[
 c(s+s^2)=as+s^2,
\]
hence $a=c=1$. This proves the morphism assertion. Adding the gate
output $h$ preserves the coordinate algebra.

An abstract isomorphism must identify each characteristic ideal. Its generic coordinate
images $W,S$ then satisfy
\[
 W=cw,\qquad S+S^2=(c-e)w+e(s+s^2),\qquad c,e\in\Q^\times .
\]
Comparison of degrees first in $w$ and then in each other variable except $s$ forces $c=e$
and $S\in\Q[s]$. Coefficient comparison gives $c=1$ and $S=s$ or $S=-1-s$. The latter
sends an integral point over $s=0$ to a forbidden visible value. Hence $W=w,S=s$, which
proves the assertion for all unmarked isomorphisms. Pointwise convergence is preserved in
both directions: each ring element uses finitely many indices, each tuple label depends on
finitely many vertices, and the vertex images can be read directly on the displayed
elements $x_v$. On computable presentations these readings and substitutions are effective
in the proposed map.

Finally, for nonzero $H\in C$ clear denominators. First substitute $w=us$ with $u$ an
indeterminate, then $t_i=sx_i^k$. For large $k$, the distinct pairs of visible and hidden
exponent vectors produce distinct exponents by separation. At least one resulting
coefficient in $s$ is a fixed nonzero integer polynomial in $u$ (up to a fixed shift of
its $s$-degree). Its value at $u=k$ is eventually nonzero, of size $O_H((1+k)^{\deg_w
H})$. For $k=k_p$ this is less than $p$ for large $p$. The reduced substitution thus
leaves a nonzero polynomial over $\mathbb F_p$ of degree $O_H(\log p)$ in the visible
variables. The polynomial zero bound proves the assertion.
\end{proof}

\begin{corollary}\label{cat:consequences}
In the single arithmetic family of Theorem~\ref{cat:full}, all closed subgroups of
$S_\infty$ occur, up to topological isomorphism, as unmarked ring automorphism groups.
There is one computable domain $A_*$ such that recognition of its isomorphism class among
computable inputs is lightface $\Sigma^1_1$-complete. On any two computable input
presentations the Turing degrees of the isomorphisms agree with the degrees of the
corresponding ring isomorphisms.
\end{corollary}
\begin{proof}
Use a fixed countable language with infinitely many relation symbols of every positive
arity. A closed subgroup of $S_\infty$ is the automorphism group of its orbit relations on
finite tuples: a permutation preserving them agrees on every finite set with a group
element, and closedness puts it in the group. Unused predicates can be empty. For $A_*$
apply the theorem to a computable Harrison linear ordering, using just one binary relation.

By strong computable approximability, for every lightface $\Sigma^1_1$ set there is a
uniformly computable sequence of structures isomorphic to the Harrison order precisely on
that set \cite{scott-harrison}. The assignment preserves computability and reflects
isomorphism. The upper bound is the existence of a bijection of the given countable
operation tables. The last assertion follows from the two uniform procedures on maps in
the proof.

One marking is minimal for full faithfulness on all homomorphisms under this arithmetic
profile. Every such domain has an integral point, hence an endomorphism factoring through
$\Z$ distinct from the identity on its nonconstant generic ring. The countable relational
structure having a separate singleton predicate for each vertex has only the identity
endomorphism.
\end{proof}

\begin{proposition}\label{cat:theory}
Let $B=\Z[s,x_0,x_1,\ldots]$ denote the common visible ring. With parameters from $B$,
every unmarked arithmetic domain $A$ of Theorem~\ref{cat:full} satisfies exactly the same
universal-existential first-order sentences as $B$, and exactly the same
existential-universal sentences. Here each quantifier block can be any finite tuple and
its matrix is any quantifier-free ring formula.
\end{proposition}
\begin{proof}
A polynomial ring $D$ over $\Z$ is existentially closed in a polynomial extension of
itself. Indeed, write the quantifier-free matrix in disjunctive normal form and keep a
conjunction witnessed by a finite tuple of polynomials in the new variables. Its equations
are polynomial identities. Multiply its finitely many nonzero polynomial values, and
specialize the new variables to integers avoiding the zero set of this product. Such a
specialization exists by induction on the number of variables since $D$ is a domain of
characteristic zero. The specialized tuple still witnesses that conjunction. The same
argument works with no inequations.

Every finite tuple of $A$ lies in a polynomial ring over $B$ inside $A$: choose a common
depth and only the finitely many divided variables used. Thus $B$ is existentially closed
in $A$. If a universal-existential sentence with visible parameters holds in $A$, take its
universal tuple in $B$ and specialize an existential witness back to $B$.

Conversely assume the sentence holds in $B$, and fix its universal tuple in $A$. Take a
polynomial stage as above and retain only the finitely many visible generators needed for
this tuple and the parameters. This gives a finite polynomial subring $D$ containing them.
Embed $D$ as a coordinate polynomial subring of $B$, fixing the visible generators used,
by assigning a fresh visible indeterminate to each divided generator. The image is
existentially closed in $B$ by the first paragraph. The sentence in $B$ thus gives
witnesses in the image of $D$. Pull them back to $D\subseteq A$. Negation gives the
assertion with the opposite prefix.
\end{proof}

\begin{corollary}\label{fo:three}
One parameter-free three-block sentence of the form $\exists\forall\exists$ in the ring
language holds in every ring of Theorems~\ref{cat:full} and~\ref{all:universal} and fails
in the visible polynomial ring. Thus three alternating quantifier blocks are optimal for
this distinction.
\end{corollary}
\begin{proof}
Take a Diophantine definition with integer coefficients of $\Z$ in $\Z[T]$, as in
Davis--Putnam and Prunescu \cite[Theorem 3.1]{fo:pru}. The same formula defines $\Z$ in
each finite polynomial stage. Witnesses for an integer specialize at $T=0$ to integer
witnesses. If a nonconstant polynomial in finitely many variables had witnesses,
substituting sufficiently widely spaced powers of $T$ would preserve nonconstancy of that
polynomial and all the witness equations.

This contradicts the univariate definition. Any finite tuple in our domain lies in a
polynomial stage, so the formula works throughout the union, as well as in $B$. The
recursively enumerable set $\{2^n:n\ge0\}$ is existentially definable in $\Z$ by the
Davis--Putnam--Robinson--Matiyasevich theorem (represent natural numbers by sums of four
squares). Relativize these existential quantifiers to the existentially defined integers
and absorb all witnesses into a tuple $v$, obtaining a quantifier-free certificate
$P(d,v)$ for positive powers including $1$. The desired sentence is
\[
 \exists a\,\bigl(a\ne0\ \land\ \forall d,v\ \exists z\ (\neg P(d,v)\ \lor\ a=dz)\bigr).
\]
In each arithmetic domain $w$ is nonzero and divisible by every power of two by its zero
evaluation at $2$. The element $t_g$ serves the same purpose in
Theorem~\ref{all:universal}. In $B$ a polynomial divisible by all these powers has every
integer coefficient zero.
\end{proof}

\begin{theorem}\label{fo:spectrum}
For the arithmetic models $A_K$ of Theorem~\ref{all:universal} made from arbitrary
countable fields of characteristic zero, the field $K$ admits a uniform parameter-free
first-order interpretation in the unmarked ring $A_K$. In particular, there are ring
sentences $\sigma_\ell$ indexed effectively by the rational primes such that every
prescribed subset of the primes occurs as $\{\ell:A_K\models\sigma_\ell\}$.

These give continuum many distinct complete theories with the same universal-existential
and existential-universal theory as the visible polynomial ring, also over visible
parameters. They have the same arithmetic point functor, all the same marked congruences,
and agree as subrings after inverting $3$.
\end{theorem}
\begin{proof}
We first give a uniform parameter-free existential definition of the rational integers in
any intermediate ring $\Z\subset A\subset C=\Q[X_i:i\in I]$ satisfying $A\cap\Q=\Z$. In
particular it applies to the visible ring and to all the present models. Use the
projective cubic
\[
E:\quad Y^2Z=X^3-2Z^3,\qquad O=[0:1:0].
\]
Declare that $d=0$, or that there are $x,y,z$ satisfying this cubic for which $z\ne0$,
$d\mid z$ and $Ax+Ay+Az=A$. All three conditions are existential. By properness and
Riemann--Hurwitz, a rational map from the projective line to an elliptic curve is constant
in characteristic zero. Applying this one variable at a time gives $E(\Q(X_i:i\in
I))=E(\Q)$, since any point involves only finitely many variables.

The unimodular triple is thus a scalar multiple of a primitive integer triple. An integral
B\'ezout identity for the latter shows that this scalar belongs to $A$, and unimodularity
of the former makes it a unit. Units of $A$ lie in $\Q^\times$ since $A\subset C$, so they
are $\pm1$. Consequently $z$ is a nonzero integer. Both factors of a nonzero integer in
$C$ are rational constants, and hence $d\in\Z$.

Conversely $P=[3:5:1]$ has infinite order by Nagell--Lutz, since $25$ does not divide
$4\cdot0^3+27(-2)^2=108$. For a nonzero integer $d$ and every $p\mid d$, choose a
neighbourhood of $O$ in $E(\Q_p)$ on which the coordinate $Y$ is a $p$-adic unit in
normalized coordinates and $Z/Y\in p^{v_p(d)}\Z_p$. In the compact group $\prod_{p\mid
d}E(\Q_p)$, positive multiples of $P$ return to every neighbourhood of the identity.

Indeed differences of two distinct positive multiples in a sufficiently small common
neighbourhood lie in the prescribed identity neighbourhood. No such nonzero multiple
equals $O$. Its primitive integral projective coordinates therefore have nonzero $z$
divisible by $d$. The cases $d=\pm1$ also follow from $P$. This proves the definition of
$\Z$.

We may now interpret $C=\Q\otimes A_K$ by fractions with nonzero integer denominators and
distinguish its canonical rational subfield. For each fixed prime $p$ the set of positive
powers including $1$ of $p$ is definable in the interpreted integers, for example by
positivity and the condition that every prime divisor be $p$. The ideal
$\bigcap_{n\ge1}p^nA_K$ is consequently first-order definable by divisibility by each such
power. Its extension $J_p$ in $C$ consists of the fractions with numerator in that ideal.
The sum $J_2+J_3$ and the ring $D=C/(J_2+J_3)$ are therefore uniformly interpretable.

By Theorem~\ref{all:universal}, $D$ is reduced with exactly three minimal primes. The
corresponding component rings are polynomial algebras over $\Q,\Q,K$. In a reduced ring
with finitely many incomparable minimal primes $P_i$, each $P_i$ is the annihilator of a
nonzero element: multiply, for each $j\ne i$, an element of $P_j\setminus P_i$. Conversely
the annihilator of a nonzero $a$ is the intersection of the minimal primes omitting $a$,
so a prime annihilator is one of the minimal primes.

Primality of $\operatorname{Ann}(a)$ is first-order in $a$. In its quotient the units
together with zero form its coefficient field. The interpreted copy of $\Q$ maps
canonically and injectively to every component. When $K\ne\Q$ up to isomorphism, exactly
one minimal prime has a quotient with a unit outside the image of that copy. This
condition defines that prime as an ideal without parameters: take the union of the
annihilators fulfilling the condition, all of which are that single ideal.

The units together with zero of the resulting quotient interpret $K$. When no such
annihilator exists, $K\simeq\Q$, and the canonical rational field supplies the
interpretation. The two definable cases give one uniform interpretation by disjointly
tagging their domains.

Take $K_S=\Q(\sqrt{p}:p\in S)$ and translate the field sentence $\exists u\,(u^2=\ell)$
through the interpretation. A finite multiquadratic extension generated by square roots of
distinct primes has as its quadratic subfields precisely those generated by square roots
of nonempty products of these primes, by its independent sign automorphisms and the
index-two subgroups. Independence of these square classes follows from their prime
valuations.

Each element of $K_S$ lies in such a finite extension, giving the prescribed pattern.
Finally the proof of Theorem~\ref{cat:theory} uses only that every finite set is contained
in a polynomial stage over the visible ring, with independent divided coordinates. The
presentation in Theorem~\ref{all:universal} has these same polynomial stages. Its point,
congruence and localization assertions apply to every $K_S$.
\end{proof}

\begin{lemma}\label{fo:rigid-pair}
There is a fixed countable finitary relational language in which, for every countable
ordinal $\alpha$, there are countably infinite structures $D_0\subsetneq D_1$ agreeing on
every $L_{\omega_1\omega}$ sentence of quantifier rank at most $\alpha$, with
\[
 \operatorname{Hom}(D_i,D_j)=
 \begin{cases}
 \{\text{inclusion}\},&i\le j,\\
 \varnothing,&i>j .
 \end{cases}
\]
Here inclusion for $i=j$ means the identity.
\end{lemma}
\begin{proof}
Use two countable lists of unary predicates, one for levels and one for the individual
natural numbers, and two binary predicates $I,J$. The language is fixed before $\alpha$ is
chosen.

For tuples of equal length let $\sim_0$ mean agreement on all atomic formulas. At a
successor stage require agreement at the preceding stage and the ability to match each
one-point extension on either side by an equivalent extension at that preceding stage. At
a limit take the intersection. Rank-$\xi$ equivalence implies agreement on all infinitary
formulas of quantifier rank at most $\xi$, by induction on formulas. Uniform bounds on the
number of rank-$\xi$ types of finite tuples in all structures of a fixed countable
relational language are
\[
 \lambda_0=2^{\aleph_0},\qquad
 \lambda_{\xi+1}=2^{\lambda_\xi},\qquad
 \lambda_\delta=2^{\sup_{\xi<\delta}\lambda_\xi}\quad(\delta>0\text{ a limit}).
\]
Indeed the atomic type is a subset of a countable set, the successor type is determined by
the previous type together with the set of types of one-point extensions, and a limit type
by the list of previous types. Countably many arities fit the same bounds. For every
countable $\alpha$ one has $\lambda_\alpha<\beth_{\omega_1}$, by induction. These bounds
are independent of the interpretation and enumeration of the level predicates.

Form disjoint tagged sets $W_0=\mathbb N$ and
\[
 W_\delta=\mathcal P\!\left(\bigsqcup_{\xi<\delta}W_\xi\right)
 \qquad (0<\delta<\omega_1),
\]
where the power sets carry the tags of their levels. Their sizes dominate $\beth_\delta$
at every level, by induction from $\beth_0=\aleph_0$. Choose a countable $\gamma>0$ with
$|W_\gamma|>\lambda_\alpha$. Assign distinct level predicates to the levels through
$\gamma$, leaving unused predicates empty. Name every element of $W_0$ by its unary
singleton. For $z$ of strictly lower level than $u$, let $I(z,u)$ or $J(z,u)$ hold
according as $z$ belongs to the subset coded by $u$ or does not belong to it. Both
relations are false on all other pairs.

Keep every level below $\gamma$ fixed and let the top level range over a strictly
increasing well-ordered chain of subsets of $W_\gamma$ of length $\lambda_\alpha^+$.
Initial segments of an injection of $\lambda_\alpha^+$ into $W_\gamma$ give such a chain.
Two of the resulting structures $A\subsetneq B$ have the same rank-$\alpha$ type of the
empty tuple. Their entire difference lies in the highest level.

Expand $B$ by a predicate for $A$, a constant $b\in B\setminus A$, and predicates
$R_{\xi,n}$, for $\xi\le\alpha$ and $n<\omega$, on a pair of $n$-tuples. Interpret them by
$\bar a\in A^n$, $\bar d\in B^n$ and $(A,\bar a)\sim_\xi(B,\bar d)$. The empty tuple can
equivalently be handled by a sentence. Take a countable elementary substructure $H$ of
this expansion, and let $D_1$ be its original-language reduct and $D_0$ the induced
substructure on $H\cap A$.

Both contain the whole ground level by the named singletons. Their lower levels agree, and
$b$ belongs only to $D_1$. On tuples in $H$, membership in $R_{\xi,n}$ implies rank-$\xi$
equivalence between the two countable reducts. For rank zero this follows from the induced
atomic diagrams. At rank $\eta+1$, the implication to $R_{\eta,n}$ and the two one-point
extension conditions are first-order assertions in the expansion: each new point in $A$
has a matching point in $B$ with the extended tuples in $R_{\eta,n+1}$, and conversely.
Elementarity supplies these witnesses inside $H$. At a limit, each implication to a
smaller rank is first-order. Induction and the original comparison of the empty tuples now
give $D_0\sim_\alpha D_1$.

In every positive level of $D_1$ distinct members have distinct membership traces on the
lower levels. For each level this transfers by elementarity from the first-order assertion
that two distinct members have a witness $z$ at which their $I$-relations differ. Such a
witness necessarily has lower level. The same distinction holds for members of $D_0$,
since its lower levels coincide with those in $D_1$.

A homomorphism in either direction fixes the ground singletons. If it fixes the preceding
levels, then preservation of both $I$ and $J$ fixes the entire lower membership trace of
every point in the next level considered. Transfinite induction therefore fixes every
common point. At the top, the trace of each source point requires its identical point as
image in the larger structure. Consequently a homomorphism exists exactly when the source
top is contained in the target top, and then inclusion is the only one.
\end{proof}

\subsection{Full faithfulness inside one complete first-order theory}
\begin{theorem}\label{fo:one}
Fix a countable finitary relational language and a countable set $\Phi$ of
$L_{\omega_1\omega}$ sentences of rings with one named element. There is a Borel
construction taking each countably infinite structure $M$ to a ring of
Theorem~\ref{cat:full} such that all the outputs agree on every member of $\Phi$. Every
relation-preserving map $M\to N$ corresponds bijectively and functorially to a ring
homomorphism preserving the one degree $h$.

Every abstract ring isomorphism automatically preserves $h$. The induced maps on
automorphism groups are topological isomorphisms. In particular there is one complete
first-order ring theory, even with $h$ named, containing a Borel-complete classification
by isomorphism with the prescribed arithmetic data. For a single fixed input language it
contains all closed subgroups of $S_\infty$ as automorphism groups of these domains.
\end{theorem}
\begin{proof}
Fix an auxiliary countable relational language for the following structures. There is one
sort of vertices, a sort for the ordered tuples of each relation symbol, incidence
predicates recording each position, and a fibre of elements attached to each tuple. A
membership predicate records the tuple for each fibre element. On each fibre put the fixed
relational language of Lemma~\ref{fo:rigid-pair}. Its relations hold only on elements of
that one fibre; repeated images of different tuples are permitted. Every possible tuple
occurs, including the empty tuple at an arity-zero symbol.

Apply Theorem~\ref{cat:full} in this fixed auxiliary language, before choosing any fibre
orders. For each sentence of $\Phi$, satisfaction in the resulting marked ring is an
isomorphism-invariant Borel condition on the input structures. Satisfaction of a fixed
infinitary sentence is Borel by induction on its syntax. By the L\'opez-Escobar theorem
\cite{fo:le} each pullback is expressed by an $L_{\omega_1\omega}$ sentence of the
auxiliary language. Choose a countable ordinal $\alpha>0$ above all their quantifier ranks.

Choose $D_0,D_1$ from Lemma~\ref{fo:rigid-pair} for this $\alpha$. Attach $D_1$ to a true
tuple and $D_0$ to a false tuple. The construction on structures on $\N$ is Borel: fix
presentations of the two countable decorations, label elements by their tuple and their
internal index, and use a fixed enumeration of the sorts. Every homomorphism of decorated
structures induces a function on vertices. The incidence predicates force the image of
each tuple to be the tuple of the images in their prescribed order.

A homomorphism on its fibre exists precisely when the truth value can be carried forward,
and the lemma makes that fibre map unique. Thus every relation-preserving map extends in
exactly one way. Fibre predicates relate only elements of that fibre, so this applies
equally to maps identifying vertices, and to repeated vertices in a relation. It also
handles nullary symbols. Unique extension respects composition.

An arbitrary bijection of underlying vertex sets identifies the incidence structures when
the decorations are forgotten. With this bijection fixed, compare the decorated structures
by back-and-forth of rank $\alpha$. In each pair of corresponding fibres start with the
local rank-$\alpha$ equivalence from the lemma. A move choosing an element of a fibre uses
only its own one-point extension property. All other local comparisons can be restricted
to the lower remaining rank.

Moves on the vertex and tuple sorts use the fixed bijection. The union of the finite
partial maps respects all the predicates, since there are no internal predicates relating
different fibres. Induction gives agreement at rank $\alpha$, so all the resulting marked
rings take the same truth values on $\Phi$.

The composite is fully faithful, and every unmarked ring isomorphism belongs to this
correspondence by Theorem~\ref{cat:full}. The image of any individual fibre element under
an automorphism is determined by the finite tuple to which it belongs. Restriction
recovers the vertex action. Hence the induced bijections on automorphism groups and their
inverses are continuous. Taking $\Phi$ to consist of all first-order sentences gives the
complete theory.

Graph isomorphism is Borel complete \cite{fri-stan}. In one universal countable language,
graphs can be encoded by a binary predicate and unused empty relations, and all closed
subgroups can be realized by the orbit predicates used in
Corollary~\ref{cat:consequences}. This argument chooses the ordinal after the fragment; no
computability claim about this choice is needed.
\end{proof}

\begin{corollary}\label{fo:monoids}
In one complete theory of rings with the degree $h$ named, every closed transformation
monoid on $\mathbb N$ occurs as the topological monoid of endomorphisms of one of these
arithmetic domains. Every category with countably many objects and morphisms admits a full
and faithful functor to this same category of domains.
\end{corollary}
\begin{proof}
Work in a fixed countable relational language having infinitely many predicates of every
positive finite arity. For a closed monoid $P\subseteq\mathbb N^{\mathbb N}$ containing
the identity, use a separate relation $P\bar a$ for every finite tuple $\bar a$. A
function preserving these agrees on each finite tuple with a member of $P$, hence belongs
to $P$ by closedness. Conversely each member preserves every displayed relation by
composition.

In the construction the image of each ring element depends on finitely many vertex images,
and the latter are read back on the vertex variables. This proves the topological
statement for all endomorphisms. For a countable category use the presheaves
$\operatorname{Hom}(-,X)$. A unary predicate names the sort for each source object and a
binary predicate gives the graph of precomposition by each arrow. Add a disjoint countably
infinite set of individually named points so that all structures are countably infinite.

All homomorphisms between these relational structures are natural transformations. The
Yoneda lemma identifies them with the arrows $X\to Y$. The unused predicates are empty, so
a single input language and hence a single complete ring theory work for all choices.
\end{proof}

\begin{corollary}\label{cat:selector}
There is one computable rank-three degree prescription with an integer parameter in a
single entry and a fixed parameter value $e_*$ such that
\[
           \{e\ge0:A_e\cong A_{e_*}\text{ as unmarked rings}\}
\]
is lightface $\Sigma^1_1$-complete. Every fibre has the common generic scheme, marked
congruence schemes and finite-type point functor of Theorem~\ref{cat:full}. The single
degree marking for its morphisms may be retained.
\end{corollary}
\begin{proof}
Take one fixed lightface $\Sigma^1_1$-complete set and the associated uniformly computable
sequence of linear orders from the Harrison construction. Insert a known copy of the
Harrison order in slot $0$. At every hidden coordinate $l$ their arithmetic models give
uniformly computable formal parameters $u_{l,e}\in\widehat B$. Choose integers $C_0=1$,
$C_i\mid C_{i+1}$ with each tail cofinal for divisibility, for instance $C_i=(i+1)!$, and
put $D_i=i!C_i$. Using polynomial lifts of successive residues, write $u_{l,e}=\sum_iD_i
d_{l,e,i}$ with $d_{l,e,i}\in B$ effectively. For $0\le a\le i$ put
\[
  P_{a,i}(v)=(-1)^{i-a}\binom ia\prod_{0\le b\le i,\ b\ne a}(v-b).
\]
Its value at $0\le e\le i$ is $i!\,\delta_{ae}$. Use a register
$z_{l,i}=(C_{i+1}/C_i)z_{l,i+1}+\sum_{a\le i}P_{a,i}(v)d_{l,a,i}$ and prescribe $v=e$. The
forced profinite value of $z_{l,0}$ is $u_{l,e}+H_{l,e}$, where the integral polynomial
$H_{l,e}$ is the difference of the two sums over $i<e$. Translating each initial
coordinate by its $H_{l,e}$ identifies the arithmetic models, by the divided-coordinate
presentation.

The guards $s,w$ are common to all inputs, so their original presentations can be used
directly, preserving $h$. Each circuit has finitely many inputs and the same degree
compiler works with the single parameter slot. The index $0$ and the uniformly shifted
sequence give the hardness claim; existence of an isomorphism of computably presented
countable rings is lightface analytic.
\end{proof}

\subsection{A computable functor into one complete theory}

\begin{theorem}\label{freeze:effective}
There is one complete theory $T$ of rings with the degree $h$ named with the following
property. For every computable relational language of finite arities, the functor on
countable structures and all their homomorphisms in Theorem~\ref{fo:one} can be chosen
computable relative to the input diagrams and maps, with image in $T$. Restriction is also
computable on the corresponding Hom sets, and unmarked isomorphisms on the image
correspond to input isomorphisms.

Every finite number of back-and-forth moves, with an arbitrary finite tuple permitted at
each move, can be matched between any two image rings. The matching strategies are uniform
relative to the two diagrams. The complete theory $T$ has Turing degree $\mathbf
0^{(\omega)}$.
\end{theorem}

\begin{proof}
Use the fixed computable language with a relation for each pair of an arity and a symbol
number. For a computable relational signature use the predicate indexed by the arity and
the original symbol code, leaving unused predicates empty. This assignment is effective
for the language and preserves all homomorphisms. We replace the fibres of
Lemma~\ref{fo:rigid-pair} by one computable pair.

Write $2^n$ for the binary words of length $n$. Take countably infinite levels $L_n$,
$n\ge0$. Each $x\in L_n$ receives a function $d_x:2^n\to\{0,1\}$. Between adjacent levels
put a binary incidence with two named relations, one for each possible bit. Require that
for each $n$, each prescribed $d_x$, and each finite set of prescribed incidence bits to
$L_{n-1}\cup L_{n+1}$, infinitely many $x\in L_n$ realize the prescription.

Omit $L_{-1}$. A computable presentation is obtained by repeating every finite request at
arbitrarily late stages. Add a fresh vertex when its prescribed neighbours have appeared,
assign the requested bits to those neighbours and give all other older neighbours bit
zero. Repeat also the requests with empty sets of neighbours. The levels are named, and
each point of $L_0$ has its own unary predicate. The functions $d_x$ are construction data.

Add a named top sort. Its elements in $P_0$ are the eventually zero paths in $2^{\mathbb
N}$, and in $P_1$ they are these same paths together with $111\cdots$. Use the unique
finite-support codes for eventually zero paths and a separate code for the new path. The
incidence bit between $x\in L_n$ and a top path $a$ is $d_x(a\restriction n)$, again
recorded by one of two positive relations. These are computable structures with computable
inclusion.

A homomorphism fixes $L_0$ pointwise. Two distinct points in $L_n$, $n>0$, have different
incidences to some point in $L_{n-1}$ by the extension requirement on the lower level.
Induction fixes all finite levels. Distinct paths are separated at a finite level by some
$d_x$, so each path must map to itself. Thus the only maps within or upwards between the
fibres are the inclusions, and a downward map cannot exist.

\par\medskip\noindent\begin{minipage}{\linewidth}\small
\begin{minipage}[c]{.40\linewidth}\centering
\begin{tabular}{c@{\quad}cc}\toprule
source $\backslash$ target & $P_0$ & $P_1$\\\midrule
$P_0$ & $\id$ & inclusion\\
$P_1$ & $\varnothing$ & $\id$\\\bottomrule
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[c]{.57\linewidth}
\textbf{The two fibres of a relation bit.} Here $P_0$ and $P_1$ agree at each finite stage of the back-and-forth comparison. The missing arrow is exactly the forbidden transition from a true tuple to a false tuple. Each allowed arrow has a unique lift.
\end{minipage}\end{minipage}\par\medskip

For the back-and-forth argument, after a finite partial matching with $r$ moves left
maintain the following conditions. Matched ordinary vertices at levels $n\le r$ are
identical, and incidences among all matched ordinary vertices agree. There is an
automorphism $\sigma$ of the rooted binary tree that fixes every word of length at most
$r$, sends each matched top path to its partner, and satisfies
\[
                 d_y(\sigma v)=d_x(v)\qquad(v\in 2^n)
\]
for every matched ordinary pair $(x,y)$ at level $n$. The empty matching works for every $r$.

Consider a move with $r>0$. Keep $\sigma$ on an initial finite tree through level $r$ and
through the levels of all previously matched ordinary vertices. For the finitely many new
distinct paths, take longer disjoint cylinders separating them also from the previously
matched paths. Both top sorts are dense, so choose new partners in the corresponding image
cylinders. Modifying $\sigma$ inside those cylinders gives precisely the indicated path
matches while retaining the old ones.

Concretely a coordinatewise binary translation of each tail sends one specified path to
the other. Match all new vertices of levels $n\le r-1$ identically. Every previously
matched ordinary neighbour of such a vertex lies at level at most $r$ and was already
matched identically. For the remaining new vertices, choose fresh partners successively
using the extension property, with the transported profile $d_x\circ\sigma^{-1}$ and the
prescribed bits to ordinary neighbours already matched.

This gives the invariant at $r-1$. All previous top incidences are preserved by the
profile condition, including at levels reached for the first time in this move. The
argument works in either direction. Finite prefixes and fresh witnesses can be found
computably: distinct coded paths can be separated by search, and the tree automorphisms
used here are finite compositions of the indicated computable tail translations. This
proves the assertion for blocks of any finite size.

In the tuple construction of Theorem~\ref{fo:one}, attach $P_1$ at a true tuple and $P_0$
at a false one. The map on vertices fixes the assignment on tuple labels, and the unique
permitted maps on fibres are the computable inclusions. Conversely the vertex map is read
from the resulting map. To compare two such structures on $\mathbb N$, match their
vertices and their all-tuple labels identically and play the previous finite-block
strategy separately in the finitely many fibres touched by each move. Untouched fibres can
drop their remaining bound by one. This gives all the asserted finite back-and-forth
bounds for the auxiliary structures.

To transfer a block to their arithmetic domains, write its elements as rational
polynomials in the generic coordinates. Take the finite support in the auxiliary universe,
including the entries of every true tuple whose witness indexes a variable in the block.
Matching this finite support renames its vertex and tuple variables injectively while
fixing $s,w$. Every graph substitution used to test integrality commutes with this
renaming: at $3$ the tuple entries were included, and the other local formulas treat the
indices uniformly.

Each rational polynomial in the block therefore gives an element of the target arithmetic
ring. Polynomial identities and inequations are preserved by renaming independent
indeterminates. The partial ring matching extends the previously matched blocks by
retaining their matched supports. This proves the finite-block assertion and hence
elementary equivalence. The domain construction provides uniform computable presentations
and acts effectively on homomorphisms by Theorem~\ref{cat:full}.

Applying it to a computable input gives $T\le_T\mathbf 0^{(\omega)}$ by evaluating
formulas according to quantifier complexity. Conversely the parameter-free definition of
the standard integers in these rings interprets true first-order arithmetic, so $\mathbf
0^{(\omega)}\le_T T$.
\end{proof}

\begin{corollary}\label{freeze:fixedeffective}
One fixed computable model of $T$ has lightface $\Sigma^1_1$-complete isomorphism
recognition in a uniformly computable sequence of models of $T$, even with the mark
forgotten. Such a sequence is realized by the fibres at nonnegative integral parameters of
one computable degree prescription. The computable domains, inclusion and endomorphism in
the universal extension and composition constructions can all be chosen in this same $T$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{freeze:effective} to the computable Harrison order and its uniformly
computable approximations used in Corollary~\ref{cat:consequences}; the finite-parameter
interpolation uses just the resulting uniformly computable formal graphs. The fixed
inclusions and transformation monoid in the extension constructions use computable
relational structures in the same universal language. Computable full faithfulness, with
the topology on each Hom set, transports both constructions. The proof of the
characteristic-ideal calculation in Theorem~\ref{cat:full} recovers the mark under every
unmarked isomorphism.
\end{proof}

A limit on the infinitary strengthening is uniform across all such effective constructions. Two hyperarithmetically presentable structures satisfying the same computable infinitary sentences are isomorphic, by Barwise--Kreisel compactness (Calvert and Knight, \href{https://arxiv.org/pdf/0803.3293}{Corollary~2.4}). Consequently a functor sending computable inputs to hyperarithmetically presentable outputs and reflecting isomorphism cannot make its images agree on the set of \emph{all} computable infinitary sentences as soon as there are two nonisomorphic computable inputs. The Borel assertion of Theorem~\ref{fo:one} applies to this prescribed countable set.

\begin{proposition}\label{freeze:sharp}
In the effective image of Theorem~\ref{freeze:effective}, the original vertex sort is
first-order interpretable without parameters. Each input predicate is uniformly definable
there by a computable $\Sigma_{\omega+1}$ infinitary formula. Counting a quantifier over a
finite tuple as one block, all the image rings agree on every infinitary sentence of
quantifier rank at most $\omega$. Two computable image rings can first differ at rank
exactly $\omega+1$.
\end{proposition}
\begin{proof}
Use the first-order interpretation of Theorem~\ref{read:structure} to recover the
auxiliary structure built from the tuple labels and their attached fibres. Its named
vertex sort gives the input universe. For a tuple label $q$, denote its fibre by $P(q)$.
Write $R_b$ for the incidence relation of bit $b$, with the lower vertex first. For each
vertex $x$ of the common lower levels there is a computable infinitary formula
$\delta_x(z,q)$ isolating its copy in $P(q)$. At level zero use its individual colour
inside the fibre. Inductively, for $x\in L_n$ with $n>0$, require $z\in L_n\cap P(q)$ and
\[
 \bigwedge_{y\in L_{n-1}}\forall v\,
       \bigl(\delta_y(v,q)\ \longrightarrow\ R_{b(y,x)}(v,z)\bigr).
\]
The lower level distinguishes any two vertices in $L_n$. The formulas at level $n$ have
ranks bounded by a finite function of $n$, uniformly in $x$. On passage to the ring all
unary level and individual colours and the two incidence predicates have uniformly bounded
first-order defining rank: the register tests for these symbols have arity at most two,
and their integer codes enter as numerals.

A path $a$ in the top sort of $P(q)$ is the added path $111\cdots$ exactly if
\[
 \bigwedge_{n<\omega}\ \bigwedge_{x\in L_n}\forall z\,
        \bigl(\delta_x(z,q)\ \longrightarrow\ R_{d_x(1^n)}(z,a)\bigr).
\]
The displayed test is a computable conjunction of finite-rank conditions. For the
predicate with symbol $j$ on a given vertex tuple, existentially quantify one block giving
its $j$-label $q$ and a top point $a\in P(q)$ passing this test. The label and position
conditions are first-order, and such a point exists exactly at the true tuples. This
proves the upper bound.

The finite-block matching of Theorem~\ref{freeze:effective} gives agreement at every
finite rank, including countable Boolean operations within each rank. At rank at most
$\omega$ any outermost quantifier has a matrix of finite rank; the remaining Boolean
operations preserve agreement. In the universal language take two computable input
structures differing on just one nullary predicate. The preceding definition for its empty
tuple is a ring sentence with one block over rank $\omega$, and it separates their images.
\end{proof}

\paragraph{Finite and empty carriers.} The same functor accepts structures of any at most countable cardinality by first adjoining a disjoint copy of $\N$ with separate named singleton predicates for the new points and unary predicates for the two sorts. Every map on the original structure has exactly one extension. For computable presentations with decidable carrier this padding is computable. The first-order vertex sort in Proposition~\ref{freeze:sharp} refers to the resulting infinite carrier; its predicate for the original sort is recovered by the indicated infinitary formula.

\par\Needspace{8\baselineskip}
\begin{question}[An effective infinitary bound]\label{q:effective}
For every notation for a computable ordinal $\alpha$, is there
a computable fully faithful functor as in
Theorem~\ref{freeze:effective} for directed graphs whose outputs
agree on all computable infinitary sentences of quantifier rank
below $\alpha$? Theorem~\ref{fo:one} achieves agreement for a
prescribed countable family by a Borel construction. Agreement
at all computable ranks in a single construction would already
force isomorphism on computable inputs.
\end{question}

\section{Degrees of homomorphisms after forgetting the mark}\label{unmark:section}
Fix identifications of the visible and hidden index sets for all inputs. In this section
the degree of a ring embedding means the extension degree of its induced map on fraction
fields. The marked element $h$ continues to denote a signed mapping degree on the
four-torus. These two uses of degree refer to different maps.

\begin{theorem}\label{unmark:spectrum}
For the domains of Theorem~\ref{cat:full}, the possible finite extension degrees of
unmarked embeddings $A_M\hookrightarrow A_N$ are
\[
  \begin{cases}
       \{1,3,4,5,\ldots\}, & M\cong N,\\
       \{4,5,\ldots\}, & M\not\cong N .
  \end{cases}
\]
Every birational homomorphism between two domains in the family is an isomorphism. For
each $k\ge4$, one polynomial substitution of generic degree $k$ takes every $A_M$ into the
intersection of all $A_N$ in the common generic ring, fixing the visible coordinates
$x_i$. After the other independent generic coordinates have been adjoined as coefficients,
this substitution gives the polynomial cover $z\mapsto z^{k-1}(1-z)$ up to source and
target scaling. Its geometric monodromy group is $S_k$.
\end{theorem}

\begin{proof}
Write $sD=S$, $wD=W$ for the common factorization that we first derive. Let $S,W,F_i,H_i$
be the generic images of $s,w,x_i,t_i$. For $k=k_p$ at a good prime, denote the
substitution $t_j=sx_j^k$ by $e_k$. Compatibility with the forced residue graphs at all
powers of $p$ gives $W=S\alpha_p$ after substituting $w=s\alpha_p$ and $t_j=sx_j^k$. Since
$\alpha_p$ is transcendental over $\Q$, substitution of $s\alpha_p$ for $w$ on the
remaining polynomial ring is injective.

Thus $e_k(sW-wS)=0$. All large integers $k$ occur. In a fixed finite monomial support,
different exponent pairs $(a,b)$ in $x^a t^b$ give distinct vectors $a+kb$ for all large
$k$. This proves $sW=wS$ as a generic polynomial identity. Since $s,w$ are relatively
prime, $S=sD$ and $W=wD$ with $D$ polynomial. For an embedding $D\ne0$.

At each good prime the second compatibility identity lifts in the same manner to
\[
                     e_k H_i=s(e_kD)(e_kF_i)^k .
\]
Work over $\Q(s,w)$. A term involving some $t_j$ in $F_i$ gives linear growth of the total
degree of $e_kF_i$ in $x$, by separation of exponents. The right side then has quadratic
growth, whereas the left side has at most linear growth. Since each $F_i$ is nonzero, it
is a polynomial in $x$. If it has more than one monomial, specialize its finitely many
variables $x_j$ to positive powers of a single variable, making these monomials distinct.

The powers can also separate the finitely many different exponent vectors of $x$ and,
separately, of $t$ occurring in $D,H_i$. Thus neither specialized $e_kD$ nor $e_kH_i$
vanishes for all sufficiently large $k$. The specialized $F_i$ has a nonzero root over an
algebraic closure. The left side would have a root of multiplicity at least $k$, although
its number of monomials is bounded by the support size of $H_i$. The Vandermonde bound for
an exponential sum, equivalently the Euler derivative bound for a sparse polynomial at a
nonzero root, precludes this. Hence $F_i=c_i x^{b_i}$ for a nonzero $c_i\in\Q[s,w]$.

Set $y_j=t_j/s$ in the fraction field. The two sides now compare the fixed supports of
$H_i$ and $sD y^{b_i}$ after $y_j=x_j^k$, with a scalar factor $c_i^k$. Separation of the
union of these two supports shows $H_i=sc_i^k D y^{b_i}$ as a polynomial in $x,y$ over
$\Q(s,w)$ for each large $k$. Comparing consecutive $k$ gives $c_i=1$. Injectivity
excludes $b_i=0$ and makes the exponent vectors independent over $\Q$, since a rational
dependence would yield a polynomial binomial relation among the images of the
algebraically independent $x_i$.

Let $u=w/s$ and $L=\Q(u,x_i,y_i:i\in I)$, so the common fraction field is $L(s)$. The
embedding restricts to a map $\theta$ of $L$ given by
\[
              u\longmapsto u,\qquad x_i\longmapsto x^{b_i},
              \qquad y_i\longmapsto y^{b_i}.
\]
After $w=su$, $t_i=sy_i$, the polynomial $P(s)=sD(s,su,x,sy)$ in $L[s]$ has degree
$r=1+\deg_{s,w,t}D$. Here the degree gives weight one to $s,w,t_i$ and zero to $x_i$; the
substitution is injective on each homogeneous piece. The generic extension degree is
\[
       [L(s):\theta(L)(P(s))]=r\,[L:\theta(L)].
\]
Indeed $[L(s):L(P(s))]=r$ for a nonconstant polynomial of degree $r$, and adjoining a
transcendental preserves the coefficient field extension degree. In particular a finite
generic degree forces $[L:\theta(L)]$ to be finite.

For clarity the remainder of the argument works with the prime-$5$ marker $w=f(s)$, where
$f\in\Z[s]$, $f(0)=0$, $a_2=[s^2]f\ne0$, and $\ell=\deg f\ge2$. The original construction
has $f=s+s^2$. Its prime-$5$ evaluation kernel in the generic polynomial ring is
$(w-f(s))$ by independence of the restricted exponentials, as in Theorem~\ref{cat:full}.
If $D_5$ denotes the evaluation of $D$, the marker identity $D_5 f(s)=f(sD_5)$ factors as
\[
 s^2D_5(1-D_5)\left(a_2+
 \sum_{j>2}[s^j]f\,s^{j-2}(1+D_5+\cdots+D_5^{j-2})\right)=0.
\]
The bracket at $s=0$ equals $a_2$ and the evaluated ring is a domain. Hence
$D_5=\epsilon\in\{0,1\}$ and
\[
                   D=\epsilon+(w-f(s))E
\]
with polynomial $E$. If $E=0$, then $D=1$. Otherwise $r=1+\ell+\deg_{s,w,t} E$. Suppose
the generic degree is finite and at most $\ell+1$. We therefore have $D=1$, or $E\ne0$
depends only on $x$. In the latter case the evaluations of $D$ at both $2$ and $3$ are
$\epsilon-f(s)E(x)\ne0$.

At $2$, comparing the formula $H_i=sD y^{b_i}$ with the source graph $S\exp(4F_i)$ and
cancelling the nonzero factor $sD_2$ gives
\[
              \exp\!\left(4\sum_j b_{ij}x_j\right)
                   =\exp(4x^{b_i}).
\]
The two exponent polynomials have zero constant term, hence applying the formal logarithm
in the variables $x$ gives equality of these polynomials. Each $b_i$ must be a standard
basis vector. The resulting index map $j$ is injective. Finite index $[L:\theta(L)]$ makes
$j$ surjective: any omitted variable $x_a$ is transcendental over $\theta(L)$. At $3$,
cancelling $sD_3$ from the tuple equations recovers precisely the original vertex map and
truth-preserving tuple assignments, by comparison of the integer codes and binary position
coefficients.

The index bijection maps vertices onto vertices and relation witnesses onto relation
witnesses, so the vertex bijection preserves and reflects all relations. Thus $M\cong N$.
If $r=1$, the map has $D=1$ and is exactly the isomorphism induced by this structure
isomorphism. Otherwise $r=\ell+1$, and the same permutation of indices makes
$[L:\theta(L)]=1$.

It remains to attain all the stated degrees. For the identity diagram one can choose
$D=w-f(s)$ and keep all indices fixed. At $2$ and at good primes the graph is homogeneous
of degree one in $s,w,t_i$ with $x$ fixed. At $5$ the multiplier vanishes. At $3$ the
source and target graphs match, so the substitution $s,w,t_i\mapsto D(s,w,t_i)$
(multiplying each of these coordinates by $D$) respects them. It defines an embedding of
degree $\ell+1$. Composition with a structure isomorphism gives this degree on any
isomorphic pair.

For arbitrary diagrams choose
\[
        D=w(w-f(s))s^{k-\ell-2},\qquad k\ge\ell+2.
\]
With $x$ fixed, the common substitution multiplying $s,w,t_i$ by $D$ annihilates all three
exceptional graphs when restricted there. All images of these coordinates are zero there
and the source evaluations agree, including the exponentials at $2,5$. The other prime
graphs are homogeneous as above. More precisely, at each prime substitution in the
completed visible ring is an integral continuous endomorphism given by $s\mapsto sD_p$,
$x_i\mapsto x_i$.

It agrees on the source rational polynomials with evaluation of their generic images on
the target graph. Every source element satisfying the local integrality conditions
therefore maps to an element satisfying all target integrality conditions. The preceding
formula for the field degree, now with $\theta=\mathrm{id}$, gives $k$ and proves
injectivity. This also gives the claimed embedding into the common intersection.

In the original quadratic case $s\mapsto u s^{k-1}(u-1-s)$. Rescaling the source by $u-1$
and the target by $u(u-1)^k$ leaves $z^{k-1}(1-z)$. Its derivative is $z^{k-2}(k-1-kz)$;
the finite branch values are $0$ and $(k-1)^{k-1}/k^k$. The ramification partitions over
the two finite branch values and infinity are $(k-1,1)$, $(2,1^{k-2})$ and $(k)$. The
geometric monodromy is transitive and contains a $(k-1)$-cycle, whose fixed-point
stabilizer is transitive on the other letters.

Thus it is doubly transitive. Conjugating the transposition from the other finite branch
value gives every transposition, so the group is $S_k$. For the isomorphic case $k=3$ the
choice $D=w-s-s^2$ gives the same polynomial after rescaling. This proves the theorem.
\end{proof}

\par\smallskip\noindent\begin{minipage}{\linewidth}
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}p{.46\linewidth}X@{}}\toprule
\textbf{First common cover} & \textbf{Reading its generic degree}\\
\end{tabularx}
\end{center}
\noindent\begin{minipage}[c]{.50\linewidth}
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(222,76)
\thinlines\put(5,20){\vector(1,0){192}}\put(38,4){\vector(0,1){63}}
\put(200,17){\scriptsize $z$}\put(28,8){\scriptsize $0$}\put(176,23){\scriptsize $1$}
\put(2,55){\scriptsize $\frac{27}{256}$}\put(135,6){\scriptsize $\frac34$}
\put(38.00,56.91){\line(1,0){2.8}}
\put(43.50,56.91){\line(1,0){2.8}}
\put(49.00,56.91){\line(1,0){2.8}}
\put(54.50,56.91){\line(1,0){2.8}}
\put(60.00,56.91){\line(1,0){2.8}}
\put(65.50,56.91){\line(1,0){2.8}}
\put(71.00,56.91){\line(1,0){2.8}}
\put(76.50,56.91){\line(1,0){2.8}}
\put(82.00,56.91){\line(1,0){2.8}}
\put(87.50,56.91){\line(1,0){2.8}}
\put(93.00,56.91){\line(1,0){2.8}}
\put(98.50,56.91){\line(1,0){2.8}}
\put(104.00,56.91){\line(1,0){2.8}}
\put(109.50,56.91){\line(1,0){2.8}}
\put(115.00,56.91){\line(1,0){2.8}}
\put(120.50,56.91){\line(1,0){2.8}}
\put(126.00,56.91){\line(1,0){2.8}}
\put(131.50,56.91){\line(1,0){2.8}}
\put(137.00,56.91){\line(1,0){2.8}}
\put(140.75,20.00){\line(0,1){2}}
\put(140.75,24.50){\line(0,1){2}}
\put(140.75,29.00){\line(0,1){2}}
\put(140.75,33.50){\line(0,1){2}}
\put(140.75,38.00){\line(0,1){2}}
\put(140.75,42.50){\line(0,1){2}}
\put(140.75,47.00){\line(0,1){2}}
\put(140.75,51.50){\line(0,1){2}}
\color{ink}\linethickness{1.1pt}
\qbezier(7.860,15.453)(11.428,17.143)(14.995,18.065)
\qbezier(14.995,18.065)(18.563,18.989)(22.131,19.393)
\qbezier(22.131,19.393)(25.699,19.799)(29.266,19.904)
\qbezier(29.266,19.904)(32.834,20.010)(36.402,19.999)
\qbezier(36.402,19.999)(39.969,19.991)(43.537,20.022)
\qbezier(43.537,20.022)(47.105,20.055)(50.672,20.251)
\qbezier(50.672,20.251)(54.240,20.450)(57.808,20.905)
\qbezier(57.808,20.905)(61.376,21.362)(64.943,22.139)
\qbezier(64.943,22.139)(68.511,22.917)(72.079,24.047)
\qbezier(72.079,24.047)(75.646,25.179)(79.214,26.662)
\qbezier(79.214,26.662)(82.782,28.148)(86.350,29.955)
\qbezier(86.350,29.955)(89.917,31.764)(93.485,33.834)
\qbezier(93.485,33.834)(97.053,35.906)(100.620,38.146)
\qbezier(100.620,38.146)(104.188,40.389)(107.756,42.677)
\qbezier(107.756,42.677)(111.324,44.967)(114.891,47.149)
\qbezier(114.891,47.149)(118.459,49.333)(122.027,51.224)
\qbezier(122.027,51.224)(125.594,53.118)(129.162,54.503)
\qbezier(129.162,54.503)(132.730,55.890)(136.298,56.522)
\qbezier(136.298,56.522)(139.865,57.156)(143.433,56.758)
\qbezier(143.433,56.758)(147.001,56.362)(150.568,54.625)
\qbezier(150.568,54.625)(154.136,52.890)(157.704,49.475)
\qbezier(157.704,49.475)(161.271,46.063)(164.839,40.600)
\qbezier(164.839,40.600)(168.407,35.140)(171.975,27.228)
\qbezier(171.975,27.228)(175.542,19.319)(179.110,8.526)
\put(38,20){\circle*{3}}\put(140.75,56.91){\circle*{3}}\put(175,20){\circle*{3}}
\end{picture}\end{center}
\end{minipage}\hfill\begin{minipage}[c]{.47\linewidth}\small
For $z^3(1-z)$ the point $z=0$ has local degree three. The other finite ramification point
is $z=3/4$ with local degree two. Over infinity the cover has one point of local degree
four. These permutations generate $S_4$.
\end{minipage}
\end{minipage}
\par\smallskip

\begin{corollary}\label{unmark:adjust}
For every integer $\ell\ge2$ the same construction, with $f(s)=s+s^2$ for $\ell=2$ and
$f(s)=s+s^2+s^\ell$ for $\ell>2$, gives finite degrees $\{1,\ell+1\}\cup\{k:k\ge\ell+2\}$
on isomorphic pairs and $\{k:k\ge\ell+2\}$ on all other pairs. In particular one can
prescribe any cutoff $\ell+2\ge4$ at which generic-degree-bounded unmarked embeddability
starts to identify all inputs. The full-faithfulness, common complete theory and
arithmetic profile assertions apply to each such family.
\end{corollary}
\begin{proof}
The degree calculation with $f$ was included above. The local evaluation at $5$ is an
integral polynomial divisible by $s$, so all arithmetic point and base-change arguments
continue to apply. For a homomorphism preserving $h$, the identity $S=sD,W=wD$ obtained
from the good primes gives $D^2=1$. The prime-$5$ identity forces $D=1$. The map
consequently fixes $s,w$, so the previous proof identifies it with a relation-preserving
map.

Every unmarked isomorphism is birational and the calculation above forces $D=1$. The
infinitary construction applies to this Borel functor in the same fixed language. In a
universal relational language upper cutoffs $\ell+2$ are sharp since there are
nonisomorphic inputs.
\end{proof}

\begin{corollary}\label{unmark:galois}
For every marker $f$ in Corollary~\ref{unmark:adjust}, a finite-degree unmarked embedding
inducing a Galois function-field extension is an isomorphism. In fact for every embedding
of finite degree greater than one, the radial polynomial cover of degree $r$ in the proof
of Theorem~\ref{unmark:spectrum} remains non-Galois over an algebraic closure of its
coefficient field $L$. Thus extending the characteristic-zero constant field cannot make
the full function-field cover Galois.
\end{corollary}
\begin{proof}
Finite degree with $r=1$ was shown to give an isomorphism. For the purely arithmetic
assertion one can already argue that if $L(s)/\theta(L)(P(s))$ is Galois, then the top
extension $L(s)/L(P(s))$ over its intermediate field is Galois. Its group acts by
$L$-automorphisms on the projective line and fixes the unique point over infinity. A
finite subgroup of affine transformations in characteristic zero injects into the roots of
unity of $L$ by its linear coefficient, as a nontrivial translation has infinite order.
Since $L$ is rational over $\Q$, its only roots of unity are $\pm1$. Hence $r\le2$, which
forces $r=1$.

Over an algebraic closure a finite affine group fixes an affine point by averaging an
orbit, and is cyclic after translating that point to zero. A polynomial inducing a Galois
cover of degree $r\ge2$ must consequently be a translated and rescaled $r$th power. Use
the polynomial coefficient ring $R=\Q[u,x_i,y_i:i\in I]$ for $P$. Write $F(s)=f(s)/s$. If
$\epsilon=0$, then $P(s)$ is divisible by $s^2(u-F(s))$.

The zero fibre has a repeated point at zero and also a point elsewhere, since $F$ is
nonconstant and $u$ is an indeterminate. An affine translate and rescaling of a power has
only one point in any fibre containing a ramification point.

If $\epsilon=1$, then $P(0)=0$ and $P'(0)=1$. Under these conditions every translated and
rescaled power has the form
\[
            P(s)=\frac{(1+c s)^r-1}{r c},
   \qquad c=\frac{2[s^2]P}{r-1}\in R\setminus\{0\}.
\]
Make the injective substitution $u=F(v)$ with $v$ an indeterminate, keeping $x_i,y_i$
fixed. The identity $D=1+(w-f(s))E$ gives $P(v)=v$ under this substitution. Thus $a=v
c(F(v),x,y)$ satisfies $(1+a)^r-1-ra=0$. This is a nonzero rational polynomial in $a$,
whereas $a$ is a nonzero polynomial divisible by $v$ and hence transcendental over $\Q$.
This excludes geometric Galoisness. If the full extension became Galois after a constant
extension, its top radial extension over the intermediate field would be Galois there and
would remain normal on further scalar extension to the algebraic closure of the radial
coefficient field. The radial polynomial has degree $r$ over every such extension, giving
the same contradiction.
\end{proof}

\section{Derivations and additive group actions}\label{diff:section}
A diagonal grading compatible with $w=s\alpha_p$ gives $s$ and $w$ the same weight.
Compatibility with $t_i=sx_i^k$ gives
$\operatorname{wt}(t_i)=\operatorname{wt}(s)+k\operatorname{wt}(x_i)$. Two distinct $k$
leave the direction $(1,1,0,1)$ on $(s,w,x_i,t_i)$. The polynomial vector fields that
extend through all the graphs can be determined even along maps identifying vertices. Put
\[
 E=s\partial_s+w\partial_w+\sum_i t_i\partial_{t_i},
 \qquad u=w-s-s^2,\qquad I_5(A)=\bigcap_{n\ge1}5^n A .
\]
The sum acts finitely on each polynomial. The mark is homogeneous
of degree two for $E$, so $E(h)=2h$. In contrast,
$E(u)=w-s-2s^2=u-s^2$. On $u=0$ the direction is therefore
transverse wherever $s$ is invertible.
\begin{theorem}\label{diff:arcs}
For a marked homomorphism $\phi:A_M\to A_N$ all derivations along $\phi$ with values in $A_N$ are
\[
               a\longmapsto F E(\phi(a)),\qquad F\in I_5(A_N)=uA_N[1/5].
\]
The only one annihilating the mark is zero. All unital maps $A_M\to A_N[[z]]$ reducing to
$\phi$ modulo $z$ are given uniquely on generic coordinates by
\[
 (s,w,x_i,t_i)\longmapsto
 (Vs,Vw,x_{j(i)},Vt_{j(i)}),\qquad V\in1+z I_5(A_N)[[z]],
\]
where $j$ is the induced index map. The formula holds modulo $z^n$ for each $n$. The
marked map has a unique marked lift at every order. Over every $\Z/p$ its reduction admits
infinitely many independent marked first-order variations.
\end{theorem}
\begin{proof}
A derivation $\delta$ extends to the rational polynomial algebras and continuously to the
$p$-adic completions since $\delta(p^nA_M)\subset p^nA_N$. It annihilates constant
$p$-adic integers there. Write $e_k$ for $t_i\mapsto sx_i^k$ on the target, leaving $w$
free. At a good prime differentiate $w=s\alpha_p$, then remove the substitution
$w=s\alpha_p$ by transcendence. This gives $e_k(s\delta w-w\delta s)=0$.

For a fixed finite monomial support, $(a,b)\mapsto a+kb$ separates the terms $x^at^b$ for
all sufficiently large $k$. Consequently $s\delta w=w\delta s$. Coprimality gives $\delta
s=sF$, $\delta w=wF$ for a polynomial $F$. The differentiated power graph gives, with
$j=j(i)$,
\[
        e_k\bigl(x_j(\delta t_i-Ft_j)\bigr)= k\, e_k(t_j\delta x_i).
\]
Separation on the union of the two fixed supports gives the unspecialized equality for
each sufficiently large occurring $k$. Two values force $\delta x_i=0$ and $\delta
t_i=Ft_j$. Since $sF\in A_N$, integrality of every evaluated $sF$ implies integrality of
the evaluated $F$ coefficientwise. At $5$, differentiating the guard gives
$-s^2\operatorname{ev}_5(F)=0$, so $F\in I_5(A_N)$.

Conversely, at all primes except $5$ the Euler field after graph evaluation acts as
$s\partial_s$ on visible polynomials and restricted series, preserving integrality. At $5$
its multiplier vanishes on the graph. Thus $FE\phi$ is integral. The generic kernel of
evaluation at $5$ is $(u)$. At every other prime the reduction of $u$ is a nonzero
polynomial: the coefficient of $s^2$ is $-1$. Multiplication by $u$ therefore preserves
the least valuation of the coefficients of any nonzero evaluated rational polynomial,
since the polynomial residue ring is a domain. This identifies the whole ideal with
$uA_N[1/5]$. The equality $E(h)=2h$ proves the claim about marked derivations.

For the proposed lifts, work at finite precision both in $p$ and in $z$. Away from $5$
each hidden graph is homogeneous of degree one in $s$ at fixed $x$, so the substituted
graph agrees with the one evaluated at $Vs$. At $5$ the evaluation of $V$ is one. The
numerator of each divided generator consequently has evaluated coefficients divisible by
its stage denominator at the primes dividing that denominator.

This gives integral maps modulo every $z^n$. Conversely, two lifts agreeing modulo $z^n$
differ at order $n$ by a derivation along $\phi$. Its multiplier gives the next
coefficient of $V$ uniquely. Induction and inverse limit prove the description. The mark
goes to $V^2 h$, giving marked uniqueness. Over $\F_p$ the reductions are polynomial
algebras and $h$ is a polynomial in $s$ alone. The image of every $x_i$ may be varied
independently by a multiple of a square-zero parameter.
\end{proof}
In particular $\operatorname{Der}_\Z(A,A)\simeq A[1/5]$. For $\Omega=\Omega^1_{A/\Z}$ this
gives $\Omega^{**}\simeq I_5(A)$, since an $A$-linear map $A[1/5]\to A$ is specified by an
element divisible by all powers of five. The bidual has generic rank one although
$\Omega\otimes\Q=\Omega^1_{C/\Q}$ has countably infinite rank.

\begin{theorem}\label{diff:ml}
Let $P$ be any set of primes, $R=\Z[1/q:q\notin P]$, and $A_R=A_M\otimes R$. For finite or
countably many polynomial variables $\mathbf Y$, write $\operatorname{ML}$ for the
intersection of kernels of all locally nilpotent $R$-derivations of $A_R[\mathbf Y]$. Then
\[
\begin{array}{c|c}
\text{surviving primes} & \operatorname{ML}(A_R[\mathbf Y])\\\hline
P\text{ infinite} & A_R\\
P\text{ finite},\ 2,5\notin P & R\\
P\text{ finite},\ 2\in P,\ 5\notin P & A_R\cap\Q[w]\\
P\text{ finite},\ 2\notin P,\ 5\in P & A_R\cap\Q[u]\\
P\text{ finite},\ 2,5\in P & A_R\cap\Q[s,w].
\end{array}
\]
Over every nonempty Zariski open of $\Spec\Z$ the arithmetic domain has no nontrivial
additive group action. Over every stalk of the base, including its generic point, there
are nontrivial additive group actions.
\end{theorem}
\begin{proof}
Membership in $A_R$ imposes integrality only at the primes of $P$, since each rational
polynomial has just one integer denominator to clear. Infinite $P$ contains good primes
with unbounded $k_p$. The coefficient comparisons of Theorem~\ref{diff:arcs} then hold for
a derivation restricted to $A_R$ with values in $A_R[\mathbf Y]$: the additional variables
are free during graph substitution. Thus it restricts generically to $FE$.

Extend any locally nilpotent derivation on the cylinder to its rationalization. In a
characteristic-zero domain a nonzero element dividing its own derivative lies in the
kernel: the largest nonzero iterate defines a degree additive on products and dropping by
one on a nonzero derivative. Apply this to $s$ and $sF$. Hence $F=0$. The ordinary partial
derivatives in cylinder variables exclude every element outside $A_R$.

For finite $P$, divisibility by all powers of a surviving prime is preserved by
derivations. The corresponding rational ideals after adjoining cylinder variables are
$(w)$ at $2$ and $(u)$ at $5$, by coefficientwise evaluation. Every locally nilpotent
derivation fixes each surviving principal generator by the same degree argument. If both
survive, differentiating $w-u=s+s^2$ fixes $s$ as well.

Use generic coordinates $s,w$, replacing $w$ by $u$ when $5$ survives and $2$ does not.
For each coordinate $v$ outside the indicated fixed list, take a nonzero polynomial $L$
independent of $v$ that vanishes on all surviving graphs. At a guard prime take its fixed
generator. At $3$ take the hidden coordinate of a fresh vertex; at a good prime take $t_i
x_j^{k_p}-t_j x_i^{k_p}$ for two fresh vertices. Multiply over $P$, with empty product one.

Now $v\mapsto v+LT$ fixes the other adapted coordinates and defines an additive group
action. Every higher coefficient on an element of $A_R$ has a factor $L$ in the rational
polynomial algebra and thus zero evaluation at every surviving prime. The action therefore
restricts over $R$. Its generic derivation is $L\partial_v$. Intersecting these kernels
and the cylinder partial derivatives gives the asserted fixed subring, with $A_R\cap\Q=R$.
A nonempty open of $\Spec\Z$ omits only finitely many primes, whereas a closed-point stalk
retains a single prime.
\end{proof}

\begin{corollary}\label{diff:cancel}
Any isomorphism between polynomial rings over $A_M$ and $A_N$, in finite or countable sets
of added variables, identifies the original arithmetic domains. The input structures are
isomorphic, and the two sets of added variables have the same cardinality.
\end{corollary}
\begin{proof}
The Makar-Limanov invariant is characteristic and equals the original ring by
Theorem~\ref{diff:ml}. Theorem~\ref{cat:full} recovers the structure; relative
transcendence degree over the recovered fraction field counts the added variables. For the
use of this invariant in cancellation see Crachiola and Makar-Limanov \cite{rig:ml}.
\end{proof}

\section{What the unmarked first-order theory recovers}
\begin{theorem}\label{read:structure}
In the unmarked ring $A_M$ of Theorem~\ref{cat:full}, the pair $(s,w)$ and the degree $h$
are uniformly definable without parameters. A parameter-free first-order interpretation
recovers $M$ itself. Its universe consists of the vertex pairs $(x_v,t_v)$, and every
input relation is recovered on those pairs. The formulas are effective in the symbol and
arity for a computable language.
\end{theorem}
\begin{proof}
Use the definition of the integers in the proof of Corollary~\ref{fo:three}. Interpret
$C=A_M\otimes\Q$ by integer fractions, together with its rational constants. For a
variable rational prime $p$ put
\[
  J(p)=\Q\otimes\bigcap_{n\ge1}p^n A_M\subset C.
\]
This is a uniform first-order family: a representative of a fraction must have numerator
divisible in $A_M$ by every positive integer power of $p$. The integer-power predicate is
definable in the interpreted arithmetic, and one can quantify over different
representatives. Equivalently $J(p)$ is the kernel on $C$ of evaluation at the prescribed
$p$-adic graph. For a numerator in $A_M$, zero evaluation implies divisibility by $p^n$
for all $n$, since division by $p$ preserves integrality away from $p$. A nonzero
evaluation has a coefficient of finite $p$-adic valuation and hence a bound on such
divisibility. Clearing integer denominators gives the formula on $C$.

In $C$ impose $(W)=J(2)$ and $(W-S-S^2)=J(5)$ on $S,W\in A_M$. The graph calculation in
Theorem~\ref{cat:full} gives $J(2)=(w)$ and $J(5)=(w-s-s^2)$. Hence $W=cw$ and
$S+S^2=(c-e)w+e(s+s^2)$ with $c,e\in\Q^{\times}$. Degree in $w$ gives $c=e$, and degree in
the remaining variables gives $S\in\Q[s]$. Coefficient comparison gives $W=w$ and $S=s$ or
$-1-s$. Impose in addition $W-2S\in7A_M$. The residue of $w$ modulo $7$ is $2s$, so
exactly $S=s$ remains. These conditions uniformly define $s,w$, and hence $h$.

There is a uniform formula $\operatorname{Pow}(F,n,Y)$ for $F^n=Y$ in this interpreted
polynomial ring, with an integer exponent $n\ge0$. For $F\in\Q$, take powers of numerator
and denominator in the interpreted integers. For nonconstant $F$, impose
\[
    (\forall m\in\Z)\quad (F-m)\mid(Y-m^n)\quad\text{in }C.
\]
If this holds, each $F-m$ divides $Y-F^n$. These are pairwise comaximal polynomials of the
same positive total degree. A nonzero polynomial in $C$ cannot be divisible by all their
finite products. This proves the power formula.

At each prime $p>5$ put $k(p)=\lfloor\log_2p\rfloor$, a definable arithmetic function. Then
\[
 J(p)=\big(t_i-s x_i^{k(p)}:i\big)C.
\]
Indeed, quotienting by the displayed ideal gives the polynomial algebra in $s,w,x_i$, and
$w\mapsto s\alpha_p$ on this algebra is injective by transcendence of $\alpha_p$. The
condition
\[
  F\notin\Q,\qquad
     (\forall p>5\text{ prime})\quad H-sF^{k(p)}\in J(p)
  \tag{*}
\]
is therefore first-order on pairs in $C$. The polynomial comparison in
Theorem~\ref{cat:full} applies directly to any pair satisfying $(*)$: substituting
$t_i=sx_i^k$ first excludes hidden variables in $F$, the multiplicity bound excludes sums
of monomials, and comparison at consecutive $k$ forces the coefficient to be $1$ and the
degree to be at most one. The nonconstant solutions are precisely $(x_i,t_i)$; all of them
lie in $A_M^2$. The pairs with $H\in J(3)$ are exactly the vertices. For vertex pairs with
first entries $F_0,\ldots,F_{k-1}$, the relation with code $c_j$ holds exactly when some
pair $(F,H)$ satisfying $(*)$ obeys
\[
                 H-s\left(c_j+\sum_{a<k}2^a F_a\right)\in J(3).
\]
The constant term identifies the relation and the binary coefficients identify the
positions, also for repeated vertices. This includes nullary symbols.
\end{proof}
The degree is definable in the pure ring language even though arbitrary unital
homomorphisms can change it. Naming it therefore changes the morphisms in the category
while adding no expressive power to its complete first-order theories.

For polynomial rings over a field, the relation between first-order interpretation and the
hereditarily finite superstructure is developed by Myasnikov and Nikolaev \cite{read:mn}.
In the present rings the coefficient field is fixed and the recovered structure varies
with the arithmetic graph.
\begin{theorem}\label{read:hf}
For a fixed finite relational language, the unmarked arithmetic domain $A_M$ and the
structure $\operatorname{HF}(M)$ of hereditarily finite sets with the elements of $M$ as
atoms and its relations on the atom sort are uniformly first-order bi-interpretable
without parameters, with effective formula translations. In particular
\[
       A_M\equiv A_N\quad\Longleftrightarrow\quad
       \operatorname{HF}(M)\equiv\operatorname{HF}(N).
\]
Both reductions of complete theories are given by computable translations of sentences.
For a map $f:M\to N$, its induced ring homomorphism is elementary precisely when the
induced map of hereditarily finite structures is elementary.
\end{theorem}
\begin{proof}
We first code finite sequences of vertices in $A_M$. A code consists of a length $n\in\N$
and $P\in C\setminus\{0\}$. For each $j<n$ require a unique vertex whose first register
$F=x_v$ has the $j$th bit of its exponent in $P$ equal to $1$. The exponent is the unique
$e\in\N$ for which $F^e\mid P$ but $F^{e+1}\nmid P$, a first-order condition by the power
formula. Every vertex sequence $v_0,\ldots,v_{n-1}$ admits the code
\[
                P=\prod_{j<n}x_{v_j}^{\,2^j}.
\]
Reading bits allows arbitrary repetitions. A natural number codes a finite rooted acyclic
directed graph with leaves labelled by positions of such a sequence or by empty sets. Its
other nodes represent the sets of their children. These objects represent precisely the
elements of $\operatorname{HF}(M)$. Equality of two represented objects and membership are
finite recursive tests on the integer graph codes and the finite equality pattern of the
atom labels.

The latter pattern is itself given by an integer code verified position by position by the
register formula. Thus all these predicates, and the quotient by extensional equality, are
first-order interpretable. Theorem~\ref{read:structure} gives the input predicates on
atoms.

Conversely $\operatorname{HF}(M)$ interprets standard arithmetic on its finite ordinals,
finite lists of atoms, and finite polynomials over $\Q$ whose indeterminates are labelled
by vertices or true relation tuples. It can express any finite computation on such data: a
run is a finite list of configurations whose successive pairs pass the machine's local
update test. Only vertex equality and truth of the finitely many named relations are
needed as oracle instructions.

Code the polynomials of $C$ in this way. To test whether a given polynomial belongs to
$A_M$, clear an integer denominator $d$ and check integrality at the prime powers dividing
$d$. At each such power the local graph is a computable polynomial residue; this includes
the truncated restricted exponentials and the indicated digits of $\alpha_p$. The
coefficients of the substituted numerator must vanish modulo the corresponding prime
powers of $d$.

The test terminates on every code. Polynomial equality, addition and multiplication now
give the interpreted domain. We verify that the two composite interpretations have
definable comparison isomorphisms. In $C$, arbitrary finite sequences $a_0,\ldots,a_{n-1}$
of polynomial elements, including intermediate results of ring operations, also have
first-order codes. Choose distinct coordinate indeterminates $X,Y$ outside the support of
all $a_i$, and put
\[
                    P=\prod_{i<n}(X-i-Y a_i).
\]
Use the tuple $(n,X,Y,P)$. At a position $i$ decode $a$ by requiring $X-i-Ya$ to be
irreducible and to divide $P$. The factors displayed above are irreducible since they are
monic linear polynomials in the fresh $X$. Unique factorization makes any irreducible
divisor a rational multiple of one of them. Reduction modulo $Y$ then gives $X-i=c(X-j)$,
hence $c=1$, $j=i$ and $a=a_i$. For general code tuples impose simply that there is
exactly one decoded entry at each position.

All finite sequences have good representatives, so a finite straight-line calculation with
given coefficients and inputs can be verified by an existentially coded run and a check at
every integer position. The construction allows repeated entries and works also for
sequences of length zero.

In the composite starting at $A_M$, a ring element of the interpreted copy is a code for a
rational polynomial in the recovered registers. The coordinate for a vertex is its pair;
the pair for a labelled true tuple is picked out uniquely by the $J(3)$ test above. The
visible guard and its companion are $s,w$. Using the just constructed sequence codes for
intermediate ring elements, evaluate the polynomial in the interpreted $C$ by its finite
additions and multiplications.

The graph of this evaluation is definable and its restriction to the coded integral
polynomials identifies the resulting ring with $A_M$. In the other direction, inside
$\operatorname{HF}(M)$ the original atom $v$ corresponds definably to the two literal
polynomial generator codes for $x_v,t_v$. A hereditarily finite set can be compared to a
decoded finite rooted graph by listing the finite transitive closure of the set together
with its atoms, labelling the atom leaves by this correspondence, and checking extensional
equality up the graph.

This is a definable finite computation in $\operatorname{HF}(M)$. It gives the comparison
isomorphism on every object in the other composite. All translations of formulas described
here are effective. The equivalence of complete theories follows.

For elementary maps in the first direction, an elementary ring embedding fixes the
definable mark and therefore is the map associated to a unique vertex map. Evaluation of
each displayed monomial sequence code commutes with this substitution. Integer shapes of
finite acyclic graphs are fixed, so the interpreted map on hereditarily finite sets is
exactly the extension of the vertex map. Conversely an elementary map on hereditarily
finite structures transports each coded polynomial by its action on the labels. The
induced map on the interpreted rings is therefore the given ring map. In either direction
elementarity is preserved by interpretation.
\end{proof}

\begin{corollary}\label{read:arith}
In the same arithmetic profile there is a family $D_X$, $X\subseteq\N$, of rigid domains
whose degree-preserving endomorphisms are all identities. One effective list of pure ring
sentences reads the characteristic function of $X$ from $D_X$. The Turing degree of the
complete ring theory of $D_X$ is exactly that of
$X^{(\omega)}=\bigoplus_{n<\omega}X^{(n)}$.
\end{corollary}
\begin{proof}
Take standard arithmetic with its successor, zero, addition, multiplication and unary
predicate $X$, written in a fixed finite relational language. Its endomorphisms fix zero
and successor, hence every natural number. Finite rooted graphs with integer-labelled atom
leaves are coded by integers. Equality of the represented sets, membership, and the
distinction between set and atom are arithmetical. This gives uniform effective
bi-interpretations of its hereditarily finite superstructure with arithmetic with $X$:
compare a finite graph code with the finite transitive closure of its represented element.

Apply Theorem~\ref{read:hf}. The sentences obtained by translating $X(\bar n)$ distinguish
all subsets. Truth of formulas of fixed arithmetical complexity is decidable by the
corresponding finite Turing jump relative to $X$, uniformly in that complexity, and each
finite jump is uniformly arithmetically definable relative to $X$. This gives the asserted
degree.
\end{proof}

\begin{corollary}\label{read:firstjet}
Over $\Z[1/3]$ the monoid of all homomorphisms preserving $h$ of the common ring
$U=A_M[1/3]$ is the full transformation monoid on its indices. There is a fully faithful
realization for any countable relational language with the same arithmetic profile in
which a substitution on $U$ extends across $3$ precisely when its two residual polynomial
assignments agree at $s=1$ over $\F_3$ on the zero vector and every vector supported at
one index. This property is compatible with the single-complete-theory construction.
\end{corollary}
\begin{proof}
Fixing $s,w$ and determining every register-pair image uses only the primes $2,5$ and
$p>5$ in Theorem~\ref{cat:full}. Every index substitution preserves these common graphs
and thus occurs on $U$.

First code an input of any fixed countable relational language by a structure in one fixed
finite signature. Its four disjoint sorts consist of vertices, true tuples labelled by
their symbol, records of positions in the tuples, and a copy of $\N$. Use a unary
predicate for each sort and another for zero. The five binary predicates give successor,
the symbol number of each tuple, and the owner tuple, position number and vertex entry of
each position record.

A homomorphism fixes every natural number and acts by a function on vertices. Each true
tuple must go to the tuple with the same symbol and its image list of vertices, because
all its positions are recorded. Conversely, any relation-preserving map has exactly that
extension, including on nullary relations.

Add the everywhere-true unary predicate for the arithmetic indexing, giving eleven
predicates of arity at most two. Choose eleven distinct $g_j\in\F_3[X]$ of degree at most
two with $g_j(0)\ne0$, and lift their coefficients to $\Z$; there are eighteen choices. At
$3$ prescribe $w=t_v=0$ for vertex indices and
\[
 t_i=s\left(g_j(x_i)+x_{v_0}+x_{v_1}^{\,2}\right)
 \qquad (i=(j,\mathbf v))
\]
for tuple indices, retaining only terms of positions present. Let $e_M$ be this
substitution on integral generic coordinates reduced modulo $3$. A substitution $f$ on
indices acts on the generic coordinate polynomials by $f_C$ and on visible polynomials by
$f_B$. At $s=1$ every coordinate of $e_N f_C-f_B e_M$ is a constant plus a sum of linear
and quadratic univariate terms. Its constant and its two coefficients at each variable are
determined by its value at zero and the values at the two vectors supported at that
variable with values $1,-1$. Indeed the matrix of the latter two differences has
determinant $2$ in $\F_3$. All residual differences vanish if and only if these probes
vanish.

The nonzero constant term distinguishes witnesses from vertices in both directions. On a
mapped witness, its own variable is then distinct from all vertex variables, so varying
that one variable identifies $g_j$ and hence the symbol. The distinct powers of the vertex
variables identify the first and second positions even when their images coincide. Thus
vanishing at the indicated points is equivalent to the required tuple preservation and to
the integral polynomial identity.

This identity yields the extension over $3$. All new graph values are polynomial and
divisible by $s$, so the common arithmetic profile and the proof away from $3$ persist.
For the one-theory statement compose the fixed finite-signature coding with the arithmetic
functor before pulling the chosen infinitary tests back to the auxiliary language in
Theorem~\ref{fo:one}. The probes compare the two maps from the chosen generic integral
coordinate polynomials into the reduction. The individual affine reduction schemes agree
for all inputs.
\end{proof}

\begin{proposition}\label{seq:normal}
For the list polynomial $P(X,Y)=\prod_{i=0}^{n-1}(X-i-Ya_i)$ from Theorem~\ref{read:hf},
the first normal coefficient along $Y=0$ induces an integral homomorphism from $\Z^n$ to
the polynomials of degree less than $n$. Its Smith factors are $0!,1!,\ldots,(n-1)!$. Over
$\Z/m$ its kernel therefore has order $\prod_{i<n}\gcd(i!,m)$. Over any field of
characteristic $p$, the jet modulo $Y^{k+1}$ determines exactly the elementary symmetric
polynomials of orders $1$ through $k$ in the entries at positions of each residue class
modulo $p$.
\end{proposition}
\begin{proof}
Put $P_0(X)=\prod_{i<n}(X-i)$. The normal coefficient with positive sign is
\[
       -\partial_Y P(X,0)=\sum_{i<n}a_i\frac{P_0(X)}{X-i}.
\]
In decreasing powers of $X$, the coefficient in position $j$ of $P_0(X)/(X-i)$ is a monic
polynomial of degree $j$ in $i$, by synthetic division. The coefficient matrix thus
differs from $(i^j)_{j,i<n}$ by a unimodular triangular change. Replacing $i^j$ with the
falling factorial $(i)_j$ is another unimodular triangular change; the resulting matrix is
$\operatorname{diag}(j!)\,(\binom ij)_{j,i<n}$, whose right factor is integral
unitriangular. This gives the Smith form and the modular kernel.

In characteristic $p$ let $e_{r,l}$ be the elementary symmetric function of order $l$ in
entries with $i\equiv r\pmod p$, with $e_{r,0}=1$. The identity
\[
    \frac{P(X,Y)}{P_0(X)}
       =\prod_{r\in\F_p}\sum_{l\ge0}\frac{(-Y)^l e_{r,l}}{(X-r)^l}
\]
shows the dependence through order $k$. Conversely, once the coefficients $e_{r,l}$ for
$l<j$ are known, the coefficient of $(-Y)^j$ gives $\sum_r e_{r,j}/(X-r)^j$ after
subtracting known terms. Its principal parts determine each $e_{r,j}$. Induction gives the
reverse implication. In particular the first normal coefficient in characteristic $p$ has
rank $\min(n,p)$; the entire polynomial retains the multiset of entries in each residue
class.
\end{proof}

\section{Faithfully flat maps and extension spaces}\label{ext:sec}
Give a set of maps between countable discrete structures the topology of pointwise
convergence. Write $\operatorname{Hom}_h$ for unital ring maps preserving the
distinguished degree. The bijection on each Hom set in Theorem~\ref{cat:full} is a
homeomorphism: the image of each arithmetic element uses only finitely many input vertex
images, and conversely vertex images are read on vertex variables. The same proof applies
to the functor of Theorem~\ref{fo:one}, since each permitted map of an attached fibre is
fixed once its source and target tuple are known.

\begin{proposition}\label{ext:flat}
For either functor and any relation-preserving map $f$, the following are equivalent: $f$
is injective; the induced arithmetic map is injective; it is flat; it is faithfully flat;
its target is a filtered union of polynomial algebras in finitely many variables over its
source. Every unmarked homomorphism between the arithmetic domains which becomes flat over
$\Q$ automatically preserves $h$. Consequently the unmarked faithfully flat maps are
precisely the maps of injective input structures.

For the direct functor, its ring map factors through the domain of the structure on $f[M]$
having precisely the images of the true source tuples. The first ring map is surjective
and the second is faithfully flat. For this functor, surjectivity of the ring map is
equivalent to surjectivity on both vertices and true tuple labels.
\end{proposition}
\begin{proof}
For an injection the old visible and hidden coordinates form subsets of the target lists;
the local rules on their images agree. Use the same residue representatives on
corresponding generators, which is possible since their substitutions agree at every
modulus. All additional visible variables and the finitely many additional divided
generators at one depth are algebraically independent over the fraction field of the old
ring.

Each finite subset of the new ring is therefore contained in a polynomial subalgebra over
the old one. These subalgebras are directed: at a greater depth include the finitely many
visible variables of the intervening residue polynomials. This proves flatness by filtered
colimits. Every fibre is nonzero since it is a filtered colimit of nonzero polynomial
algebras over a field with unital transition maps.

Conversely a noninjective vertex map kills a nonzero difference of two source vertex
variables. Flatness to a nonzero ring out of a domain implies injectivity, by tensoring
multiplication by any nonzero element. The padding in Theorem~\ref{fo:one} preserves and
reflects injectivity: the maps on a given fibre are inclusions, and an injective vertex
map sends distinct labels to distinct labels.

For the unmarked assertion, the calculation at the good primes in the proof of
Theorem~\ref{unmark:spectrum} gives $S=sG$, $W=wG$ for the generic images of the source
$s,w$. Equivalently, use transcendence to obtain $sD_kW=wD_kS$, and separate the exponents
as $k$ increases. The two source variables form a regular sequence in the generic
polynomial algebra. A flat generic map preserves injectivity of multiplication by the
second variable modulo the first.

Also it is injective, since its source is a domain and its target is nonzero. Hence
$G\ne0$. If $G$ were a nonunit, the class of $s$ would be nonzero modulo $(S)=(sG)$,
whereas $Ws=wS$ would annihilate it there. Thus $G=c\in\Q^\times$. The graph at $5$ now
gives $c(s+s^2)=cs+c^2s^2$, so $c=1$, and the map fixes $h$. Apply the first part of the
proposition to the corresponding structure map; conversely the polynomial-stage
description makes every injective structure map flat after rationalization.

For a surjection on vertices and true tuple labels, every target visible variable and
initial hidden variable has a preimage. At each depth the residue representatives on such
a pair differ after substitution by an integral polynomial multiple of the denominator at
that depth. Since every polynomial in the visible variables is in the image, the divided
target variable has a preimage as well. A missing label or vertex omits an independent
visible variable even after rationalization, which proves the converse and the asserted
factorization.
\end{proof}

\begin{theorem}\label{ext:univ}
There are fixed arithmetic domains $R_0,R_1,S$ and one faithfully flat marked inclusion
$i:R_0\longrightarrow R_1$ such that every continuous map between zero-dimensional Polish
spaces is, up to homeomorphism over its target, a pullback of
\[
 i^*:\operatorname{Hom}_h(R_1,S)\longrightarrow\operatorname{Hom}_h(R_0,S).
\]
The source Hom space is Baire space and the base Hom space is Cantor space, up to
homeomorphism. The extendible maps form a complete analytic subset of the base, and every
closed subspace of Baire space occurs as a fibre, with its full topology. Every marked map
out of $R_0$ into any ring extends to each finitely generated intermediate
$R_0$-subalgebra of $R_1$. The inclusion admits a marked retraction after base change to
$\Z[1/3]$, to $\Z_{(3)}$ and to $\widehat\Z$, hence after base change to any local
coefficient ring. It also admits extensions of all marked maps into finite-type arithmetic
rings.

The three domains and the inclusion can be chosen computable in the single complete
marked-ring theory of Theorem~\ref{freeze:effective}, with computable homeomorphisms of
the Hom spaces in the construction below.
\end{theorem}
\begin{proof}
Let $J$ be the set of nonempty finite words over $\N$. In a countable relational language
let $X$ consist of one vertex $u_\sigma$ of colour $U_\sigma$ for each $\sigma\in J$.
Enlarge $X$ to $Y$ by adjoining vertices $v_n$ of colours $V_n$, $n\in\N$. For each word
$\sigma$ of length $k$, put the single tuple $(u_\sigma,v_0,\ldots,v_{k-1})$ in a relation
$D_\sigma$ of arity $k+1$. In a target $Z$ give each colour $U_\sigma$ two points, indexed
by $0,1$, and colour $V_n$ one point for each natural number.

The relation $D_\sigma$ contains exactly the correctly coloured tuples
$(b,a_0,\ldots,a_{k-1})$ with $b=1$ or $(a_0,\ldots,a_{k-1})\ne\sigma$. All unspecified
relations are empty. Writing $j:X\hookrightarrow Y$, its restriction on maps to $Z$ is
precisely
\[
 \{(t,a)\in 2^J\times\N^\N:\ \forall k\ge1,\ t(a\restriction k)=1\}
       \ \longrightarrow\ 2^J,\qquad (t,a)\longmapsto t.
\]
The identifications are homeomorphisms by direct reading of the coloured vertices. They
and the three structures are computable. The displayed domain is closed. For each $a$,
enumerate all words which are not its prefixes in a fixed enumeration order. Reading $t$
on those words identifies the domain with $\N^\N\times2^\N$: the prefix tests are clopen
and only finitely many are needed to read any specified output bit in either direction.

Pair the bits with the Baire coordinates to identify the product with Baire space.
Restricting the input bits to codes for trees gives exactly the ill-founded trees as its
image there. This is complete analytic (Kechris, \emph{Classical Descriptive Set Theory},
Theorem 27.1).

For an arbitrary continuous $q:D\to E$, embed the two zero-dimensional Polish spaces as
closed subspaces of Baire space (ibid., Theorem 7.8). The graph $F=\{(q(y),y):y\in D\}$ is
then closed in the product of two Baire spaces. For $x\in E$ and $|\sigma|=k$ give
$t_x(\sigma)$ the value one if $F$ meets the product of the prefix cylinders
$[x\restriction k]\times[\sigma]$. Each bit depends on a finite prefix of $x$.

By closedness, $\forall k\ t_x(y\restriction k)=1$ is equivalent to $(x,y)\in F$. Hence
the pullback by the continuous map $x\mapsto t_x$ is the graph of $q$, with its projection
to $E$. This includes empty fibres and the empty source. Applying Theorems~\ref{cat:full}
and~\ref{fo:one} gives the two constructions; Theorem~\ref{freeze:effective} makes the
common-theory construction computable, with $R_0,R_1,S$ the domains of $X,Y,Z$. Every
intermediate subalgebra finitely generated over $R_0$ lies in a polynomial stage over
$R_0$ by Proposition~\ref{ext:flat}. Evaluate the extra stage variables at zero to extend
any given map over that subalgebra.

For the arithmetic splittings work with the final inclusion of index sets before the
arithmetic construction, including the expanded index sets in the padded case. Away from
$3$ any retraction of the large index set onto the small one gives a substitution on
$(x_l,t_l)$ preserving the common local graphs and fixing $s,w$. Over $\Z_{(3)}$ send each
new visible coordinate to zero and each new hidden $t_l$ to its polynomial $3$-graph after
that visible substitution, fixing all old variables.

Both substitutions give ring retractions by the defining local integrality conditions.
Combining their formulas with the idempotent of $\widehat\Z$ supported at $3$ gives a
profinite retraction: the divided coordinates map to integral divided stages because the
graph congruences match modulo every depth. More explicitly, use the product decomposition
$\widehat\Z=\Z_3\times\prod_{p\ne3}\Z_p$ and extend the two retractions on the two factors.

A local coefficient ring in which $3$ is a unit receives $\Z[1/3]$; when $3$ is a nonunit
every integer prime to $3$ is a unit, so it receives $\Z_{(3)}$. Finally a map from $R_0$
to a finite-type arithmetic ring has torsion $s$. Extend its visible assignment by zeros
on all new labels and use unique lifting at this same $s$.
\end{proof}

\begin{corollary}\label{ext:end}
There is a single computable arithmetic domain $A$ of Theorem~\ref{cat:full} and a
computable $u\in P=\operatorname{End}_h(A)$ such that every continuous map between
zero-dimensional Polish spaces is a pullback of the one continuous map $P\to P$, $g\mapsto
g\circ u$. Its range, the principal left ideal $Pu$, is complete analytic. The set of
indices of extendible maps in a uniform computable family of elements of $P$ can be
lightface $\Sigma^1_1$-complete. Moreover, $u^2$ is an absorbing element of the monoid of
unital marked endomorphisms.
\end{corollary}
\begin{proof}
Use the disjoint union of the three sets $X,Y,Z$ from the preceding proof and one new
point $\bot$. Extend any specified arrow between two of these sets by sending everything
outside its source to $\bot$. Keep the arrows $j:X\to Y$, the three local identity maps,
all maps $X\to Z$ and all maps $Y\to Z$ of that proof. Add the global identity and the
constant map with value $\bot$. These transformations form a monoid $P'$: two local arrows
compose as their given maps when composable, and otherwise give the constant.

Each of the finitely many types of arrows is closed in the space of all transformations,
as is seen from its source, its target and the closed incidence relation above. Each such
type is therefore also clopen in $P'$. For an arrow with source $X$ and target $Z$, its
preimages under right composition by the extended $j$ are precisely its extensions from
$Y$ to $Z$. The full pullback assertion and the range complexity follow. The square of
this $j$ is the absorbing constant, since its source and target are disjoint.

We verify effectiveness of the realization by orbit predicates. Given finitely many
specified values of a transformation, membership in the set of restrictions of elements of
$P'$ is decidable. Test each of the finitely many types. For the $Y\to Z$ type, the
specified values fix finitely many bits and path entries. Check consistency of repeated
assignments and the colours. Among words whose bit was set to zero, reject exactly when
all their positions were fixed to the matching prefix.

If none matches in this way, assign all remaining path positions a value larger than every
entry of the finitely many forbidden words, and all unspecified bits the value one. This
gives an extension. The $X\to Z$ type permits arbitrary bit assignments, and the remaining
types are fixed computable maps. Thus the relations $P'\bar a$ for finite tuples $\bar a$
are uniformly decidable. The resulting computable relational structure has transformation
monoid $P'$: a map preserving these orbit predicates belongs on every finite tuple to the
restriction of an element of $P'$, and $P'$ is closed.

The direct functor gives the required computable domain, the topological monoid
isomorphism and the computable element $u$. A uniformly computable family of trees with
lightface $\Sigma^1_1$-complete ill-foundedness set gives the corresponding family of
$X\to Z$ arrows. Right multiplication has the same extension sets, with one fixed $A$ and
$u$ throughout. The absorbing endomorphism is unital; it corresponds to the constant
transformation of the encoded structure.
\end{proof}

\begin{theorem}\label{freeze:selector}
There is a single computable rank-three degree prescription on the four-torus with one
selected integer entry such that its arithmetic coordinate domains $A_e$, $e\in\mathbb N$,
all satisfy $T$. The selecting integer is an external parameter of the table; the ring
language names $h$. For every lightface analytic equivalence relation $E$ on $\mathbb N$
there is a total computable $f$ such that, for all $m,n$,
\[
 m\mathrel E n
 \quad\Longleftrightarrow\quad A_{f(m)}\cong A_{f(n)}
 \quad\Longleftrightarrow\quad
 A_{f(m)}\hookrightarrow A_{f(n)}\text{ at generic degree }3 .
\]
The isomorphisms and embeddings here are unmarked. One fixed fibre has lightface
$\Sigma^1_1$-complete recognition within this same parameter family. After the explicit
translations to common generic coordinates, one substitution of generic degree four embeds
every fibre into every other.
\end{theorem}
\begin{proof}
Use a universal lightface analytic binary predicate $V(e,m,n)$, obtained for instance by
coding recursive trees and the existence of a path. On pairs $(e,n)$ form an equivalence
relation $U$ by keeping different rows disjoint and taking the equivalence closure of
$V(e,\cdot,\cdot)$ within each row. The closure is lightface analytic, since a finite
undirected path with analytic edge witnesses can be coded by one real, and paths of length
zero give the diagonal.

Every lightface analytic equivalence relation already occurs as a row and is unchanged
there, so inclusion into this row is a total computable reduction. To obtain one complete
class, take a lightface analytic complete set $H$ and use the row for the equivalence
relation with unique designated class $\{0\}\cup\{n+1:n\in H\}$ and all remaining elements
singleton.

By Fokina, Friedman, Harizanov, Knight, McCoy and Montalb\'an, \emph{Isomorphism relations on computable structures}, \href{https://ddd.uab.cat/pub/prepub/2011/hdl_2072_169264/Pr1003.pdf}{Theorem~2}, one uniformly computable sequence of trees realizes $U$ by isomorphism. Code pairs by integers and present the trees in the universal relational language, adding a distinguished infinite dummy sort if necessary to have a uniformly infinite universe. Apply Theorem~\ref{freeze:effective} to this sequence. The construction of Corollary~\ref{cat:selector} interpolates its uniformly computable arithmetic graph residues by one parameter in a single degree table, retaining each marked fibre scheme. The unmarked isomorphisms recover the input tree isomorphisms. The generic-degree statements are Theorem~\ref{unmark:spectrum} on the resulting common arithmetic models.
\end{proof}

\begin{corollary}\label{freeze:monoid}
In the common complete theory there are computable arithmetic domains $A_0,A_1$ such that
$\operatorname{End}_h(A_0)$ is trivial and the first-order theory in the language of
monoids of $\operatorname{End}_h(A_1)$ is computably many-one equivalent to truth in full
second-order arithmetic. The latter is an upper bound for the marked endomorphism monoid
of every computable countable ring with a computable mark.
\end{corollary}
\begin{proof}
In one computable language take a structure on $\N$ with a singleton predicate for every
element, and a second structure interpreting all these predicates as empty. The
endomorphism monoids are respectively trivial and the full transformation monoid
$T=\N^\N$. Apply Theorem~\ref{freeze:effective} to the two structures. For the upper bound
a set of natural numbers codes the graph of a function on a computable ring. The
conditions of being a unital marked homomorphism, the composition law and equality are
arithmetical in the codes. Replacing monoid quantifiers by set quantifiers translates each
sentence effectively.

Here is the reverse translation for $T$, including the coding of arbitrary binary
operations. Its left zeros $c$ (those with $cf=c$ for all $f$) are precisely the constant
functions. They identify the underlying set $U$; evaluation of $f$ at $c$ is $fc$. For two
distinct constants $b_0,b_1$, all subsets of $U$ are represented by the fibres over $b_1$
of functions with image in $\{b_0,b_1\}$. Quantify two functions $p,q$ for which
$(p,q):U\to U^2$ is bijective, a first-order condition using constants as points.

A function on $U$ now codes an arbitrary binary operation using $(p,q)$ as projections.
Quantify a zero, successor and two such binary operations, impose the successor axioms,
the recursion equations for addition and multiplication, and induction for every coded
subset. Such choices exist. Full induction makes each such structure isomorphic to
standard arithmetic, since the set of finite successors of zero is among the allowed
subsets. Every second-order arithmetic sentence thus translates into the first-order
assertion that some such choice satisfies it, using the same represented subsets for its
set quantifiers. Both translations are effective.
\end{proof}

\section{Tensor products of formal graphs and their congruence quotients}\label{cone:section}

Two formal coordinates can be algebraically independent in a tensor product while their
images at every prime satisfy a relation. The relations surviving all primes are
determined by joint evaluation. This gives a realization of affine schemes and of the
morphisms obtained by forgetting some coordinates.

Let $B=\Z$ or $B=\Z[x]$, $B_0=B\otimes\Q$ and $\widehat B=\varprojlim_m B/mB$. For
$u\in\widehat B$ use the one-coordinate arithmetic model
\[
 A_u=\{F\in B_0[t]:F(u)\in\widehat B\}.
\]
The evaluation on rational polynomials takes values in $\widehat B\otimes\Q$. Write
$K(T)=\bigcap_{m\ge1}mT$ and $T^{\mathrm{sep}}=T/K(T)$.

\begin{proposition}\label{cone:square}
For $u_1,\ldots,u_r\in\widehat B$ the relative tensor product $T=\bigotimes_{i=1}^r
A_{u_i}$ over $B$ is a flat normal domain. It is an increasing union of polynomial
$B$-algebras, with generic algebra $C=B_0[t_1,\ldots,t_r]$ and reductions $B/mB$. In this
common generic algebra,
\[
 K(T)=\ker\!\left(C\xrightarrow{\ t_i\mapsto u_i\ }\widehat B\otimes\Q\right),
 \qquad (T^{\mathrm{sep}})_\Q=\operatorname{im}(C\to\widehat B\otimes\Q).
\]
The quotient has the same reductions and the same functor of points on every finitely
generated $\Z$-algebra. For a subset of the coordinates, the separated tensor embeds in
$T^{\mathrm{sep}}$. On generic schemes this is projection onto the scheme-theoretic image.
\end{proposition}
\begin{proof}
Put $D_n=n!$ and choose $b_{i,n}\in B$ lifting $u_i\bmod D_n$. Expansion of a polynomial
about $b_{i,n}$ identifies $A_{u_i}$ with the union of the polynomial algebras
$B[(t_i-b_{i,n})/D_n]$. Indeed, after clearing a denominator dividing $D_n$, integrality
of the evaluation is precisely the divisibility of the constant term required in this
expansion. The diagonal stages of the tensor are polynomial algebras in $r$ independent
variables inside $C$ with common fraction field.

This proves normality and flatness. For the same expansion in all variables, $T$ is the
preimage of $\widehat B$ under joint evaluation. Hence $F\in T$ belongs to $mT$ exactly
when its evaluation lies in $m\widehat B$. This proves the formula, including the fact
that the rational kernel lies entirely inside $T$. Reduction is surjective from $B$, with
kernel $mB$, and quotienting by $K(T)$ preserves it. The quotient embeds in $\widehat B$
and is separated.

For any $R$ with $\bigcap_m mR=0$, every map $T\to R$ kills $K(T)$. A finite-type
$\Z$-algebra has this property: at a maximal ideal of residue characteristic $p$, Krull
intersection kills $\bigcap_n p^nR$ after localization, and every maximal residue field
has finite characteristic. Finally, restriction of the same evaluation to a polynomial
subring intersects its kernel with that subring. This is the ideal of the scheme-theoretic
image on forgetting coordinates.
\end{proof}

For example, take $B=\Z[x]$, choose $c_p\in\Z_p$ transcendental over $\Q$ at each $p$, and
put $u_{1,p}=xc_p$, $u_{2,p}=\lambda_pxc_p$, where $\lambda_2=1$ and $\lambda_p=2$ at
every odd prime. On rational polynomials the kernel at $p$ is $(t_2-\lambda_pt_1)$: after
imposing this relation, substituting $t_1=xc_p$ is injective by transcendence. Thus the
raw generic scheme is affine three-space and
\[
 (T^{\mathrm{sep}})_\Q=
 \Q[x,t_1,t_2]/\big((t_2-t_1)(t_2-2t_1)\big).
\]
Over the visible line the hidden affine plane has become the union of the two lines. Each
single-coordinate tensor is separated. The transformation to a reducible scheme occurs
when the coordinates are tested together. On a finite-type ring both models have a unique
point over each torsion value of $x$, as also follows from the argument below.

\par\medskip\noindent\begin{minipage}{\linewidth}\small
\begin{minipage}[c]{.43\linewidth}\centering
\setlength{\unitlength}{1pt}\begin{picture}(158,104)
\put(7,15){\vector(1,0){138}}\put(24,2){\vector(0,1){93}}
\put(145,10){$t_1$}\put(12,92){$t_2$}
{\color{ink}\linethickness{1.1pt}\put(16,7){\line(1,1){82}}\put(17,1){\line(1,2){44}}}
\put(92,72){\scriptsize $p=2$}\put(63,91){\scriptsize $p$ odd}
\put(24,15){\circle*{3}}\put(26,4){\scriptsize $0$}
\end{picture}\end{minipage}\hfill
\begin{minipage}[c]{.54\linewidth}
\textbf{Two hidden coordinates at $x=1$.} Each line projects onto each axis, so a single register has zero congruence kernel. Joint evaluation has kernel $((t_2-t_1)(t_2-2t_1))$. The two slopes identify the prime sets contributing the rational components.
\end{minipage}
\end{minipage}\par\medskip

\begin{theorem}\label{cone:realize}
Let $V\subset\A^r_\Q$ be a nonempty reduced affine cone, including cones with only the
origin as a rational point. There are computable formal graphs $t_i=xc_{p,i}$, with every
$c_{p,i}\in\Z_p$ algebraic over $\Q$, such that
\[
  T_\Q=\Q[x,t_1,\ldots,t_r],\qquad
  (T^{\mathrm{sep}})_\Q=\Q[x]\otimes_\Q\mathcal O(V).
\]
Every coordinate subproduct simultaneously realizes the scheme-theoretic image of $V$ in
that coordinate subspace. The kernel $K(T)$ is already the intersection of the kernels of
all maps $T\to\mathbb F_p$ outside any prescribed finite set of primes. All these graphs
and their degree-table presentations can be constructed uniformly from homogeneous
generators of the radical ideal of $V$.

If $V$ has positive dimension, both $T$ and $T^{\mathrm{sep}}$ have one point over each
torsion value of $x$ on a finite-type arithmetic ring and none over any other value. Both
reductions modulo $m$ are the visible affine line for every $m$. For the cone consisting
of the origin, every visible value lifts uniquely.
\end{theorem}
\begin{proof}
We give the choices of coefficients. Enumerate each $g\in\Q[t_1,\ldots,t_r]$ nonzero on
$V$ infinitely often, testing ideal membership by a Gr\"obner basis. At each occurrence
choose an algebraic point $b\in V(\overline\Q)$ with $g(b)\ne0$. Such a point exists by
the Nullstellensatz and can be found by enumerating finite number field presentations and
point coordinates therein. Choose a prime $p$, strictly larger than every previously
chosen prime, and an embedding $\Q(b)\hookrightarrow\Q_p$ for which $b$ is integral and
$g(b)$ is a unit.

For existence take a prime completely split in the normal closure outside the finite
denominator and norm exceptions. For computation take an integral primitive element,
search for a simple root of its minimal polynomial modulo a suitable prime, and lift by
Hensel's lemma. Put $c_p=b$ in this embedding and put $c_p=0$ at all unused primes. The
selected primes increase without bound, so all coordinates of $c_p$ are uniformly
computable to every precision. The rational cone contains the default point $0$. For every
nonzero $g$ on $V$, its reduction at $c_p$ is nonzero for infinitely many $p$.

For $F\in\Q[x,t_1,\ldots,t_r]$ expand
\[
                 F(x,xz)=\sum_j x^j g_j(z).
\]
All these coefficients vanish on $V$ exactly when $F$ belongs to $I(V)\Q[x,t]$. To see
this, invert $x$ and use the homogeneity of $I(V)$; multiplication by $x$ on $\mathcal
O(V)[x]$ is injective. If some $g_j$ survives, infinitely many primes, outside all
denominators, make $F(x,xc_p)$ nonzero modulo $p$. For primes larger than its fixed degree
in $x$ this polynomial survives at some $x\in\mathbb F_p$. Proposition~\ref{cone:square}
proves both the generic algebra and the claim about prime fields.

Restriction gives the coordinate projections. Computable profinite coefficients give the
integral lifts at each factorial stage by the Chinese remainder theorem. The signed
addition and multiplication gates then compile the countable presentation into a
computable rank-three table. The quotient can also be presented effectively by imposing
$f/D_n=0$ for a finite set of integral generators $f$ of the rational kernel and all $n$.
Each such fraction has zero evaluation and is computably expressible by the same
polynomial-stage expansion.

Suppose a point in a finite-type ring $R$ sends $x$ to $a$ with $a_\Q\ne0$. Choose a
finite-dimensional quotient of $R_\Q$ in which $a$ survives: localize at a maximal ideal
containing its annihilator and take a sufficiently thick quotient by a power of that
maximal ideal. Choose a rational functional $\lambda$ on this quotient with
$\lambda(a)\ne0$. On the image of $R$ its values lie in $\Z[1/N]$ for some $N$, by
clearing the denominators of a multiplication table and of the images of finitely many
algebra generators. Writing $b_i$ for the image of $t_i$, the stage congruences give
\[
             \lambda(b_i)=c_{p,i}\lambda(a)\quad(p\nmid N).
\]
Every $c_p$ outside this finite set would therefore equal the same rational tuple. Our
choice detects every nonzero polynomial on $V$ outside every finite set, forcing $V$ to be
that single point. Conversely, if $ma=0$, choose $b_{i,n}=x d_{i,n}$ with $d_{i,n}\equiv
c_i\bmod D_n$. Send $(t_i-b_{i,n})/D_n$ to $((c_i-d_{i,n})/D_n\bmod m)a$. The assignments
agree between stages, and any difference of two lifts belongs to every $m'R$. If $V=\{0\}$
the coefficients all vanish and evaluation at $t=0$ provides the unique lift over any $a$.
The same argument applies to the two-line example: at every odd prime its first
coefficient is irrational.
\end{proof}

The condition on a cone may be removed when there is no visible coordinate. Write $\mathbb
A_f=\widehat\Z\otimes\Q$ for the finite adeles.

\begin{theorem}\label{cone:adelic}
A finite-type affine $\Q$-scheme $X$ occurs as the generic fibre of $T^{\mathrm{sep}}$ for
a finite tensor of one-coordinate models over $\Z$ if and only if $X$ is reduced and
$X(\Q_p)\ne\varnothing$ at every prime. The schemes and maps obtained by forgetting
coordinates are precisely the dominant morphisms $X\to Y$ between reduced finite-type
affine $\Q$-schemes with this local condition on $X$. For each such $X$ one may choose
computable algebraic graph coefficients.

One may also arrange that every nonzero element of the separated tensor survives in
$\mathbb F_p$ for infinitely many $p$. If $X\not\simeq\Spec\Q$, its finite-type arithmetic
test rings may all be taken to have the same point functor: one point on rings of positive
characteristic and none on rings with nonzero rationalization.
\end{theorem}
\begin{proof}
A generic algebra in Proposition~\ref{cone:square} embeds into $\mathbb A_f$, a reduced
ring with projections to every $\Q_p$. For the converse, local solubility gives a
finite-adelic point of $X$. Here is the integrality at almost all primes for possibly
singular, reducible or nonproper $X$. Stratify $X$ into finitely many smooth integral
affine locally closed subschemes. Each stratum is geometrically integral over the number
field $k$ algebraically closed in its function field: normality puts $k$ in its coordinate
ring, and the function field is regular over $k$.

Spread out the stratum and its morphism to $X$ away from finitely many primes. At all
sufficiently large places of $k$ the smooth geometrically integral special fibre has a
rational point by the Lang--Weil estimate \cite{fz:lw}, which lifts by smoothness. A
$\Q_p$-point on this stratum induces an embedding $k\hookrightarrow\Q_p$, hence a place
with completion $\Q_p$. The lifted point gives an integral point on the chosen model of
$X$. There are only finitely many strata. Combining with the given points at the remaining
primes gives the claimed finite-adelic point.

\smallskip\noindent\emph{Algebraic coordinates.}
Scale a generating set of $\mathcal O(X)$ by one integer making the
adelic coordinates integral everywhere. The choice of this integer
is existential. Once fixed, the search at each $p$ is effective.
A smooth stratum at the given point admits an étale chart.
Rational tuples near its image lift analytically to algebraic points,
still integral by proximity. In dimension zero the points are already
algebraic. Enumerate number-field points and approximate $p$-adic roots
of their separable primitive-element polynomials until
\[
 v_p(f(a))>2v_p(f'(a)).
\]
Hensel lifting certifies the root. Testing each coordinate modulo
$\Z_p$ decides integrality, so the search terminates.

\smallskip\noindent\emph{Detection and maps.}
At increasing split primes substitute the detecting points of
Theorem~\ref{cone:realize}. Every nonzero function survives modulo
infinitely many primes, so evaluation embeds $\mathcal O(X)$ into
$\mathbb A_f$. Proposition~\ref{cone:square} gives the tensor.
For dominant $f:X\to Y$ adjoin scaled pullbacks of generators of
$\mathcal O(Y)$. Forgetting the original coordinates realizes $f$
since $f^*$ is injective. Conversely omission includes one image
algebra in another, hence induces a dominant map.

Finally, by the argument of Theorem~\ref{cone:realize} with $a=1$,
a point over a finite-type ring of nonzero rationalization would
make every coordinate rationally constant outside finitely many primes.
Infinite detection then forces $\mathcal O(X)=\Q$. In positive
characteristic use the canonical reductions.
\end{proof}

For an example with no real point, the smooth affine quadric
\[
                 z_1^2+z_2^2+z_3^2+z_4^2=-1
\]
has integral points at every finite prime. At $2$ take $(1,1,2,\sqrt{-7})$. At any odd
prime the two sets $\{a^2\}$ and $\{-1-b^2\}$ in $\mathbb F_p$ both have cardinality
$(p+1)/2$. A common value gives a smooth solution and lifts. Theorem~\ref{cone:adelic}
therefore realizes this geometrically integral quadric, with its empty real locus, as the
generic scheme obtained from joint congruences on four arithmetic lines.

\begin{corollary}\label{cone:effective}
From finitely many rational polynomial equations one can decide whether their affine
scheme is a generic separated tensor over $\Z$. On affirmative inputs one algorithm
produces computable algebraic graph coefficients, a rank-three table for the raw model,
and a rank-three table for its separated quotient. The construction is also uniform for a
given dominant morphism specified by coordinate polynomials.
\end{corollary}
\begin{proof}
Compute the radical of the defining ideal and test its equality with the input ideal by
Gr\"obner bases. For a reduced algebra one must decide whether the equations have a
solution in $\mathbb A_f$. The full adele ring $\mathbb A_\Q$ of $\Q$ has decidable
first-order theory (Derakhshan and Macintyre, \emph{Model theory of adeles I}, Ann. Pure
Appl. Logic 173 (2022), 103074, \S7.1). Its real-place idempotent $e$ is definable: $e$ is
a nonzero primitive idempotent and $-e$ is not a sum of four squares in $e\mathbb A_\Q$.

Indeed, primitive idempotents are the one-place idempotents, and the preceding quadric has
a point over every finite completion. The corner $(1-e)\mathbb A_\Q$ therefore interprets
$\mathbb A_f$, with its unit $1-e$. Solubility of the input equations in this corner is
one first-order sentence.

For an affirmative input, write $X=V(f_1,\ldots,f_s)$ with $f_j$ integral. For each
$M\ge1$ form the integer polynomials
\[
                  f_{j,M}(Y)=M^{\deg f_j}f_j(Y/M).
\]
Zero equations may be dropped. The sentence $\exists Y\,\bigwedge_j f_{j,M}(Y)=0$ holds in every $\Z/m$ for $m>1$ precisely when it has a solution in $\widehat\Z$. Indeed, the solution sets of the congruences are closed in the compact space $\widehat\Z^r$, and a common multiple treats each finite subcollection. Derakhshan and Macintyre decide the theory of this class of finite rings (\emph{Decidability of the class of all the rings $\Z/m\Z$: A problem of Ax}, \href{https://doi.org/10.1017/fms.2023.62}{Forum Math. Sigma 11 (2023), e64}). Test successive $M$ by this procedure. A finite-adelic solution has a common denominator, so the search terminates. The preceding algebraic-point searches, factorial stages and degree gates are now uniform in the input; computing the rational kernel of a coordinate projection uses elimination. The same argument applies to the joint graph of a given morphism. Dominance itself is decidable by checking its kernel on coordinate algebras.
\end{proof}

\begin{corollary}\label{cone:stalk}
In the realization over $\Z$, both the raw tensor and its congruence quotient have exactly
one point over each finite prime $p$, and the completed local ring there is $\Z_p$. For
either ring $S$ the separated quotient of its local ring at this point is the valuation
ring
\[
    S_{pS}\Big/\bigcap_{n\ge1}p^n S_{pS}
       \ \simeq\ \Q(c_{p,1},\ldots,c_{p,r})\cap\Z_p.
\]
In the algebraic construction this is a discrete valuation ring of a number field at a
place with completion $\Q_p$.
\end{corollary}
\begin{proof}
The isomorphisms $S/p^n S=\Z/p^n$ identify $pS$ as a maximal ideal and persist after
localization at $pS$. They identify the completion with $\Z_p$ and its canonical map with
evaluation at the chosen $p$-coordinates. Its image has fraction field
$\Q(c_{p,1},\ldots,c_{p,r})$ since $S_\Q$ is generated by the initial coordinates. Its
maximal ideal is generated by $p$. Each nonzero element of the image with valuation $v$ is
$p^v$ times a unit: divisibility by $p^v$ follows from reduction modulo $p^v$ in the local
ring, and the remaining factor has nonzero residue. Comparing numerator and denominator of
a fraction now gives precisely the displayed valuation ring. For a number field the
completion of this induced place is $\Q_p$ since its image there contains $\Q$.
\end{proof}

\begin{corollary}\label{cone:diagram}
Consider a finite diagram of reduced affine finite-type rational schemes $X_j$ with
specified polynomial morphisms. There is a compatible family of injective
coordinate-algebra evaluations $\mathcal O(X_j)\hookrightarrow\mathbb A_f$ if and only if
the reduced inverse limit $Y=(\varprojlim_j X_j)_{\mathrm{red}}$ has a point over every
$\Q_p$ and each projection $Y\to X_j$ is dominant. This criterion is decidable from
equations. On affirmative inputs the evaluations can be chosen computably and their
integral subrings are compatible with the diagram.
\end{corollary}
\begin{proof}
A compatible tuple is a point of the limit over $\mathbb A_f$. This point factors through
$Y$ because $\mathbb A_f$ is reduced, and injectivity at every vertex implies dominance of
the projections. Conversely, use the faithful evaluation of $\mathcal O(Y)$ from
Theorem~\ref{cone:adelic} and restrict to the vertex algebras, whose maps to $\mathcal
O(Y)$ are injective by dominance. Taking the inverse images of $\widehat\Z$ gives the
compatible arithmetic rings.

The limit, its reduction and the kernels of the vertex maps are computed by polynomial
ideal operations; Corollary~\ref{cone:effective} decides the remaining local condition.
For example, the translation $t\mapsto t+1$ of the affine line is realized as a morphism
between two copies, while the finite diagram consisting of the identity and the
translation as parallel arrows has empty limit.
\end{proof}

\subsection{Which subproducts are separated?}\label{joint:subproducts}
Let $I$ be a nonempty finite or countably infinite set. For $S\subset I$ let $T_S$ be the
tensor product over $B=\Z[x]$ of the registers indexed by $S$, with $T_\varnothing=B$.
Tensor products on infinite index sets are filtered unions. The empty tensor $B$ is
congruence-separated.

\begin{theorem}\label{joint:complex}
For individually separated registers of the formal-graph construction, the sets $S$ for
which $T_S$ is separated form a closed hereditary family in $2^I$ containing every
singleton. Every such family occurs. If its finite members form the simplicial complex
$\Delta$, one may arrange simultaneously for every $S$ that
\[
 K(T_S)= I_{\Delta|S}\,\Q[x,t_i:i\in S],
 \qquad
 (T_S/K(T_S))_\Q=\Q[x]\otimes_\Q\Q[\Delta|S],
\]
where $I_{\Delta|S}$ is the Stanley--Reisner ideal generated by the squarefree monomials
of nonfaces. All slopes at all primes may be ordinary nonnegative integers, and each
$K(T_S)$ is the intersection of the kernels of all maps to prime fields outside any
prescribed finite set of primes. Every nonempty subproduct has the same marked point
functor on finite-type arithmetic rings, given by $x=0$ after rationalization.
\end{theorem}
\begin{proof}
In the realization below the register for $i$ uses $t_i=x c_{p,i}$ at $p$. The tensor and
kernel calculation of Proposition~\ref{cone:square} applies to each finite set and then by
finite support to each $S$. Namely the generic variables are independent, and $K(T_S)$ is
the joint kernel of all graph evaluations in the rational polynomial ring. For $S\subset
S'$ it follows that $K(T_S)=T_S\cap K(T_{S'})$. Every polynomial has finite support. A
subset is therefore separated if and only if all its finite subsets are separated, proving
heredity and closedness. Individual separation gives the singletons.

Conversely assign infinitely many primes to each finite face
$F\in\Delta$ and each $v\in\N^F$. Use slopes $v$ on $F$ and zero
off $F$. For finite $J\subset I$, substitution $t_i=xv_i$ tests
every integral grid on every coordinate face. The grid is dense
over $\Q(x)$, so the common kernel is
\[
 \bigcap_{F\in\Delta|J}(t_i:i\in J\setminus F)
   = I_{\Delta|J}.
\]
Indeed a monomial survives exactly when its support is a face.
Finite support extends this identity to arbitrary $S$. Closedness
recovers the prescribed family from its finite members.

Each nonzero substituted polynomial recurs at infinitely many primes.
Exclude denominators, divisors of its content and primes below or
equal to its degree. The reduction is nonzero somewhere over each
remaining prime field. Finally each index has slopes zero and one
infinitely often. For nontorsion $x$, the finite-dimensional quotient
and functional of Theorem~\ref{cone:realize} would force
$0=\lambda(t_i)=\lambda(x)\ne0$. Torsion $x$ lifts uniquely
factor by factor.
\end{proof}

In particular for every $r\ge2$ there are $r$ individually separated domains for which
every proper tensor subproduct is separated and the full product has $K(T)=t_1\cdots
t_r\,\Q[x,t_1,\ldots,t_r]$. More generally any antichain of finite subsets of size at
least two can be prescribed as the minimal supports of undetectable relations.

\begin{theorem}\label{joint:effective}
For uniformly computable formal-graph registers with polynomial residues, separation of a
finite subproduct is a $\Pi^0_2$ predicate on its index set. Every downward-closed
$\Pi^0_2$ predicate on finite sets containing the singletons occurs for a uniformly
computable sequence of individually separated registers with nonnegative integral slopes
and the common arithmetic point functor of Theorem~\ref{joint:complex}. In particular for
one such sequence separation of a pair is $\Pi^0_2$-complete under computable many-one
reductions.
\end{theorem}
\begin{proof}
Use Proposition~\ref{cone:square} to test nonzero integral polynomials in $x,t_i$ on the
chosen finite set. Separation means that for each such polynomial there exists a prime and
a power at which a coefficient of its substituted polynomial is nonzero. Every individual
test is decidable, giving the upper bound.

For the converse write the predicate as $H(F)\Longleftrightarrow\forall k\,\exists s\,
R(F,k,s)$ with $R$ computable. Number the primes computably by quadruples $(F,n,v,h)$,
where $F$ is a finite set, $n,h\in\N$ and $v\in\{0,\ldots,n\}^F$. Put the slopes $v$ on
$F$ and zero off $F$ if
\[
       \forall G\subseteq F\ \forall k<n\ \exists s\le h\ R(G,k,s);
\]
otherwise put every slope zero. This bounded test is effective. If $H(J)$ holds, heredity
gives all the tests for $G\subseteq J$; for each $n$ sufficiently large $h$ realizes the
entire grid $\{0,\ldots,n\}^J$ using $F=J$. Thus $T_J$ is separated by polynomial density.
If $H(J)$ fails, choose $k$ for which no $s$ works. Any activated support containing $J$
then has $n\le k$. All other supports miss some coordinate of $J$. Fix $j\in J$. The
nonzero polynomial
\[
          \left(\prod_{i\in J}t_i\right)\prod_{a=0}^{k}(t_j-a x)
\]
vanishes at every prescribed direction. Each activated vector recurs for arbitrarily large
$h$, and the zero vector also recurs. Thus prime fields outside every finite set again
detect each nonzero class in the separated quotient. Both zero and one occur infinitely
often at every single index, so the point functor proof still applies. Each register and
each finite tensor diagram has a uniform computable presentation: after clearing an
integer denominator, membership in the integral subring tests only polynomial residues at
the prime powers dividing that denominator.

For completeness let the only admitted pairs be $\{2e,2e+1\}$ for indices $e$ of total
partial computable functions, admit every singleton and no larger set. Totality is
$\Pi^0_2$-complete, and the map $e\mapsto\{2e,2e+1\}$ gives the reduction.
\end{proof}

\begin{theorem}\label{freeze:components}
Let $\Delta$ be a simplicial complex on a finite set of register indices. Among
realizations over $B=\Z[x]$ in which precisely the subtensors indexed by faces of $\Delta$
are congruence-separated, the least number of rational irreducible components of the
separated generic fibre equals the least number of characteristic-zero linearly
representable matroids whose independent sets together form $\Delta$. Loops are allowed in
the individual matroids. In particular an integral generic fibre is possible exactly for
the independence complexes of characteristic-zero representable matroids.
\end{theorem}
\begin{proof}
Write $D$ for the rational coordinate algebra of the separated quotient. Every nonzero
polynomial in $\Q[x]$ acts injectively on $D$: multiplication is injective in each of the
completed graph targets and $D$ embeds into their product after clearing denominators.
Thus every minimal prime survives passage to $K=\Q(x)$. With $r$ registers, $D_K$ is a
reduced quotient of $K[t_1,\ldots,t_r]$ by an ideal $I=\bigcap_a P_a$ with finitely many
minimal primes.

The kernel on a subtensor indexed by $S$ vanishes precisely when $I\cap K[t_i:i\in S]=0$,
by localization and injectivity of multiplication by nonzero polynomials in $x$ in the raw
tensor. This contraction vanishes if and only if one of the contractions of the $P_a$
vanishes: otherwise the product of their nonzero elements gives a nonzero element of the
intersection. On component $a$ the condition says that the coordinates in $S$ are
algebraically independent.

They form the algebraic matroid of the coordinate functions. In characteristic zero $dt_i$
in the differential space of its function field over $K$ represent this matroid linearly,
by extension of a transcendence basis and separability. This is the classical
characteristic-zero representation of algebraic matroids by differentials
\cite{fz:matroid}.

Conversely, take a finite cover by such matroids. For each choose a matrix over a number
field giving its representation. This choice is possible because the nonvanishing and
vanishing conditions on the finitely many minors have a solution over a
characteristic-zero field and hence over $\overline\Q$ by the Nullstellensatz. If its
columns specify linear forms $L_1,\ldots,L_r$ in independent variables, the kernel of
$\Q[t_1,\ldots,t_r]\to\overline\Q[z_1,\ldots,z_d]$, $t_i\mapsto L_i$, is homogeneous and
prime.

Algebraic extension of the constant field preserves the transcendence degrees of these
lists. Its rational irreducible cone therefore has exactly the prescribed algebraic
matroid. Apply the simultaneous cone construction to the reduced union of these cones. A
coordinate projection is dominant on that union exactly when it is dominant on some
component. This realizes the cover with at most its indicated number of irreducible
components.

Together the two inequalities give the minimum. The construction also covers the
zero-dimensional cone of the all-loop matroid. The minimum is computable from the face
list: enumerate all matroids on the finite ground set, decide their characteristic-zero
representability by testing the minor equations and inequations over $\overline\Q$, and
minimize the finite cover. Algebraic solutions of the successful systems can be found by
enumeration, giving a realization attaining the minimum.
\end{proof}
\begin{corollary}\label{freeze:many}
For $n\ge4$ there are $n$ individually congruence-separated registers for which the
separatedness of their subtensors alone forces at least
\[
             \left\lceil \frac1n\binom{n}{\lfloor n/2\rfloor}\right\rceil
\]
rational irreducible components in every realization. Over all such families on $n$
registers, the maximum possible minimum has binary logarithm $n-O(\log n)$.
\end{corollary}
\begin{proof}
Put $d=\lfloor n/2\rfloor$. Colour a $d$-subset of $\{0,\ldots,n-1\}$ by the sum of its
elements modulo $n$, and choose a largest colour class $\mathcal B$. Two distinct members
cannot differ by one exchange. Let $\Delta$ consist of their subsets together with all
singletons. In any matroid contributing to a cover of $\Delta$, two different members of
$\mathcal B$ cannot both be independent. They would both be bases, and basis exchange
would give a $d$-face outside the chosen colour class.

Thus each of the $|\mathcal B|$ sets needs its own component. Theorem~\ref{joint:complex}
realizes the complex, and one coordinate subspace per facet bounds every such minimum by
$2^n$. The stated logarithmic estimate follows from the central binomial coefficient.
\end{proof}
\begin{example}\label{freeze:fano}
The independence complex of the Fano matroid requires exactly two rational irreducible
components. Identify its elements with the seven nonzero binary triples and fix $e=111$.
In a characteristic-zero representation the three unit columns could be taken as
coordinate vectors and scaled so that $e$ has coordinates $(1,1,1)$. Incidence with $e$
and the coordinate axes would then force the three weight-two columns to be proportional
to $(1,1,0),(1,0,1),(0,1,1)$. These must be collinear projectively, whereas their
determinant has absolute value two.

Two rational linear spaces suffice. On the first take the deletion of $e$, reinstating it
as a loop: the unit columns and the three differences of pairs of unit columns represent
this deletion (the graphic matroid of $K_4$). On the second take the contraction by $e$
together with $e$ as a coloop: its three parallel pairs may be represented by
$(1,0),(0,1),(1,1)$ in a plane, and $e$ on a complementary axis.

The first component carries every independent set missing $e$ and the second carries every
independent set containing $e$. The example places the classical characteristic-two
obstruction in the number of components that the tensor observations require.
\end{example}

\subsection{The scaling map on infinitesimal neighbourhoods}\label{joint:jets}
The two-line construction gives a concrete base change at which formation of the schematic
image fails. The following calculation applies to every nonempty affine cone with standard
graded coordinate algebra $C=\bigoplus_{d\ge0} C_d$ over $\Q$, including nonreduced cones,
with $C_0=\Q$. On the generic rational diagram consider its scaling map
$(x,c)\mapsto(x,xc)$ on $\mathbb A^1\times\Spec C$.
\begin{proposition}\label{joint:hilbert}
The scaling map has schematic image $\mathbb A^1\times\Spec C$. Restrict its source and
target to $x^n=0$ before forming the image, and let $L_n$ be the length of this new image,
with $L_0=0$. Then
\[
       L_n=\sum_{d<n}(n-d)\dim_\Q C_d,\qquad
       \sum_{n\ge0}L_n z^n=\frac{z}{(1-z)^2}\sum_{d\ge0}(\dim_\Q C_d)z^d .
\]
With $L_{-1}=0$, the inverse formula is
$\dim_\Q C_d=L_{d+1}-2L_d+L_{d-1}$ for every $d\ge0$.
\end{proposition}
\begin{proof}
The comorphism sends a homogeneous element of degree $d$ to $x^d$ times itself. Over
$\Q[x]$ it is injective. Over $R_n=\Q[x]/(x^n)$ its image on that summand is
$x^dR_n\otimes C_d$, of dimension $\max(n-d,0)\dim C_d$. Sum in $d$ and then in $n$.
\end{proof}
For the two lines the dimensions are $1,2,2,\ldots$, so $L_n=n^2$.
On degree $d$ the kernel over $R_n$ is
$x^{\max(n-d,0)}R_n\otimes C_d$. Pulling back to the polynomial
ring gives the image ideal at every order,
\[
 ((t_2-t_1)(t_2-2t_1))+(x,t_1,t_2)^n.
\]
At $n=1$ only the vertex survives, while the fibre of the full image
contains both lines. These are neighbourhoods along the rational
coordinate $x$. Integer-modulus reductions still agree by
Proposition~\ref{cone:square}.

\section{Coordinate recognition and minimal visible dimension}
\subsection{Recognizing the standard model}\label{frontier:coords}
Let $C=\Q[X_1,\ldots,X_n]$ and $B=\Z[y_1,\ldots,y_{n-1}]$.
For a surjection $\pi:C\twoheadrightarrow B_\Q$ with kernel $(f)$, put
\[
 A_\pi=\pi^{-1}(B)\subset C.
\]
This domain is flat over $\Z$ and has fraction field
$\operatorname{Frac}(C)$ by clearing denominators. It is normal:
an integral element lies first in $C$ by normality, and its image
then lies in $B$ for the same reason. Lifting the variables of $B$
gives a section.
\begin{proposition}\label{frontier:as}
These rings have common generic scheme $\mathbb A^n_\Q$, reduction $\mathbb
A^{n-1}_{\Z/m}$ and the full visible point functor on finitely generated arithmetic rings.
Let $A_0=B+t B_\Q[t]$ be the model for the standard projection. Then $A_\pi\cong A_0$ as
abstract rings if and only if $f$ is a coordinate of $C$ up to a nonzero rational scalar.
\end{proposition}
\begin{proof}
The ideal $(f)C$ is divisible by every integer, and $B$ is separated.
Consequently
\[
 \bigcap_{m\ge1}mA_\pi=(f)C,\qquad A_\pi/mA_\pi=B/mB.
\]
For a finite-type arithmetic ring $R$, every maximal ideal has
positive residue characteristic $p$. An element of $\bigcap_m mR$
lies locally in every power of $p$, hence vanishes by Krull
intersection. Every map $A_\pi\to R$ therefore factors through $B$.

Any isomorphism with $A_0$ must carry the intrinsic intersection to
its counterpart. After tensoring with $\Q$ it carries $(f)$ to $(t)$,
so $f$ maps to a rational multiple of $t$. Conversely a coordinate
change carrying $(f)$ to $(t)$ induces an automorphism of $B_\Q$.
Lift its inverse on the $y$ variables while fixing $t$. The composite
is the identity on the quotient, so it identifies the two inverse
images of $B$.
\end{proof}
Thus the standardness question in this explicit family in dimension three is precisely
rectifiability over $\Q$ of an embedded affine plane in affine three-space, the
corresponding case of the Abhyankar--Sathaye embedding problem. The intersection discarded
by separatedness in Theorem~\ref{jump:finite} remembers the embedding. The equivalence
gives a test for any proposed arithmetic invariant: it must detect a coordinate in the
rational polynomial algebra. In dimension two the epimorphism theorem gives standardness
in characteristic zero \cite{as-sathaye}.

\subsection{Visible dimension for smooth affine motivic representatives}
\begin{proposition}\label{frontier:mot}
If a smooth affine closed subscheme of $\mathbb A^d_\Z$ represents the motivic type of
$\mathbb P^n_\Z$ for $n\ge1$, then $d\ge2n+1$. In the class of realizations obtained from
such representatives, the least visible dimension for $\mathbb P^1$ is three.
\end{proposition}
\begin{proof}
Complex Betti realization has nonzero homology in degree $2n$. A smooth complex affine
variety of complex dimension $e$ has the homotopy type of a CW complex of real dimension
at most $e$, by the Andreotti--Frankel theorem \cite{af-classical}. Thus some component
has dimension at least $2n$. If $d\le2n$, the only possibility is a closed subset
containing all of the irreducible affine $d$-space. Smoothness makes the affine
representative reduced, and affine space has trivial positive-degree homology. The
projector in Corollary~\ref{par:motives} attains three for $n=1$.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{question}[The cost of projective space]\label{q:motives}
Suppose a flat arithmetic model has generic fibre
$\mathbb A^{d+1}_\Q$, reduction $\mathbb A^d_{\Z/m}$ at every
modulus, and on smooth tests the motivic homotopy type of
$\mathbb P^n_\Z$. For $n\ge1$ must $d\ge2n+1$? Is this bound
attainable for every $n$? Proposition~\ref{frontier:mot} uses a
smooth affine representative embedded in the visible space.
Here no such representative is assumed.
\end{question}

\end{document}